\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,bm,microtype,booktabs,array,enumitem,graphicx}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Ordered 3D Ising Magnets Become a Gapped Quantum Field Theory Made Only of Particles},
  pdfauthor={Dave Goel}
}
\setlist[enumerate,1]{label=(\roman*)}
\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}{0.7\baselineskip}{0.25\baselineskip}{\normalfont\bfseries}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{\z@}{0.55\baselineskip}{0.2\baselineskip}{\normalfont\bfseries\itshape}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}{0.7\baselineskip}{-0.5em}{\normalfont\bfseries}}
\makeatother

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{question}[theorem]{Open Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\cH}{\mathcal H}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Var}{Var}
\numberwithin{equation}{section}
\title[The ordered 3D Ising magnet in the scaling limit]{Ordered 3D Ising Magnets Become a Gapped Quantum Field Theory Made Only of Particles}
\author{Dave Goel}
\subjclass[2020]{Primary 81T08; Secondary 82B20, 82B26, 60K35}
\keywords{three-dimensional Ising model, ordered phase, scaling limit, mass gap, spontaneous magnetization, susceptibility, constructive quantum field theory, random currents, asymptotic completeness, scattering theory}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25605183}{December 24, 2026, 15:32 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/LSQHQ.RCZLB}{mathpreprints.org/LSQHQ.RCZLB}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Whether the zero-field ordered phases of the nearest-neighbor Ising model on $\Z^3$ have a gapped scaling limit made only of particles as temperature $T$ approaches the critical temperature $T_c$ from below has remained open. Using the energy-response length scale and critical spin normalization, we prove that the plus phase converges without passing to subsequences to a Euclidean-invariant, reflection-positive field with positive mean whose $(2+1)$-dimensional relativistic quantum field theory has one vacuum and a mass gap $m\in(0,\infty)$; the minus phase reverses the field sign. Near $T_c$, we prove exponential decay of plus- and minus-phase truncated pair correlations uniformly at that scale, comparability of the correlation length to it, and regular variation as $T\uparrow T_c$ of the spontaneous magnetization and pure-phase susceptibility. We prove asymptotic completeness at all energies, with a unitary scattering matrix, a particle of mass $m$, and mass accumulation only at multi-particle sums. Together with earlier results for $T>T_c$ at zero field and for nonzero rescaled fields, this proves completeness for the massive scaling limits of all translation-invariant pure states of this model at zero field or nonzero rescaled field.\footnotemark[2]
\end{abstract}

\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/LSQHQ.RCZLB}{mathpreprints.org/LSQHQ.RCZLB} and \href{https://github.com/david44hello/paper_3d-ising-ordered-phase-mass-gap/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-24, 15:32 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25605183}{doi:10.5281/zenodo.25605183} (latest \href{https://doi.org/10.5281/zenodo.25605182}{25605182}) \textperiodcentered{} \href{https://github.com/david44hello/paper_3d-ising-ordered-phase-mass-gap/tree/v1}{GitHub v1}
\item \textbf{2026-12-24, 18:40 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25610277}{doi:10.5281/zenodo.25610277} \textperiodcentered{} \href{https://github.com/david44hello/paper_3d-ising-ordered-phase-mass-gap/tree/v2}{GitHub v2}
\item \textbf{2026-12-25, 10:20 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25626609}{doi:10.5281/zenodo.25626609} \textperiodcentered{} \href{https://github.com/david44hello/paper_3d-ising-ordered-phase-mass-gap/tree/v3}{GitHub v3}
\item \textbf{2026-12-27, 23:50 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25700544}{doi:10.5281/zenodo.25700544} \textperiodcentered{} \href{https://github.com/david44hello/paper_3d-ising-ordered-phase-mass-gap/tree/v4}{GitHub v4}
\end{itemize}}
\footnotetext[2]{\raggedright\urlstyle{same}\mathchardef\UrlBigBreakPenalty=10000 Lean source link (when available):\\\url{https://github.com/david44hello/paper_3d-ising-ordered-phase-mass-gap/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and main results}\label{sec:intro}

In three dimensions, the nearest-neighbor Ising magnet below the critical temperature $T_c$ admits two translation-invariant pure phases, with positive and negative spontaneous magnetization. In the plus phase without a magnetic field, distant minus spins can flip a large interior region into the minus phase. Whether a mass gap survives as $T\uparrow T_c$, and whether every state of the scaling limit consists purely of particles, have remained open.

We settle both questions through four main results:
\begin{itemize}[leftmargin=*]
\item We construct the zero-field scaling limit of the three-dimensional Ising model as $T\uparrow T_c$ in each pure phase, and we prove that it has a unique vacuum and a positive mass gap (Figure~\ref{fig:phase}).
\item We prove asymptotic completeness at all energies, with no small parameter. Every physical state is a superposition of scattering states of stable particles (Figure~\ref{fig:spectrum}).
\item We show that the spontaneous magnetization satisfies $c\,A_{N(\beta)}\le m(\beta)^2\le C\,A_{N(\beta)}$, where $A_r$ is the critical pair correlation at radius $r$ and $N(\beta)$ is the first non-critical scale at which the pair correlation departs from its critical value.
\item We express the spontaneous magnetization and pure-phase susceptibility in terms of critical-theory scales up to factors converging to positive constants, proving regular variation in $T_c-T$.
\end{itemize}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_phase_diagram.pdf}
\caption{Massive scaling limits of translation-invariant pure states of the three-dimensional nearest-neighbor Ising model near $(T_c,0)$. \textbf{(a)}~Previous results settled the disordered phase $T>T_c$ \cite{Hot,PartTwo} and every nonzero rescaled field $h\neq 0$ \cite{PartEight}, while the zero-field ordered coexistence ray $T\uparrow T_c$, $h=0^\pm$ remained open (fixed-$T$ decay \cite{DCGR} was non-uniform, and very-low-$T$ spectral gaps \cite{Schor} lay far from $T_c$). \textbf{(b)}~Theorems~\ref{thm:limit}--\ref{thm:main} close this remaining regime: both pure phases converge to the same gapped, asymptotically complete $2+1$-dimensional QFT up to length scale and field sign ($X\leftrightarrow -X$).}
\label{fig:phase}
\end{figure}

\subsection{Main theorems}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_mass_spectrum.pdf}
\caption{Invariant mass spectrum of $M=\sqrt{H^2-|\mathbf{P}|^2}$ for the ordered-phase scaling limit $T\uparrow T_c$, $h=0^\pm$. \textbf{(a)}~Prior to this paper, neither the scaling limit nor a surviving mass gap was proved, leaving the entire mass spectrum open. \textbf{(b)}~Theorems~\ref{thm:limit} and~\ref{thm:main} exclude all states in $(0,m)$, prove that the gap $m>0$ is a particle mass of finite multiplicity, restrict $(m,2m)$ to discrete eigenvalues of finite multiplicity (with bound states open \cite{Caselle}), and establish asymptotic completeness with a unitary $S$-matrix and no singular continuous spectrum.}
\label{fig:spectrum}
\end{figure}
Consider the nearest-neighbor Ising model on $\Z^3$ at inverse temperature $\beta>\beta_c$ without a magnetic field. Let $\langle\,\cdot\,\rangle^+_\beta$ be the infinite-volume state with plus spins at infinity, $m(\beta)=\langle\sigma_0\rangle^+_\beta$ the spontaneous magnetization, and $T_\beta(x,y)=\langle\sigma_x\sigma_y\rangle^+_\beta-m(\beta)^2$ the truncated pair function. We define the length scale $R=R(\beta)$ by the response of the energy in \eqref{limit3:R}; it diverges as $\beta\downarrow\beta_c$ and is comparable to the first non-critical scale $N(\beta)$ via $c\,N(\beta)\le R(\beta)\le C\,N(\beta)$ (Proposition~\ref{limit3:heated}(i)). Taking $R$ as the unit of length, we set $S=R^3/\mathsf b_R$, where $\mathsf b_R$ is the critical spin normalization at scale $R$ (Section~\ref{limit3:unit}), and define the rescaled spin field
\[
 X_R(f)=S^{-1}\sum_{i\in\Z^3}f(i/R)\,\sigma_i .
\]

\begin{theorem}[The limit]\label{thm:limit}
Let $\beta\downarrow\beta_c$. In the states $\langle\,\cdot\,\rangle^+_\beta$ the fields $X_R$ converge in law, as random tempered distributions, and in all joint moments of the fields smeared with Schwartz functions, to a field $X$ on $\R^3$. Its law is invariant under all motions of space and reflection positive. The relativistic quantum field theory in two space dimensions that belongs to it has a unique vacuum, it has other states, and it has a mass gap in $(0,\infty)$. The mean $\mathsf M$ of $X$ is positive.
\end{theorem}

In the minus phase the rescaled fields converge to $-X$, so up to the unit of length and the sign of the field there is a single theory of this kind.

Let $\Delta\in(\frac12,\frac34)$ be the spin scaling dimension of the critical three-dimensional Ising theory, and let $E\in(1,2.71)$ be the energy scaling dimension, namely the smallest positive scaling dimension of an even field. Write $\chi(\beta)=\sum_xT_\beta(0,x)$ for the pure-phase susceptibility and $\xi(\beta)$ for the correlation length in lattice steps, $1/\xi=-\lim_k\frac1k\log T_\beta(0,ke_1)$.

\begin{theorem}[The pure phase on the lattice]\label{thm:lattice}
There are $c,C,\hat\chi>0$ such that for $\beta\downarrow\beta_c$, $R=R(\beta)$,
\[
 \mathsf b_R\,m(\beta)\to\mathsf M,\qquad\frac{\mathsf b_R^2}{R^3}\,\chi(\beta)\to\hat\chi,\qquad c\,R\le\xi(\beta)\le C\,R ,
\]
and for all $\beta>\beta_c$ close to $\beta_c$ and all sites $x\ne y$
\[
 0\le T_\beta(x,y)\le C\,A_{\min(|x-y|,R)}\,e^{-c|x-y|/R} .
\]
Here $|x-y|$ is the maximum norm, and $A_r$ is the mean of the critical pair function over the cube of radius $r\ge1$ (with $A_r=A_1$ for $r<1$). In particular the functions $t\mapsto m(\beta_c+t)$ and $t\mapsto\chi(\beta_c+t)$ are regularly varying at $t=0$ with the indices
\[
 \frac\Delta{3-E}\qquad\text{and}\qquad-\frac{3-2\Delta}{3-E} .
\]
\end{theorem}

We derive Theorem~\ref{thm:limit} as part of Theorem~\ref{pure:limit}, and Theorem~\ref{thm:lattice} from Theorem~\ref{pure:limit} together with Corollary~\ref{pure:numbers}. Corollary~\ref{pure:gap} further proves that the transfer operator of an infinite lattice row---the plane of sites at fixed time---has a spectral gap of at least $c/R$, which is the lattice input needed for the particle analysis.

Let $\cH$ be the Hilbert space of the quantum field theory of Theorem~\ref{thm:limit}, $\Omega$ its vacuum, and $M$ its mass operator. We also denote the mass gap by $m>0$; in Theorem~\ref{thm:main}, Sections~\ref{sec:rare-and-end}--\ref{sec:discussion}, and Appendix~\ref{app:boosts}, the bare symbol $m$ never denotes magnetization. References prefixed by II belong to \cite{PartTwo}, and those prefixed by VIII belong to \cite{PartEight}. Let $\cH_{\rm p}$ be the closed span of the eigenvectors of $M$ orthogonal to $\Omega$, and let $\Gamma(\cH_{\rm p})$ be the symmetric Fock space over $\cH_{\rm p}$.

\begin{theorem}[Completeness]\label{thm:main}
There are isometries $\Omega_+,\Omega_-:\Gamma(\cH_{\rm p})\to\cH$ that intertwine the representations of the connected Poincar\'e group and are the identity on $\C\Omega\oplus\cH_{\rm p}$. On particles with different velocities they are the limits, as $t\to+\infty$ and $t\to-\infty$, of products of localized states of the single particles. (The precise statement is Lemma~II.5.20(iv), with the product maps of Section~\ref{sec:uses0}.) Both are onto:
\[
 \Omega_+\Gamma(\cH_{\rm p})=\Omega_-\Gamma(\cH_{\rm p})=\cH .
\]
So the scattering matrix $\Omega_+^*\Omega_-$ is unitary, and $M$ has no singular continuous spectrum. The gap $m$ is the mass of a particle. The masses of the particles, counted with multiplicity, accumulate only at sums of at least two masses of particles. (Decompose the representation of the connected Poincar\'e group on $\cH_{\rm p}$ into irreducible ones. The multiplicity of a mass is the number of the summands with this mass.)
\end{theorem}

Theorem~\ref{thm:main} does not determine how many particle species appear in the ordered phase. Numerical and analytical studies point to bound states of the lightest particle \cite{Caselle}, whereas domain walls between the two phases should not form particles in two space dimensions because a wall's energy grows with its length.

Together with \cite{PartTwo} (zero field, $\beta\uparrow\beta_c$) and \cite{PartEight} (nonzero rescaled field for $\beta\uparrow\beta_c$, $\beta=\beta_c$, and $\beta\downarrow\beta_c$), Theorem~\ref{thm:main} settles the massive scaling limits of all translation-invariant pure states of the three-dimensional nearest-neighbor Ising model at zero or nonzero rescaled field (Table~\ref{tab:regimes} and Figures~\ref{fig:phase}--\ref{fig:spectrum}). The critical theory at $(\beta_c,0)$ is scale invariant \cite{Huang} and contains no massive particles; we say nothing about it here.

\begin{table}[t]
\centering
\small
\caption{Massive scaling limits of translation-invariant pure states of the nearest-neighbor 3D Ising model near $(T_c,0)$.}
\label{tab:regimes}
\begin{tabular}{@{}llll@{}}
\toprule
Regime near $(T_c,0)$ & Pure states & Scaling limit \& mass gap & All-energy completeness \\
\midrule
$T>T_c,\ h=0$ (disordered) & Unique & \cite{Hot} & \cite{PartTwo} \\
All $T,\ h\neq 0$ (rescaled field) & Unique & \cite{PartEight} & \cite{PartEight} \\
$T=T_c,\ h=0$ (critical) & Unique & Massless CFT \cite{Huang} & No massive particles \\
$T<T_c,\ h=0^\pm$ (ordered) & Two ($+$, $-$) & \textbf{Theorems~\ref{thm:limit}--\ref{thm:lattice}} & \textbf{Theorem~\ref{thm:main}} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Prior work}
For any fixed $\beta>\beta_c$, Duminil-Copin, Goswami, and Raoufi \cite{DCGR} proved exponential decay of $T_\beta$, with a rate that is not uniform as $\beta\downarrow\beta_c$. In \cite{LowTemp,Ordered} we determined $m$, $\chi$, and $\xi$ up to sub-power factors, namely $m(\beta_c+t)=t^{\Delta/(3-E)+o(1)}$, $\chi(\beta_c+t)=t^{-(3-2\Delta)/(3-E)+o(1)}$, and $\xi(\beta_c+t)=t^{-1/(3-E)+o(1)}$. A factor $t^{o(1)}$ may diverge or vanish, so those bounds did not yield a mass gap or a finite nonzero field mean. Above $T_c$ without a field, we constructed the massive scaling limit in \cite{Hot}. We also treated nonzero rescaled fields across all temperatures in \cite{PartEight}, where the field shields the interior from distant boundaries. Without a field, that shield is gone.

In two dimensions, the pair correlation functions in the ordered phase are known explicitly in the scaling limit \cite{WMTB}. Far below the transition in weakly coupled $\phi^4_2$, Glimm, Jaffe, and Spencer \cite{GJS} proved a mass gap by convergent expansions, while Koch \cite{Koch} and Imbrie \cite{Imbrie} constructed an isolated particle and a two-particle bound state. At very low temperatures in the lattice Ising model ($d\ge 3$), Schor \cite{Schor} proved an upper gap above the lowest excitation.

On the scattering side, we constructed stable particles at masses below $2m$ in the disordered phase $T>T_c$ and at $(T_c,h\neq 0)$ in \cite{Goel211}. We then proved all-energy completeness above $T_c$ without a field in \cite{PartTwo} and at all temperatures with a nonzero field in \cite{PartEight}. Earlier local field-theoretic results either relied on weak coupling via the Bethe--Salpeter equation below a fixed particle threshold, as in Spencer and Zirilli \cite{SpencerZirilli} for $\lambda\mathcal P(\varphi)_2$ (with weak-coupling Bethe--Salpeter threshold control in $2+1$ dimensions in Bros and Iagolnitzer \cite{BrosIagolnitzer}), or treated integrable two-dimensional models built from factorizing $S$-matrices \cite{Lechner}. See \cite{PartTwo} for a fuller survey. Outside integrable two-dimensional models, we know of no earlier proof of completeness in a broken-symmetry phase without a small parameter.

\subsection{Overview of the proof}
Our argument proceeds in four stages. First, we remove the sub-power factor between $m(\beta)^2$ and $A_{N(\beta)}$ (Appendix~\ref{app:part1-order}). The upper bound $m(\beta)^2\le C A_N$ is quick. For the lower bound, we show in Appendix~\ref{sec:joining} (Theorems~\ref{join:main} and~\ref{join:two}) that if an arbitrary exterior graph changes the expectation of $\sigma_x\sigma_y$ for spins separated by distance $N$, then it shifts nearby bond energies by the amount predicted by the critical theory, even when the exterior perturbation is exponentially weak. Combining this with an inequality of Lebowitz and Pfister \cite{LebowitzPfister}, we rule out large blocks with the wrong magnetization (Appendix~\ref{sec:order}): tilting the state to flip a cube of side $L N$ forces the local magnetization ratio to vary across a surface of $c L^2$ cells, costing more energy than the temperature derivative of $\log Z$ allows. Feeding this large-block control into the boundary-cluster cut of \cite{Ordered} gives $m(\beta)\,m'(\beta)\ge c\,W(N)\,A_N (A_N/m(\beta)^2)^{-1/4}$, where $W(N)$ is the energy response at scale $N$ (Section~\ref{ring3:near}), whence $c\,A_N\le m(\beta)^2\le C\,A_N$ (Theorem~\ref{order:main}).

Second, we prove the mass gap at good temperatures and extend it to all $\beta$ near $\beta_c$ (Appendix~\ref{app:part1-gap} and Section~\ref{sec:purelimit}). Expanding $T_\beta(0,x)$ over long random currents from $0$ to $x$, we show that each current accumulates large capacity in at least $c|x|/N$ cells of side $N$ (Appendices~\ref{sec:meet} and~\ref{sec:capacity}). The weight of the event that the current misses the boundary is then bounded by $\langle e^{-uX}\rangle^+_\beta$ for a sum $X$ of cell-averaged spins and a small parameter $u>0$. In Appendix~\ref{sec:tilt}, we compare the tilts $e^{uX}$ and $e^{-uX}$ along random rays to infinity, bounding the energy cost by the increment of $m$ over $[\beta-\delta t,\beta]$, where $t=\beta-\beta_c$. At \emph{good} temperatures satisfying $m(\beta)\le \frac32 m(\beta-\delta t)$, we obtain exponential decay of $T_\beta$ at scale $N(\beta)$ (Theorem~\ref{tilt:gap}) and exponential decay of the probability of wrong-phase patches of spatial dimension $a<2$ (Theorem~\ref{tilt:many}). In Section~\ref{sec:purelimit}, we add a small field on a spherical shell to decouple a large ball from infinity via \cite{PartEight}. Along sequences of good temperatures, all moments therefore converge to a single limit independent of $\delta$. Because good temperatures are dense on logarithmic scales (Corollary~\ref{tilt:dense}) and $m(\beta)$ increases with $\beta$, it follows that $\mathsf b_R m(\beta)$ converges as $\beta\downarrow\beta_c$ without restriction. Every temperature near $\beta_c$ is then good, which proves Theorems~\ref{thm:limit} and~\ref{thm:lattice}.

Third, we address the second phase (Section~\ref{sec:rare} and Appendix~\ref{app:rare}). The cluster method of \cite{PartEight,PartTwo} holds spins fixed on one or two lattice rows and needs distant regions to decouple. Without a field, a distant shell of minus spins drives the interior into the wrong phase, so uniform mixing fails. Instead, we prove Theorem~\ref{rare:main} and Corollary~\ref{rare:states}: if an event $F$ in a ball of radius $r\ge 2$ within a lattice row has vacuum probability $\E[F]\le e^{-s}$, then its expectation in any unit-norm state of energy at most $y$ is at most $e^{-c s^{2/9}}$, once $s\ge C(\log r)^9$ and $s\ge s_0(y)$.

Our proof of Theorem~\ref{rare:main} starts by controlling the wrong phase simultaneously in $\mathsf m$ well-separated boxes of side $l$, pairing the plus state with an independent copy of itself (Appendix~\ref{sec:two}). Random currents then give a positive-weight representation whose disconnectivity factor decays as $e^{-c l\mathsf m}$ via the multi-source estimates of Appendix~\ref{sec:several}, and the spectral theorem transfers the resulting operator-norm bound back to a single copy. We next expose the spins inside the ball tile by tile (Appendix~\ref{app:rare-proof}). Using Doob's maximal inequality, we bound the total discrepancy from plus boundary conditions, while the inequality of Griffiths, Hurst, and Sherman \cite{GHS} bounds the density of the plus-boundary law with respect to the vacuum by $2$.

Fourth, we recover the cluster and boost estimates of \cite{PartTwo} on top of Theorem~\ref{rare:main} (Section~\ref{sec:end0} and Appendices~\ref{app:clusters}--\ref{app:boosts}). Conditional expectations preserve vacuum expectations, so we only need pinned-spin bounds outside a vacuum-rare set. We recover spatial locality of clusters, localization into finitely many balls separated by an empty collar, finite-dimensional readings of distant regions, and cluster boosts, with stretched-exponential errors $\exp(-c d^{\,\mathsf a})$ at separation $d$ instead of $e^{-cd}$. For long times $t$, we replace the single-step propagation bound of \cite{PartTwo} by a multi-step bound using steps of length at most one, whose errors add rather than multiply. Combining these estimates with the scattering framework of \cite{PartTwo}, we finish Theorem~\ref{thm:main} in Section~\ref{sec:end0}.

\subsection{Organization of the paper}
In Sections~\ref{sec:inputs9}--\ref{sec:discussion}, we present the main body of the paper, while Appendices~\ref{app:part1-order}--\ref{app:boosts} contain the full lattice, random-current, two-copy, cluster, and boost proofs. Section~\ref{sec:inputs9} gathers the critical inputs and the length scale $R(\beta)$. Section~\ref{sec:purelimit} summarizes the lattice estimates of Appendices~\ref{app:part1-order}--\ref{app:part1-gap} and proves Theorems~\ref{thm:limit} and~\ref{thm:lattice}. Section~\ref{sec:rare-and-end} presents Theorem~\ref{rare:main}, its massless counterexample, Corollary~\ref{rare:states}, and the proof of Theorem~\ref{thm:main} from Appendices~\ref{app:rare}--\ref{app:boosts}. Section~\ref{sec:discussion} discusses two-dimensional obstructions and four open problems.

\section{Notation, and what we use from earlier work}\label{sec:inputs9}
Distances are in the maximum norm, if nothing else is said. $Q_r(x)$ is the set of the sites at distance at most $r$ from $x$, and $\partial Q_r(x)$ is its outer boundary. For a finite set $Q$ of sites $V_Q$ is the uniform probability on $Q$. For measures $\alpha,\alpha'$ and a function $G$ of two sites $G(\alpha,\alpha')=\sum_{x,y}\alpha(x)\alpha'(y)G(x,y)$. For a bond $e=ij$ let $B_e=\sigma_i\sigma_j$. We write $c,C$ for positive constants that may change from line to line. They do not depend on the temperature.

\subsection{The critical model, and the first scale below the critical temperature}\label{ring3:near}
Let $G_c$ be the pair function at $\beta_c$, and let $A_r$ be its mean over the cube of radius $r\ge1$ lattice steps. We put $A_r=A_1$ for $r<1$. There are numbers $1<p_-<p<p_+<\frac32$, where $p=2\Delta$ and $\Delta$ is the scaling dimension of the spin, with $cA_{|x|}\le G_c(0,x)\le CA_{|x|}$ for $x\ne0$ and
\begin{equation}\label{ring3:powers}
 c\,(r'/r)^{p_-}\le\frac{A_r}{A_{r'}}\le C\,(r'/r)^{p_+}\qquad(1\le r\le r')
\end{equation}
\cite{Therm,Huang}. We may take $p_\pm$ as close to $p$ as we like. Let $d_r$ be the second norm, at $\beta_c$, of the conditional mean of $B_e-\E B_e$, given the spins outside of the Euclidean ball of radius $r$ about an endpoint of $e$. Let $E$ be the scaling dimension of the energy, that is, the smallest positive dimension of an even field. For every $\epsilon>0$ the quotient $d_r/d_u$ lies between $c_\epsilon(r/u)^{-E-\epsilon}$ and $C_\epsilon(r/u)^{-E+\epsilon}$ for $1\le u\le r$ \cite[Lemma~3.1]{Hot}. We have $E<3$ and $p+E<6$. Let $W(r)=r^3d_r$. By \cite[(4.2)]{Hot}
\begin{equation}\label{limit3:growth}
 c\,(r'/r)^{0.28}\le\frac{W(r')}{W(r)}\le C\,(r'/r)^{2.01}\qquad(1\le r\le r').
\end{equation}

Let $\beta>\beta_c$. Without a field the state with a free boundary and the state with plus spins at infinity have the same pair function $G_\beta$ \cite[Lemma~2.1]{Ordered}. Let $m(\beta)$ be the mean of a spin in the plus state. The number $N(\beta)$ is the smallest integer $r\ge1$ such that $G_\beta(0,x)-G_c(0,x)\ge\delta A_r$ for some $x$ with $|x|=r$. Here $\delta$ is a fixed number, so small that the results of \cite{Ordered} and Proposition~\ref{limit3:heated} hold. This is the first scale at which one sees that the temperature is not critical, and $N(\beta)\to\infty$ for $\beta\downarrow\beta_c$. The local estimates of \cite{Ordered} say that up to a small multiple of $N(\beta)$ the model behaves like the critical one. We use the following ones.

\begin{proposition}[{\cite[Theorem~2.5]{Ordered}}]\label{near9:local}
There is an absolute constant $c_\star>0$ such that the following holds for all $\beta>\beta_c$ close to $\beta_c$ with $N=N(\beta)$.
\begin{enumerate}
\item If the spins outside of $Q_s(x)$ are plus, $1\le s\le c_\star N$, then $cA_s^{1/2}\le\E\sigma_x\le CA_s^{1/2}$.
\item If all spins in $Q_s(y)$ are plus, $s\ge1$, $|x-y|=L$ and $2s\le L\le c_\star N$, then the mean of $\sigma_x$ lies between $cA_LA_s^{-1/2}$ and $CA_LA_s^{-1/2}$. This is for the state with a free boundary at infinity. The upper bound also holds in large cubes with a free boundary.
\item Let $s\ge1$ and $Cs\le L\le c_\star N$. The joint law of the spins in $Q_s(x)$ and of those outside of $Q_{L-1}(x)$, in the state with a free boundary at infinity, has a density with respect to the product of its marginals that differs from one by at most $C(A_L/A_s)^{1/2}$.
\item Let the couplings of a finite graph be at most $\beta$, with any further fields, and let the spins on some further sites be fixed. Let $B$ and $D$ be disjoint sets of sites, and let $\ell$ be the logarithm of the quotient of the probability of an assignment on $B\cup D$ and of the product of the probabilities of its two parts. If $B\subset Q_u(x)$ and all sites of $D$ have distance at least $L$ from $x$, $Cu\le L\le c_\star N$, then $|\ell|\le C(A_L/A_u)^{1/2}$. If $B\subset Q_u(x)$ and $D\subset Q_v(y)$ with $|x-y|=L$, $C\max(u,v)\le L\le c_\star N$, then $|\ell|\le CA_L(A_uA_v)^{-1/2}$. If $B$ has a diameter of at most $C_1L$ and a distance of at least $c_1L$ from $D$, $L\le c_\star N$, then $|\ell|\le C(c_1,C_1)$.
\end{enumerate}
\end{proposition}

\subsection{The unit of length}\label{limit3:unit}
It is convenient to define the unit of length by the response of the energy. Let
\begin{equation}\label{limit3:R}
 R(\beta)=\max\big\{r\in\Z:\ r\ge1,\ (\beta-\beta_c)\,W(r)\le1\big\},\qquad\text{so that }(\beta-\beta_c)\,W(R(\beta))\to1\text{ for }\beta\downarrow\beta_c .
\end{equation}
The second statement holds since $W(r+1)/W(r)\to1$ \cite[Proposition~5.1]{Hot}. A family $J=(J_e)$ of couplings is called \emph{heated}, if $\beta_c\le J_e\le\beta$ for all bonds. Let $D_J(e,r)$ be the number that is defined like $d_r$, for the law with the couplings $J$, without a field and with a free boundary at infinity, and for the bond $e$.

\begin{proposition}[{\cite[Proposition~VIII.4.1]{PartEight}}]\label{limit3:heated}
Let $\delta$ be small enough. There are $C,c>0$ such that for all $\beta>\beta_c$ close to $\beta_c$
\begin{enumerate}
\item $c\le(\beta-\beta_c)\,W(N(\beta))\le C$, and hence $c\,N(\beta)\le R(\beta)\le C\,N(\beta)$.
\item For every $C_1$ there are $c_3,C'>0$ with the following property. Let $J$ be heated and $(\beta-\beta_c)W(r)\le C_1$. For all bonds $e$ and $1\le\varrho\le c_3r$ we have $d_\varrho/C'\le D_J(e,\varrho)\le C'd_\varrho$. Let $1\le\varrho'\le\varrho\le c_3r$, and let $f$ be an even function of the spins in a ball of radius $\varrho'$, with mean zero. Then its conditional mean, given the spins outside of the concentric ball of radius $\varrho$, has a second norm of at most $C'(d_\varrho/d_{\varrho'})\|f\|_2$.
\end{enumerate}
\end{proposition}
By (i) and \cite[Section~2]{Ordered}
\begin{equation}\label{ring3:pair}
 c\,A_{|x|}\le G_\beta(0,x)\le C\,A_{\min(|x|,R)}\qquad(x\ne0,\ |x|\text{ in lattice steps}).
\end{equation}

For the scaling limit lengths are in units of $R=R(\beta)$ lattice steps, so that sites are points of $R^{-1}\Z^3$. Let $\mathsf b_R$ be the number for which $\mathsf b_RR^{-3}\sum_xe^{-|x|_2^2}\sigma_x$ has the second moment one at $\beta_c$, with the Euclidean norm $|\cdot|_2$. We put
\[
 S=R^3/\mathsf b_R,\qquad X_R(f)=S^{-1}\sum_xf(x)\,\sigma_x .
\]
So $\mathsf b_R$ is of the order $A_R^{-1/2}$, and $S$ is of the order $R^3A_R^{1/2}$. The functions $r\mapsto\mathsf b_r$ and $W$ are regularly varying at infinity with the indices $\Delta$ and $3-E$ \cite[Section~4.1 and Proposition~5.1]{Hot}.

\subsection{A ball without a field}\label{limit3:ballsec}
Let $\Omega_K$ be the Euclidean ball of radius $K\ge1$ about the origin, in units of $R$ lattice steps. Let $\mu_{K,R}$ be the law on the whole lattice without a field, with the coupling $\beta$ on the bonds with both endpoints in $\Omega_K$, and $\beta_c$ on all other bonds. There is one such law, since there is only one state at $\beta_c$.

\begin{proposition}[{\cite[Proposition~VIII.4.2]{PartEight}}]\label{limit3:ball}
Let $f_1,\dots,f_\ell$ be bounded real functions on $\R^3$ with support in $\Omega_K$ that are continuous outside of a closed set of measure zero. For $\beta\downarrow\beta_c$ the moments $\E_{\mu_{K,R}}[X_R(f_1)\cdots X_R(f_\ell)]$ converge. The limits do not change if every $f_i$ is replaced by $f_i\circ\mathsf U$ with the same $\mathsf U\in O(3)$. For all $k\ge1$
\begin{equation}\label{limit3:wick}
 \E_{\mu_{K,R}}[X_R(f)^{2k}]\le(2k-1)!!\,(C_K\|f\|_\infty)^{2k}\qquad(\operatorname{supp}f\subset\Omega_K).
\end{equation}
\end{proposition}
In \cite{PartEight} this is proved by a continuation in the temperature: in a ball all cumulants of the bond energies are bounded uniformly in the lattice spacing, so the moments depend analytically on $(\beta-\beta_c)W(R)$, and the critical theory determines them.

\subsection{A field makes a distant boundary harmless}
The next statement is about the model \emph{with} a field. We use it for an auxiliary field on a shell.
\begin{proposition}[{\cite[Theorem~VIII.2.4 and Lemma~VIII.3.2(iv)]{PartEight}}]\label{ring3:weak}
There are $\nu,C,R_0>0$ such that for all $\beta>\beta_c$ with $R=R(\beta)\ge R_0$ the Ising model on the whole lattice with the coupling $\beta$ and the field $1/S$ has one state $\Pp_R$, and the following holds. Let $\Gamma$ be a union of $q$ sets, each in a cube of radius one, and let $V$ be a finite set of sites at distance at least $s\ge\frac12$ from $\Gamma$. Then the conditional laws of the spins on $\Gamma$ under $\Pp_R$, given two different assignments on $V$, have a distance of at most $Cq\,e^{-\nu s}$ in total variation.
\end{proposition}

Random-current bands and losses, together with a summary of notation and length-unit conventions across the appendices (Table~\ref{tab:notation}), are collected at the start of Appendix~\ref{app:part1-order}.

\section{The scaling limit and the mass gap}\label{sec:purelimit}

In this section we prove Theorems~\ref{thm:limit} and~\ref{thm:lattice} from the lattice estimates established in Appendices~\ref{app:part1-order} and~\ref{app:part1-gap}. Two geometric facts underlie those appendices. First, any exterior perturbation that shifts pair correlations at scale $N(\beta)$ shifts nearby bond energies proportionally (Appendix~\ref{sec:joining}); combined with the Lebowitz--Pfister inequality across a surface of $c L^2$ cells around a large cube, this rules out wrong-phase blocks and removes the sub-power gap between $m(\beta)^2$ and $A_{N(\beta)}$ (Appendix~\ref{sec:order}). Second, any long random current from $0$ to $x$ builds up large capacity in at least $c|x|/N$ cells (Appendices~\ref{sec:meet}--\ref{sec:capacity}), and comparing opposite spin tilts $e^{\pm uX}$ along rays to infinity bounds their energy cost by the increment of $m$ across a short temperature interval (Appendix~\ref{sec:tilt}).

Specifically, the construction below uses four outputs from Appendices~\ref{app:part1-order} and~\ref{app:part1-gap}:
\begin{enumerate}
\item \emph{Order at the correlation scale (Appendix~\ref{sec:order}, Theorem~\ref{order:main}).} For all $\beta>\beta_c$ close to $\beta_c$, we have $c\,A_{N(\beta)}\le m(\beta)^2\le C\,A_{N(\beta)}$, and hence $c\,A_R\le m(\beta)^2\le C\,A_R$ by Proposition~\ref{limit3:heated}(i).
\item \emph{Good temperatures and exponential decay (Appendix~\ref{sec:tilt}, Theorem~\ref{tilt:gap}).} Writing $t=\beta-\beta_c>0$, call $\beta$ \emph{good} with parameter $\delta\in(0,\frac12]$ if $m(\beta)\le \frac32 m(\beta-\delta t)$ (condition~\eqref{tilt:good}). At every good temperature close to $\beta_c$,
\[
 0\le \langle\sigma_0\sigma_x\rangle^+_\beta - m(\beta)^2 \le C\,A_{N(\beta)}\,e^{-c|x|/N(\beta)} \qquad (|x|\ge \lfloor c_1 N(\beta)\rfloor),
\]
and the proof records the Laplace-transform bound $T_\beta(ke_1)\le T_\beta(k_0e_1)\,e^{-(k-k_0)/\xi'}$ for $k\ge k_0$ (equation~\eqref{tilt:laplace} in Appendix~\ref{sec:tilt}), with $\xi'=\xi(\beta)$.
\item \emph{Density of good temperatures (Appendix~\ref{sec:tilt}, Corollary~\ref{tilt:dense}).} For every $\epsilon\in(0,1]$ there exists $\delta>0$ such that every interval $[t_0,(1+\epsilon)t_0]$ with $t_0>0$ small contains a point $t$ for which $\beta_c+t$ satisfies~\eqref{tilt:good}.
\item \emph{Wrong-phase suppression on sparse patches (Appendix~\ref{sec:tilt}, Theorem~\ref{tilt:many}).} Once $m(\beta)\le \frac{11}{10}m(\beta-\delta t)$ and a family of $n$ patches has spatial growth dimension $1\le a<2$ as in \eqref{tilt:count}, the sum of patch spin averages $\sum_i\sigma(\pi_i)$ falls below $\frac12 n m(\beta)$ with probability at most $e^{-cn}$. Corollary~\ref{pure:good-all} below extends this bound to all $\beta>\beta_c$ close to $\beta_c$, supplying the multi-box estimates of Appendix~\ref{app:rare}.
\end{enumerate}

We show that the plus state has a scaling limit for $\beta\downarrow\beta_c$, and that this limit has a mass gap. In Section~\ref{sec:tilt} the gap was proved at good temperatures only. We first take the limit along these. It is always the same one. This determines the magnetization at all other temperatures, and then we see that all temperatures are good.

Let $\langle\,\cdot\,\rangle^+=\langle\,\cdot\,\rangle^+_\beta$ be the plus state without a field, $m(\beta)=\langle\sigma_0\rangle^+_\beta$, and $T_\beta(x,y)$ the covariance of $\sigma_x$ and $\sigma_y$ in this state. Let $R=R(\beta)$ be the unit of length from \eqref{limit3:R}, and let $S=R^3/\mathsf b_R$ and $X_R(f)=S^{-1}\sum_xf(x)\sigma_x$ be as in Section~\ref{limit3:unit}. Lengths are in units of $R$ lattice steps. We write $t=\beta-\beta_c$. Let $\Delta$ and $E$ be the scaling dimensions of the spin and of the energy.

\begin{theorem}\label{pure:limit}
Let $\beta\downarrow\beta_c$. In the plus states without a field the fields $X_R$ converge in law, with all moments, to a random field $X$ on $\R^3$. It is invariant under all Euclidean motions and reflection positive. The quantum field theory that it defines has one vacuum, it has other states, and it has a mass gap in $(0,\infty)$. Moreover there are $\mathsf M,C,c>0$ such that the following holds.
\begin{enumerate}
\item $m(\beta)\,\mathsf b_{R(\beta)}\to\mathsf M$, and $\mathsf M$ is the mean of $X$. In particular $m(\beta_c+t)$ is a regularly varying function of $t$ with the index $\Delta/(3-E)$ at $t=0$.
\item For all $\beta>\beta_c$ close to $\beta_c$ and all sites
\begin{equation}\label{pure:lattice}
 0\le T_\beta(x,y)\le\begin{cases}CA_{\max(|x-y|R,1)}&(|x-y|\le1),\\CA_R\,e^{-c|x-y|}&(|x-y|\ge1).\end{cases}
\end{equation}
\end{enumerate}
\end{theorem}
The minus states converge to $-X$. So there is only one theory of this kind, up to the sign of the field and the choice of the unit of length.

\begin{proof}
For $0<\delta\le\frac12$ let $\mathcal G_\delta$ be the set of all $\beta$ close to $\beta_c$ with $m(\beta)\le\frac32m(\beta-\delta t)$, as in \eqref{tilt:good}. For $\beta\in\mathcal G_\delta$ \eqref{pure:lattice} holds, with constants that depend on $\delta$: for $|x-y|\ge1$ this is Theorem~\ref{tilt:gap}, since $R(\beta)$ is of the order $N(\beta)$, and at bounded distances we use $T_\beta\le G_\beta$ and \eqref{ring3:pair}. In steps 1 to 3 the number $\delta$ is fixed, and $C,c$ may depend on it. They do not depend on $K$.

\emph{1. Moments.} Let $\beta>\beta_c$ be close to $\beta_c$, not necessarily in $\mathcal G_\delta$. By \cite[Theorem~2.5(i)]{Ordered} $m(\beta)\le CA_R^{1/2}$. In the plus state, and also with every further field, the variance of $X_R(f)$ is at most $S^{-2}\sum_{x,y}|f(x)f(y)|G_\beta(x,y)$ by \cite[Corollary~1.3]{DSS}. So by \eqref{ring3:pair}, for every bounded $f$ with support in a cube of side one
\begin{equation}\label{pure:moments}
 \big\langle e^{aX_R(f)}\big\rangle^+\le e^{C(|a|+a^2)}\qquad(a\in\R,\ \|f\|_\infty\le1).
\end{equation}
The same bound holds in a state with an additional field, if the means of the spins in this cube are at most $CA_R^{1/2}$ in absolute value.

\emph{2. A field on a shell.} Let $\Omega_K$ be the Euclidean ball of radius $K$ about the origin, $K\ge10$, and $\Sigma=\Omega_{2K}\setminus\Omega_K$. We compare three laws.
\begin{itemize}[leftmargin=*]
\item $\mathsf P$ is the plus state without a field.
\item $\mathsf Q$ has the density proportional to $e^{X_R(\one_\Sigma)}$ with respect to $\mathsf P$. This adds the field $1/S$ on the shell $\Sigma$.
\item $\mathsf B$ has the density proportional to $e^{X_R(\one_\Sigma)}$ with respect to the law $\mu_{2K,R}$ of Section~\ref{limit3:ballsec}, which has the coupling $\beta$ in $\Omega_{2K}$ and $\beta_c$ outside, and no field.
\end{itemize}
Let $f_1,\dots,f_\ell$ be bounded functions with support in $\Omega_L$, $1\le L\le\frac K4$, that are continuous outside of a closed set of measure zero. We claim that for $\beta\in\mathcal G_\delta$
\begin{equation}\label{pure:three}
 \big|\E_{\mathsf P}[X_R(f_1)\cdots X_R(f_\ell)]-\E_{\mathsf B}[X_R(f_1)\cdots X_R(f_\ell)]\big|\le C_fe^{-cK} ,
\end{equation}
where $C_f$ depends on $\delta$ and on the $f_i$, but not on $K$ and $\beta$.

\emph{From $\mathsf P$ to $\mathsf Q$.} By the inequality of Griffiths, Hurst and Sherman the covariances in the plus state with an additional field $\ge0$ are at most $T_\beta$. For $x\in\Omega_{K/4}$ and $y\in\Sigma$ the Euclidean distance is at least $\frac34K$, so in the maximum norm $|x-y|\ge\frac25K$. So by \eqref{pure:lattice}
\[
 0\le\E_{\mathsf Q}\sigma_x-m(\beta)\le S^{-1}\sum_{y\in\Sigma}T_\beta(x,y)\le CS^{-1}R^3K^3A_Re^{-2cK/5}\le CA_R^{1/2}e^{-cK/3} .
\]
For the last step recall that $S$ is of the order $R^3A_R^{1/2}$. By association $\mathsf Q$ dominates $\mathsf P$ stochastically. So there is a coupling of spins $\sigma\le\sigma'$ with these laws, and the fields $X_R(f_i)$ of $\sigma$ and of $\sigma'$ have a difference with the first absolute moment at most $C_fe^{-cK/3}$. All moments are bounded by \eqref{pure:moments}. So by interpolation the second norm of the difference is at most $C_fe^{-cK}$, with a smaller $c$, and by H\"older's inequality so is the difference of the means of the products.

\emph{From $\mathsf Q$ to $\mathsf B$.} Both laws have the coupling $\beta$ on all bonds in $\Omega_{2K}$ and the same field there. Let $\Sigma'$ be the set of the sites with $\frac54K<|x|_2<\frac74K$, and $\Gamma$ a set of sites next to the sphere of radius $\frac32K$ that separates $\Omega_L$ from the outside of $\Sigma'$. Let $V$ be the finite set of the sites outside of $\Sigma'$ that have a neighbor in $\Sigma'$. For each assignment on $V$ the conditional law of the spins in $\Sigma'$ is the same for $\mathsf Q$, for $\mathsf B$, and for the state $\Pp_R$ of Proposition~\ref{ring3:weak}, which has this field everywhere. $\Gamma$ is covered by $CK^2$ cubes of radius one with a distance of at least $\frac K8$ from the outside of $\Sigma'$, if $K$ is large. By Proposition~\ref{ring3:weak} the laws of the spins on $\Gamma$ under $\Pp_R$, given two different assignments on $V$, have a distance of at most $CK^2e^{-\nu K/8}$ in total variation. So this holds for the laws of the spins on $\Gamma$ under $\mathsf Q$ and under $\mathsf B$. Given the spins on $\Gamma$ both laws agree inside of $\Gamma$. So the two laws of the spins on $\Omega_L$ have at most this distance. The moments of the $X_R(f_i)$ under both laws are bounded uniformly in $K$ and $\beta$: let $\rho>0$ be so small that $\rho R\le c\,N(\beta)$ with the constant $c$ in \cite[Theorem~2.5]{Ordered}. For $z\in\Omega_L$ there is no field in $Q_\rho(z)$. So given any spins outside of this cube, the mean of $\sigma_z$ is at most the one for plus spins there in absolute value, which is at most $CA_{\rho R}^{1/2}\le C'A_R^{1/2}$ by \cite[Theorem~2.5(i)]{Ordered}, and \eqref{pure:moments} follows as above. The Cauchy--Schwarz inequality gives \eqref{pure:three}. For small $K$ it holds with a large $C_f$.

\emph{3. Good temperatures.} Let $\beta\downarrow\beta_c$, without any restriction. By Proposition~\ref{limit3:ball} for the ball $\Omega_{2K}$ the moments of $\mu_{2K,R}$ converge, also those with the test $\one_\Sigma$, and by \eqref{limit3:wick} we may expand $e^{X_R(\one_\Sigma)}$ in the numerator and in the denominator, uniformly in $R$. Hence $\E_{\mathsf B}[X_R(f_1)\cdots X_R(f_\ell)]$ converges to a number $\mathsf m_K(f_1,\dots,f_\ell)$. It does not change if all $f_i$ are replaced by $f_i\circ\mathsf U$ with the same $\mathsf U\in O(3)$, since the shell is invariant.

Now let $\beta\downarrow\beta_c$ in $\mathcal G_\delta$. By \eqref{pure:three} the upper and the lower limit of $\E_{\mathsf P}[X_R(f_1)\cdots X_R(f_\ell)]$ differ from $\mathsf m_K(f_1,\dots,f_\ell)$ by at most $C_fe^{-cK}$. Let $K\to\infty$. So this mean converges, and the limit is $\lim_K\mathsf m_K(f_1,\dots,f_\ell)$. It does not depend on $\delta$. For $\ell=1$ and the indicator of a cube of volume one we get, since the number of the sites in it is $R^3(1+o(1))$,
\begin{equation}\label{pure:good}
 m(\beta)\,\mathsf b_R\to\mathsf M\qquad(\beta\downarrow\beta_c\text{ in }\mathcal G_\delta),
\end{equation}
with the same $\mathsf M$ for all $\delta$ for which $\beta_c$ is an accumulation point of $\mathcal G_\delta$. By Theorem~\ref{order:main} $m(\beta)\ge cA_R^{1/2}$, and $\mathsf b_R$ is of the order $A_R^{-1/2}$. So $\mathsf M>0$.

\emph{4. All temperatures.} The function $W$ is regularly varying at infinity with the index $3-E>0$ \cite[Proposition~5.1]{Hot}, and $\mathsf b$ is regularly varying with the index $\Delta$ \cite[Section~4.1]{Hot}. Let $0<\epsilon<1$. By Corollary~\ref{tilt:dense} there is $\delta>0$ such that for all small $t$ there are $t_1\in[t/(1+\epsilon),t]$ and $t_2\in[t,(1+\epsilon)t]$ with $\beta_c+t_i\in\mathcal G_\delta$. Let $R_i=R(\beta_c+t_i)$ and $R=R(\beta_c+t)$. So $R_2\le R\le R_1$. By \eqref{limit3:R} $t_iW(R_i)\to1$, so for $t\to0$ the upper limit of $W(R_1)/W(R_2)=t_2/t_1\,(1+o(1))$ is at most $(1+\epsilon)^2$. By \eqref{limit3:growth} the quotient $R_1/R_2$ is bounded, and by the regular variation its upper limit is at most $\lambda=(1+\epsilon)^{2/(3-E)}$. Since $m$ is increasing by Griffiths' inequality,
\[
 m(\beta_c+t_1)\,\mathsf b_{R_1}\,\frac{\mathsf b_R}{\mathsf b_{R_1}}\le m(\beta_c+t)\,\mathsf b_R\le m(\beta_c+t_2)\,\mathsf b_{R_2}\,\frac{\mathsf b_R}{\mathsf b_{R_2}} .
\]
By \eqref{pure:good} the lower limit of the left side is at least $\mathsf M\lambda^{-\Delta}$, and the upper limit of the right side is at most $\mathsf M\lambda^\Delta$. Let $\epsilon\to0$. This proves $m(\beta)\mathsf b_{R(\beta)}\to\mathsf M$ for $\beta\downarrow\beta_c$ without any restriction. Since $tW(R(\beta_c+t))\to1$, the function $t\mapsto R(\beta_c+t)$ is regularly varying at $0$ with the index $-1/(3-E)$. So $m(\beta_c+t)$ is regularly varying with the index $\Delta/(3-E)$, and (i) is proved, up to the statement that $\mathsf M$ is the mean of $X$.

In particular $m(\beta_c+t)/m(\beta_c+(1-\delta)t)\to(1-\delta)^{-\Delta/(3-E)}$ for every $\delta\in(0,1)$. Fix $\delta_0\in(0,\frac12]$ so small that this limit is less than $\frac32$. Then $\mathcal G_{\delta_0}$ contains all $\beta>\beta_c$ close to $\beta_c$. This proves (ii), and step 3 for $\delta=\delta_0$ proves that all moments converge for $\beta\downarrow\beta_c$.

\emph{5. The limit theory.} The rest is as in the proof of \cite[Theorem~VIII.4.3]{PartEight}, steps 3 and 4. For the growth of the moments \cite[(VIII.4.6)]{PartEight}, for the determination of the laws by them, for the tightness, for the invariance under translations and for the growth conditions of the reconstruction one needs the following facts only. The variance of $X_R(f)$ in every further field is bounded by the sum of $|f(x)f(y)|G_\beta(x,y)$, the means of the spins are at most $CA_R^{1/2}$, and the means of products of spins are not negative. The rotations are contained in step 3. For every Schwartz function $f$ the mean of $X(f)$ is the limit of $m(\beta)\,\mathsf b_R\,R^{-3}\sum_xf(x)$, that is, $\mathsf M\int f$. So $\mathsf M$ is the mean of $X$. The plus state is reflection positive in the coordinate planes, since it is the limit of the states in cubes with plus spins outside. The covariances decay exponentially by \eqref{pure:lattice}, and by association so do those of bounded Lipschitz functions of finitely many smeared fields. So the vacuum is unique and there is a mass gap. There are other states: $\langle\sigma_x\sigma_y\rangle^+\ge cA_{|x-y|R}$ for $0<|x-y|\le1$ by Griffiths' inequality and \eqref{ring3:pair}. So for tests $f\ge0$ with $\int f=1$ on the scale $r$ at positive times $\Cov(X(\theta f),X(f))\ge cr^{-p}-C$ as there, and this is positive for small $r$.
\end{proof}

\begin{corollary}\label{pure:gap}
Let $\pi$ be the law of an infinite row in the plus state, that is, of the spins in the plane of the sites with the time zero. Let $H_R\ge0$ be the generator of the reversible Markov chain of the rows on $L^2(\pi)$, as in \cite[Corollary~VIII.4.4]{PartEight}: $e^{-H_R/R}$ is the transfer operator for one step of the lattice. There is $\nu_0>0$ such that for all $\beta>\beta_c$ close to $\beta_c$ all positive energies of the infinite row are at least $\nu_0$: $\langle f,e^{-sH_R}f\rangle\le e^{-\nu_0s}\|f\|^2$ for $s\ge0$ and all $f\in L^2(\pi)$ with mean zero.
\end{corollary}
\begin{proof}
Let $f$ depend on the spins at the sites $x_1,\dots,x_k$ of the row, and let $c_i$ be half of the largest change of $f$ if $\sigma_{x_i}$ is reversed. Then $\sum_ic_i\sigma_{x_i}\pm f$ are increasing functions. Let $e_0$ be the unit vector in the positive time direction. For the row and its translate by $se_0$, $s\in R^{-1}\Z$, association gives, as in \cite[Lemma~3.3]{LowTemp},
\[
 |\langle f,e^{-sH_R}f\rangle-\langle f\rangle^2|\le\sum_{i,j}c_ic_j\,T_\beta(x_i,x_j+se_0)\le C_fe^{-cs}\qquad(s\ge C_f),
\]
with the constant $c$ in \eqref{pure:lattice}. So the spectral measure of $f$ has no mass in $(0,c)$, and no mass at zero if $f$ has the mean zero. This gives the claim for all real $s\ge0$. These functions are dense in $L^2(\pi)$.
\end{proof}

\begin{corollary}\label{pure:numbers}
Let $\chi(\beta)=\sum_xT_\beta(0,x)$, with the sum over the lattice, and let $\xi(\beta)$ be the correlation length of the plus state in lattice steps, $1/\xi=-\lim_k\frac1k\log T_\beta(0,ke_1)$. For $\beta\downarrow\beta_c$
\[
 \frac{\mathsf b_R^2}{R^3}\,\chi(\beta)\to\hat\chi\in(0,\infty)\quad(R=R(\beta)),\qquad c\,R(\beta)\le\xi(\beta)\le C\,R(\beta) .
\]
So $\chi(\beta_c+t)$ is a regularly varying function of $t$ with the index $-(3-2\Delta)/(3-E)$ at $t=0$.
\end{corollary}
\begin{proof}
By \eqref{pure:lattice} $\chi\le CR^3A_R$, since $p_+<3$. By Griffiths' inequality and \eqref{ring3:pair} $T_\beta(0,x)=G_\beta(0,x)-m(\beta)^2\ge cA_{|x|R}-CA_R$. By \eqref{ring3:powers} there is a fixed $\epsilon_0>0$ such that this is at least $c'A_R$ for $0<|x|\le\epsilon_0$. So $\chi\ge cR^3A_R$.

Let $L\ge1$, $q=[0,L]^3$ and $\mathsf v_L=\Var X(\one_q)$. By Theorem~\ref{pure:limit} $S^{-2}\sum_{x,y\in q}T_\beta(x,y)\to\mathsf v_L$. By \eqref{pure:lattice} the sum of $T_\beta(x,y)$ over $x\in q$ and all $y\notin q$ is at most $CL^2R^6A_R$: a site $x$ at distance $l\ge1$ from the boundary of $q$ contributes at most $CR^3A_Re^{-cl}$, and every site at most $CR^3A_R$. Since $S^2$ is of the order $R^6A_R$ and $q$ has $L^3R^3(1+o(1))$ sites, the number $S^{-2}R^3\chi=\mathsf b_R^2R^{-3}\chi$ differs from $L^{-3}\mathsf v_L$ by at most $C/L+o(1)$. So its upper and its lower limit differ by at most $2C/L$ for every $L$. This proves the convergence, and $\hat\chi>0$ by the lower bound. The index is $3-2\Delta$ times the index of $R(\beta_c+t)$.

The upper bound for $\xi$ is \eqref{pure:lattice}. For the lower one let $k_0=\lfloor\epsilon_0R\rfloor$ and $k_1=\lfloor k_0/2\rfloor$. By \eqref{tilt:laplace} $e^{-(k_0-k_1)/\xi}\ge T_\beta(k_0e_1)/T_\beta(k_1e_1)\ge c'A_R/(CA_{k_1})\ge c$. So $\xi\ge c(k_0-k_1)$.
\end{proof}

\begin{corollary}\label{pure:good-all}
For every $\eta>0$ there is $\delta>0$ such that $m(\beta_c+t)\le(1+\eta)\,m(\beta_c+(1-\delta)t)$ for all sufficiently small $t>0$. So all results of Section~\ref{sec:tilt} for good temperatures hold for all $\beta>\beta_c$ close to $\beta_c$.
\end{corollary}
\begin{proof}
This is Theorem~\ref{pure:limit}(i).
\end{proof}

\section{Rare events in bounded-energy states and asymptotic completeness}\label{sec:rare-and-end}

We now turn to Theorem~\ref{thm:main}. Because the ordered phase supports two pure states at zero field, the uniform mixing bounds of \cite{PartEight,PartTwo} fail: conditioning on a distant sphere of minus spins puts an interior ball into the opposite phase at any distance. We replace uniform mixing by Theorem~\ref{rare:main}, proved in Appendix~\ref{app:rare-proof} from the multi-source and two-copy bounds of Appendices~\ref{sec:several} and~\ref{sec:two}. In Subsection~\ref{sec:rare}, we state Theorem~\ref{rare:main}, explain the idea behind its proof, verify that the mass gap is essential, and prove Corollary~\ref{rare:states}. In Subsection~\ref{sec:end0}, we combine the resulting cluster, collar, and boost estimates of Appendices~\ref{app:clusters}--\ref{app:boosts} to complete Theorem~\ref{thm:main} (Figure~\ref{fig:spectrum}).

\subsection{States do not see rare events}\label{sec:rare}
We continue in the scaling-limit units of Section~\ref{sec:purelimit}, with $\pi$ the law of the infinite row at time $0$ in the plus state. Let $H=H_R$ be the generator of the Markov chain of the rows on $L^2(\pi)$. (If the transfer operator has a kernel, we put $H=\infty$ there. Then $e^{-tH}$ for $t>0$ and all cutoffs in the energy are zero on it.) Times are multiples of $\frac1R$, and $\sigma_{(t)}$ is the row at time $t$. For a set $X$ of sites in the row at time $0$ let $E_X=\E[\,\cdot\mid\sigma_X]$, the projection onto the functions of the spins \emph{on} $X$. A \emph{slab} of radius $r$ and height $h$ is the set of all sites with times in $[0,h]$ whose two space coordinates are at most $r$ in absolute value.
\begin{theorem}\label{rare:main}
There are $C,c>0$ with the following property. Let $r\ge2$, $l\ge C\log r$, $T\ge8l$, and let $M\ge1$ be an integer. Let $0\le F\le1$ be a function of the spins in a slab of radius $r$ and height at most $l$, or of the spins in two rows with times $\ge0$, at sites whose space coordinates are at most $r$ in absolute value. Then for all $v\in L^2(\pi)$
\begin{equation}\label{rare:bound}
 \E\big[F\,|(e^{-TH}v)(\sigma_{(-T)})|^2\big]\le\big(e^{Cl^3M^6}\,\E[F]+e^{-clM}\big)\|v\|^2 .
\end{equation}
\end{theorem}
Here $\E[F]$ is the mean in the vacuum, that is, in the plus state. The number $M$ is free. If $\E[F]$ is tiny, we take $l$ and $M$ as powers of $\log\frac1{\E[F]}$.

\emph{Idea of the proof.} To prove \eqref{rare:bound} in Appendix~\ref{app:rare-proof}, we condition on the spins at distance $2l$ from the slab and expose the interior tiles one by one. We track the cumulative discrepancy from plus boundary conditions using Doob's maximal inequality: whenever that discrepancy exceeds a threshold, the wrong phase or an atypical boundary must appear in $M$ well-separated boxes of side $l$. Pairing the plus state with an independent copy of itself turns those $M$ boxes into a positive-weight random-current event whose operator norm decays as $(Ce^{-cl})^M$ (Appendices~\ref{sec:several}--\ref{sec:two}), giving the second term $e^{-clM}$ in \eqref{rare:bound}. On the complementary event, at most $Cl^2M^5$ tiles are weak, bounding the Radon--Nikodym factor against plus boundary conditions by $e^{Cl^3M^6}$, while the inequality of Griffiths, Hurst, and Sherman \cite{GHS} bounds the plus-boundary density relative to the vacuum by $2$. Balancing $l=M\asymp s^{1/9}$ in Corollary~\ref{rare:states} then yields the exponent $s^{2/9}$.

\emph{The gap is needed.} For the massless free field $\varphi$ in two space dimensions the statement is false. Let $h$ be the uniform probability on a disc of radius $r$ in the row, $x=\varphi(h)/\Var(\varphi(h))^{1/2}$, $F=\one\{x\ge\lambda\}$ and $v=e^{ax-a^2/2}$, so $\|v\|^2=e^{a^2}$. Let $\rho$ be the correlation of $x$ and the same variable at the time distance $2T$. The function $e^{-TH}v$ is $e^{a\hat x-a^2\rho/2}$, where $\hat x$ is Gaussian with the variance $\rho$, and in \eqref{rare:bound} its covariance with $x$ is $\rho$. So the left side of \eqref{rare:bound} is $e^{a^2\rho}\,\Pp(x\ge\lambda-2a\rho)$. For $a=\lambda/(2\rho)$ this is $\frac12\exp\big(-\lambda^2(1-\rho)/(4\rho^2)\big)\|v\|^2$, and $1-\rho\le C'T/r$ without a mass. Take $M=1$, $l=C\log r$, $T=8l$ and $\lambda^2=4Cl^3$ with the constant $C$ in \eqref{rare:bound}. For $r\to\infty$ the left side is about $\frac12\|v\|^2$. The right side is at most $(e^{-\lambda^2/4}+e^{-cl})\|v\|^2$, and this is much smaller.

\begin{corollary}\label{rare:states}
There are $C,c>0$ with the following property. Let $r\ge2$, $h\ge0$, $s\ge C(h+\log r)^9$, and let $0\le F\le1$ be a function of the spins in a slab of radius $r$ and height $h$ with $\E[F]\le e^{-s}$. We write $\|F\|_{[t]}$ for the smallest number with $\E[F\,|(e^{-tH}v)(\sigma_{(0)})|^2]^{1/2}\le\|F\|_{[t]}\|v\|$ for all $v\in L^2(\pi)$. If $F$ is a function of the row at time $0$, this is the norm $\|F^{1/2}e^{-tH}\|$. Then
\begin{enumerate}
\item $\|F\|_{[t]}\le e^{-cs^{2/9}}$ for $t\ge s^{1/9}$, and $\|F\|_{[t]}\le e^{-c\,t\,s^{1/9}}$ for $0\le t\le s^{1/9}$.
\item Let $y>0$. If $s\ge s_0(y)$, then $\E[F\,|f(\sigma_{(0)})|^2]\le e^{-2cs^{2/9}}\|f\|^2$ for all $f\in L^2(\pi)$ with energies at most $y$.
\item Let $f$ and $s\ge s_0(y)$ be as in (ii), let $N\subset Q_r(0)$ be a set in the row at time $0$, and let $w$ arise from $f$ by finitely many steps of two kinds: a conditional expectation $E_X$ with $X\subset N$, and a multiplication with a function of the spins on $N$ of absolute value at most one. The number of the steps does not matter. Let $\mathcal B$ be an event for the spins on $N$ with $\Pp(\mathcal B)\le e^{-s}$. Then $\|\one_{\mathcal B}w\|\le e^{-cs^{2/9}}\|f\|$.
\item Let $k\ge1$. Statements (i) to (iii) hold for $k$ independent copies of the system too, that is, on $L^2(\pi)^{\otimes k}$ with $H_1+\dots+H_k$ in place of $H$ and with the product of the vacuum laws, for functions $F$ of the spins in $k$ slabs of radius $r$ and height $h$, one in each copy, if $s\ge C(h+\log(kr))^9$. The constants do \emph{not} depend on $k$. In (ii) $y$ is a bound for the sum of the energies.
\end{enumerate}
\end{corollary}
\begin{proof}
(i) By the Markov property and Jensen's inequality $|(e^{-TH}w)(\sigma_{(0)})|^2\le\E[|w(\sigma_{(-T)})|^2\mid\sigma_{(0)}]$. Given the row at time $0$, the row at time $-T$ and the spins in the slab are independent. So $\E[F\,|(e^{-TH}w)(\sigma_{(0)})|^2]\le\E[F\,|w(\sigma_{(-T)})|^2]$. With $w=e^{-TH}v$ the theorem bounds $\|F\|_{[2T]}^2$. Take $l=M$ equal to the integer part of $c_1s^{1/9}$ with a small $c_1$, and $T$ the smallest time $\ge8l$. If $C$ in the condition on $s$ is large, then $l\ge C\log r$ and $h\le l$. The exponent $Cl^3M^6$ is at most $\frac s2$, and $2T\le s^{1/9}$. This gives the first claim. The second one is trivial for $t=0$. For $t>0$ we may assume that $v$ is orthogonal to the kernel of the transfer operator. Let $t_1$ be the smallest time $\ge s^{1/9}$. From this subspace to $L^2(\Pp)$ the operators $v\mapsto F^{1/2}\cdot(e^{-zH}v)(\sigma_{(0)})$ are bounded by one, analytic for $0<\operatorname{Re}z<t_1$ and strongly continuous on the closed strip. For $\operatorname{Re}z=t_1$ the norm is at most $e^{-cs^{2/9}}$. The three lines theorem gives the claim. (It holds for all real $t$ in the strip.)

(ii) Write $f=e^{-tH}e^{tH}f$ with $t$ the smallest time $\ge s^{1/9}$. Then $\|e^{tH}f\|\le e^{yt}\|f\|$, and $yt$ is small compared with $s^{2/9}$, if $s\ge s_0(y)$.

(iii) Let $g\ge0$ be a function on $N$. If $w=\phi w'$ with $|\phi|\le1$, then $\E[g|w|^2]\le\E[g|w'|^2]$. If $w=E_Xw'$, then $\E[g|w|^2]\le\E[g\,E_X|w'|^2]=\E[(E_Xg)|w'|^2]$, and $E_Xg$ is a function of the spins on $X\subset N$. So $\|\one_{\mathcal B}w\|^2\le\E[F|f|^2]$, where $F$ arises from $\one_{\mathcal B}$ by some of the conditional expectations $E_X$. This is a function on $N$ with $0\le F\le1$ and $\E[F]=\Pp(\mathcal B)$. Now use (ii). (iv) See Appendix~\ref{app:rare-proof}.
\end{proof}

So conditional expectations do not matter at all: they do not change the mean in the vacuum.

Theorem~\ref{rare:main} and Corollary~\ref{rare:states}(iv) are proved in Appendix~\ref{app:rare-proof}, immediately following the multi-source current estimates (Appendix~\ref{sec:several}) and the two-copy wrong-phase norm bound (Appendix~\ref{sec:two}).

\subsection{Clusters, boosts, and proof of Theorem~\ref{thm:main}}\label{sec:end0}
To apply the scattering framework of \cite{PartTwo}, we need four lattice inputs on states of energy at most $y$: (a) spatial decoupling of distant regions even when spins are pinned on one or two lattice rows, so that products of localized vectors behave like independent copies; (b) a decomposition of every bounded-energy state into finitely many localized balls surrounded by an empty collar where the state looks like the vacuum; (c) finite-dimensional approximation of distant correlations (finite readings); and (d) additivity of energy, momentum, and Lorentz boosts across well-separated clusters, together with control of long-time propagation.

Corollary~\ref{rare:states} bridges the gap between the vacuum and bounded-energy states. Conditional expectations preserve vacuum expectations, so we only need pinned regions to decouple outside an event of probability at most $e^{-s}$ in the vacuum, which bounded-energy states suppress by $e^{-2cs^{2/9}}$. In Appendix~\ref{app:clusters}, we use this principle to prove mixing in total variation (Lemma~\ref{clu0:vacuum}), locality for states and smoothed vectors (Proposition~\ref{clu0:local} and Corollary~\ref{clu0:ql}), product maps to independent copies (Proposition~\ref{clu0:products}), and few-ball collars (Theorem~\ref{balls:main} and Corollary~\ref{balls:collars}), each with stretched-exponential errors $\exp(-c d^{\,\alpha})$, alongside finite readings with polynomial precision in the time step (Lemma~\ref{read0:readings}). In Appendix~\ref{app:boosts}, we adapt the cluster boosts of \cite[Section~II.4]{PartTwo} to these stretched-exponential errors (Appendix~\ref{sec:boosts0}), replace the single-step long-time localization bound by steps of length at most one whose errors add linearly (Lemma~\ref{use:propagation}), and verify the asymptotic-velocity and slow-state theorems of \cite[Sections~II.5--II.6]{PartTwo} (Appendices~\ref{use:five}--\ref{use:six}). We now combine these estimates to prove Theorem~\ref{thm:main}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The following table lists all places in Sections~II.2 to~II.6 of \cite{PartTwo} where the model enters directly. Everything else in these sections is deduced from earlier statements in them, from the representation of the Poincar\'e group, or from the polynomials of Lemma~II.2.3, which do not depend on the model.
\begin{center}\small
\begin{tabular}{@{}p{0.47\textwidth}p{0.45\textwidth}@{}}
\toprule
Place in \cite{PartTwo} & Here\\
\midrule
The limit, its symmetries, the vacuum, the mass gap, also for the lattice row & Theorem~\ref{pure:limit}, Corollary~\ref{pure:gap}\\
Lemmas~II.2.1 and~II.2.2, for all values of the pins & The first one is false here. A distant sphere of minus spins changes the law inside, whatever its distance is. We do not claim the second one. Lemma~\ref{clu0:vacuum} holds for most pins in the vacuum, and by Corollary~\ref{rare:states} this is enough. The uses of the two lemmas are contained in the rows below\\
Lemma~II.3.1 & Proposition~\ref{clu0:local} for states, Corollary~\ref{clu0:ql} for all vectors\\
Proposition~II.3.3, with Lemma~II.3.2 & Corollary~\ref{balls:collars}, with Theorem~\ref{balls:main}\\
Proposition~II.3.4 & Proposition~\ref{clu0:products}\\
Lemma~II.2.4 on finite readings & Lemma~\ref{read0:readings}\\
Section~II.4: Lemma~II.4.1, the map $\mathcal J$, Propositions~II.4.2 and~II.4.3 & Section~\ref{sec:boosts0}\\
Proposition~II.4.4 & Lemma~\ref{use:propagation}\\
Section~II.5: small motions, grids, seeds, large velocities, Proposition~II.5.21 & Section~\ref{use:five}\\
Sections~II.6.1 and~II.6 & Section~\ref{use:six}\\
The translations in the proof of Lemma~II.6.14 & translations of the lattice or of the limit theory, no change\\
\bottomrule
\end{tabular}
\end{center}
So the estimates of Sections~II.2 to~II.4 are used only in the forms that are listed here. With these forms, and with the conventions of Section~\ref{sec:uses0}, the results of Sections~II.5 and~II.6 hold for the theory of Theorem~\ref{thm:limit}, in particular Theorems~II.5.23 and~II.6.15 and Corollaries~II.5.24 and~II.6.16. By Theorem~II.6.15 every slow vector is a particle state, and by Theorem~II.5.23 $\cH=\operatorname{Ran}\Omega_+=\operatorname{Ran}\Omega_-$. By Corollary~II.5.24 $M$ has no singular continuous spectrum, and by Corollary~II.6.16 the masses of the particles, counted with multiplicity, accumulate only at sums of at least two of them. It remains to consider the gap. By Theorem~\ref{pure:limit} $\cH\ne\C\Omega$, so by completeness there are particles. Let $m_1$ be the infimum of their masses. All masses are at least $m>0$, so a sum of two of them is at least $2m_1>m_1$. Hence the masses do not accumulate at $m_1$, and $m_1$ is the mass of a particle. A state of two or more particles has a mass of at least $2m_1$. So by completeness $M\ge m_1$ on $\cH\ominus\C\Omega$, and $m=m_1$.
\end{proof}

\section{Discussion}\label{sec:discussion}

With Theorems~\ref{thm:limit}--\ref{thm:main}, we close the last massive scaling regime of translation-invariant pure states for the three-dimensional nearest-neighbor Ising model. One geometric fact in three dimensions drives both the mass-gap construction and the completeness proof. Reversing the magnetization inside a ball of radius $L$ costs a surface energy of order $L^2$. In Appendices~\ref{sec:order} and~\ref{sec:tilt}, we use that cost to suppress wrong-phase blocks and sparse patch families of spatial dimension $a<2$ (Theorem~\ref{tilt:many}).

In Appendices~\ref{sec:several} and~\ref{sec:two}, we rely on the same bound $a<2$ in Proposition~\ref{several:boxes} and in the two-copy wrong-phase estimate. Here our method stops in two dimensions without a field. In two space-time dimensions, a domain wall is a one-dimensional curve: two walls enclosing arbitrarily many distant boxes along a row have bounded energy, so the multi-box estimate fails and excitations consist of kinks (pairs of walls). Adding a nonzero magnetic field restores confinement and asymptotic completeness in two dimensions \cite{PartSix}.

We record four open problems about the ordered scaling limit $X$.

\begin{conjecture}[Bound states below the two-particle threshold]\label{conj:bound}
The mass operator $M$ of the ordered scaling limit $X$ of Theorem~\ref{thm:limit} has at least one discrete eigenvalue strictly inside $(m,2m)$.
\end{conjecture}

By Theorem~\ref{thm:main}, the spectrum of $M$ in $(m,2m)$ consists purely of discrete eigenvalues of finite multiplicity, accumulating at most at $2m$. Without spin-flip symmetry, cubic interactions are allowed. Analogous bound states below $2m$ were proved in weakly coupled $\phi^4_2$ \cite{Imbrie,Koch}, and both Bethe--Salpeter calculations and Monte Carlo data point to bound states below $2m$ in ordered three-dimensional Ising systems \cite{Caselle}.

\begin{conjecture}[Scaling limit of the correlation length]\label{conj:xi}
As $\beta\downarrow\beta_c$, the ratio $\xi(\beta)/R(\beta)$ converges to $1/m$, where $m>0$ is the mass gap of the limiting quantum field theory of Theorems~\ref{thm:limit} and~\ref{thm:main}. In particular, $t\mapsto\xi(\beta_c+t)$ is regularly varying at $t=0$ with index $-1/(3-E)$.
\end{conjecture}

In Theorem~\ref{thm:lattice} we already proved $c\,R(\beta)\le \xi(\beta)\le C\,R(\beta)$, together with the limits of $\mathsf b_R m(\beta)$ and $(\mathsf b_R^2/R^3)\chi(\beta)$. Proving $\xi(\beta)/R(\beta)\to 1/m$ would tie the lattice decay rate directly to the lightest particle mass $m$ of Theorem~\ref{thm:main}.

\begin{question}[Multiplicity of the lightest particle and nontrivial scattering]\label{q:mult}
Does the mass-$m$ eigenspace of $M$ carry a single irreducible representation of the connected Poincar\'e group, and do two lightest particles scatter nontrivially ($\Omega_+^*\Omega_-\neq\mathrm{Id}$)?
\end{question}

Above $T_c$, we proved nontrivial two-particle scattering in \cite{Goel223} using spin-flip symmetry and random currents. Below $T_c$ at zero field, we do not know whether the lightest particle is unique or whether $\Omega_+^*\Omega_-\neq\mathrm{Id}$.

\begin{question}[Hypercontractivity and sharp rare-event decay]\label{q:hyper}
Does the ordered scaling limit fail to be hypercontractive, and what is the optimal exponent replacing $2/9$ in Corollary~\ref{rare:states}?
\end{question}

Heuristically, a wrong-phase droplet of radius $L$ has vacuum probability around $e^{-cL^2}$, yet once formed it should persist for time $T$ with probability around $e^{-CLT}$. For large $L$, this exceeds any fixed power of $e^{-cL^2}$ and suggests that hypercontractivity fails. We do not know how far the exponent $2/9$ in Corollary~\ref{rare:states} can be sharpened.

\appendix

\section{Random currents, energy response, and order at the correlation scale}\label{app:part1-order}
\noindent\emph{Conventions:} Throughout Appendices~\ref{near9:currents} and~\ref{sec:joining}, lengths are in lattice steps; in Appendix~\ref{sec:order}, after the opening statement, lengths are in units of $r=\lfloor c_0 N(\beta_c+2t)\rfloor$ lattice steps. Here $p=2\Delta$ and $m$ or $m(\beta)$ denotes the spontaneous magnetization (see Table~\ref{tab:notation}).

\subsection{Random currents}\label{near9:currents}
We use random currents as in \cite{Ordered,Therm}. We recall the notions that occur below. For a finite graph $F$ with couplings $\ge0$ and without a field, a subgraph $J$ and a site $z$ let
\[
 E_m(z)=\{x:\ 2m\le|x-z|\le6m\}
\]
be the \emph{band} of radius $m$ about $z$, and $V_m=V_{E_m(z)}$ the uniform probability on it. A field or a boundary of plus spins is described by further vertices, the \emph{ghosts}. The \emph{loss} $K_m(J)\ge1$ of the band is a weighted sum over cubes $B\subset E_m(z)$ of the numbers $(G_F(V_B,V_B)-G_J(V_B,V_B))/A_m$, see Lemma~\ref{join:transfer}. It is bounded if the sites of $F\setminus J$ keep a distance of the order $m$ from the band. In a band with a bounded loss $J$ behaves like the homogeneous lattice, although a part of the graph is missing. In detail, if $F$ is a large cube of the lattice at $\beta$ and $m\le c\,N(\beta)$, there is $P'$ such that for all subgraphs $J$ of $F$ with $K=K_m(J)$:
\begin{enumerate}
\item[(a)] $G_J(i,j)\le CK^{P'}\,G_J(i,V_m)\,G_J(j,V_m)/A_m$ for $|i-z|\le m$ and $|j-z|\ge8m$ \cite[(5.6)]{Therm}, \cite[(5.3)]{Ordered}. We call this the \emph{band cut}.
\item[(b)] If all spins of $J$ in a set $T\subset Q_m(z)$ are plus, and $|i-z|\ge8m$, then the mean of $\sigma_i$ is at most $CK^{P'}\,G_J(i,V_m)\,A_m^{-1/2}$ \cite[Lemma~5.1]{Ordered}.
\item[(c)] For two currents without sources on $J$ and a set $T$ outside of $Q_{8m}(z)$ the probability that $Q_m(z)$ is connected to $T$ is at most $CK^{P'}A_m^{-1}\sum_xV_m(x)\,\mathsf q_J(x,T)$, where $\mathsf q_J(x,T)$ is the probability that $x$ is connected to $T$ \cite[(A.3)]{Ordered}.
\item[(d)] The loss is seldom large: if $D$ is the component of $i$ in two currents, one of them with the sources $i,j$, then the loss of $F-D$ has exponential tails \cite[Lemma~5.1]{Ordered}, \cite[Lemma~7.6]{Therm}.
\end{enumerate}
Here $G_F$ may be replaced by the pair function of a graph that is homogeneous only near $z$, with an arbitrary exterior. This is Lemma~\ref{join:transfer} and Lemma~\ref{join:tail}.

\subsection{Notation and length units across the appendices}\label{sec:notation-guide}
Because the lattice-scale mass-gap proofs and the row-level scattering proofs operate at different scales, a few symbols change meaning between appendices and lengths switch between lattice steps and units of $R(\beta)$. Table~\ref{tab:notation} summarizes these conventions. Throughout the row-level sections (Section~\ref{sec:rare-and-end} and Appendices~\ref{sec:two}--\ref{app:boosts}), a \emph{row} is the plane of lattice sites at a given time, space and rows are tiled into unit cubes and squares (called \emph{tiles}), and for a union $A$ of tiles in a row, $A^s$ denotes the union of all tiles meeting the $s$-neighborhood of $A$ (if $A$ and $B$ have distance $d$, then $A^s$ and $B^s$ have distance at least $d-2s-2$, with the additive shift absorbed into constants). From Section~\ref{sec:rare-and-end} onward, a \emph{state} can also mean a vector of bounded energy (as in \cite{PartTwo}), not only a probability measure. Numbered constants such as $C_7$ stay fixed within the section where they are introduced, while the same symbol may be reused in another section. (In some cited papers, the sum over the cube in $A_r$ is divided by $r^3$, which changes constants only.)

\begin{table}[t]
\centering
\small
\caption{Length units and recurring symbols across the paper and appendices.}
\label{tab:notation}
\begin{tabular}{@{}p{0.14\textwidth}p{0.39\textwidth}p{0.40\textwidth}@{}}
\toprule
Symbol / item & Lattice scale (Sec.~\ref{ring3:near}, App.~\ref{app:part1-order}, \ref{app:part1-gap}, \ref{sec:several}) & Scaling-limit \& particle scale (Sec.~\ref{limit3:unit}--\ref{sec:discussion}, App.~\ref{sec:two}--\ref{app:boosts}) \\
\midrule
Length unit & Lattice steps (or units of $r=\lfloor c_0 N\rfloor$ in App.~\ref{sec:order}) & Units of $R=R(\beta)$ lattice steps ($R^{-1}\Z^3$) \\
$m$, $m(\beta)$ & $m$ or $m(\beta)$ magnetization; band radius in $E_m(z)$ (App.~\ref{near9:currents}, \ref{sec:joining}) & Always $m(\beta)$ for magnetization; bare $m$ is mass gap (Thm.~\ref{thm:main}, Sec.~\ref{sec:rare-and-end}--\ref{sec:discussion}, App.~\ref{sec:uses0}) or box/patch count (App.~\ref{sec:two}--\ref{sec:clu0}) \\
$p$, $p_\pm$ & $p=2\Delta\in(1,\frac32)$, with $1<p_-<p<p_+<\frac32$ & $p$ denotes $p_-\in(1,\frac32)$ from App.~\ref{sec:two} onward (as in \cite{PartEight}) \\
$H$, $H_R$ & Large sparsity parameter or $H(\beta)=A/m(\beta)^2$ (App.~\ref{app:part1-order}--\ref{app:part1-gap}); graph/matrix (App.~\ref{sec:several}, \ref{sec:two}) & Row transfer generator $H=H_R\ge 0$ (Cor.~\ref{pure:gap}) and limit Hamiltonian \\
$N$, $M$ & $N=N(\beta)$ first non-critical scale; $\mathsf M$ field mean & Pin set $N$ (fixed spins; Sec.~\ref{sec:rare}, App.~\ref{app:rare-proof}, \ref{sec:clu0}); mass operator $M$ (Thm.~\ref{thm:main}) or integer cutoff $M\ge 1$ (Thm.~\ref{rare:main}) \\
Patch & Site $z_i$ with probability $\pi_i$ on $Q_{4r}(z_i)$ (App.~\ref{sec:tilt}) & Nonempty site set $b\subset Q_\rho(x)$, $\frac1R\le\rho\le\rho_0$ (App.~\ref{two:setting} onward) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{The energy feels everything that a pair of spins feels}\label{sec:joining}
In this section lengths are in lattice steps and distances are in the maximum norm. Let $\beta\ge\beta_c$ be close to $\beta_c$ and $N=N(\beta)$ the first scale at which the pair function without a field differs from the critical one by the factor $1+\delta$, as in \cite[(2.1)]{Ordered}, and $N(\beta_c)=\infty$. Let $G$ be the pair function of the state with free boundary, $G_c$ the critical one, and let $A_r$, $d_r$, $E$, $p$ be the critical numbers of \cite{Hot}: $G_c(x)\asymp A_{|x|}$, and $d_r$ is the second norm of the prediction of a bond from the distance $r$. We have $c(r/u)^{p_-}\le A_u/A_r\le C(r/u)^{p_+}$ for $1\le u\le r$, with $1<p_-<p<p_+<\frac32$.

A \emph{graph} is a finite graph with couplings $\ge0$ and without a field. A boundary with plus spins, or a field, is described by further vertices (ghosts). We call a graph $F$ \emph{homogeneous in $Q_R(z)$}, if it contains the sites of $Q_R(z)$, and if its bonds with an endpoint in $Q_{R-1}(z)$ are exactly the bonds between nearest neighbors, with the coupling $\beta$. There is no condition on the rest of $F$. For a subgraph $J$ of $F$ let $G_J(a,b)=\langle\sigma_a\sigma_b\rangle_J$, extended linearly to measures. Let $W_J(a,b)(dD)$ be the law of the component $D$ of $a$ in the sum of a current with the sources $a,b$ and one without sources, multiplied by $G_J(a,b)$, and $M_J(a,b;a',b')=\int W_J(a,b)(dD)\,G_{J-D}(a',b')$, as in \cite[(1.6)]{Therm}. By the switching lemma
\begin{equation}\label{join:cov}
 \Cov_J(\sigma_a\sigma_{a'},\sigma_b\sigma_{b'})=M_J(a,b;a',b')+M_J(a,b';a',b).
\end{equation}

\begin{theorem}\label{join:main}
There are absolute constants $c_0>0$ and $C_2$ with the following property. Let $0<\epsilon<\frac1{10}$, $P\ge1$ and $C_1\ge1$. There are $C$, $C_5$ and $H_0$ such that the following holds for all $H\ge H_0$ and $H^{C_5}\le r\le c_0N$. Let $e$ be a bond, $z$ an endpoint of $e$, and let $F$ be homogeneous in $Q_{C_2r}(z)$. Let $\varrho=\lfloor rH^{-\epsilon}\rfloor$. Let $\eta$ be a probability on pairs of sites in $Q_\varrho(z)$, for which each of the two marginals $\eta_i$ has $G_c(\eta_i,\eta_i)\le H^{C_1}A_r$. Let $\alpha_1,\alpha_2$ be finite measures $\ge0$ on vertices of $F$ outside of $Q_{2r}(z)$. Put $S_i=\sum_a\alpha_i(a)\sigma_a$ and $N_i=G_F(V,\alpha_i)$, where $V$ is the uniform probability on $Q_r(z)$. If
\begin{equation}\label{join:floor}
 N_i\ge H^{-C_1}A_r^{1/2}\,\|S_i\|_2\qquad(i=1,2),
\end{equation}
then
\[
 \Cov_F\Big(S_1S_2,\int\sigma_x\sigma_y\,d\eta(x,y)\Big)\le C\,\frac{A_r}{d_r}\,\Cov_F(S_1S_2,B_e)+H^{-P}N_1N_2 .
\]
\end{theorem}
The number $H$ is free, and $C$ depends on $P$. The condition \eqref{join:floor} holds for a ghost whose pairs with the sites of $Q_r(z)$ are at least $H^{-C_1}A_r^{1/2}$. It also holds for the sum of the spins in a cube of side $r$, if the pair function in this cube is at most a constant times the critical one, and if its pairs with $Q_r(z)$ are at least $H^{-C_1}A_r$, for a slightly larger $C_1$. It does not hold for a single site of the lattice far away from the ghosts, since its spin has the second moment one.

For two ghosts there is a better statement. Let $s,g$ be two vertices of $F$ outside of $Q_{2r}(z)$, and suppose that $\sigma_s\sigma_g$ takes both signs with positive probabilities $\mathsf p$ and $1-\mathsf p$. For a function $f$ of the spins that is even let $\E^\pm f$ be its mean given $\sigma_s\sigma_g=\pm1$, and $\Delta(f)=\E^+f-\E^-f$. Then
\begin{equation}\label{join:Delta}
 \Cov_F(\sigma_s\sigma_g,f)=2\mathsf p(1-\mathsf p)\,\Delta(f).
\end{equation}

\begin{theorem}\label{join:two}
Let $0<\epsilon<\frac1{10}$, $P\ge1$ and $C_1\ge1$. There are $C$, $C_5$ and $H_0$ such that for all $H\ge H_0$, $H^{C_5}\le r\le c_0N$, and $F$, $e$, $z$, $\eta$ as in Theorem~\ref{join:main}
\[
 \Delta\Big(\int\sigma_x\sigma_y\,d\eta(x,y)\Big)\le C\,\frac{A_r}{d_r}\,\Delta(B_e)+H^{-P}A_r .
\]
Apart from this, that is, from their place outside of $Q_{2r}(z)$ and from the positive probability of both events, there is no condition on $s$ and $g$. In particular the error does not depend on $\mathsf p$, however small $1-\mathsf p$ may be.
\end{theorem}
If the spin $s$ describes a tilt that acts at many places, $1-\mathsf p$ is exponentially small in their number. So the last statement is important.

The rest of the section is the proof. It is the proof of \cite[Proposition~7.4]{Hot}, with three changes: the graph has an arbitrary exterior, the far marks may be ghosts, and the errors are measured in units of $N_1N_2$, or of $\mathsf p(1-\mathsf p)A_r$. A comparison with an arbitrary exterior is also proved in \cite[Appendix~A]{LowTemp}. There a power of $r$ with a small exponent is lost.

\subsubsection{Estimates in the homogeneous cube}
Let $\Lambda=Q_{C_2r-1}(z)$. We choose $c_0$ so small that $C_2r\le c_\star N$ with the number $c_\star$ of \cite[Theorem~2.5]{Ordered}.
\begin{enumerate}
\item[(J1)] For sites $v\ne w$ in $Q_{100r}(z)$ we have $|G_F(v,w)-G(v-w)|\le CA_{C_2r}$. Indeed let $G^{\rm f}$ be the pair function in $\Lambda$ with a free boundary, and $G^+$ the mean of $\sigma_v\sigma_w$ in $\Lambda$ with plus spins outside. By Griffiths' inequality $G^{\rm f}\le G_F\le G^+$, since $G^+$ is the result of raising all couplings between vertices outside of $\Lambda$ to infinity, and also $G^{\rm f}\le G\le G^+$. By the inequality of Griffiths, Hurst and Sherman $G^+-G^{\rm f}$ is at most the product of the two means with plus spins outside, and these are at most $CA_{C_2r}^{1/2}$ by \cite[Theorem~2.5(i)]{Ordered}. So if $C_2$ is large in terms of $\delta$, then for $1\le|v-w|\le200r$
\begin{equation}\label{join:pair}
 cA_{|v-w|}\le G_F(v,w)\le CA_{|v-w|},\qquad|G_F(v,w)-G_c(v-w)|\le2\delta A_{|v-w|}.
\end{equation}
For subgraphs $J$ of $F$ we have $G_J\le G_F$.
\item[(J2)] Let $J\subset F$, $x\in Q_{50r}(z)$ and $1\le l\le50r$. Given any values of the spins of $J$ at distance at least $l$ from $x$, the mean of $\sigma_x$ is at most $CA_l^{1/2}$ in absolute value. If only the spins in $Q_s(y)$ are given, $|x-y|=L\ge2s$, $y\in Q_{50r}(z)$, then it is at most $CA_L/A_s^{1/2}$. By Griffiths' inequality we may take plus spins and $J=F$. The first claim is \cite[Theorem~2.5(i)]{Ordered}. For the second one let $g$ be a vertex that is joined to $Q_s(y)$ with infinite coupling. The mean is the pair function of $x$ and $g$. As in (J1) it is at most its value in $\Lambda$ with a free boundary, which is at most $CA_L/A_s^{1/2}$ by \cite[Theorem~2.5(ii)]{Ordered}, plus the product of the means of $\sigma_x$ and $\sigma_g$ in $\Lambda$ with plus spins outside. These are at most $CA_{C_2r}^{1/2}$ and $C(A_{C_2r}/A_s)^{1/2}$, by (i) and (iii) of this theorem.
\item[(J3)] The bounds \cite[Theorem~2.5(iv)]{Ordered} for logarithms of cross ratios hold for $J\subset F$, for a set $B$ of sites in a cube $Q_u(x)$, $x\in Q_{50r}(z)$, and a set $D$ that is either a set of vertices of $J$ outside of $Q_L(x)$, $L\le50r$, ghosts included, or a set of sites in $Q_v(y)$, $y\in Q_{50r}(z)$. Indeed by \cite[Lemma~14.5]{Huang} the absolute values of these numbers are at most $4\operatorname{artanh}\rho$, where $\rho$ is the pair function, without a field, of two vertices that are joined to $B$ and to $D$ with infinite couplings. This bound increases with $B$, with $D$ and with the couplings. In the first case take for $D$ all vertices outside of $Q_{L-1}(x)$. By the Markov property only the homogeneous cube $Q_L(x)$ matters then, and \cite[Theorem~2.5(iv)]{Ordered} applies to it. In the second case let $L=|x-y|$. Then $\rho$ is, as in (J2), at most its value in $\Lambda$ with a free boundary plus the product of the means of the spins of the two vertices in $\Lambda$ with plus spins outside. By (iv) and (iii) of this theorem, and since $A_{C_2r}\le CA_L$, the sum is at most $CA_L(A_uA_v)^{-1/2}$. If $L$ is at least a large multiple of $\max(u,v)$, this is at most $\frac12$, and then $4\operatorname{artanh}\rho\le8\rho$. The first case, for the set $B$ and for all $D$ at a distance comparable with $L$, uses only that the graph is homogeneous in $Q_L(x)$ and that $L\le c_\star N$.
\end{enumerate}

\begin{lemma}\label{join:transfer}
Let $F$ be homogeneous in $Q_{C_2r}(z)$. The statements \cite[Lemmas~5.1 and 5.2]{Ordered} and \cite[Lemmas~5.1--5.4, Proposition~5.5, Lemmas~7.8, 7.10, 7.11 and 8.2--8.7]{Therm} hold for all subgraphs of $F$, with $F$ as the graph of reference in the losses
\[
 K_m(J)=1+\sum_{\substack{u\le m\\u\ \rm dyadic}}\Big(\frac um\Big)^{3+\nu_0}\sum_{\substack{B\subset E_m\\{\rm side}(B)=u}}\frac{G_F(V_B,V_B)-G_J(V_B,V_B)}{A_m},
\]
for bands $E_m$, cubes and tubes in $Q_{20r}(z)$, and for all marks in $F$, also outside of $Q_{C_2r}(z)$. The constants do not depend on $F$, $r$ and $\beta$. (All cubes that are used in these statements, for comparison or for confinement, have to lie in $Q_{20r}(z)$ too.)
\end{lemma}
\begin{proof}
For bands of radius $o(r)$ this is \cite[Lemmas~A.2--A.8 and A.12--A.15]{LowTemp}. In \cite[proofs of Lemmas~5.1 and 5.2]{Ordered} it is proved for a cube with plus spins outside, whose boundary has a distance of more than $100N$ from the bands. We say where this distance is used there.

\emph{1. Bounds for pairs, means and densities.} These are (J1), (J2) and (J3) here. In the estimates of \cite{Therm} the exterior of a cube, as it is seen from inside, may always be replaced by its boundary layer, and marks outside occur only through their pair functions with sites of the band. The interaction of separated components in \cite[Lemma~8.2]{Therm} is the quotient of the means of functions of the spins at the components and at their neighbors. A vertex outside of $Q_{C_2r}(z)$ has no neighbors in $Q_{C_2r-1}(z)$, so the two functions depend on separated sets, and (J3) applies. The reflections in \cite[Lemma~8.4]{Therm} take place inside of cubes in which $J$ is homogeneous. The loss of a pair by the deletion of a layer at distance $R'$ is at most $CA_{R'}$ by \cite[(5.4)]{Therm} and (J2).

\emph{2. Translations.} The proof of the lower bound \cite[(5.7)]{Therm} for rows on cubes that pass uses that the reference is invariant under translations. There $z'\in E_m$, $B_u$ is the cube of side $u$ of the grid that contains $z'$, and $u=2^{-j}m$. For $y,y'$ in the same cube $B_v\subset B_u$ of side $v$ we have by (J1), and since $G$ is invariant,
\begin{equation}\label{join:shift}
 |G_F(y,V_{B_u})-G_F(y',V_{B_u})|\le C\frac vuA_u+CA_{C_2r}\le C\Big(\frac vu+2^{-p_-j}\Big)A_u ,
\end{equation}
because $A_{C_2r}\le CA_m\le C(u/m)^{p_-}A_u$. The first term is the one in \cite{Therm}: the difference of the sums of $G$ over two shifted cubes. The bound is used for the sides $v_i$ between $2^{-bj}u$ and $2^{-bj/2}u$ and for two cubes of the sides $v_i<v_l$. In both cases the new term changes the quotients of rows by at most $C2^{-p_-j}$. The proof allows errors of the form $C2^{-cj}$ in the first and second moments of the numbers of visits, since it takes the mean over about $j$ scales and loses $C/j$ there. So it holds as it stands, with the rows of $F$ as normalization.

\emph{3. The rest} of these proofs concerns finite graphs and does not use the distance of the boundary.
\end{proof}

\subsubsection{Far marks}
\begin{lemma}\label{join:rows}
There are $\kappa>0$, $r_0$ and $C$ such that for $r_0\le r\le c_0N$, for $F$ homogeneous in $Q_{C_2r}(z)$, and for every finite measure $\alpha\ge0$ on vertices of $F$ outside of $Q_{2r}(z)$, with $S=\sum_a\alpha(a)\sigma_a$ and $N_\alpha=G_F(V,\alpha)$:
\begin{enumerate}
\item $N_\alpha/C\le G_F(v,\alpha)\le CN_\alpha$ for all $v\in Q_r(z)$.
\item $|\E_F[S\mid\text{the spins in }Q_{\kappa r}(z)]|\le CN_\alpha A_r^{-1/2}$ for all values of these spins.
\end{enumerate}
\end{lemma}
\begin{proof}
We may assume that $\alpha$ is the unit mass at a vertex $a$. If $N_\alpha=0$, then all pairs in question are zero by (i). For (i) apply \cite[Lemma~8.4]{Therm} in cubes $Q_{r/2}(w)$, $w\in Q_r(z)$. These are homogeneous, and $a$ is outside. So $G_F(\cdot,a)$ changes by a bounded factor in $Q_{cr}(w)$, and a chain of boundedly many such cubes connects any two sites of $Q_r(z)$. For (ii) the mean is largest for plus spins in $Q_{\kappa r}(z)$, by Griffiths' inequality, and by symmetry this bounds its absolute value. Let $m=\lfloor r/10\rfloor$ and $\kappa=1/(20L)$. By (J2) the mean of a spin in $E_m$, given plus spins in $Q_{\lfloor m/L\rfloor}(z)$, is at most $u=C_3A_mA_{\lfloor m/L\rfloor}^{-1/2}$. For a large constant $L$ this is small compared with $A_m^{1/2}$. So \cite[(5.9)]{Therm} applies with $J=F$, where the loss is $K=1$, and gives that the mean of $\sigma_a$ is at most $C(u/A_m)\,G_F(a,V_m)\le CA_r^{-1/2}G_F(a,V_m)$. By (i) this is at most $CA_r^{-1/2}N_\alpha$.
\end{proof}

\begin{lemma}\label{join:tail}
Let $\mathcal I$ be a set of integers and $m_k$, $k\in\mathcal I$, radii of bands $E_{m_k}\subset Q_{\kappa r}(z)$ whose quotients are at least $B_0=2^{18}$, with any translations of the grids as in \cite[Section~7]{Therm}. For every $L\ge1$ there is $C_L$ such that for all probabilities $\pi$ on $Q_{\kappa r}(z)$, for $\alpha$ as in Lemma~\ref{join:rows}, and for all probabilities $\nu$ on the vertices of $F$
\begin{align*}
 W_F(\pi,\alpha)\Big\{\sum_{k\in\mathcal I}K_{m_k}(F-D)>C_L|\mathcal I|\Big\}&\le Ce^{-L|\mathcal I|}\,\Big(\frac{G_F(\pi,\pi)}{A_r}\Big)^{1/2}N_\alpha,\\
 W_F(\pi,\nu)\Big\{\sum_{k\in\mathcal I}K_{m_k}(F-D)>C_L|\mathcal I|\Big\}&\le Ce^{-L|\mathcal I|}\,\big(G_F(\pi,\pi)\,G_F(\nu,\nu)\big)^{1/2}.
\end{align*}
The second bound holds for all probabilities $\pi$ on the vertices of $F$ too.
\end{lemma}
\begin{proof}
Let $\mathsf B$ be the matrix with entries $\ge0$ for which $\sum_k(K_{m_k}(J)-1)=\sum_{v,w}\mathsf B_{vw}(G_F-G_J)(v,w)$, and $\mathcal Q(X)=X^{\rm T}\mathsf BX$. Let $X,X'$ be two independent samples of the spins of $F$, and
\[
 \Phi_v=\exp\Big\{v\Big(\E\,\mathcal Q(X)-\mathcal Q\big(\tfrac{X+X'}{\sqrt2}\big)\Big)\Big\}.
\]
In \cite[proof of Lemma~5.2(iv)]{Ordered} it is shown for all vertices $i,j$ of $F$ and small $v>0$ that
\begin{equation}\label{join:two2}
 \int\exp\Big\{v\sum_{k\in\mathcal I}\big(K_{m_k}(F-D)-1\big)\Big\}\,W_F(i,j)(dD)\le\frac12\,\E\big[(X_i-X_i')(X_j-X_j')\,\Phi_v\big],\qquad\E\,\Phi_v^2\le Ce^{C|\mathcal I|} .
\end{equation}
The second bound rests on the operator norm and the trace of $(G_F\mathsf B)^2$ on the support of $\mathsf B$, and by \eqref{join:pair} these are at most a constant times the critical ones. Both sides of the first bound are linear in the marks, so we may replace them by measures. $\Phi_v$ is a function of the spins of $X$ and $X'$ in $Q_{\kappa r}(z)$, and so is $X_\pi=\sum\pi(i)X_i$. So for the mark $\alpha$ we may replace $X_\alpha-X'_\alpha$ by its conditional mean given these spins. By Lemma~\ref{join:rows}(ii) this is at most $CN_\alpha A_r^{-1/2}$ in absolute value. Now $\E[(X_\pi-X_\pi')^2]=2G_F(\pi,\pi)$, and the Cauchy--Schwarz inequality gives the bound $Ce^{C|\mathcal I|}(G_F(\pi,\pi)/A_r)^{1/2}N_\alpha$ for the left side of \eqref{join:two2}. For the second bound use H\"older's inequality, $\E[X_\pi^4]\le3G_F(\pi,\pi)^2$, and the same for $\nu$. This does not use where the marks are. In both cases the claim follows with $C_L=1+(C+L)/v$ by Markov's inequality.
\end{proof}

\begin{lemma}\label{join:pairtail}
Let $s,g$ and $\mathsf p$ be as in Theorem~\ref{join:two}, and let $\pi$ be a probability on $Q_{\kappa r}(z)$ with $G_F(\pi,\pi)\le C'A_r$. For every $L\ge1$ there is $C_L$ with
\begin{align*}
 W_F(\pi,s)\{g\notin D\}&\le C\,\mathsf p(1-\mathsf p)\,(C'A_r)^{1/2},\\
 W_F(\pi,s)\Big\{g\notin D,\ \sum_{k\in\mathcal I}K_{m_k}(F-D)>C_L|\mathcal I|\Big\}&\le Ce^{-L|\mathcal I|}\,\mathsf p(1-\mathsf p)\,(C'A_r)^{1/2}.
\end{align*}
The same holds if $s$ and $g$ are exchanged.
\end{lemma}
\begin{proof}
Let $X,X'$ be two independent samples of the spins of $F$, and $X^{\rm s}=\frac12(X+X')$, $X^{\rm d}=\frac12(X-X')$. For every function $f\ge0$ of the spins $X^{\rm s}$ we have \cite[(A.5)]{LowTemp}
\begin{equation}\label{join:copies}
 2\,\E\big[X^{\rm d}_iX^{\rm d}_s\,f(X^{\rm s})\big]=\int W_F(i,s)(dD)\ \E_{F-D}\big[f(X^{\rm s})\big],
\end{equation}
where on the right $X,X'$ are samples for $F-D$, and are zero on $D$. Let $\one_g$ be the indicator of $X^{\rm s}_g\ne0$, that is, of $X_g=X'_g\ne0$. Take $f=\one_g\Phi$, where $\Phi=\exp\{v(\E\,\mathcal Q(X)-\mathcal Q(\sqrt2X^{\rm s}))\}$ is the function $\Phi_v$ of the last proof, or $\Phi=1$.

\emph{The right side.} If $g\in D$, the mean is zero. Let $g\notin D$ and $J=F-D$. By symmetry $\one_g=1$ with probability $\frac12$. By (J3), applied to both copies, the law of the spins of $(X,X')$ in $Q_{\kappa r}(z)$, given all their spins outside of $Q_r(z)$, has a density between two positive constants with respect to the law without this condition. ($\kappa$ is small.) So $\E_J[\one_g\Phi]\ge c\,\E_J[\Phi]$. By Jensen's inequality $\E_J[\Phi]\ge\exp\{v\sum_k(K_{m_k}(J)-1)\}$, since the mean of $\mathcal Q(\sqrt2X^{\rm s})$ is $\sum\mathsf B_{vw}G_J(v,w)$.

\emph{The left side.} $X^{\rm d}_s\ne0$ means $X_s\ne X_s'$, and $\one_g=1$ means $X_g=X'_g$. If both hold, then $X_sX_g\ne X'_sX'_g$. This and $X_g=X_g'$ have the probability $\frac12\cdot2\mathsf p(1-\mathsf p)$. Average $i$ over $\pi$, and take the conditional mean of $X^{\rm d}_\pi\Phi$ given all spins outside of $Q_r(z)$. By the bound for the densities it is at most
\[
 C\,\E\big[(X^{\rm d}_\pi)^2\big]^{1/2}\,\E\big[\Phi^2\big]^{1/2}\le C\,G_F(\pi,\pi)^{1/2}\,e^{C|\mathcal I|}
\]
in absolute value, by \eqref{join:two2}. So the left side is at most $C\mathsf p(1-\mathsf p)(C'A_r)^{1/2}e^{C|\mathcal I|}$. For $\Phi=1$ this is the first claim, and in general the second one follows by Markov's inequality.
\end{proof}

\subsubsection{The bond and two near spins}
\begin{lemma}\label{join:bond}
Let $s\le r$. Let $Y=X_{\pi_1}X_{\pi_2}$ be a product of two positive smooth averages of spins with total weight one, in disjoint balls of the size $s$ in the ball of radius $s$ about $z$, with fixed profiles. For large $s$ and $r/s$ there is $b>0$ of the order $A_s/d_s$ with:
\begin{enumerate}
\item Given all spins of $F$ at Euclidean distance more than $r/8$ from $z$, the conditional mean of $Y-bB_e$ differs from a constant by at most $C\,b\,d_r(s/r)^\omega$, for all values of these spins. Here $\omega>0$ is an absolute constant.
\item There are smooth probabilities $\nu_1,\nu_2$ in two balls of a size of the order $r$, at distances between $r$ and $2r$ from $z$, with $\Cov_F(Y,X_{\nu_1}X_{\nu_2})\ge c\,b\,d_rA_r$.
\end{enumerate}
\end{lemma}
\begin{proof}
For the homogeneous lattice (i) is \cite[Lemma~3.1(3)]{Hot}, with the bound in the maximum norm that is stated there. It holds for $\beta>\beta_c$ and distances up to $c\,N(\beta)$, and $D_J(e,\cdot)$ there is of the order $d_\cdot$, by Proposition~\ref{limit3:heated} and steps 1 and 2 of its proof in \cite{PartEight}. The conditional mean depends only on the spins next to the ball, and $F$ and the lattice agree in the ball. So it is the same function for both, and (i) holds for $F$ with the same constant and the same $b$.

For (ii) let first $\mu$ be the law of the homogeneous lattice with the state $\mu^{\rm f}_\beta$, and $X=X_{\nu_1}X_{\nu_2}$. As in step 4 of the proof of Proposition~\ref{limit3:heated} in \cite{PartEight} there are $\nu_1,\nu_2$ with $\Cov_\mu(B_e,X)\ge c_4d_rA_r$. Let $\mathsf D$ be the density of the law of the spins in $Q_{3r}(z)$ under $F$ with respect to $\mu$. By the Markov property it depends only on the spins at the boundary of $Q_{3r}(z)$. Given any spins on the boundary of $Q_{C_2r-1}(z)$ the laws in $Q_{3r}(z)$ are the same for $F$ and for the lattice, and by \cite[Theorem~2.5(iii)]{Ordered} their densities with respect to $\mu$ are in $[1-\epsilon_2,1+\epsilon_2]$ with $\epsilon_2=C(A_{C_2r}/A_{3r})^{1/2}$. So $|\mathsf D-1|\le\epsilon_2$. Let $u$ be the conditional mean of $B_e-\E_\mu B_e$ under $\mu$ given the spins at distance more than $r/4$ from $z$, so $\|u\|_2\le Cd_r$. Then
\[
 \E_F[(B_e-\E_\mu B_e)X]=\E_\mu[u\,X\,\mathsf D],\qquad\E_F[B_e-\E_\mu B_e]=\E_\mu[u\,\mathsf D]=\E_\mu[u(\mathsf D-1)].
\]
So $\Cov_F(B_e,X)$ differs from $\Cov_\mu(B_e,X)$ by at most $C\epsilon_2\|u\|_2\|X\|_2\le C\epsilon_2d_rA_r$. If $C_2$ is large, this is at most $\frac12c_4d_rA_r$. By (i) the covariance of $Y-bB_e$ with $X$ is at most $Cbd_r(s/r)^\omega A_r$, and this is small compared with $b\,d_rA_r$ if $r/s$ is large.
\end{proof}

\subsubsection{Proof of Theorem~\ref{join:main}}
Let $s=\lfloor rH^{-D_*}\rfloor$ with $D_*=(2C_1+P+1)/\omega+1$. Write $X_\eta=\int\sigma_x\sigma_y\,d\eta$. If $\alpha_1$ or $\alpha_2$ is zero, there is nothing to show. Otherwise $\|S_i\|_2>0$, and $N_i>0$ by \eqref{join:floor}. We may assume that $\Cov_F(S_1S_2,X_\eta)\ge H^{-P}N_1N_2$, or else there is nothing to show. By \eqref{join:cov}, and exchanging the names of $\alpha_1$ and $\alpha_2$ if necessary, the number
\[
 O=\int\!\!\int M_F(x,a;y,b)\,d\eta(x,y)\,d\alpha_1(a)\,d\alpha_2(b)\quad\text{satisfies}\quad O\ge\tfrac12\Cov_F(S_1S_2,X_\eta)\ge\tfrac12H^{-P}N_1N_2 .
\]
In the same way Lemma~\ref{join:bond}(ii) gives, after exchanging $\nu_1$ and $\nu_2$ if necessary,
\[
 I=\int M_F(x,u;y,v)\,d\pi_1(x)\,d\pi_2(y)\,d\nu_1(u)\,d\nu_2(v)\ge c\,b\,d_rA_r\ge c'A_s\frac{d_r}{d_s}A_r .
\]

\emph{1. A common regular band.} As in \cite[Section~7]{Hot} we take the $n=\frac\epsilon2\log_{B_0}H+O(1)$ powers of $B_0=2^{18}$ between $rH^{-3\epsilon/4}$ and $rH^{-\epsilon/4}$ as radii of bands. For large $H$ all bands with the fixed finite set of offsets are in $Q_{\kappa r}(z)$, and they separate the near marks, which are in $Q_\varrho(z)$ or in $Q_s(z)$, from the far ones, which are outside of $Q_{r}(z)$. We claim that \cite[Proposition~7.3]{Hot} holds for the two families of weights in $I$ and in $O$: for a random band and a random configuration from the normalized weights the five conditions of regularity hold with probability at least $1-\theta$, $\theta=1/800$, with constants that depend on $\epsilon$, $P$, $C_1$ and the pattern only. The proof there has three parts.

\emph{(a) What is excluded.} Let $N_1(a)=G_F(V,a)$, so $N_1=\int N_1(a)\,d\alpha_1(a)$. In the family $O$ we exclude the configurations in which an arm, say from $x$ to $a$, has $G_J(x,a)<H^{-P_1}N_1(a)$ in the graph $J=F-D$, where $D$ is the component of the other arm. The weight of these is at most
\[
 H^{-P_1}\int N_1(a)\,d\alpha_1(a)\int G_F(y,\alpha_2)\,d\eta_2(y)\le CH^{-P_1}N_1N_2
\]
by Lemma~\ref{join:rows}(i). We also exclude those in which the sum of the losses $K_m(F-D)$ of an arm is more than $C_Ln$. Since $G_{F-D}(x,a)\le CN_1(a)$, their weight is at most $CN_1\,W_F(\eta_2,\alpha_2)\{\,\cdot\,\}\le Ce^{-Ln}H^{C_1/2}N_1N_2$ by Lemma~\ref{join:tail} and the bound for $G_c(\eta_2,\eta_2)$. The same holds for the other arm. We have $e^{-Ln}\le CH^{-c\epsilon L}$. So for $P_1>P$ and large $L$ the excluded part of $O$ tends to zero for $H\to\infty$. In the family $I$ the bounds are $CA_r^2H^{-P_1}$ and $CA_re^{-Ln}(A_sA_r)^{1/2}$, as in \cite{Hot}, by the second bound of Lemma~\ref{join:tail}. Since $d_s/d_r$ and $A_s/A_r$ are at most powers of $r/s$, and so of $H$, they are small compared with $I$ for large $P_1$ and $L$, which depend on $D_*$.

\emph{(b) The variation of the rows.} Let $a_m=G_J(x,V_m)$ and $b_m=G_J(a,V_m)$ for an arm that is not excluded. Then $a_m\le CA_m\le CH^CA_r$, and $b_m\le CN_1(a)$ by Lemma~\ref{join:rows}(i). The band cut \cite[(5.6)]{Therm} gives $H^{-P_1}N_1(a)\le G_J(x,a)\le CK_m(J)^{P'}a_mb_m/A_m$. So $|\log(a_m/A_r)|+|\log(b_m/N_1(a))|\le C(1+\log H+\log K_m(J))$, and as in \cite{Hot} the total variation of $\log a_m$ and $\log b_m$ over the bands is $O(n)$. The unit $N_1(a)$ of the second row does not depend on $m$, so it does not matter.

\emph{(c) The five conditions} follow from (a) and (b) as in \cite{Hot}: one counts bands, and uses \cite[Lemmas~7.8, 7.10 and 7.11]{Therm}, which hold for $F$ and for far marks by Lemma~\ref{join:transfer}. All sides of the grids and all radii have to be larger than certain constants. They are at least $cs=crH^{-D_*}$. This is the reason for the condition $r\ge H^{C_5}$.

\emph{2. The cuts and the tubes.} We claim that
\begin{equation}\label{join:joined}
 \int M_F(x,a;y,b)\,d\pi_1(x)\,d\pi_2(y)\,d\alpha_1(a)\,d\alpha_2(b)\ge c\,\frac{I\,O}{A_r^2}.
\end{equation}
This is \cite[Proposition~7.4]{Hot}. We go through its proof. The marks that are kept are $x,y$ from the inner family and $a,b$ from the outer one. The marks that are cut off are $u,v$ from the inner family, at distances between $r$ and $2r$, and $x,y$ from the outer family. So the factors $\Gamma_1,\Gamma_2$ of the cuts contain only pairs of sites in $Q_{3r}(z)$. By \eqref{join:pair} they are at most $CA_r/A_m$ in the inner and at most $C$ in the outer family. The two cuts are inequalities for fixed marks. They use \cite[Lemma~5.4, Proposition~5.5, Lemmas~8.3 and 8.7]{Therm} at the selected band, and $a$ or $b$ occurs as a mark in the exterior only, which Lemma~\ref{join:transfer} allows. The weights $\eta$ are summed over the marks that are cut off, and their sum is one. The tubes and the windows are at distances of the order $m\le rH^{-\epsilon/4}$ from $z$, so the marks that are kept are outside of them. The joining of the four ends uses \cite[Lemmas~8.2, 8.5 and 8.6]{Therm} for fixed marks. At the end one integrates over $\pi_1,\pi_2,\alpha_1,\alpha_2$. The constant does not depend on the measures.

\emph{3. Return to the bond.} By \eqref{join:cov} the left side of \eqref{join:joined} is at most $\Cov_F(Y,S_1S_2)$. By Lemma~\ref{join:bond}(i), and since $S_1S_2$ is a function of the spins outside of $Q_{2r}(z)$,
\[
 \Cov_F(Y,S_1S_2)\le b\,\Cov_F(B_e,S_1S_2)+C\,b\,d_r(s/r)^\omega\,\E|S_1S_2| ,\quad\E|S_1S_2|\le\|S_1\|_2\|S_2\|_2\le H^{2C_1}\frac{N_1N_2}{A_r}
\]
by \eqref{join:floor}. With $I\ge cb\,d_rA_r$ and \eqref{join:joined} we get $cb\,(d_r/A_r)\,O\le\Cov_F(Y,S_1S_2)$, and after division by $c\,b\,d_r/A_r$
\[
 O\le C\,\frac{A_r}{d_r}\,\Cov_F(B_e,S_1S_2)+C\,H^{2C_1}\Big(\frac sr\Big)^{\omega}N_1N_2 .
\]
By the choice of $D_*$ the last term is at most $CH^{-P-1}N_1N_2\le\frac12H^{-P}N_1N_2$ for large $H$. Since $\Cov_F(S_1S_2,X_\eta)\le2O$, this proves the theorem.\qed

\medskip
The order of the constants is: $C_2$, $c_0$; then $\epsilon,P,C_1$; then $D_*$ and $C_5=D_*+1$; then $P_1,L$; then the constants of regularity and of the tubes, and $c$ in \eqref{join:joined}; then $H_0$.

\subsubsection{Proof of Theorem~\ref{join:two}}
The proof is the same, with the marks $a=s$ and $b=g$, or in the other order. We say what changes. Let $D_*=(P+1)/\omega+1$. We may assume $\Delta(X_\eta)\ge H^{-P}A_r$. By \eqref{join:cov} and \eqref{join:Delta} one of the two orders gives
\[
 O=\int M_F(x,a;y,b)\,d\eta(x,y)\ge\mathsf p(1-\mathsf p)\,\Delta(X_\eta)\ge\mathsf p(1-\mathsf p)H^{-P}A_r .
\]
The unit for the rows of $a$ and $b$ is now $A_r^{1/2}$ in place of $N_1(a)$ and $N_2(b)$. By (J2) $G_J(a,v)\le CA_r^{1/2}$ for all $J\subset F$ and $v\in Q_r(z)$, since this is the mean of $\sigma_v$ given $\sigma_a=1$.

\emph{(a) What is excluded.} The configurations in which an arm, say from $x$ to $a$, has $G_J(x,a)<H^{-P_1}A_r^{1/2}$, where $J=F-D$ and $D$ is the component of $y$ and $b$. If $a\in D$, the weight is zero. So the excluded weight is at most
\[
 H^{-P_1}A_r^{1/2}\,W_F(\eta_2,b)\{a\notin D\}\le CH^{-P_1+C_1/2}\,\mathsf p(1-\mathsf p)\,A_r
\]
by Lemma~\ref{join:pairtail}. The configurations in which the sum of the losses of an arm is more than $C_Ln$ have at most the weight $CA_r^{1/2}\,W_F(\eta_2,b)\{a\notin D,\,\cdot\,\}\le Ce^{-Ln}H^{C_1/2}\,\mathsf p(1-\mathsf p)A_r$. For large $P_1$ and $L$ both are small compared with $O$. The factor $\mathsf p(1-\mathsf p)$ cancels.

\emph{(b) The variation of the rows.} We have $a_m\le CA_m$, $b_m\le CA_r^{1/2}$, and for an arm that is not excluded $a_mb_m/A_m\ge cH^{-P_1}A_r^{1/2}K_m(J)^{-P'}$. So the logarithms of $a_m/A_r$ and of $b_m/A_r^{1/2}$ are bounded as before.

The other steps up to \eqref{join:joined} do not change. In step 3 the function $Y-bB_e$ has a conditional mean, given the spins outside, that differs from a constant by at most $Cbd_r(\mathsf s/r)^\omega$. So by \eqref{join:Delta}
\[
 \Cov_F(Y,\sigma_s\sigma_g)\le b\,\Cov_F(B_e,\sigma_s\sigma_g)+4\mathsf p(1-\mathsf p)\,C\,b\,d_r\Big(\frac{\mathsf s}r\Big)^\omega ,
\]
where $\mathsf s=\lfloor rH^{-D_*}\rfloor$ is the scale of $Y$. As before $O\le C(A_r/d_r)\,2\mathsf p(1-\mathsf p)\Delta(B_e)+C\mathsf p(1-\mathsf p)A_rH^{-P-1}$. Divide by $\mathsf p(1-\mathsf p)$.\qed

\subsection{Order at the scale of the correlation length}\label{sec:order}
Let $m(\beta)=\langle\sigma_0\rangle^+_\beta$ be the spontaneous magnetization, $N(\beta)$ the first scale at which one sees that $\beta>\beta_c$, and $A_r$, $d_r$, $W(r)=r^3d_r$ the critical numbers, as in Sections~\ref{ring3:near} and~\ref{limit3:unit}. It is known that $m(\beta)^2\le CA_{N(\beta)}$, and that $m(\beta)^2\ge A_{N(\beta)}N(\beta)^{-o(1)}$ \cite{Ordered}. We remove the last factor.

\begin{theorem}\label{order:main}
There are $c,C>0$ with $c\,A_{N(\beta)}\le m(\beta)^2\le C\,A_{N(\beta)}$ for all $\beta>\beta_c$ close to $\beta_c$.
\end{theorem}

\subsubsection{Setting}\label{order:setting}
Let $t>0$ be small and $\mathsf J=[\beta_c+t,\beta_c+2t]$. We fix $r=\lfloor c_0N(\beta_c+2t)\rfloor$ with a small constant $c_0$. By Proposition~\ref{limit3:heated}(i) and \eqref{limit3:growth} $N(\beta_c+t)\le CN(\beta_c+2t)$ and $c\le tW(r)\le C$. For all $\beta\in\mathsf J$ the local estimates of \cite[Section~2]{Ordered} hold up to the radius $100\mathsf K_0r$, if $c_0$ is small. Here $\mathsf K_0\ge1000$ is a large constant that is fixed below. From now on lengths are in units of $r$ lattice steps, so that sites are points of $r^{-1}\Z^3$. We write $A=A_r$, $d=d_r$, $W=W(r)$, and $A_\varrho$, $d_\varrho$ for $A_{\varrho r}$, $d_{\varrho r}$. Let $\E_\beta$ be the mean in the plus state, $T_\beta(x,y)$ the covariance of $\sigma_x$ and $\sigma_y$, and
\[
 H(\beta)=\frac A{m(\beta)^2}\ge c .
\]
This is a decreasing function on $\mathsf J$, and $H\le r^{o(1)}$ by \cite{Ordered}. We must show that $H(\beta_c+2t)$ is bounded. So we consider only $\beta$ with $H(\beta)\ge H_0$, where $H_0$ is a large constant. Powers of $H$ with a small exponent will not matter: it is enough to show that
\begin{equation}\label{order:ode}
 m(\beta)\,m'(\beta)\ge c\,W\!A\,H(\beta)^{-1/2}
\end{equation}
for most $\beta\in\mathsf J$. For a probability measure $V$ on the sites let $\sigma(V)=\sum_xV(x)\sigma_x$, and similarly for other functions of the sites.

We use the following known facts for $\beta\in\mathsf J$.
\begin{enumerate}[label=(\alph*)]
\item $c\,A_{|x-y|}\le G_\beta(x,y)\le C\,A_{|x-y|}$ for $0<|x-y|\le100\mathsf K_0$, and $G_\beta(x,y)=m^2+T_\beta(x,y)$. So $\sum_{|y|\le1}G_\beta(0,y)\le Cr^3A$, and $m^2\le CA$. The covariances of two spins are at most $G_\beta$ in every further field \cite[Corollary~1.3]{DSS}.
\item If the further field is not negative, then the covariances of two spins are at most $T_\beta$ \cite{GHS}, and the means are at least $m$.
\item If $V$ is a probability measure on a cube of side $L\ge1$ with $V(x)\le\mathsf D(Lr)^{-3}$, then $\Var_\beta\sigma(V)\le C_{\mathsf D}A/L$ and $\sum_yV(y)T_\beta(x,y)\le C_{\mathsf D}A/L$ for all $x$. For $L=1$ this follows from (a). For $L\ge1$ it is \cite[Lemma~3.1]{LowTemp}, with the radii $r$ and $Lr$: there are no other constants in this bound.
\end{enumerate}

\subsubsection{The energy feels what a pair of spins feels}\label{order:joinsec}
Let $F$ be a finite graph with ferromagnetic couplings and without a field. We say that a site $z$ is \emph{intact} in $F$, if $F$ is homogeneous in the cube of radius $\mathsf K_0$ about $z$, as in Section~\ref{sec:joining}: there it consists of the bonds between nearest neighbors with the coupling $\beta\in\mathsf J$, and no other bond of $F$ ends in the interior of this cube. Outside of the cube $F$ is arbitrary. For a finite measure $\alpha\ge0$ on the vertices of $F$ let $\sigma(\alpha)=\sum_a\alpha(a)\sigma_a$, and let $\mathsf n_z(\alpha)=G_F(V_z,\alpha)=\sum_a\alpha(a)\,G_F(V_z,a)$, where $V_z$ is the uniform probability on $Q_1(z)$. This is the size of $\sigma(\alpha)$ as it is seen from $z$.

\begin{proposition}[Theorems~\ref{join:main} and~\ref{join:two}]\label{order:join}
Let $q\ge1$. There are $C,C_5,\mathsf H_0$ such that the following holds for $\mathsf H_0\le\mathsf H\le r^{1/C_5}$ and $\varrho=\mathsf H^{-1/200}$. Let $z$ be intact in $F$, let $e$ be a bond at $z$, and let $\eta$ be a probability measure on the pairs of sites in $Q_{100\varrho}(z)$ whose two marginals have a density of at most $C_0(\varrho r)^{-3}$.
\begin{enumerate}
\item Let $\alpha,\alpha'\ge0$ be finite measures on vertices outside of $Q_{10}(z)$ with
\begin{equation}\label{order:floor}
 \mathsf n_z(\alpha)\ge\mathsf H^{-2}A^{1/2}\big(\E_F[\sigma(\alpha)^2]\big)^{1/2},
\end{equation}
and the same for $\alpha'$. Then
\[
 \int\Cov_F\big(\sigma(\alpha)\sigma(\alpha'),\sigma_x\sigma_y\big)\,\eta(dx,dy)\le C\,\frac Ad\,\Cov_F\big(\sigma(\alpha)\sigma(\alpha'),B_e\big)+\mathsf H^{-q}\,\mathsf n_z(\alpha)\,\mathsf n_z(\alpha') .
\]
\item Let $\mathsf s,\mathsf g$ be two vertices outside of $Q_{10}(z)$ such that $\sigma_{\mathsf s}\sigma_{\mathsf g}$ takes both signs. For even $f$ let $\Delta_F(f)$ be the mean of $f$ given $\sigma_{\mathsf s}\sigma_{\mathsf g}=1$ minus the one given $\sigma_{\mathsf s}\sigma_{\mathsf g}=-1$. Then
\[
 \int\Delta_F(\sigma_x\sigma_y)\,\eta(dx,dy)\le C\,\frac Ad\,\Delta_F(B_e)+\mathsf H^{-q}A .
\]
\end{enumerate}
\end{proposition}
Here $\mathsf K_0$ is larger than the constant $C_2$ of these theorems. We use them with the exponent $\frac1{300}$, since $100\varrho\le\mathsf H^{-1/300}$ for large $\mathsf H$. The pair function of each marginal of $\eta$ with itself is at most $CA_\varrho\le\mathsf HA$, and the condition $r\ge\mathsf H^{C_5}$ is assumed here. (In the applications $\mathsf H\le r^{o(1)}$.) In words: from far away the energy at $z$ feels everything that a pair of spins near $z$ feels. For a single site far away from the boundary \eqref{order:floor} fails in our applications: its spin has the second moment one, and $\mathsf n_z$ is of the order $A$ only. We shall use (i) for the ghost and for unit cubes of sites.

\subsubsection{The inequality of Lebowitz and Pfister}\label{order:lpsec}
\begin{lemma}\label{order:lp}
Let $\mu$ and $\mu'$ be Ising laws on a finite graph with the same ferromagnetic couplings and with the fields $h$ and $h'$, $|h'_x|\le h_x$ for all $x$. Then for all sites
\[
 \mu(\sigma_x\sigma_y)-\mu'(\sigma_x\sigma_y)\ge\big|\mu(\sigma_x)\,\mu'(\sigma_y)-\mu(\sigma_y)\,\mu'(\sigma_x)\big| .
\]
\end{lemma}
\begin{proof}
\cite{LebowitzPfister}. Let $\sigma,\sigma'$ be independent with these laws, $p=\frac12(\sigma+\sigma')$ and $q=\frac12(\sigma-\sigma')$. Then $\sigma_x\sigma_y+\sigma'_x\sigma'_y=2(p_xp_y+q_xq_y)$ and $h_x\sigma_x+h'_x\sigma'_x=(h_x+h'_x)p_x+(h_x-h'_x)q_x$. All coefficients are nonnegative, so $\E[p_xq_y]\ge0$ by the inequalities of Griffiths for these variables, and $4\E[p_xq_y]=\mu(\sigma_x\sigma_y)-\mu'(\sigma_x\sigma_y)+\mu'(\sigma_x)\mu(\sigma_y)-\mu(\sigma_x)\mu'(\sigma_y)$. Exchange $x$ and $y$.
\end{proof}
If $a_x=\mu(\sigma_x)>0$ and $\rho_x=\mu'(\sigma_x)/a_x$, the right side is $a_xa_y|\rho_x-\rho_y|$. These numbers add up along a path without any loss.

\subsubsection{A block with the wrong magnetization}\label{order:blocksec}
The unit cubes $\mathsf p_i=Q_{1/2}(i)$, $i\in10\mathsf K_0\Z^3$ (up to rounding to sites), are called \emph{islands}. For $L\ge100\mathsf K_0$ let $V_L$ be the uniform probability on the sites of all islands that are contained in $Q_L(0)$, and $S_L=\sigma(V_L)$. So $V_L(x)\le C(Lr)^{-3}$, and fact (c) applies. We say that $\beta\in\mathsf J$ is \emph{regular}, if with $H=H(\beta)$
\begin{equation}\label{order:good}
 \beta-H^{-2}t\in\mathsf J,\qquad m(\beta)\le\Big(1+\frac{c_1}{\log H}\Big)\,m(\beta-H^{-2}t).
\end{equation}

\begin{lemma}\label{order:own}
Let $i$ be an island, $S_i=\sigma(\mathsf p_i)$ the mean of its spins, and let $\nu$ be the law of the model with a coupling in $\mathsf J$ and without a field in $Q_{6\mathsf K_0}(i)$, given arbitrary spins outside. Let $|a|A^{1/2}\le1$, and let $\nu_a$ have the density proportional to $e^{aS_i}$ with respect to $\nu$. For every bond $e$ in $Q_{5\mathsf K_0+1}(i)$ there is a number $\mathsf b_e$, independent of $a$ and of the spins outside, such that the means under $\nu_a$ satisfy
\[
 |\nu_a(S_i)|\le CA^{1/2},\qquad|\nu_a(B_e-\mathsf b_e)|\le C\,d,\qquad|\nu_a((B_e-\mathsf b_e)S_i)|\le C\,A^{1/2}d .
\]
\end{lemma}
\begin{proof}
Let $\mu$ be the state without a field and with a free boundary, and $\mathsf b_e=\mu(B_e)$, $\bar B=B_e-\mathsf b_e$. For $0<s\le1$ let $\mathcal F_s$ be the $\sigma$-algebra of the spins at distance more than $s$ from $e$. We use three facts, with constants that do not depend on the spins outside of $Q_{6\mathsf K_0}(i)$.

(a) $\bar B$ has the same conditional mean $\beta_s$ given $\mathcal F_s$ under $\nu$ and under $\mu$. It is an even function of the spins next to the ball of radius $s$, and $|\beta_s|\le Cd_s$ for $\frac1r\le s\le1$. Indeed predict first from the distance $\frac s2$. This has a second norm of the order $d_s$ under $\mu$, by Proposition~\ref{limit3:heated}(ii). Then use the bounds for densities \cite[Theorem~2.5(iv)]{Ordered}.

(b) Let $Y$ be the sum of $\sigma_x$ times the weights of $\mathsf p_i$ over a set of sites at distance at most $s$ from $e$, $\frac1r\le s\le1$. Then $\|Y\|_{L^4(\nu)}\le Cs^3A_s^{1/2}$, and $e^{t|Y|A^{-1/2}}$ has a bounded mean for every $t$. The second claim holds for $Y=S_i$ too. For $\mu$ this follows from the bound of the moments by pairings, and $\nu$ has a bounded density with respect to $\mu$ on $Q_{5\mathsf K_0+3}(i)$.

(c) Let $Z$ be an odd function of the spins at distance at most $s$ from $e$, and $Z'$ a function that is measurable for $\mathcal F_{s'}$, $0<s\le2s'$, $s'\le1$. Then $|\nu(ZZ')|\le C(A_{s'}/A_s)^{1/2}\|Z\|_{L^2(\nu)}\|Z'\|_{L^2(\nu)}$. For $s'\le C's$ this is the Cauchy--Schwarz inequality. For $s'\ge C's$ the joint density under $\mu$ of the spins within $s$ and those beyond $s'$ is $1+O((A_{s'}/A_s)^{1/2})$ with respect to the product of the marginals \cite[Theorem~2.5(iii)]{Ordered}. Since $\mu(Z)=0$, the conditional mean of $Z$ given $\mathcal F_{s'}$ is at most $C(A_{s'}/A_s)^{1/2}\mu|Z|$ in absolute value, for all values of the spins beyond $s'$. It is the same function under $\nu$, and $\mu|Z|\le C\nu|Z|$.

\emph{Claim.} Let $F$ be a smooth function on $\R$ with $|F|+A^{1/2}|F'|+A|F''|\le\mathsf M\exp(2|\cdot|A^{-1/2})$. Then $|\nu(\bar BF(S_i))|\le C\mathsf Md$. The lemma follows: use it for $F(x)=e^{ax}$ with $\mathsf M=3$, and for $F(x)=xe^{ax}$ with $\mathsf M=CA^{1/2}$, and divide by $\nu(e^{aS_i})\ge e^{-C}$. The first bound follows from (b).

\emph{Proof of the claim.} Let $s_n=2^{-n}$ for $0\le n\le n_1$, where $s_{n_1}r\in[1,2)$. Let $R_n$ be the part of $S_i$ that comes from the sites at distance more than $s_n$ from $e$, for $n\le n_1$, and $R_{n_1+1}=S_i$. Let $Y_n=R_{n+1}-R_n$. So $R_n$ is measurable for $\mathcal F_{s_n}$. Since $|\beta_1|\le Cd$, we have $|\nu(\bar BF(R_0))|\le C\mathsf Md$. It remains to add, for $0\le n\le n_1$, the means of $\bar B$ times
\[
 F(R_{n+1})-F(R_n)=Y_nF'(R_n)+Y_n^2\mathsf g_n .
\]
Here all functions on the right are measurable for $\mathcal F_{s_{n+1}}$ if $n<n_1$. So we may replace $\bar B$ by $\beta_{s_{n+1}}$. For $n=n_1$ we keep $\bar B$, which is bounded by $2\le Cd_{1/r}$. Write $\beta^{(n)}$ for the factor that we have now. By (b) the second term contributes at most $Cd_{s_n}s_n^6A_{s_n}\,\mathsf MA^{-1}$. For the first one let $Z_n=\beta^{(n)}Y_n$. This is an odd function of the spins at distance at most $2s_n$ from $e$, with a second norm of at most $Cd_{s_n}s_n^3A_{s_n}^{1/2}$. Write $F'(R_n)$ as the sum of $F'(R_0)$ and of the differences $F'(R_{k+1})-F'(R_k)$, $k<n$. These are measurable for $\mathcal F_{s_{k+1}}$ and have the second norms $C\mathsf MA^{-1/2}$ and $C\mathsf MA^{-1}s_k^3A_{s_k}^{1/2}$. By (c)
\[
 |\nu(Z_nF'(R_n))|\le C\mathsf M\,d_{s_n}s_n^3\Big(1+\sum_{k<n}\frac{s_k^3A_{s_k}}A\Big)\le C\mathsf M\,d_{s_n}s_n^3 ,
\]
since $p_+<3$. Now $d_{s}\le Cs^{-E-\epsilon}d$ and $A_s\le Cs^{-p_+}A$, with $E+\epsilon<3$. So the sum over $n$ of both contributions is at most $C\mathsf Md$.
\end{proof}

\begin{proposition}\label{order:block}
For every $P\ge1$ there are $c_1>0$ and $H_0$, such that for every regular $\beta$ with $H=H(\beta)\ge H_0$ and $L=H^2$
\[
 \Pp^+_\beta\big(S_L\le\tfrac12m(\beta)\big)\le H^{-P} .
\]
\end{proposition}
With the variance alone one gets the power $1$ only. It is important that the side $L$ does not depend on $P$.
\begin{proof}
Let $\theta=\frac1{100}$, $\theta'=\frac\theta{20}$, $\Lambda=10P\log H$, $\Lambda'=\theta'^{-2}\Lambda^2$, and $\eta=\theta\Lambda/\Lambda'$, which is of the order $1/\log H$. We choose $c_1$ such that $m(\beta)\le(1+\eta)m(\beta')$ for all $\beta'$ in $\mathsf J'=[\beta-H^{-2}t,\beta]$. Put $L'=H^{2P+4}$, $S=S_L$, $S'=S_{L'}$, $V=V_L$, $V'=V_{L'}$, $\lambda=\Lambda/m(\beta)$ and $\lambda'=\Lambda'/m(\beta)$. By Chebyshev's inequality and (c) the probability of $S'\le(1-\eta)m(\beta)$ is at most $C\eta^{-2}H/L'\le\frac12H^{-P}$. For $\beta'\in\mathsf J'$ let
\[
 \varphi_{\beta'}(a,b)=\log\E_{\beta'}\big[e^{aS+bS'}\big].
\]
By Chernoff's bound
\begin{equation}\label{order:chernoff}
 \Pp^+_\beta\big(S\le\tfrac12m(\beta),\ S'\ge(1-\eta)m(\beta)\big)\le\exp\big(\tfrac12\Lambda-(1-\eta)\Lambda'+\varphi_\beta(-\lambda,\lambda')\big).
\end{equation}
So it is enough to show
\begin{equation}\label{order:phi}
 \varphi_\beta(-\lambda,\lambda')\le\Lambda'-\tfrac45\Lambda .
\end{equation}
Then \eqref{order:chernoff} is at most $\exp(-\frac3{10}\Lambda+\eta\Lambda')\le\exp(-\frac14\Lambda)\le\frac12H^{-P}$.

We work in a large box with plus spins outside. The covariances in it are at most $T_{\beta'}$ by (b), the means are at least $m(\beta')$, and for a large box they are at most $(1+\eta)m(\beta)$ in $Q_{2L'}$ for $\beta'=\beta$, and so for all $\beta'\in\mathsf J'$. All bounds below are uniform in the box. We do not mention it any more. Let $\E^\pm$ be the mean for $\beta'$ with the additional density proportional to $e^{\pm\lambda S+\lambda'S'}$, and $a_x=\E^+\sigma_x$, $\rho_x=\E^-\sigma_x/a_x$. By association $|\rho_x|\le1$. By (b) and (c), for all sites in $Q_{2L'}(0)$,
\begin{equation}\label{order:means}
 m(\beta')\le a_x\le(1+\eta)m(\beta)+C(\lambda+\lambda')\frac AL\le(1+2\eta)\,m(\beta)\le(1+4\eta)\,m(\beta') ,
\end{equation}
since $\lambda'A/L=\Lambda'm(\beta)H/L=\Lambda'm(\beta)/H$. The same bound holds for the fields $aS+bS'$ with $0\le a\le\lambda$, $0\le b\le\lambda'$. Hence, by integration and by Jensen's inequality,
\begin{equation}\label{order:phiplus}
 \frac{\Lambda+\Lambda'}{1+\eta}\le\varphi_{\beta'}(\lambda,\lambda')\le(1+2\eta)(\Lambda+\Lambda'),\qquad\varphi_{\beta'}(0,\lambda')\le(1+2\eta)\Lambda' .
\end{equation}
Let $\mathsf D(\beta')=\varphi_{\beta'}(\lambda,\lambda')-\varphi_{\beta'}(-\lambda,\lambda')$. Its derivative is
\begin{equation}\label{order:Dprime}
 \mathsf D'(\beta')=\sum_e\Delta(B_e),\qquad\Delta(f)=\E^+f-\E^-f,\qquad\Delta(B_e)\ge0,
\end{equation}
with the sum over all bonds. By Lemma~\ref{order:lp} $\Delta(B_e)\ge0$. So $\mathsf D$ is increasing. It is not negative: it is the integral over $0\le a\le\lambda$ of the sum of the means of $S$ for the fields $aS+\lambda'S'$ and $-aS+\lambda'S'$, and by association this sum is at least zero. If for \emph{one} $\beta'\in\mathsf J'$
\begin{equation}\label{order:one}
 \varphi_{\beta'}(-\lambda,\lambda')\le\Lambda'-\tfrac9{10}\Lambda ,
\end{equation}
then $\varphi_\beta(-\lambda,\lambda')=\varphi_\beta(\lambda,\lambda')-\mathsf D(\beta)\le\varphi_\beta(\lambda,\lambda')-\varphi_{\beta'}(\lambda,\lambda')+\varphi_{\beta'}(-\lambda,\lambda')$, and by \eqref{order:phiplus} this is at most $4\eta(\Lambda+\Lambda')+\Lambda'-\frac9{10}\Lambda\le\Lambda'-\frac45\Lambda$, that is, \eqref{order:phi}. So we assume that \eqref{order:one} is false for all $\beta'\in\mathsf J'$. We shall show
\begin{equation}\label{order:gain}
 \mathsf D'(\beta')\ge\frac{L^2}{t\,H^{3/2}}=\frac{H^{5/2}}t\qquad\text{for all }\beta'\in\mathsf J' .
\end{equation}
Then $\mathsf D(\beta)\ge H^{1/2}\ge4\Lambda'$ for large $H$, and $\varphi_\beta(-\lambda,\lambda')\le(1+2\eta)(\Lambda+\Lambda')-4\Lambda'$, which is stronger than \eqref{order:phi}. We fix $\beta'\in\mathsf J'$ and write $m=m(\beta')$.

\emph{1. The means of $S$ and $S'$.} We have $\E^-S\le(1-\theta)m$. Indeed the derivative of $\varphi_{\beta'}(-a,\lambda')$ in $a$ is minus the mean of $S$ in the corresponding law, and this mean decreases in $a$. So if $\E^-S>(1-\theta)m$, then $\varphi_{\beta'}(-\lambda,\lambda')\le\varphi_{\beta'}(0,\lambda')-(1-\theta)\lambda m\le(1+2\eta)\Lambda'-(1-\theta)(1-\eta)\Lambda$, and this is \eqref{order:one}. Moreover $\E^-S'\ge(1-\theta')m$. Indeed $b\mapsto\varphi_{\beta'}(-\lambda,b)$ is convex, so its value at $\lambda'$ is at most $\varphi_{\beta'}(-\lambda,0)+\lambda'\E^-S'$. By (a) the variance of $S$ in every field is at most $G_{\beta'}(V,V)=m^2+\Var S\le2m^2$, so $\varphi_{\beta'}(-\lambda,0)\le-\lambda m+\lambda^2m^2\le2\Lambda^2$. If $\E^-S'<(1-\theta')m$, then $\varphi_{\beta'}(-\lambda,\lambda')\le2\Lambda^2+(1-\theta')\Lambda'\le\Lambda'-\Lambda^2$, since $\theta'\Lambda'=\theta'^{-1}\Lambda^2$, and this is \eqref{order:one}.

\emph{2. Islands.} By \eqref{order:means} and step 1 the set of the sites with $\rho_x\le1-\frac\theta2$ has at least the measure $\frac\theta8$ under $V$: if this measure is $v$, then $(1-\theta)m\ge\E^-S\ge(1-\frac\theta2)(1-v)m-2vm$. In the same way the set of the sites with $\rho_x\ge1-2\theta'$ has at least the measure $\frac13$ under $V'$: if this measure is $v'$, then $(1-\theta')m\le\E^-S'\le(1+4\eta)m\,(v'+(1-2\theta')(1-v'))$.

\emph{3. Local comparison.} Let $\varrho=H^{-1/200}$. We cover the sites by the cells $\mathsf c_z=Q_{\varrho/2}(z)$, $z\in\varrho\Z^3$ (up to rounding), and let $\bar\rho_z$ be the mean of $\rho_x$ over $\mathsf c_z$. Let $\mathcal B_z$ be the set of the bonds with an endpoint in $\mathsf c_z$. So it has of the order $(\varrho r)^3$ elements. Let $U_1,U_2$ be two probability measures on $Q_{10\varrho}(z)$ with densities of at most $C_0(\varrho r)^{-3}$, and $\rho(U)=\sum_xU(x)\rho_x$. We claim that for all $z\in Q_{L'+3}(0)$
\begin{equation}\label{order:local}
 m^2\,|\rho(U_1)-\rho(U_2)|\le\sum_{x,y}U_1(x)U_2(y)\,\Delta(\sigma_x\sigma_y)\le\mathsf q_z,\qquad\mathsf q_z=\frac{C\,A}{(\varrho r)^3d}\sum_{e\in\mathcal B_z}\Delta(B_e)+\epsilon_zA,
\end{equation}
with $C$ depending on $C_0$ and errors $\epsilon_z\ge0$ whose sum over $z$ is at most $H$. The first inequality is Lemma~\ref{order:lp} with $a_x\ge m$.

For the second one let $i$ be the island next to $z$, and let $\E^\pm_{(i)}$ and $\Delta_{(i)}$ be defined like $\E^\pm$ and $\Delta$, without the terms of the island $\mathsf p_i$ in $S$ and in $S'$. The weight of one island is $\lambda_i\le C\lambda L^{-3}\one\{i\in Q_L\}+C\lambda'L'^{-3}$. So for every function $f$ the means of $f$ under $\E^\pm$ and $\E^\pm_{(i)}$ differ by at most $\lambda_i\sup|\Cov(f,\sigma(\mathsf p_i))|$, with the supremum over the laws in between. These laws have arbitrary spins and fields far away, and near $z$ only the field $a\,\sigma(\mathsf p_i)$ with $|a|\le\lambda_i$. It is small: $\lambda_iA^{1/2}\le C(\Lambda+\Lambda')H^{1/2}L^{-3}\to0$. We claim
\begin{equation}\label{order:three}
 \sum_{x,y}U_1(x)U_2(y)\,|\Cov(\sigma_x\sigma_y,\sigma(\mathsf p_i))|\le C\varrho^{-3}A^{3/2},\qquad|\Cov(B_e,\sigma(\mathsf p_i))|\le C\,A^{1/2}d\quad(e\in\mathcal B_z).
\end{equation}
For the first bound replace all fields and boundary spins by their absolute values. By Ginibre's inequality this raises $|\E[\sigma_A]|$ for every set $A$ of sites, and $|\Cov(\sigma_x\sigma_y,\sigma_u)|\le|\E[\sigma_x\sigma_y\sigma_u]|+|\E[\sigma_x\sigma_y]|\,|\E\sigma_u|$. For nonnegative fields $\E[\sigma_x\sigma_y\sigma_u]$ is at most the sum of the three products of a pair function and a mean \cite{GHS}, the means are at most $CA^{1/2}$, since the field on $\mathsf p_i$ raises them by at most $C|a|A$, and the pair function is at most $G_\beta+CA$, so its mean over $U_1\otimes U_2$ is at most $CA_\varrho\le C\varrho^{-2}A$. For the second bound use Lemma~\ref{order:own} given the spins outside of $Q_{6\mathsf K_0}(i)$. The number $\mathsf b_e$ does not depend on them, so the covariance is $\E[(B_e-\mathsf b_e)\sigma(\mathsf p_i)]-\E[B_e-\mathsf b_e]\,\E[\sigma(\mathsf p_i)]$, and all three means are bounded there.

Let $\epsilon_z=C\varrho^{-3}\lambda_iA^{1/2}+H^{-6P-20}$. The islands have disjoint neighborhoods, each with $C\varrho^{-3}$ cells. So the sum of the first terms is at most $C\varrho^{-6}(\lambda+\lambda')A^{1/2}\le C\varrho^{-6}(\Lambda+\Lambda')H^{1/2}\le\frac12H$. There are at most $CH^{6P+13}$ cells, so the sum of the second ones is less than $1$.

Now consider the graph $F$ whose vertices are the sites of the box, a vertex $\mathsf g$ for the spins outside, to which the sites are also coupled with the strengths $\lambda'V'$, and a vertex $\mathsf s$ to which they are coupled with the strengths $\lambda V$. We leave out the couplings of the sites of the island $\mathsf p_i$ to $\mathsf s$ and those to $\mathsf g$ that come from $\lambda'V'$. The bonds between nearest neighbors stay. There is no field. Given $\sigma_{\mathsf s}\sigma_{\mathsf g}=\pm1$, even functions of the spins have the means $\E^\pm_{(i)}$. So $\Delta_F=\Delta_{(i)}$. At distance less than $4\mathsf K_0$ from $z$ only the island $\mathsf p_i$ was coupled to $\mathsf s$ or $\mathsf g$. So $z$ is intact in $F$. We use Proposition~\ref{order:join}(ii) with $\eta=U_1\otimes U_2$, $\mathsf H=H$ and $q=6P+21$. Here $z$ may be any site of the cell that has a bond in $\mathcal B_z$. The mean over the bonds in $\mathcal B_z$ gives the second inequality in \eqref{order:local} for $\Delta_{(i)}$ with the error $\frac12H^{-6P-20}A$, and with \eqref{order:three} for $\Delta$. It is important that this error does not depend on the probability of $\sigma_{\mathsf s}\sigma_{\mathsf g}=-1$, which may be as small as $H^{-CP}$.

\emph{4. From sites to cells.} We may assume that the islands consist of whole cells. Call an island $i$ in $Q_L(0)$ \emph{low}, if at least the fraction $\frac\theta{16}$ of its sites has $\rho_x\le1-\frac\theta2$. By step 2 at least the fraction $\frac\theta{16}$ of the islands in $Q_L(0)$ is low. A low island contains a cell $\mathsf c_z$ in which at least the fraction $\frac\theta{16}$ of the sites has $\rho_x\le1-\frac\theta2$. Let $U_1$ be the uniform probability on these sites, and $U_2$ the one on $\mathsf c_z$. By \eqref{order:local} $\bar\rho_z\le1-\frac38\theta$ or $\mathsf q_z\ge\frac\theta8m^2$. Now go from $\mathsf c_z$ to any other cell in $Q_1(i)$ through neighboring cells, with \eqref{order:local} for the uniform probabilities on two neighbors. We see that either all cells in $Q_1(i)$ have $\bar\rho\le1-\frac\theta4$, or the sum of $\mathsf q_z$ over the cells in $Q_2(i)$ is at least $\frac\theta8m^2$. If the second case occurs for half of the low islands, then
\begin{equation}\label{order:many}
 \sum_z\mathsf q_z\ge c\,m^2L^3 .
\end{equation}
Otherwise there are at least $c\varrho^{-3}L^3$ cells in $Q_{2L}(0)$ with $\bar\rho_z\le1-\frac\theta4$. In the same way the second claim in step 2 shows that either $\sum_z\mathsf q_z\ge c\,m^2L'^3$, or there are at least $c\varrho^{-3}L'^3$ cells in $Q_{L'}(0)$ with $\bar\rho_z\ge1-3\theta'>1-\frac\theta5$.

\emph{5. The surface.} For $s\in(1-\frac\theta4,1-\frac\theta5)$ let $E_s$ be the set of the cells in $Q_{L'}(0)$ with $\bar\rho_z\le s$. It has at least $c\varrho^{-3}L^3$ elements, and so has its complement in $Q_{L'}(0)$. By the relative isoperimetric inequality in a cube there are at least $c\varrho^{-2}L^2$ pairs of neighboring cells in $Q_{L'}(0)$ of which one belongs to $E_s$ and the other one does not. Integrate over $s$: the sum of $|\bar\rho_z-\bar\rho_{z'}|$ over all pairs of neighboring cells in $Q_{L'}(0)$ is at least $c\,\theta\varrho^{-2}L^2$. So \eqref{order:local} gives $\sum_z\mathsf q_z\ge c\,m^2\varrho^{-2}L^2$, and by step 4 this holds in all cases. Each bond belongs to at most two of the sets $\mathcal B_z$. Hence
\[
 \frac{C\,A}{(\varrho r)^3d}\sum_e\Delta(B_e)\ge c\,m^2\varrho^{-2}L^2-HA .
\]
Here $m^2$ is of the order $A/H$, and $L^2=H^4$. So the last term is negligible. Since $r^3d=W\ge c/t$, we get $\mathsf D'(\beta')\ge\frac ct\,\varrho\,L^2/H$. This proves \eqref{order:gain}.
\end{proof}

\subsubsection{The susceptibility}\label{order:chisec}
The function $m$ is increasing, so it has a derivative $m'(\beta)$ at almost all $\beta$. By \cite[(3.2)]{Ordered}, for almost all $\beta$ and each bond $e$,
\begin{equation}\label{order:bondsum}
 \sum_a\Cov^+_\beta(\sigma_a,B_e)\le m'(\beta).
\end{equation}

From now on $c_1$ in \eqref{order:good} is the constant of Proposition~\ref{order:block} for $P=200$.
\begin{proposition}\label{order:chi}
There is $H_0$ such that the following holds for almost all regular $\beta$ with $H=H(\beta)\ge H_0$. If $m'(\beta)\le W\,m(\beta)\,H$, then
\[
 \sum_{|a|\le H^{10}}T_\beta(0,a)\le H^{7}\,r^3A .
\]
\end{proposition}
\begin{proof}
Let $\pi$ be the uniform probability on $Q_1(0)$, $V=V_L$ with $L=H^2$, and $\mathsf R=2H^{10}$. It is enough to bound the sum of $T(\pi,a)$ over $|a|\le\mathsf R$, by translation. Take two independent copies $\sigma,\sigma'$ of the plus state, $d_x=\frac12(\sigma_x-\sigma'_x)$ and $s_x=\frac12(\sigma_x+\sigma_x')$. As in \cite[proof of Lemma~3.1]{Ordered} we have $T(x,a)=2\E[d_xd_a]$, $M(x,a;v,\mathsf g)=2\E[d_xd_as_v]$, and $\E[d_xd_a\psi]\ge0$ for every function $\psi\ge0$ of the variables $s$. Since $\frac m2\le s(V)+(\frac m2-s(V))^+$,
\begin{equation}\label{order:split}
 \tfrac m2\,T(\pi,a)\le\sum_vV(v)\,M(\pi,a;v,\mathsf g)+2\,\E\big[d(\pi)d_a\big(\tfrac m2-s(V)\big)^+\big].
\end{equation}
If $s(V)\le\frac m2$, then $S_L\le\frac m2$ for one of the two copies. By Proposition~\ref{order:block} this has at most the probability $2H^{-P}$. We sum the last term over the sites $a$ of a unit cube and use H\"older's inequality. The fourth moments of the means over unit cubes are at most $CA^2$, those of $S_L$ at most $Cm^4$, since moments of the free state are bounded by pairings. So the sum is at most $Cr^3A\,m\,H^{-P/4}$ for each cube. There are at most $C\mathsf R^3$ cubes, and for $P=200$ the total is at most $r^3A\,m$.

For the first term let $H_a(x,y)=\Cov^+(\sigma_a,\sigma_x\sigma_y)=M(x,a;y,\mathsf g)+M(y,a;x,\mathsf g)$. By the same proof \cite[proof of Lemma~3.1]{Ordered} (using \cite[Corollary~1.3]{DSS} and translation invariance in the infinite-volume limit), $H_a^{1/2}$ is a distance in a Hilbert space on the sites. Let $\varrho=H^{-1/200}$. We go from $x_0=x$ to $x_n=v$ in $n\le CL/\varrho$ steps $y_k=x_k-x_{k-1}$ with $|y_k|\le\varrho$. So $H_a(x,v)\le n\sum_kH_a(x_{k-1},x_k)$. Sum over $|a|\le\mathsf R$. In the $k$th term translate all points by $-x_{k-1}+u$, and take the mean over $u\in Q_\varrho(0)$. Since $|x_{k-1}|\le L+1$ and $L+2\le\mathsf R$, the translated site $a$ lies in $Q_{2\mathsf R}(0)$. Hence
\[
 \sum_{|a|\le\mathsf R}M(\pi,a;v,\mathsf g)\le n^2\max_{|y|\le\varrho}\ \sum_{|a|\le2\mathsf R}\int H_a(x,x+y)\,\omega(dx)
\]
with the uniform probability $\omega$ on $Q_\varrho(0)$. The sites $a\in Q_{10}(0)$ contribute at most $Cr^3A\,m$, since $M(x,a;y,\mathsf g)\le G(x,a)\,m$. The other ones lie in at most $CH^{30}$ unit cubes $B$. For each of them we use Proposition~\ref{order:join}(i) with the counting measure $\alpha$ on $B$ and the unit mass $\alpha'$ at $\mathsf g$, in a large box with plus spins outside in place of the infinite volume, with $\mathsf H=H$ and $q=40$. The condition \eqref{order:floor} holds for large $H$: we have $\mathsf n_z(\alpha)\ge cr^3m^2=cr^3A/H$, since $G\ge m^2$, and the second moment of $\sigma(\alpha)$ is at most $Cr^6A$. For $\mathsf g$ the size is of the order $m=(A/H)^{1/2}$. Since $\mathsf n_z(\alpha)\le Cr^3A$, the sum of the errors is at most $CH^{30-40}\,r^3A\,m$. By \eqref{order:bondsum} and the assumption the sum of the main terms is at most $C\frac Ad\,m'(\beta)\le C\,r^3A\,m\,H$. So the right side is at most $CL^2\varrho^{-2}H\,r^3A\,m\le H^{6}\,r^3A\,m$. Divide \eqref{order:split} by $\frac m2$.
\end{proof}

\subsubsection{A cut around the cluster of the boundary}\label{order:cutsec}
\begin{proposition}\label{order:cut}
In the situation of Proposition~\ref{order:chi} we have $m(\beta)\,m'(\beta)\ge c\,W\!A\,H^{-1/4}$.
\end{proposition}
\begin{proof}
If $m'(\beta)>Wm(\beta)H$, nothing is to be shown, but this is excluded here. The proof is the one of \cite[Lemma~4.1]{Ordered} with the cutoff of Proposition~\ref{order:chi}. We repeat the steps, since the powers of the lattice scale have to be avoided. Let $\varrho=H^{-1/200}$, and let $F$ be a large box with plus spins outside, represented by a vertex $\mathsf g$ without a field, such that $G_F(x,\mathsf g)\le2m$ in $Q_{10H^{9}}(0)$. Let $C_{\mathsf g}$ be the component of $\mathsf g$ in two currents without sources, and $J=F-C_{\mathsf g}$. Then $\E G_J(x,u)=T_F(x,u)$ is the covariance in the box with plus spins outside. For a site $w$ let $V^w$ be the uniform probability on the sites with a distance between $2\varrho$ and $6\varrho$ from $w$. We use the pin inequality of \cite[Lemma~5.1]{Ordered} at the scale $\varrho$: for a set $P$ in a cube $Q_\varrho(w)$, a subgraph $F'$ and a vertex $i$ outside of $Q_{8\varrho}(w)$, $\mathsf g$ included,
\begin{equation}\label{order:pin}
 m_{F'}(i\mid P+)\le C\,K(F';w)^C\,\frac{G_{F'}(i,V^w)}{\sqrt{A_\varrho}},
\end{equation}
where $K(F';w)\ge1$ is the loss of the band about $w$ at the scale $\varrho$. In \cite{Ordered} this is stated for smaller radii. By Lemma~\ref{join:transfer} the estimates on which it rests hold for all radii of at most $r$ lattice steps and for marks at all places, since $F$ is homogeneous near $w$.

\emph{1. The cut.} The probability that $C_{\mathsf g}$ meets $Q_{60\varrho}(0)$ is at most $Cm^2/A_\varrho\le C/H$. Consider the other realizations. Let $H^{8}\le l\le2H^{8}$ be a multiple of $\varrho$. The sites in $Q_l(0)$ at distance $20\varrho$ from $C_{\mathsf g}\setminus\{\mathsf g\}$, and the sites in the inner boundary of $Q_l(0)$ with a larger distance from it, separate $0$ from $\mathsf g$ and from $C_{\mathsf g}$. Divide this set by a grid of cubes of side $\varrho$ into pieces $P_w$. As in \cite{Ordered}, for $x\in Q_\varrho(0)$
\[
 G_F(x,\mathsf g)\le\sum_wm_F(\mathsf g\mid P_w+)\,m_J(x\mid P_w+)\le\frac{Cm}{A_\varrho}\sum_wG_J(x,V^w).
\]
In the second step we used \eqref{order:pin}. The loss is bounded, since $C_{\mathsf g}$ has distance at least $\varrho$ from the band about $w$.

\emph{2. The pieces on the boundary of $Q_l(0)$.} Take the mean over the realizations and over the $cH^8/\varrho$ values of $l$. Each $w$ belongs to a bounded number of these boundaries. So the pieces contribute at most
\[
 \frac{Cm}{A_\varrho}\cdot\frac\varrho{H^8}\sum_{w\in Q_{3H^8}}T_F(x,V^w)\le\frac{Cm}{A_\varrho}\cdot\frac\varrho{H^8}\cdot\frac{H^7r^3A}{(\varrho r)^3}\le\frac m8
\]
by Proposition~\ref{order:chi} and (b).

\emph{3. The other pieces.} If $P_w$ has distance $20\varrho$ from $C_{\mathsf g}$, then $C_{\mathsf g}$ meets a cube $\mathsf B_z=Q_\varrho(z)$ of the grid with $|z-w|\le24\varrho$. Let $\omega$ be the uniform probability on $Q_\varrho(0)$. If we expose the component $D$ of the origin first,
\[
 \E\big[\one\{C_{\mathsf g}\cap\mathsf B_z\ne\emptyset\}\,G_J(\omega,V^w)\big]=\int W_F(\omega,V^w)(dD)\ \Pp_{F-D}(\mathsf g\leftrightarrow\mathsf B_z),
\]
where $\Pp_{F-D}$ is the law of two currents without sources on $F-D$. Let $K=K(F-D;z)$. We need the exponential bound for the loss of one band with the factor $A_\varrho$, that is, $W_F(\omega,V^w)[K>\kappa]\le Ce^{-c\kappa}A_\varrho$. This is the second bound in Lemma~\ref{join:tail} for one band. In its proof the marks enter through their fourth moments only, by H\"older's inequality, so it holds for marks at all places. Here $G_F(\omega,\omega)$ and $G_F(V^w,V^w)$ are at most $CA_\varrho$. There are at most $CH^{25}$ pairs $w,z$. So for $\kappa=C'\log H$ the part with $K>\kappa$ contributes at most $\frac m8$. For $K\le\kappa$ the probability is at most $m_{F-D}(\mathsf g\mid\mathsf B_z+)^2\le C(\log H)^C\,\frac{m}{A_\varrho}\,G_{F-D}(\mathsf g,V^z)$, by \eqref{order:pin} and $G_{F-D}\le G_F\le2m$. Hence
\begin{equation}\label{order:aftercut}
 \frac m2\le\frac{Cm^2(\log H)^C}{A_\varrho^2}\sum_{w,z:\,|w-z|\le24\varrho}M_F(\omega,V^w;V^z,\mathsf g),
\end{equation}
with $w,z\in Q_{3H^8}(0)$.

\emph{4. The end.} The pairs with $|w|\le12$ contribute at most $\frac{Cm^2(\log H)^C}{A_\varrho^2}\cdot C\varrho^{-3}Am\le\frac m8$ to the right side, since $m^2A\varrho^{-3}\le A^2\varrho^{-3}/H$ and $A\le CA_\varrho$. For the other ones there is one difference $z-w$, up to rounding, that gives a fixed part of the sum. Let $F$ tend to the whole space, and translate by $-w$. The sum over $w$ of the translates of $\omega$ is at most $C(\varrho r)^{-3}$ times the counting measure. So with the law $\eta$ of $(x,y)$, $x$ and $y$ independent with the laws $V^0$ and $V^{z-w}$,
\[
 \sum_{10\le|a|\le4H^8}\int M(x,a;y,\mathsf g)\,\eta(dx,dy)\ge\frac{c\,(\varrho r)^3A_\varrho^2}{m\,(\log H)^C} .
\]
We use Proposition~\ref{order:join}(i) for unit cubes of sites $a$ and for $\mathsf g$, as in the last proof. The right side here is at least $c\,r^3A\,mH^{1/2}$, so the sum of the errors is negligible. By \eqref{order:bondsum}
\[
 m'(\beta)\ge c\,\frac dA\cdot\frac{(\varrho r)^3A_\varrho^2}{m\,(\log H)^C}\ge\frac{c\,W\!A}m\,\varrho^3(\log H)^{-C} . \qedhere
\]
\end{proof}

\subsubsection{Proof of Theorem~\ref{order:main}}\label{order:proof}
The upper bound is known, see (a). For the lower bound let $H(\beta_c+2t)\ge H_0$, otherwise there is nothing to prove, since $A_{N(\beta)}\le CA_r$. So $H(\beta)\ge H_0$ on $\mathsf J$. For almost every regular $\beta$ we have \eqref{order:ode}: if $m'>WmH$, then $mm'>Wm^2H=W\!A$, and otherwise this is Proposition~\ref{order:cut}.

\emph{Most $\beta$ are regular.} For $k\ge k_0$ let $\mathsf J_k=\{\beta\in\mathsf J:\ 2^k\le\log H(\beta)<2^{k+1}\}$, where $2^{k_0}\le\log H_0<2^{k_0+1}$. Let $\beta\in\mathsf J_k$ be not regular. Then either $\beta-H(\beta)^{-2}t\notin\mathsf J$, or $m$ grows on the interval $I_\beta=[\beta-H(\beta)^{-2}t,\beta]$ at least by the factor $1+c_12^{-k-1}$. The length of $I_\beta$ is at most $e^{-2^{k+1}}t$. The first case concerns a set of measure at most $H_0^{-2}t$. In the second case we choose disjoint intervals $I_{\beta_1},I_{\beta_2},\dots$ of this kind, such that the concentric intervals of five times the length cover the set of these $\beta$ (Vitali). Here we leave out those $\beta\in\mathsf J_k$ for which $I_\beta$ is not contained in $\mathsf J_k\cup\mathsf J_{k+1}$. They have distance at most $e^{-2^{k+1}}t$ from the left end of $\mathsf J_k$. On $\mathsf J_k\cup\mathsf J_{k+1}$ the function $\log m$ grows by at most $2^{k+2}$. So the number of the intervals is at most $C2^{k+2}2^{k+1}$, and the $\beta\in\mathsf J_k$ that are not regular have at most the measure $C4^ke^{-2^{k+1}}t$. The sum over $k\ge k_0$ is at most $\frac t4$ for large $H_0$.

\emph{Integration.} Let $\Theta=1/H=m^2/A$. This is an increasing function on $\mathsf J$, and at almost every regular $\beta$ we have $\Theta'=2mm'/A\ge cW\,\Theta^{1/2}\ge\frac ct\Theta^{1/2}$. So $(\Theta^{1/2})'\ge\frac ct$ on a set of measure at least $\frac t2$, and an increasing function grows at least by the integral of its derivative. Hence $\Theta(\beta_c+2t)^{1/2}\ge c$, which is the claim. \qed

\section{Capacity of long currents and the gap at good temperatures}\label{app:part1-gap}
\noindent\emph{Conventions:} Lengths in Appendix~\ref{app:part1-gap} are in lattice steps; $p=2\Delta$, $m(\beta)$ is the spontaneous magnetization, and in Appendix~\ref{sec:tilt} a \emph{patch} is a site $z_i$ paired with a probability $\pi_i$ on $Q_{4r}(z_i)$ (see Table~\ref{tab:notation}).

\subsection{A current that meets several sets}\label{sec:meet}
Let $J$ be a finite graph with couplings $K_e\ge0$. For disjoint sets $U_1,\dots,U_k$ of vertices let $L_i\subset U_i$ be a set that contains all vertices of $U_i$ with neighbors outside of $U_i$, and let $B_i\subset U_i\setminus L_i$. Let $0,x$ be two vertices that are not in any of the sets $U_i\setminus L_i$. Let $W_J$ be the law of the component $\mathcal C$ of $0$ in $\mathsf n_1+\mathsf n_2$, where the currents have the sources $\{0,x\}$ and $\varnothing$, multiplied by $\langle\sigma_0\sigma_x\rangle_J$. Let $\mathsf P_i$ be the probability that $B_i$ and $L_i$ are connected in the sum of two currents without sources on $U_i$, where $L_i$ is identified to one vertex.

\begin{lemma}\label{meet:several}
$W_J\big(\mathcal C\cap B_i\ne\varnothing\text{ for }i=1,\dots,k\big)\le\prod_{i=1}^k\mathsf P_i$.
\end{lemma}
\begin{proof}
Let $E_i$ be the set of the edges in $U_i$ with at least one endpoint in $U_i\setminus L_i$. A path in $\mathcal C$ from $B_i$ to $0$ passes through $L_i$, and up to its first vertex in $L_i$ it uses edges in $E_i$ only. So the event implies the events $\mathsf M_i$ that $B_i$ and $L_i$ are connected by edges in $E_i$ with $\mathsf n_1+\mathsf n_2>0$.

\emph{1. Boundary spins.} Write the condition on the sources with spins: the sum of the weights of the currents with the sources $A$ is the mean, over independent uniform signs $X_v$, of $X_A$ times the sum of $\prod_e(K_eX_e)^{n_e}/n_e!$ over all $\mathsf n$, where $X_e$ is the product of the two spins of $e$. We do this for both currents, with spins $X$ and $X'$, and first sum over the currents in $E_i$ and the spins in $U_i\setminus L_i$. For given spins $\sigma,\sigma'$ on $L_i$ let $Z_i(\sigma)Z_i(\sigma')$ be the result without a condition, so $Z_i(\sigma)$ is the partition function with the boundary values $\sigma$, and let $\mathcal M_i(\sigma,\sigma')$ be the result with the condition $\mathsf M_i$. We show
\begin{equation}\label{meet:bound}
 0\le\mathcal M_i(\sigma,\sigma')\le\mathsf P_i\,Z_i(\sigma)\,Z_i(\sigma')\qquad\text{for all }\sigma,\sigma' .
\end{equation}
Then the lemma follows: the other edges give positive weights, $|X_0X_x|\le1$, and the sum of all weights without conditions and with $1$ in place of $X_0X_x$ is $Z_J^2$.

\emph{2. The complement.} Let $\mathcal N_i=Z_i(\sigma)Z_i(\sigma')-\mathcal M_i(\sigma,\sigma')$, the sum with the condition that $B_i$ and $L_i$ are not connected. Let $D\subset U_i\setminus L_i$ be the union of the components that meet $B_i$. No edge between $D$ and its complement is used. So
\begin{equation}\label{meet:sum}
 \mathcal N_i(\sigma,\sigma')=\sum_D\Psi_D\,Z_{i,D}(\sigma)\,Z_{i,D}(\sigma'),
\end{equation}
where $\Psi_D\ge0$ does not depend on $\sigma,\sigma'$, and $Z_{i,D}$ is the partition function on $U_i\setminus D$.

\emph{3. The upper bound.} Multiply the couplings of the edges in $E_i$ that meet $D$ by $s\in[0,1]$. The logarithm of the partition function has the derivative $\sum_eK_e\langle X_e\rangle^{(s)}_\sigma$. This is at most the derivative for $\sigma=+$: for independent spins $S$ with plus boundary values and $T$ with the boundary values $\sigma$, put $p=\frac12(S+T)$ and $q=\frac12(S-T)$. These are not negative on $L_i$, the sum of the two energies has positive coefficients in $p,q$, and $S_uS_v-T_uT_v=2(p_uq_v+q_up_v)$ has a mean $\ge0$ (Ginibre). For $s=0$ the partition function is $Z_{i,D}$. Hence $Z_{i,D}(\sigma)/Z_i(\sigma)\ge Z_{i,D}(+)/Z_i(+)$, and by \eqref{meet:sum}
\[
 \frac{\mathcal N_i(\sigma,\sigma')}{Z_i(\sigma)Z_i(\sigma')}\ge\frac{\mathcal N_i(+,+)}{Z_i(+)^2}=1-\mathsf P_i .
\]

\emph{4. The lower bound.} By \eqref{meet:sum} and the Cauchy--Schwarz inequality the square of $\mathcal N_i(\sigma,\sigma')$ is at most $\mathcal N_i(\sigma,\sigma)\,\mathcal N_i(\sigma',\sigma')$. So it is enough to show $\mathcal M_i(\sigma,\sigma)\ge0$. Explore the components of the vertices of $B_i$ one after the other, until one of them is connected to $L_i$. The components explored before do not meet $L_i$, so their weights are positive and do not depend on $\sigma$. Hence $\mathcal M_i(\sigma,\sigma)$ is a sum with positive weights of the numbers $\mathcal M'(\sigma,\sigma)$ for one vertex $y$ and the graph $U_i\setminus D'$, where $D'$ is the union of the components explored before. By the switching lemma $\mathcal M'(\sigma,\sigma)=Z'(\sigma)^2\,(\langle X_y\rangle'_\sigma)^2$: if $y$ is connected to $a\in L_i$, move a path from $y$ to $a$ from one current to the other. This changes the sources of both currents at $a$, and the sign $\sigma_a^2=1$ does not change.
\end{proof}

\subsection{Capacity of a long current, and the gap}\label{sec:capacity}
Lengths are in lattice steps, $\beta>\beta_c$ is close to $\beta_c$, and $N=N(\beta)$, $A_r$, $G_J$, $W_J$ are as in Section~\ref{sec:joining}. Let $c_1>0$ be a small absolute constant and $r\le c_1N$. We take $c_1\le c_0$ and $40\,\ell_0(C_2+20)c_1\le c_\star$, with the numbers $c_0$ and $C_2$ of Theorems~\ref{join:main} and~\ref{join:two}, the number $c_\star$ of Proposition~\ref{near9:local}, and the absolute constant $\ell_0\ge2$ in the proof of Lemma~\ref{tilt:shell}. Let $\mathbb F$ be a finite cube of the homogeneous lattice with the coupling $\beta$ and a free boundary, so large in terms of $\beta$ and of the site $x$ below that it is admissible at all centres in $Q_{|x|+20r}(0)$, as in \cite[Section~3]{LowTemp}. For a set $T$ of sites let $1/\operatorname{cap}(T)$ be the minimum of $G_{\mathbb F}(\pi,\pi)$ over the probabilities $\pi$ on $T$, and $\operatorname{cap}(\varnothing)=0$. Let $D$ be the component of $0$ in a \emph{single} current with the sources $0$ and $x$ on $\mathbb F$, and $\Pr^{0x}$ its law. We cut the lattice into cubes of side $r$, the \emph{cells}. A cell is \emph{visited} if $D$ meets it. For $c>0$ a visited cell is \emph{deficient} if the part of $D$ in the concentric cube of side $7r$ has a capacity less than $c/A_r$.

\begin{proposition}\label{cap:main}
For every $P\ge1$ there are $c>0$ and $r_0$ with the following property. Let $r_0\le r\le c_1N$. For all $k\ge1$ and all cells $q_1,\dots,q_k$ that meet $Q_{|x|+10r}(0)$, with mutual distances of at least $20r$ and with distances of at least $4r$ from $0$ and $x$
\[
 G_{\mathbb F}(0,x)\,\Pr{}^{0x}(\text{all the cells }q_i\text{ are visited and deficient})\le e^{-Pk}.
\]
\end{proposition}
This is \cite[Lemma~3.10]{LowTemp} with constants. There the cells are smaller than $N$ by a power of $N$, there are a multiple of $\log r$ bands around each marked site, and the bound is $r^{-Pk}$. The number of bands was needed to pay for the $r^{3k}$ choices of the marked sites and for a factor $(Cr^2)^k$ that comes from the boundaries of the cells. We mark small cubes in place of sites, and we use Lemma~\ref{meet:several} in place of the boundary sum. Then a constant number of bands is enough.

\subsubsection{Marks and bands}
Let $K$ be a large number and $\kappa_1$ a small power of $2$. Put $\varrho_0=2^{-18(K+2)}\kappa_1r$. For a site $y$ let $B(y)=Q_{\varrho_0}(y)$. Around each $y$ we take the $K$ bands $E_v(y)=\{2v\le|z-y|\le6v\}$ with
\[
 v=2^{18j}\varrho_0,\quad j=2,\dots,K+1,\qquad\text{so that}\quad2^{36}\varrho_0\le v\le2^{-18}\kappa_1r .
\]
A cell is covered by at most $(4r/\varrho_0)^3\le C\kappa_1^{-3}2^{54K}$ cubes $B(y)$ with $y$ in a fixed grid. Fix one such $y_i$ for each $q_i$, and let $n=kK$ be the number of all bands $(i,v)$. For $J\subset\mathbb F$ let
\[
 w(J)=W_J\big(\mathcal C\cap B(y_i)\ne\varnothing\text{ for }i=1,\dots,k\big),
\]
where $\mathcal C$ is the marked component, and let
\[
 I_{iv}=V_{E_{v/64}(y_i)},\qquad O_{iv}=V_{E_{64v}(y_i)},\qquad T_{iv}(J)=G_J(I_{iv},O_{iv})/A_v,
\]
where $V_Q$ is the uniform probability on $Q$. Let $K_u(i,J)$ be the loss of $J$ on the band $E_u(y_i)$ with the reference $\mathbb F$, as in \cite[Section~A.1]{Ordered}.

\begin{lemma}\label{cap:product}
There is $C$, and for every $M$ there is $C_M$, such that the following holds if $\kappa_1$ is smaller than an absolute constant. Let $\mathcal S$ be a set of bands $(i,v)$ with $K_{v/64}(i,J)\le M$ and $K_{64v}(i,J)\le M$. Then
\[
 w(J)\le C^k\prod_{(i,v)\in\mathcal S}C_M\big(T_{iv}(J)+\kappa_1^{p_-}\big).
\]
\end{lemma}
\begin{proof}
Let $U_i=Q_{r/4}(y_i)$. These sets are disjoint and do not contain $0$ and $x$. By Lemma~\ref{meet:several} $w(J)\le\prod_i\mathsf P_i$, where $\mathsf P_i$ is the probability that $B(y_i)$ is connected to $g_i$ in two currents without sources on the following graph $J_i$. Let $L_i$ be the set of the sites of $U_i$ that have a neighbor in the lattice outside of $U_i$. The graph $J_i$ consists of $J\cap U_i$ and of one more vertex $g_i$, which is joined to all sites of $J\cap L_i$ with infinite couplings. We fix $i$ and omit it. Let $F'$ be the graph that comes from $\mathbb F\cap U_i$ in the same way, with the same set $L_i$. So $J_i$ is a subgraph of $F'$, and no site is lost.

\emph{1. Comparison of the graphs.} For sites $a,b$ in $Q_{r/8}(y)$
\begin{equation}\label{cap:graphs}
 G_{J\cap U}(a,b)\le G_J(a,b)\le G_{J_i}(a,b)\le G_{J\cap U}(a,b)+CA_r .
\end{equation}
The first two inequalities are Griffiths' inequality, since $J_i$ describes the result of raising all couplings between the vertices in $L_i$ and outside to infinity. The last one holds since by the inequality of Griffiths, Hurst and Sherman the difference is at most the product of the two means with plus spins at the boundary, and these are at most $CA_r^{1/2}$ by \cite[Theorem~2.5(i)]{Ordered}. The graph $F'$ is homogeneous in $Q_{r/4}(y)$ in the sense of Section~\ref{sec:joining}. So for small $\kappa_1$ Lemma~\ref{join:transfer} applies to $F'$ and its subgraph $J_i$, with $4\kappa_1r$ in place of $r$, for all bands in $Q_{\kappa_1r}(y)$. Let $K'_u$ be the loss of $J_i$ with the reference $F'$. By \eqref{cap:graphs} $G_{F'}-G_{J_i}\le G_{\mathbb F}-G_J+CA_r$. The entries of the matrix in the definition of $K_u$ have the sum $O(1/A_u)$, and $A_r\le CA_u$. So $K'_u\le K_u(i,J)+C$.

\emph{2. The first band.} Let $v_1<\dots<v_q$ be the radii with $(i,v)\in\mathcal S$. If $q=0$ use $\mathsf P_i\le1$. Let $q\ge1$ and $m=v_1/64$. Then $B(y)\subset Q_m(y)$. By \cite[(A.3)]{Ordered}, applied to $J_i\subset F'$ and the target $g_i$,
\[
 \mathsf P_i\le C_M\,A_m^{-1}\sum_aV_{E_m(y)}(a)\,G_{J_i}(a,g_i)^2\le C_MA_m^{-1}A_r^{1/2}\,G_{J_i}(I_{iv_1},g_i).
\]
Here we used that by the switching lemma $a$ and $g_i$ are connected with the probability $G_{J_i}(a,g_i)^2$, and that $G_{J_i}(a,g_i)$ is the mean of $\sigma_a$ with plus spins at the boundary of $U_i$ and so at most $CA_r^{1/2}$. The proof of \cite[(A.3)]{Ordered} uses the band cut, positive predictions, and that a hit of a set at distance $u$ from the band has the weight $O(A_u)$ in the pair function. The first two are in Lemma~\ref{join:transfer}, and the third is (J2) with \cite[(5.8)]{Therm}. So it holds for the reference $F'$.

\emph{3. The chain.} Apply the band cut \cite[(5.6)]{Therm} to $J_i$ successively at the bands $64v_1$, $v_2/64$, $64v_2,\dots,v_q/64$, $64v_q$. Successive bands have quotients of at least $64$, and $g_i$ is outside of all of them. This gives
\[
 G_{J_i}(I_{iv_1},g_i)\le\Big(\prod_{d=1}^qC_M\frac{G_{J_i}(I_{iv_d},O_{iv_d})}{A_{64v_d}}\Big)\Big(\prod_{d=2}^qC_M\frac{G_{J_i}(O_{iv_{d-1}},I_{iv_d})}{A_{v_d/64}}\Big)\,G_{J_i}(O_{iv_q},g_i).
\]
The last factor is at most $CA_r^{1/2}$. In the second product the quotients are at most $C$. By \eqref{cap:graphs} $G_{J_i}(I_{iv},O_{iv})\le G_J(I_{iv},O_{iv})+CA_r$, and $A_r/A_v\le C(v/r)^{p_-}\le C\kappa_1^{p_-}$. So the quotients in the first product are at most $C(T_{iv}(J)+\kappa_1^{p_-})$. Together with step 2 we have $\mathsf P_i\le C(A_r/A_m)\prod_dC_M(T_{iv_d}(J)+\kappa_1^{p_-})$ with a larger $C_M$, and $A_r\le CA_m$.
\end{proof}

\begin{lemma}\label{cap:single}
For every $B\ge1$ there are $\kappa_1$ and $K_0$ such that for every $K\ge K_0$ there are $c>0$ and $r_0$ with the following property. Let $r_0\le r\le c_1N$. Let $\mathcal E$ be the event that $D$ meets $B(y_i)$ for all $i\le k$ and that all cells $q_i$ are deficient. Then $G_{\mathbb F}(0,x)\Pr^{0x}(\mathcal E)\le\frac43e^{-BkK}$.
\end{lemma}
\begin{proof}
We go through \cite[Lemmas~3.11--3.20]{LowTemp}. There $Y=\{y_1,\dots,y_k\}$ is a set of sites, and the event is $Y\subset\mathcal C$. We replace it by the event that $\mathcal C$ meets all the cubes $B(y_i)$, and $w_Y(J)$ by $w(J)$.

\emph{1. Constants.} The constants $B$, $D_0$, $D_1$, $\theta=\frac18$, $s$, $C_1$, $H_{D_1}$, $H_*$, $M$ are chosen as in \cite[Lemma~3.11]{LowTemp}, with our $B$. Let $C_M$ be at least the constant of Lemma~\ref{cap:product} and the one of the clock estimate \cite[(A.5)]{Ordered}. Then let
\[
 \delta_1=\tfrac12C_M^{-1}e^{-4(D_0+3)/\theta},\qquad C\kappa_1^{p_-}\le\delta_1,
\]
and choose $\eta$, $a$, $M_2$, $H_2$, the number that is called $K$ there and that we call $K_1$, and $\epsilon$ as there. If necessary make $\kappa_1$ smaller, so that $(K_1+500)\kappa_1<\frac14$. None of these numbers depends on our $K$. Now let $K\ge K_0$, where $K_0$ is so large that $C^k\le e^{kK}=e^n$ for the factors $C^k$ that occur. Let $v_{\min}=2^{36}\varrho_0=2^{-18K}\kappa_1r$ be the smallest radius, and $c=c_6\,\epsilon\,(2^{-18K}\kappa_1)^{p_+}$ with a small absolute constant $c_6$. This number does not depend on $r$, and $c/A_r\le\epsilon/(CA_v)$ for all radii $v\ge v_{\min}$. At last let $r_0$ be so large that $\eta v_{\min}\ge2$.

\emph{2. The product.} \cite[Lemma~3.13]{LowTemp} is replaced by Lemma~\ref{cap:product}. It is used in the proof of \cite[Lemma~3.18]{LowTemp}: if at least $q/4\ge\theta n/4$ bands have $T_{iv}(J)<\delta_1$ and losses of at most $M$, then
\[
 w(J)\le C^k(2C_M\delta_1)^{\theta n/4}\le e^{n-(D_0+3)n}=e^{-(D_0+2)n},
\]
as is needed there.

\emph{3. The other lemmas} do not change. The bounds of the losses in \cite[Lemma~3.14]{LowTemp} do not contain the visits. They use at each centre a stack of bands with quotients at least $64$, that the bands are in $Q_{r/4}(y_i)$, and that $C^k\le e^n$. The identity \cite[(3.9)]{LowTemp} for the reverse exposure holds for every event that depends on $\mathcal C$ only: the erased components do not meet $\mathcal C$. \cite[Lemma~3.16]{LowTemp} uses only that the weight $Z$ of the visits, with the clocks, is at least $e^{-D_0n}$. If it is smaller, then \cite[Lemma~3.18]{LowTemp} has nothing to show. \cite[Lemmas~3.17 and 3.19]{LowTemp} are estimates for the single bands and do not contain the visits. In \cite[Lemma~3.20]{LowTemp} one fixes $D$ in the event $\mathcal E$ and adds a second current. Since $D\subset\mathcal C$, the visits remain. The capacity of $D\cap Q_{K_1v}(y_i)$ is used, and this set is contained in the cube of side $7r$ about $q_i$. By the choice of $c$ its capacity is at most $\epsilon/A_v$ for all our radii $v$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{cap:main}]
Let $B=P+40$, and take $\kappa_1$ and $K_0$ from Lemma~\ref{cap:single}. If all cells $q_i$ are visited, then there are $y_1,\dots,y_k$ in the grid such that $D$ meets all $B(y_i)$. The number of the choices is at most $(C\kappa_1^{-3}2^{54K})^k$, and $54\log2<38$. So the weight is at most
\[
 \tfrac43\big(C\kappa_1^{-3}e^{38K-(P+40)K}\big)^k\le e^{-Pk}
\]
if $K\ge K_0$ is large in terms of $\kappa_1$. Now $K$ is fixed, and $c$ and $r_0$ depend on $P$ only.
\end{proof}

\subsubsection{Many cells with a large capacity}
For $H\ge1$ we call a finite family of sites $z_1,\dots,z_n$ \emph{sparse}, with the constant $H$, if their mutual distances are at least $Hr$ and
\begin{equation}\label{cap:sparse}
 \#\{i:\ z_i\in Q_R(y)\}\le C_0\big(1+R/(Hr)\big)\qquad\text{for all }R\ge1\text{ and all sites }y,
\end{equation}
with an absolute constant $C_0$. This is \cite[(3.3)]{LowTemp}.

\begin{lemma}\label{cap:many}
There are absolute constants $c_2,C,c>0$ such that for $H\ge1$, $r_0\le r\le c_1N$ and $d=|x|/r$ the following holds, except for an event of $\Pr^{0x}$ with $G_{\mathbb F}(0,x)\Pr^{0x}(\,\cdot\,)\le Ce^{-cd}$. There is a sparse family $z_1,\dots,z_n$ with the constant $H$ and $n\ge(c/H)d-C$, such that for every $i$ the set $D\cap Q_{4r}(z_i)$ has a capacity of at least $c_2/A_r$.
\end{lemma}
\begin{proof}
We may assume that $d$ is large. Call two cells neighbors if they touch. $D$ contains a path from $0$ to the boundary of $Q_{|x|}(0)$. The cells that it visits, until it leaves this cube for the first time, contain a path $\gamma$ of neighboring cells from the cell of $0$ to a cell at distance at least $d-1$, in units of $r$. Let $\mathcal W$ be the set of the cells of $\gamma$ that are not deficient, and those at distance at most $4r$ from $0$ or $x$. For a set of cells let its content be the minimum of $\sum_j\ell_j$ over the coverings by dyadic cubes with sides of $\ell_j\ge1$ cells. Let $\delta>0$ be a small absolute constant.

\emph{1. Small content.} Suppose that the content of $\mathcal W$ is less than $\delta d$. Take disjoint dyadic cubes that cover $\mathcal W$ with $\sum\ell_j\le\delta d$. Whenever $\gamma$ enters one of these cubes, replace its part up to the last visit of this cube by a shortest path in the cube. Then erase the loops. The result is a path $\gamma'$ of $\ell\ge d-1$ different cells that contains at most $C\delta d\le\ell/4$ cells that are not in $\gamma\setminus\mathcal W$. So at least $\ell/2$ of its cells are visited and deficient, and are not close to $0$ or $x$. Among these there are at least $c_3\ell$ cells with mutual distances of at least $20r$, with an absolute constant $c_3$. For given $\ell$ there are at most $27^\ell$ paths $\gamma'$ and $2^\ell$ sets of cells in each. By Proposition~\ref{cap:main} with $P=(6+1)/c_3$ the weight is at most $\sum_{\ell\ge d-1}54^\ell e^{-7\ell}\le Ce^{-d}$. This fixes $P$, and so the constant $c_2=c$ of the proposition and $r_0$, as absolute constants.

\emph{2. Large content.} If the content is at least $\delta d$, then there is a set $\mathcal V\subset\mathcal W$ of at least $\delta d$ cells such that every dyadic cube with a side of $\ell'\ge1$ cells contains at most $\ell'$ cells of $\mathcal V$. This is the theorem on maximal flows and minimal cuts on the tree of the dyadic cubes, with the capacity $\ell'$ for a cube with this side. All capacities are integers, so there is a maximal flow with integer values. Order the cells of $\mathcal V$ such that the cells in each dyadic cube follow each other, and keep every $\lceil H\rceil$-th cell. Then a dyadic cube with the side $\ell'$ contains at most $1+\ell'/H$ of them. Every cube $Q_R(y)$ is covered by at most $8$ dyadic cubes with sides of at most $2+4R/r$ cells. This gives \eqref{cap:sparse} for the centres. At last take away the cells close to $0$ and $x$, and choose a subset with mutual distances of at least $Hr$. By \eqref{cap:sparse} a fixed fraction remains, that is, at least $(c/H)d-C$ cells.
\end{proof}

\subsubsection{The gap}
Let $\langle\,\cdot\,\rangle^+$ be the state with plus spins at infinity and $G$ the pair function without a field. For $H\ge1$, $u\ge0$ and $c_5>0$ we consider the following property.
\begin{equation}\label{cap:tilt}
 \parbox{.86\linewidth}{For all sparse families $z_1,\dots,z_n$ with the constant $H$, and for all probabilities $\pi_i$ on $Q_{4r}(z_i)$ with $G(\pi_i,\pi_i)\le\frac2{c_2}A_r$, we have $\big\langle e^{-uX}\big\rangle^+\le C'e^{-c_5n}$, where $X=\sum_i\sum_z\pi_i(z)\sigma_z$.}
\end{equation}
Here $c_2$ is the constant of Lemma~\ref{cap:many}.
\begin{proposition}\label{cap:gap}
There are absolute constants $C,c>0$ such that for all $\beta>\beta_c$ close to $\beta_c$, $r_0\le r\le c_1N(\beta)$, $H$, $u$, $c_5\le1$ and $C'\ge1$ with \eqref{cap:tilt}, and all sites $x$
\[
 0\le\langle\sigma_0\sigma_x\rangle^+-\langle\sigma_0\rangle^+\langle\sigma_x\rangle^+\le CC'\exp\Big(-\frac{c\,c_5}H\,\frac{|x|}r\Big).
\]
\end{proposition}
The property is proved in Section~\ref{sec:tilt}. There $H$ is of the order of the logarithm of the correlation length.
\begin{proof}
Let $\mathbb F$ be as above, and let $\langle\,\cdot\,\rangle^+_{\mathbb F}$ be the law in this cube with plus spins outside. This is the law on the free cube with a nonnegative field at the sites that have a neighbor outside. So \cite[Lemma~14.1]{Huang}, which holds for all nonnegative fields, applies. Its proof gives for every choice of a function $\mathsf b=\mathsf b_D\ge0$ of $D$ with support in $D$
\[
 \langle\sigma_0;\sigma_x\rangle^+_{\mathbb F}\le G_{\mathbb F}(0,x)\,\mathbb E^{0x}\Big[\big\langle e^{-\sigma(\mathsf b_D)}\big\rangle^+_{\mathbb F}\Big],\qquad\sigma(\mathsf b)=\sum_z\mathsf b(z)\sigma_z .
\]
We recall the reason. Expose $D$ in the first of two currents on the graph with the ghost, where the ghost describes the boundary. The weight of $D$, if it does not contain the ghost, is at most the one of the single current on $\mathbb F$. The covariance has the additional factor that the ghost is not connected to $D$ when the second current is added. By \cite[(9.2)]{Huang} this is at most $\sum_s(p_+(s)p_-(s))^{1/2}$, where $p_\pm$ are the laws of the spins on $D$ under plus and minus boundary values. By the Cauchy--Schwarz inequality and the symmetry this is at most $(\langle e^{-\sigma(\mathsf b)}\rangle^+\langle e^{\sigma(\mathsf b)}\rangle^-)^{1/2}=\langle e^{-\sigma(\mathsf b)}\rangle^+$.

The sites $z_i$ in Lemma~\ref{cap:many} may be chosen in a finite set $\Lambda_0$ that depends on $x$ and $r$ only, since the path $\gamma$ in its proof ends when it leaves the cube $Q_{|x|}(0)$ for the first time. For each nonempty subset $\mathsf T$ of the union of the cubes $Q_{4r}(z)$, $z\in\Lambda_0$, let $\pi_{\mathsf T}$ be a probability on $\mathsf T$ for which $G(\pi,\pi)$ is minimal. These are finitely many measures, and they do not depend on $\mathbb F$. On the event of Lemma~\ref{cap:many}, with the constant $H$ of \eqref{cap:tilt}, let $\pi_i=\pi_{\mathsf T}$ for $\mathsf T=D\cap Q_{4r}(z_i)$, and $\mathsf b=u\sum_i\pi_i$. On the exceptional event let $\mathsf b=0$. If $\mathbb F$ is large, then $G$ and $G_{\mathbb F}$ are so close to each other on the finite set in question that $G(\pi_i,\pi_i)\le2A_r/c_2$, because there is a probability on $\mathsf T$ with $G_{\mathbb F}(\pi,\pi)\le A_r/c_2$. Moreover, for large $\mathbb F$, $\langle e^{-\sigma(\mathsf b)}\rangle^+_{\mathbb F}\le2\langle e^{-\sigma(\mathsf b)}\rangle^+$ for all of them. Hence $\langle\sigma_0;\sigma_x\rangle^+_{\mathbb F}\le Ce^{-cd}+2C'e^{-c_5n}$ with $n\ge(c/H)d-C$ and $d=|x|/r$. Let $\mathbb F$ increase to the lattice.
\end{proof}

\subsection{The tilt, and the gap at good temperatures}\label{sec:tilt}
Let $t=\beta-\beta_c>0$ be small, $N=N(\beta)$, $r=\lfloor c_1N\rfloor$ with the constant of Section~\ref{sec:capacity}, $A=A_r$, $d=d_r$ and $W=r^3d_r$. By Proposition~\ref{limit3:heated}(i) $c\le tW\le C$. Let $m(\beta)=\langle\sigma_0\rangle^+_\beta$. By Theorem~\ref{order:main} $c\,A\le m(\beta)^2\le CA$. For $\beta'\in[\beta_c+\frac t2,\beta]$ the scale $N(\beta')$ lies between $N$ and $CN$, so $m(\beta')^2\ge cA$ too. Let $T_\beta(x)$ be the truncated pair function in the state with plus spins at infinity.

A \emph{family of patches} consists of sites $z_1,\dots,z_n$ and of probabilities $\pi_i$ on $Q_{4r}(z_i)$ with $G_\beta(\pi_i,\pi_i)\le C_3A$. Put $X=\sum_i\sigma(\pi_i)$, $\sigma(\pi)=\sum_x\pi(x)\sigma_x$. Let $1\le a<2$. We consider the conditions
\begin{gather}
 \#\{i:\ z_i\in Q_R(y)\}\le C_4\,(R/r)^a\qquad\text{for all }R\ge r\text{ and all sites }y,\label{tilt:count}\\
 |z_i-z_j|\ge Hr\ (i\ne j),\qquad\sum_{j:\,|x-z_j|\ge Hr/4}\ \sum_y\pi_j(y)\,T_\beta(x-y)\le A\quad\text{for all sites }x.\label{tilt:sum}
\end{gather}

\begin{proposition}\label{tilt:main}
Let $0<\delta\le\frac12$, $1\le a<2$, $C_3,C_4\ge1$ and $\kappa>0$. There are $H_1$, which depends on $a$ and $C_4$ only, and $\bar u>0$ with the following property. Let $\beta>\beta_c$ be close to $\beta_c$, and consider a family of patches with \eqref{tilt:count}, and with \eqref{tilt:sum} for a number $H\ge H_1$. Then for $u=u_0A^{-1/2}$, $0<u_0\le\bar u$,
\[
 \log\big\langle e^{-uX}\big\rangle^+_\beta\le-un\big(2m(\beta-\delta t)-m(\beta)\big)+\kappa\,u_0n .
\]
\end{proposition}
The right side is negative for small $\kappa$ if $m(\beta)$ is not much larger than $m(\beta-\delta t)$. We call $\beta$ \emph{good}, with the constant $\delta$, if
\begin{equation}\label{tilt:good}
 m(\beta)\le\tfrac32\,m(\beta-\delta t).
\end{equation}

\begin{theorem}\label{tilt:gap}
For every $\delta\in(0,\frac12]$ there are $C,c>0$ such that for all $\beta>\beta_c$ close to $\beta_c$ with \eqref{tilt:good} and all sites $x$ with $|x|\ge r$
\[
 0\le\langle\sigma_0\sigma_x\rangle^+_\beta-m(\beta)^2\le C\,A_{N(\beta)}\,e^{-c|x|/N(\beta)} .
\]
\end{theorem}
\begin{proof}
Let $\xi'=\xi'(\beta)$ be the correlation length, that is, $1/\xi'=-\lim_k\frac1k\log T_\beta(ke_1)$. It is finite \cite{DCGR}. We do not know yet that $\xi'/r$ is bounded. Put $L=1+\log(2+\xi'/r)$.

\emph{1. The function $T_\beta$.} In the proof of \cite[Proposition~3.2]{LowTemp} it is shown that $T_\beta(ke_1)=\int v^k\,d\mu_0(v)$ with a positive measure on $[0,e^{-1/\xi'}]$. So
\begin{equation}\label{tilt:laplace}
 T_\beta(ke_1)\le T_\beta(k_0e_1)\,e^{-(k-k_0)/\xi'}\qquad(k\ge k_0),
\end{equation}
and $T_\beta(x)\le T_\beta(|x|e_1)$ \cite[proof of Lemma~3.1]{LowTemp}. By \cite[Lemma~3.1]{LowTemp} with the radii $r$ and $|y|$ we have $T_\beta(y)\le CrA/|y|$ for $|y|\ge r$. With \eqref{tilt:laplace} for $k_0=\lceil k/2\rceil$ we get $T_\beta(y)\le C(rA/|y|)\,e^{-c|y|/\xi'}$ for $|y|\ge2r$.

\emph{2. Sparse families.} Let $z_1,\dots,z_n$ be sparse with the constant $H=C_8L$, see \eqref{cap:sparse}. Then \eqref{tilt:count} holds with $a=1$ and $C_4=2C_0$. We check \eqref{tilt:sum}. There are at most $C(1+2^k)$ centres $z_j$ at a distance between $2^{k-1}Hr$ and $2^kHr$ from $x$. So the sum in \eqref{tilt:sum} is at most
\[
 \sum_{k\ge-1}C(1+2^k)\,\frac A{2^kH}\,e^{-c2^kHr/\xi'}\le\frac{CAL}H ,
\]
and this is at most $A$ if $C_8$ is large.

\emph{3. The gap.} By \eqref{tilt:good} $2m(\beta-\delta t)-m(\beta)\ge\frac13m(\beta)\ge cA^{1/2}$. So Proposition~\ref{tilt:main} with $C_3=2/c_2$, where $c_2$ is the constant of Lemma~\ref{cap:many}, and with a small absolute constant $\kappa$ gives \eqref{cap:tilt} with $H=C_8L$, $C'=1$, and $u_0,c_5>0$ that depend on $\delta$ only. By Proposition~\ref{cap:gap} $T_\beta(x)\le Ce^{-c|x|/(rL)}$ for all $x$. Hence $\xi'/r\le CL=C(1+\log(2+\xi'/r))$. This bounds $\xi'/r$. Now \eqref{tilt:laplace} for $k_0=r$ and $T_\beta(re_1)\le G_\beta(re_1)\le CA$ give the claim.
\end{proof}

\begin{theorem}[Many patches]\label{tilt:many}
Let $0<\delta\le\frac12$, $1\le a<2$ and $C_3,C_4\ge1$. There are $c,u_0>0$ with the following property. Let $\beta>\beta_c$ be close to $\beta_c$ with $m(\beta)\le\frac{11}{10}m(\beta-\delta t)$. For all families of patches with \eqref{tilt:count}
\[
 \Pp^+_\beta\Big(\sum_i\sigma(\pi_i)\le\tfrac12\,n\,m(\beta)\Big)\le e^{-cn}\qquad\text{and}\qquad\big\langle e^{-uX}\big\rangle^+_\beta\le e^{-cn},\quad u=u_0A^{-1/2}.
\]
\end{theorem}
\begin{proof}
Let $H\ge H_1$ be a large number that depends on $\delta$, $a$, $C_4$. For each $i$ there are at most $C_4H^a$ indices $j$ with $|z_i-z_j|<Hr$. So we can divide the family into $q\le C_4H^a+1$ parts, in each of which the mutual distances are at least $Hr$. By Theorem~\ref{tilt:gap} the sum in \eqref{tilt:sum}, for one part, is at most $\sum_{k\ge-1}C_4(2^kH)^aCAe^{-c2^kH}$, and this is at most $A$ if $H$ is large. Let $X_l$ and $n_l$ belong to the $l$th part. By H\"older's inequality, and by Proposition~\ref{tilt:main} with $qu_0\le\bar u$ in place of $u_0$,
\[
 \log\langle e^{-uX}\rangle^+\le\frac1q\sum_{l=1}^q\log\langle e^{-quX_l}\rangle^+\le\sum_l\big(-\tfrac9{11}un_lm(\beta)+\kappa u_0n_l\big)=-\tfrac9{11}un\,m(\beta)+\kappa u_0n ,
\]
since $2\cdot\frac{10}{11}-1=\frac9{11}$. By Markov's inequality the logarithm of the probability in question is at most this number plus $\frac12un\,m(\beta)$. As $um(\beta)\ge cu_0$, both claims follow if $\kappa$ is a small absolute constant.
\end{proof}
The condition $a<2$ is almost optimal. If the patches fill a cube of the lattice of side $L_0r$, we expect that the sum is negative with a probability of at least $\exp(-CL_0^2)$, since the wrong phase costs a surface only. For $a=2$, for instance for the patches in a plane, our proof gives a bound of the form $\exp(-cn^{1-\epsilon})$ only. We do not need this case.

The rest of the section is the proof of Proposition~\ref{tilt:main}. In it $C$ and $c$ may depend on $a$ and $C_4$, but not on $n$, on the family, on $C_3$, $\kappa$, $\delta$ and on $u_0$. We assume $u_0\le1/C_3$. By \eqref{tilt:sum} each site $x$ has at most one centre with $|x-z_i|<Hr/4$.

\subsubsection{Frame}\label{tilt:frame}
Let $\mathsf J=[\beta-\delta t,\beta]$. For $\beta'\in\mathsf J$ and $|b|\le u$ let $\E_b$ be the mean in the state with the density proportional to $e^{bX}$ with respect to the plus state at $\beta'$, and let $\varphi_{\beta'}(b)=\log\langle e^{bX}\rangle^+_{\beta'}$. Put
\[
 U_x=\E_u\sigma_x,\qquad V_x=\E_{-u}\sigma_x,\qquad w_x=U_x-V_x,\qquad\rho_x=V_x/U_x,\qquad\Delta(f)=\E_uf-\E_{-u}f .
\]
By association $|V_x|\le U_x$, $w_x\ge0$, and $U_x\ge m(\beta')\ge cA^{1/2}$. In a large box with plus spins outside, the two laws are the conditional laws given $\sigma_s\sigma_g=\pm1$ in a graph $F$ without a field: $g$ is joined to the boundary with infinite couplings, and $s$ is joined to the sites $x$ with the couplings $u\sum_i\pi_i(x)$. We use the results of Section~\ref{sec:joining} for this graph, and let the box increase. All bounds are uniform in the box. $F$ is homogeneous in $Q_{C_2r}(z)$, if $z$ has a distance of more than $(C_2+5)r$ from all $z_i$. By Lemma~\ref{order:lp} for all sites
\begin{equation}\label{tilt:lp}
 U_xU_y\,|\rho_x-\rho_y|\le\Delta(\sigma_x\sigma_y),\qquad\Delta(B_e)\ge0\text{ for all bonds }e .
\end{equation}

\emph{The cost of the positive tilt.} Let $0\le b\le u$ and $\beta'=\beta$. By the inequality of Griffiths, Hurst and Sherman the covariances under $\E_b$ are at most $T_\beta$, and $T_\beta\le G_\beta$. So by \eqref{tilt:sum}
\begin{equation}\label{tilt:plus}
 \operatorname{Var}_b(X)\le(C_3+1)nA\quad(0\le b\le u),\qquad\varphi_\beta(u)\le unm(\beta)+C_3u_0^2n .
\end{equation}
For all $\beta'\in\mathsf J$, by Griffiths' inequality in the coupling and then in the same way at $\beta$,
\begin{equation}\label{tilt:means}
 U_x\le CA^{1/2}\quad\text{if $x$ has distance at least $5r$ from all $z_j$},\qquad\sum_x\pi_i(x)U_x\le CA^{1/2}.
\end{equation}

\emph{A temperature with a small response.} Let $\mathsf D(\beta')=\varphi_{\beta'}(u)-\varphi_{\beta'}(-u)=\int_0^u\big(\E_b[X]+\E_{-b}[X]\big)\,db$. By association this is $\ge0$. In a box its derivative in $\beta'$ is the sum of $\Delta(B_e)\ge0$ over all bonds, together with a sum over the bonds to the boundary, which is $\ge0$ too. So $\mathsf D$ is increasing. By Jensen's inequality $\varphi_\beta(-u)\ge-unm(\beta)$. So $\mathsf D(\beta)\le2unm(\beta)+C_3u_0^2n\le Cu_0n$. Since $\mathsf D(\beta-\delta t)\ge0$, there is $\beta'\in\mathsf J$ with
\begin{equation}\label{tilt:response}
 \sum_e\Delta(B_e)\le\frac{Cu_0n}{\delta t}\le\frac{Cu_0}\delta\,nW .
\end{equation}
(In infinite volume integrate the sum over a finite set of bonds over $\mathsf J$, let the box and then this set increase, and use Fatou's lemma.) We fix this $\beta'$.

\begin{lemma}\label{tilt:response-lemma}
For every $\kappa>0$ there is $\bar u>0$, which depends on $\kappa,\delta,C_3,a,C_4$, with $\sum_i\sum_x\pi_i(x)\,w_x\le\kappa\,nA^{1/2}$ if $u_0\le\bar u$.
\end{lemma}

\begin{proof}[Proof of Proposition~\ref{tilt:main} from the lemma]
The mean $\E_{-b}[X]$ decreases in $b$. So $\varphi_{\beta'}(-u)=-\int_0^u\E_{-b}[X]\,db\le-u\,\E_{-u}[X]=-u\sum_i\sum_x\pi_i(x)(U_x-w_x)\le-unm(\beta')+u\kappa nA^{1/2}$. Also $\varphi_{\beta'}(u)\ge unm(\beta')$. So $\mathsf D(\beta)\ge\mathsf D(\beta')\ge2unm(\beta')-\kappa u_0n$, and with \eqref{tilt:plus}
\[
 \varphi_\beta(-u)=\varphi_\beta(u)-\mathsf D(\beta)\le-un\big(2m(\beta')-m(\beta)\big)+(\kappa+C_3u_0)u_0n .
\]
Here $m(\beta')\ge m(\beta-\delta t)$. Take $\frac\kappa2$ in the lemma and $C_3\bar u\le\frac\kappa2$.
\end{proof}

\subsubsection{From a patch to a shell around it}
Let $\mathsf R=(C_2+20)r$ and $\mathsf S_i=Q_{10\mathsf R}(z_i)\setminus Q_{5\mathsf R}(z_i)$. We take $H_1$ so large that $H_1r\ge100\mathsf R$.
\begin{lemma}\label{tilt:shell}
For every $\vartheta\in(0,\frac1{100})$ there is $C_\vartheta$ such that for all $\beta$ close to $\beta_c$
\[
 \sum_x\pi_i(x)w_x\le CC_3u_0A^{1/2}+C\vartheta^{8}A^{1/2}+C_\vartheta\,\frac1{|\mathsf S_i|}\sum_{x\in\mathsf S_i}w_x .
\]
\end{lemma}
\begin{proof}
This is the first part of the proof of \cite[Proposition~3.6]{LowTemp}, with constants. Let $w^{(i)}$ be defined like $w$, but without the terms of the patch $i$ in both tilts. If we add them, $U_x$ increases and $V_x$ decreases, so $w^{(i)}_x\le w_x$. By \cite[Corollary~1.3]{DSS} each of $U_x,V_x$ changes by at most $u\,G_{\beta'}(x,\pi_i)$, and $G_{\beta'}(\pi_i,\pi_i)\le C_3A$. This gives the first term. So it is enough to bound $w_x^{(i)}$ for $x\in Q_{4r}(z_i)$.

Let $\nu$ be the law in the box with $\sigma_g=1$ given, in which $s$ is free, without the couplings between $s$ and the patch $i$. Let $\mathsf q=\nu(\sigma_s=1)$ and $\mathsf Q=4\mathsf q(1-\mathsf q)$, the variance of $\sigma_s$. Then $\Cov_\nu(\sigma_s,\sigma_x)=\frac12\mathsf Q\,w^{(i)}_x$. For a set $B$ of sites let $\mathsf D(B)=\E_\nu[\sigma_s\mid B+]-\E_\nu[\sigma_s\mid B-]$. If $B$ lies in $Q_{12\mathsf R}(z_i)$, then $\mathsf D(B)\le C\mathsf Q$. Indeed the graph is homogeneous in $Q_{20\mathsf R}(z_i)$, and $20\mathsf R\le c_\star N\le c_\star N(\beta')$ by the choice of $c_1$. The first claims of (J2) and (J3) use only these two facts, so they hold in this cube too. So by (J3) the probabilities of any values on $B$, given $\sigma_s=1$ and given $\sigma_s=-1$, have a quotient $\ell$ between two positive constants, and $|\E_\nu[\sigma_s\mid\cdot\,]-\E_\nu\sigma_s|=2\mathsf q(1-\mathsf q)|\ell-1|/(\mathsf q\ell+1-\mathsf q)\le C\mathsf Q$.

Let $b=\lfloor\vartheta\mathsf R\rfloor$. Take a radius $\mathsf r$ between $7\mathsf R$ and $8\mathsf R$, and reveal the spins on $\partial Q_{\mathsf r}(z_i)$ in at most $C\vartheta^{-2}$ pieces, each in a cube $B$ of radius $b$. Since this surface separates $x$ from $s$, the covariance is the sum of the means of the products of the increments of the two conditional means. For $\sigma_x$ these are at most $CA^{1/2}$ by (J2). For $\sigma_s$ the mean of the absolute value of an increment is at most $\mathsf D(B)$, by association. So $\Cov_\nu(\sigma_s,\sigma_x)\le CA^{1/2}\sum_B\mathsf D(B)$.

By \cite[(2.2)]{Therm}, which holds for heated couplings \cite[Proposition~2.7]{Ordered} and for every exterior and all fields outside, there is an absolute constant $\ell_0\ge2$ such that $\mathsf D(B)\le\ell_0^{-10}\mathsf D(\ell_0B)+C\Cov_\nu(\sigma_s,Z_B)$, where $\ell_0B$ is the concentric cube of $\ell_0$ times the radius, and $Z_B$ is the mean of the spins in $B$ divided by the square root of $A$ for the radius of $B$. We iterate this up to a radius of the order $\mathsf R/\ell_0$:
\[
 \mathsf D(B)\le C\sum_j\ell_0^{-10j}\Cov_\nu(\sigma_s,Z_{B_j})+C\vartheta^{10}\mathsf Q ,
\]
where $B_j$ has the radius $\ell_0^jb$. Now $\Cov_\nu(\sigma_s,Z_{B_j})\le C\mathsf QA^{-1/2}|B_j|^{-1}\sum_{y\in B_j}w_y^{(i)}$. Take the mean over $\mathsf r$. Each site is in $B_j$ for at most $C\ell_0^{2j}$ of the cubes $B$, and only for a part $C\ell_0^jb/\mathsf R$ of the radii. All $B_j$ lie in $\mathsf S_i$. So the mean of $\sum_B|B_j|^{-1}\sum_{y\in B_j}w^{(i)}_y$ is at most $C_\vartheta|\mathsf S_i|^{-1}\sum_{y\in\mathsf S_i}w^{(i)}_y\le C_\vartheta|\mathsf S_i|^{-1}\sum_{y\in\mathsf S_i}w_y$. Divide by $\frac12\mathsf Q$. The remainder is $CA^{1/2}\vartheta^{-2}\vartheta^{10}$.
\end{proof}

\subsubsection{Along rays to infinity}
\begin{lemma}\label{tilt:rays}
For every $\mathsf H_0\ge1$ that is larger than a constant there is $C(\mathsf H_0)$ such that for all $\beta$ close to $\beta_c$
\[
 \sum_{i=1}^n\frac1{|\mathsf S_i|}\sum_{x\in\mathsf S_i}w_x\le A^{1/2}n\Big(\frac C{\mathsf H_0}+C(\mathsf H_0)\frac{u_0}\delta\Big).
\]
\end{lemma}
\begin{proof}
For $x\in\mathsf S_i$ we have $w_x=U_x(1-\rho_x)\le CA^{1/2}(1-\rho_x)$ by \eqref{tilt:means}. We follow $\rho$ along a path to infinity, where $\rho\to1$: the two tilts change the plus state by a bounded function of finitely many spins, and the plus state is mixing, so $U_x$ and $V_x$ tend to $m(\beta')$. For a measure $V$ write $\rho(V)=\sum_xV(x)\rho_x$. In this proof distances are Euclidean, and points of $\R^3$ are rounded to sites.

\emph{1. The rays.} Let $\epsilon=\min(\frac1{100},\frac{2-a}4)$ and $P=5$, and take $C_5$ from Theorem~\ref{join:two} for these numbers and $C_1=1$. Let $\epsilon_1=1/C_5$. For $\mathsf d\ge1$ let $\mathsf H(\mathsf d)=\max(\mathsf H_0,\mathsf d)$ and $\varrho(\mathsf d)=\frac1{10}\mathsf H(\mathsf d)^{-\epsilon}$. Cut $\mathsf S_i$ into boxes $\mathsf b$ whose sides are between $\frac14\varrho(1)r$ and $\frac12\varrho(1)r$. Choose one of them with the probability $|\mathsf b|/|\mathsf S_i|$, let $V_0$ be the uniform probability on it, and $y_0$ its centre. So the mean of $\rho(V_0)$ is the mean of $\rho$ over $\mathsf S_i$. Let $\omega$ be a random unit vector, and consider the points $y_0,y_1,y_2,\dots$ on the ray from $y_0$ in the direction $\omega$, where $y_{k+1}$ has the distance $\varrho(\mathsf d_k)r$ from $y_k$, and $\mathsf d_kr$ is the distance of $y_k$ from $z_i$. We take only $\omega$ with a nonnegative scalar product with $y_0-z_i$, so that $\mathsf d_k$ increases, and only those for which the ray keeps a distance of more than $2(C_2+12)r$ from all $z_j$, $j\ne i$. Since a Euclidean distance is at most $\sqrt3$ times the one in the maximum norm, $F$ is then homogeneous in $Q_{C_2r}(z)$ for all $z$ at distance at most $r$ from the ray. For one $j$ this excludes a set of directions of measure at most $C(r/|z_i-z_j|)^2$. By \eqref{tilt:count} and \eqref{tilt:sum} the sum over $j$ is at most $C\sum_{k\ge0}(2^kH)^{a-2}\le CH^{a-2}$, which is small if $H_1$ is large. So we choose $\omega$ uniformly from a set of directions whose measure is bounded below.

\emph{2. Up to the distance $R_0r$, $R_0=\frac12r^{\epsilon_1}$.} For $k\ge1$ let $V_k$ be the uniform probability on the cube $\mathsf c_k$ of radius $\varrho(\mathsf d_k)r$ about $y_k$, and let $\mathsf c_0$ be the cube of radius $\varrho(1)r$ about $y_0$. Let $k_*$ be the first $k$ with $\mathsf d_k\ge R_0$. For $k<k_*$ let $\eta=V_k\otimes V_{k+1}$. Its marginals have energies $G_c(V_k,V_k)\le CA_{\varrho r}\le\mathsf H(\mathsf d_k)A$. Theorem~\ref{join:two} with $\mathsf H(\mathsf d_k)$ in place of $H$ for each bond $e$ in $\mathsf c_k$, and \eqref{tilt:lp} with $U\ge cA^{1/2}$, give
\begin{equation}\label{tilt:step}
 \big|\rho(V_k)-\rho(V_{k+1})\big|\le\frac CA\Delta(\eta)\le\frac Cd\,\frac1{(\varrho(\mathsf d_k)r)^3}\sum_{e\subset\mathsf c_k}\Delta(B_e)+C\,\mathsf H(\mathsf d_k)^{-5},
\end{equation}
where $\Delta(\eta)$ is the mean of $\Delta(\sigma_x\sigma_y)$ over $\eta$. The condition $r\ge\mathsf H(\mathsf d_k)^{C_5}$ holds. There are at most $C\mathsf D\,\mathsf H(2\mathsf D)^\epsilon$ steps with $\mathsf d_k$ between $\mathsf D$ and $2\mathsf D$. So the sum of the last terms is at most $C\mathsf H_0^{-3}$.

Now take the mean over $\mathsf b$ and $\omega$, and the sum over $i$. For a bond $e$ let $\mathsf d_i=\mathsf d_i(e)$ be its distance from $z_i$ in units of $r$. It is in $\mathsf c_k$ for a bounded number of $k$ only. There is a constant $C_*$ such that for $\mathsf d_i\ge C_*$ it is in one of the $\mathsf c_k$ with a probability of at most $C(\varrho(\mathsf d_i)/\mathsf d_i)^2$, and there is at most one $i$ with $\mathsf d_i<C_*$. So the coefficient of $\Delta(B_e)$ in the sum is at most
\[
 \frac C{d\,r^3}\Big(\varrho(1)^{-3}+\sum_{i:\,\mathsf d_i\ge C_*}\varrho(\mathsf d_i)^{-1}\mathsf d_i^{-2}\Big)\le\frac C{d\,r^3}\Big(\mathsf H_0^{3\epsilon}+\mathsf H_0^\epsilon\sum_{i:\,\mathsf d_i\ge C_*}\mathsf d_i^{-2+\epsilon}\Big)\le\frac{C\mathsf H_0^{3\epsilon}}W ,
\]
since by \eqref{tilt:count} the last sum is at most $C\sum_{k\ge0}2^{k(a-2+\epsilon)}\le C$. By \eqref{tilt:response} the total contribution of the bonds is at most $C\mathsf H_0^{3\epsilon}(u_0/\delta)\,n$.

\emph{3. Beyond the distance $R_0r$.} Here we use \cite[Lemma~3.5]{LowTemp}, which has no absolute error. Let $\nu_{\rm th}=1/(3-E)$. Since $W$ is regularly varying with the index $3-E$ and $c\le tW\le C$, we have $r=t^{-\nu_{\rm th}+o(1)}$. Let $\alpha_0,\eta_0>0$ be small and $r'=\lfloor t^{-\nu_{\rm th}+\alpha_0}\rfloor$, $s'=\lfloor(r')^{1-3\eta_0}\rfloor$. So $r^{1/2}\le r'\le r$, and $r/s'\le r^\gamma$, where $\gamma$ is as small as we like. The graph is homogeneous in the cubes of radius $2r'$ about the points that occur, and $\beta'\in[\beta_c+\frac t2,\beta_c+t]$. The means $U_x\ge cA^{1/2}$ are at least a fixed power of $1/r'$. So the lemma says, for sites $x,y$ with $|x-y|\le200s'$, all bonds $e$ at $x$, and every fixed $K$ (it is used with the exponent $2K$ for the scale $r'$),
\[
 U_xU_y|\rho_x-\rho_y|\le C\,A_{r'}(r')^{E+\eta_0}\,\Delta(B_e)+r^{-K}\sum_{f\subset Q_{r'}(x)}\Delta(B_f).
\]
Here $A_{r'}(r')^{E+\eta_0}\le r^{\epsilon_2}A/d$, where $\epsilon_2$ is as small as we like. We choose $\alpha_0,\eta_0$ such that $\gamma,\epsilon_2\le\frac14(2-a)\epsilon_1$.

Let $\xi$ be uniformly distributed on $Q_{b}(0)$, where $b$ is the radius of the cube $\mathsf c_{k_*}$. So $b$ is between $crR_0^{-\epsilon}$ and $rR_0^{-\epsilon}$. We consider the sites $x_l=y_{k_*}+\frac12ls'\omega+\xi$, $l\ge0$. The \emph{same} $\xi$ is used for all $l$. The law of $x_0$ is $V_{k_*}$, so the mean of $\rho_{x_0}$ over $\xi$ is $\rho(V_{k_*})$, and the rays of step 2 are continued without a gap. We apply the lemma to $x_l$ and $x_{l+1}$, with a bond $e$ at $x_l$.

For a site $v$ at the distance $\mathsf d_ir\ge\frac12R_0r$ from $z_i$ we need the mean number of the $l$ with $x_l=v$. This event needs that $y_{k_*}+\frac12ls'\omega$ has a distance of at most $Cb$ from $v$. The probability that this is true for some $l$ is at most $C(b/\mathsf d_ir)^2$, and then it is true for at most $C(1+b/s')$ numbers $l$. For each of them $x_l=v$ has the probability $Cb^{-3}$ at most, given $\omega$. So the mean number is at most $C(\mathsf d_ir)^{-2}(\frac1b+\frac1{s'})$. Therefore the coefficient of $\Delta(B_e)$ is at most
\[
 \frac{Cr^{\epsilon_2}}d\sum_{i:\,\mathsf d_i\ge\frac12R_0}\frac1{(\mathsf d_ir)^2}\Big(\frac1b+\frac1{s'}\Big)\le\frac C{d\,r^3}\,r^{\epsilon_2}\big(R_0^\epsilon+r^\gamma\big)R_0^{a-2}\le\frac CW ,
\]
since $\sum_i\mathsf d_i^{-2}\one\{\mathsf d_i\ge\frac12R_0\}\le CR_0^{a-2}$ by \eqref{tilt:count}, and $R_0^\epsilon\le r^{(2-a)\epsilon_1/4}$. The sums over $f$ contribute less. We have to divide them by $U_xU_y\ge cA$. For each $i$ at most $Cr/s'$ of the $x_l$ are at distance at most $r'$ from $f$, and the probability that there is one is at most $C\mathsf d_i^{-2}$. So the coefficient of $\Delta(B_f)$ is at most $CA^{-1}r^{-K}r^\gamma$, and this is at most $C/W$ for $K=10$. By \eqref{tilt:response} the contribution of all these steps is at most $C(u_0/\delta)n$.

\emph{4. The end.} The sites $x_l$ tend to infinity, and $1-\rho\to0$ there. Since $|\rho|\le1$, the mean of $1-\rho$ at the end of the rays tends to zero, if their length tends to infinity, for fixed $n$, $\beta$ and $X$. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{tilt:response-lemma}]
By Lemmas~\ref{tilt:shell} and~\ref{tilt:rays} the sum in question is at most
\[
 nA^{1/2}\Big(CC_3u_0+C\vartheta^8+\frac{C_\vartheta}{\mathsf H_0}+C_\vartheta C(\mathsf H_0)\frac{u_0}\delta\Big).
\]
Choose first $\vartheta$, then $\mathsf H_0$, then $\bar u$.
\end{proof}

\subsubsection{Good temperatures}
\begin{corollary}\label{tilt:dense}
For every $\epsilon\in(0,1]$ there is $\delta>0$ such that for all small $t_0>0$ every interval $[t_0,(1+\epsilon)t_0]$ contains a $t$ for which $\beta_c+t$ satisfies \eqref{tilt:good}.
\end{corollary}
\begin{proof}
By Theorem~\ref{order:main} $m(\beta_c+(1+\epsilon)t_0)\le C_9m(\beta_c+t_0)$. Cut the interval into $k$ equal parts with $(\frac32)^k>C_9$. In at least one part $m$ grows by at most the factor $\frac32$. Let $t$ be the right end of this part, and $\delta=\epsilon/(2k(1+\epsilon))$. Then $\delta t\le\epsilon t_0/(2k)$ is less than the length of the part.
\end{proof}

\section{Multi-source currents, two copies, and the rare-events bound}\label{app:rare}
\noindent\emph{Conventions:} In Appendix~\ref{sec:several}, lengths are in lattice steps and $m(\beta)$ is the spontaneous magnetization. From Appendix~\ref{sec:two} onward, lengths are in units of $R=R(\beta)$ lattice steps, $p$ denotes $p_-\in(1,\frac32)$, $H=H_R$ is the row generator, a \emph{patch} is a nonempty subset $b\subset Q_\rho(x)$, and bare $m$ is an integer count (see Table~\ref{tab:notation}).

\subsection{A current with many sources}\label{sec:several}
In Section~\ref{sec:capacity} a current had the two sources $0$ and $x$. Now there is one source in each of $n$ distant boxes, and there are finitely many further sources. We need bounds of the form $C^n$, since $n$ will tend to infinity. A sum over the pairings of the sources would give a factor $n!$. So we never sum over pairings: we use that the means of spins in disjoint boxes are bounded by a product, whatever the spins outside are.

\subsubsection{Setting}\label{several:setting}
Let $\beta>\beta_c$ be close to $\beta_c$, and let $r\le c_1N(\beta)$, $A_r$ and the cube $\mathbb F$ with a free boundary be as in Section~\ref{sec:capacity}. Let $z_1,\dots,z_{n'}$, $n'\ge n$, be sites of $\mathbb F$ with mutual distances of at least $20r$ and distances of at least $20r$ from the boundary of $\mathbb F$. Let $F$ be a graph that comes from $\mathbb F$ by raising couplings between sites that lie in the same cube $Q_r(z_i)$, $i\le n'$. The new couplings may be infinite, so sites may be joined to one vertex. (Then all statements are limits of those for finite couplings, and the constants do not depend on the couplings.) Outside of the cubes $Q_r(z_i)$ nothing is changed. In each of the first $n$ cubes $Q_r(z_i)$ we take one vertex $b_i$. The other cubes are changed, but contain no source. For $i\le n$ let $\nu_i$ be the mean of $\sigma_{b_i}$ in $F\cap Q_{2r}(z_i)$, if the spins of all sites of this cube with a neighbor outside are $+1$. This is an upper bound for the absolute value of the mean of $\sigma_{b_i}$, for every subgraph of $F$ and all values of the spins outside of $Q_{2r}(z_i)$. Indeed the mean increases with the spins outside, by association. So its absolute value is largest if they are all plus, by the symmetry. Then Griffiths' inequality allows us to add couplings, and to hold the spins next to the boundary at $+1$. For $F=\mathbb F$ we have $\nu_i\le CA_r^{1/2}$ by \cite[Theorem~2.5(i)]{Ordered}.

Let $Y$ be a finite set of sites with distances of at least $20r$ from all $z_i$, and such that $n+|Y|$ is even and positive. Let $X=\{b_1,\dots,b_n\}\cup Y$ and $\sigma_X=\prod_{v\in X}\sigma_v$. For a subgraph $J$ of $F$ let $G_J(a,b)=\langle\sigma_a\sigma_b\rangle_J$, and zero if $a$ or $b$ is missing in $J$. As before $G$ is the pair function of the whole lattice, without changes. Let $D$ be the union of the components of the points of $X$ in a single current on $F$ with the sources $X$, and $\Pr^X$ its law, with the mean $\E^X$. In such unions we remember the single components. When we delete the union, or take its capacity, it is a set of sites. For a subgraph $J$ of $F$ let $W^X_J$ be the law of the union $\mathcal C$ of the components of the points of $X$ in $\mathsf n_1+\mathsf n_2$, where the two independent currents on $J$ have the sources $X$ and $\varnothing$, multiplied by $\langle\sigma_X\rangle_J$. (This is zero if a point of $X$ is missing in $J$.) Put
\[
 \nu_*=2^{|Y|}\prod_{i=1}^n(2\nu_i).
\]
Cells, visited cells and deficient cells are defined as in Section~\ref{sec:capacity}, with the present $D$ and with the capacity of $\mathbb F$. So for a number $c>0$ a cell that is visited by $D$ is deficient, if the part of $D$ in the concentric cube of side $7r$ has a capacity less than $c/A_r$. This is the number $c$ in the next proposition. We shall mark cells in a finite set $\Lambda_0$ of sites only, and we assume that $\mathbb F$ is admissible at all centres in $\Lambda_0$, as in \cite[Section~3]{LowTemp}. For given $\beta$ and $\Lambda_0$ this is true for every large cube $\mathbb F$. So near the marked cells there is no free boundary.

\begin{proposition}\label{several:main}
For every $P\ge1$ there are $c>0$ and $r_0$ with the following property. Let $r_0\le r\le c_1N$, and let $n$, $F$, $b_i$, $Y$ be as above. For all $k\ge1$ and all cells $q_1,\dots,q_k$ in $\Lambda_0$ with distances of at least $9r$ from the complement of $\Lambda_0$, with mutual distances of at least $20r$ and with distances of at least $4r$ from $Y$ and from the cubes $Q_r(z_i)$, $i\le n'$,
\[
 \langle\sigma_X\rangle_F\,\Pr{}^X(\text{all the cells }q_j\text{ are visited and deficient})\le\nu_*\,e^{-Pk}.
\]
\end{proposition}
The numbers $c$ and $r_0$ do not depend on $n$, $n'$, $F$, $Y$ and $\Lambda_0$. For $n=0$, $Y=\{0,x\}$, $x\ne0$, $F=\mathbb F$ and $\Lambda_0=Q_{|x|+20r}(0)$ this gives Proposition~\ref{cap:main}, up to a small change in the condition on the outer cells. The factor $\nu_*=4$ disappears if $P$ is replaced by $P+\log4$. The factor $\nu_*$ is the point of the statement: $\langle\sigma_X\rangle_F\le\nu_*$, and so the proposition says that the event has a small probability in comparison with this natural upper bound of the total weight.

\subsubsection{Two bounds with a factor for each source}
\begin{lemma}\label{several:visits}
Let $J$ be a subgraph of $F$ and let $U_j,L_j,B_j$, $j\le k$, be as in Lemma~\ref{meet:several}, where the sets $U_j$ do not meet $Y$ and the cubes $Q_{2r}(z_i)$. Then
\[
 W^X_J\big(\mathcal C\cap B_j\ne\varnothing\text{ for }j=1,\dots,k\big)\le\prod_{i=1}^n\nu_i\,\prod_{j=1}^k\mathsf P_j .
\]
In particular $\langle\sigma_X\rangle_J\le\prod_i\nu_i$.
\end{lemma}
\begin{proof}
Every component in $\mathcal C$ contains a point of $X$, and this point is not in $U_j$. So the event implies the events $\mathsf M_j$ of the proof of Lemma~\ref{meet:several}. Write the condition on the sources with spins $X_v$, $X'_v$ for the two currents, as in step 1 there. The sum over the currents in the edges $E_j$ and over the spins in $U_j\setminus L_j$, for given spins on $L_j$, is between $0$ and $\mathsf P_jZ_j(\sigma)Z_j(\sigma')$ by \eqref{meet:bound}. Similarly let $U'_i$ be the set of the vertices of $J$ in $Q_{2r}(z_i)$, and $L'_i$ the set of those with a neighbor outside. Sum over all currents in the edges with an endpoint in $U'_i\setminus L'_i$ and over the spins in this set. The first current has the source $b_i$ there. So the result is $Z'_i(\sigma)\langle\sigma_{b_i}\rangle_\sigma Z'_i(\sigma')$, where $Z'_i(\sigma)$ is the partition function with the boundary values $\sigma$ and $\langle\,\cdot\,\rangle_\sigma$ is the mean for them. In absolute value this is at most $\nu_iZ'_i(\sigma)Z'_i(\sigma')$. The sums over the currents in all other edges are exponentials of the spins and so positive, the product of the spins at the points of $Y$ is $\pm1$, and the sum of all weights without conditions and without sources is $Z_J^2$.
\end{proof}

\begin{lemma}\label{several:copies}
Let $S,T$ be two independent samples of the spins of $F$, and let $f$ be a function of the numbers $S_v+T_v$. Then
\[
 \E\Big[\prod_{v\in X}(S_v-T_v)\,f(S+T)\Big]=\int W^X_F(d\mathcal C)\,2^{|X|-\kappa(\mathcal C)}\,\E_{F-\mathcal C}\big[f(S+T)\big],
\]
where $\kappa(\mathcal C)$ is the number of components of $\mathcal C$, and on the right $S,T$ are independent samples for $F-\mathcal C$, with $S_v+T_v=0$ for $v\in\mathcal C$.
\end{lemma}
\begin{proof}
It is enough to consider $f=\prod_{v\in\mathsf R}(S_v+T_v)$, where $\mathsf R$ is a finite family of vertices in which a vertex may occur several times. Expand both products. The term in which $S$ gets $X\setminus X'$ and $\mathsf R\setminus\mathsf R'$, and $T$ gets $X'$ and $\mathsf R'$, has the sign $(-1)^{|X'|}$. It is the sum over two currents with the corresponding sources. By the switching lemma all these sources can be moved to the first current, if one inserts the indicator that $\mathsf n_1+\mathsf n_2$ has a subgraph with the sources of the second one. This means that each component $K$ of $\mathsf n_1+\mathsf n_2$ contains an even number of members of $X'$ and $\mathsf R'$ together. So for given $\mathsf n_1,\mathsf n_2$ the sum over $X'$ and $\mathsf R'$ is a product over the components. Let $K$ contain $a$ points of $X$ and $b$ members of $\mathsf R$. If $a,b\ge1$, then its factor is
\[
 \tfrac12\sum_{X',\mathsf R'}(-1)^{|X'|}\big(1+(-1)^{|X'|+|\mathsf R'|}\big)=0 .
\]
If $a\ge1$ and $b=0$, it is $2^{a-1}$, if $a=0$ and $b\ge1$, it is $2^{b-1}$, and if $a=b=0$, it is one. So only those currents contribute for which no member of $\mathsf R$ lies in $\mathcal C$. The components in $\mathcal C$ give the factor $2^{|X|-\kappa(\mathcal C)}$. For given $\mathcal C$ the sum over the currents on $F-\mathcal C$ is $Z_{F-\mathcal C}^2$ times the mean of $f$ there, by the same formula without $X$.
\end{proof}
For $|X|=2$ this is \cite[(2.10)]{Huang}. Each component of $\mathcal C$ contains at least two points of $X$, since $F$ has no ghost. So for $f\ge0$
\begin{equation}\label{several:upper}
 \int W^X_F(d\mathcal C)\,\E_{F-\mathcal C}[f(S+T)]\le\E\Big[\prod_{v\in X}(S_v-T_v)\,f(S+T)\Big].
\end{equation}
If $f$ depends only on spins outside of the cubes $Q_{2r}(z_i)$, then we may take on the right the conditional mean given the spins of $S$ and $T$ outside of these cubes. There the factors $S_{b_i}-T_{b_i}$ become independent, and each has a conditional mean of at most $2\nu_i$ in absolute value. So the right side of \eqref{several:upper} is at most
\begin{equation}\label{several:upper2}
 \prod_{i=1}^n(2\nu_i)\ 2^{|Y|}\ \E[f(S+T)]=\nu_*\,\E[f(S+T)] .
\end{equation}

\subsubsection{Proof of Proposition~\ref{several:main}}
Let $y_j$ be a site of $q_j$, and let the cubes $B(y_j)$, the $K$ bands $E_v(y_j)$ and the numbers $K$, $\kappa_1$ be as in Section~\ref{sec:capacity}. All of these are in $Q_{r/4}(y_j)$. The cube $Q^j=Q_{r}(y_j)$ lies in $\Lambda_0$, so $\mathbb F$ is admissible at all centres that occur in it. It does not meet the cubes $Q_r(z_i)$, so $F$ and $\mathbb F$ agree there. The estimates for connections that we quote are proved for the graph without changes only, and we do not apply them to $F$. Instead we cut out the cubes $Q^j$, and compare the components in $F$ with those in these cubes. For $J\subset F$ let $J^j=J\cap Q^j$, a subgraph of $\mathbb F$.
\begin{lemma}\label{several:isolate}
Let $J\subset F$, let $a,b\in Q_{r/2}(y_j)$ be vertices of $J$, and let $\mathcal C$ be the component of $a$ and $b$ under $W^{ab}_J$. The case $a=b$ is allowed: then both currents have no sources, $\mathcal C$ is the component of $a$, and the total mass is one. (If $a$ or $b$ is missing in $J$, then $W_J^{ab}$, $G_J(a,b)$ and $G_{J^j}(a,b)$ are zero, and (i) and (ii) are trivial.)
\begin{enumerate}
\item If $1\le u\le\frac r2$ and $S$ is a set of vertices at distance at least $u$ from $a$ and $b$, then $W^{ab}_J(\mathcal C\cap S\ne\varnothing)\le CA_u$.
\item Let $\partial^j$ be the set of the sites of $Q^j$ with a neighbor outside. The restriction of the measure $W^{ab}_J$ to the event $\mathcal C\cap\partial^j=\varnothing$ is at most the restriction of $W^{ab}_{J^j}$ to this event. In particular $0\le G_J(a,b)-G_{J^j}(a,b)\le CA_r$.
\item For every set $T\subset Q^j$ the probability that $a$ is connected to $T$ in two currents without sources on $F$ is at most the one on $\mathbb F$ plus $CA_r$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The total mass is $G_J(a,b)$, and for $|a-b|\ge\frac u2$ this is at most the product of the two means with plus spins next to the cubes $Q_{u/8}(a)$ and $Q_{u/8}(b)$, so at most $CA_u$ by \cite[Theorem~2.5(i)]{Ordered}. Let $|a-b|<\frac u2$ and $U=Q_{3u/4}(a)$, and let $L$ be the set of the sites of $U$ with a neighbor outside. We may assume $u\ge8$, since $A_u\ge c$ for bounded $u$ and the total mass is at most one. Then $b\in U$ has distance at least $\frac u4-1\ge\frac u8$ from $L$, and $S$ does not meet $U$ (or only $L$). So on the event $\mathcal C$ contains a point of $L$, and already the component of $a$ and $b$ in the edges with an endpoint in $U\setminus L$, or one of the two components, meets $L$. Write the weights with spins as in the proof of Lemma~\ref{meet:several}. For given spins $\sigma,\sigma'$ on $L$ let $\mathcal N$ be the sum over the currents in these edges with the sources $\{a,b\}$ and $\varnothing$ for which $a$ and $b$ are not connected to $L$. As in steps 2 and 3 there $\mathcal N\ge Z(\sigma)Z(\sigma')\,\mathcal N(+,+)/Z(+)^2$, and by the switching lemma $\mathcal N(+,+)/Z(+)^2=\langle\sigma_a\sigma_b\rangle_+-\langle\sigma_a\rangle_+\langle\sigma_b\rangle_+$. The sum without this condition is $Z(\sigma)Z(\sigma')\langle\sigma_a\sigma_b\rangle_\sigma$, and $\langle\sigma_a\sigma_b\rangle_\sigma\le\langle\sigma_a\sigma_b\rangle_+$ by Ginibre's inequality. So the sum with a connection to $L$ is at most $Z(\sigma)Z(\sigma')\langle\sigma_a\rangle_+\langle\sigma_b\rangle_+$. The sums over the other edges are positive. So the mass in question is at most $\langle\sigma_a\rangle_+\langle\sigma_b\rangle_+\le CA_u$.

(ii) The weight of a given component $\mathcal C$ under $W^{ab}_J$ is a number that depends on $\mathcal C$ only, times $Z_{J\setminus\mathcal C}^2/Z_J^2$. If $\mathcal C\subset Q^j\setminus\partial^j$, then no edge between $\mathcal C$ and the outside of $Q^j$ exists, and $Z_{J\setminus\mathcal C}/Z_J$ is a decreasing function of the couplings of the other edges, by Griffiths' inequality. So it is at most $Z_{J^j\setminus\mathcal C}/Z_{J^j}$. The last claim follows from this and from (i) with $S=\partial^j$.

(iii) If the component of $a$ meets $\partial^j$, use (i). Otherwise argue as in (ii): the couplings of $\mathbb F$ are at most those of $F$, so the weight of a component in $Q^j\setminus\partial^j$ is larger for $\mathbb F$.
\end{proof}
We take $\mathbb F$ as the graph of reference in all losses, and we define the loss $K_u(j,J)$ of $J\subset F$ on a band about $y_j$ as the loss of the subgraph $J^j$ of $\mathbb F$. By (ii), and since $G_{\mathbb F}\le G_F$ on $Q^j$,
\begin{equation}\label{several:loss}
 G_{\mathbb F}-G_{J^j}\le G_F-G_J+CA_r\quad\text{on }Q_{r/2}(y_j).
\end{equation}
The entries of the matrix in $K_u$ have the sum $O(1/A_u)$. So the last term changes a loss by at most an absolute constant for each test, and by at most a multiple of the number $n_0$ of the bands in total.

\emph{The constants.} As in \cite{LowTemp} we write $U_v=v^3A_v$. The constants are chosen in the order of Lemma~\ref{cap:single}. First $B$, and an absolute constant $C$ that covers the additional costs per band in (b) and (d) below. Then $D_0,D_1,s,C_1,H_{D_1},H_*$ and $M$, which contain these costs. Then $C_M$, at least twice the constant of the clock estimate \cite[(A.5)]{Ordered}, and $\delta_1,\eta,a,M_2,H_2,K_1,\epsilon$, where in \cite[Lemma~3.20]{LowTemp} each of the three parts of the number of sites with a low potential gets at most $\frac1{64}aU_v$. Then $\kappa_1$ is so small that
\begin{equation}\label{several:kappa}
 C\kappa_1^{p_-}\le\min\big(\delta_1,\ \tfrac12C_M\eta^{c_1},\ \tfrac1{64}a\big),
\end{equation}
with the exponent $c_1$ of the clock estimate, and that the cubes in question lie in $Q_{r/4}(y_j)$. All these numbers depend on $B$ only. At last $K$, the constant $c$ in the definition of a deficient cell, and $r_0$.

We go through the proof of Lemma~\ref{cap:single}, that is, through \cite[Lemmas~3.11--3.20]{LowTemp}, with $F$ in place of $\mathbb F$, with $X$ in place of $\{0,x\}$, with the unions $\mathcal C$ and $D$ of the components of the sources, and with
\[
 w(J)=W^X_J\big(\mathcal C\cap B(y_j)\ne\varnothing\text{ for }j=1,\dots,k\big).
\]
There all weights are compared with $1$. Here they are compared with $\nu_*$. The sources occur in the following places only.

\emph{(a) The product (Lemma~\ref{cap:product}).} Lemma~\ref{several:visits} gives $w(J)\le\prod_i\nu_i\prod_j\mathsf P_j$ for the sets $U_j=Q_{r/4}(y_j)$, with the same numbers $\mathsf P_j$ as there. These depend on $J\cap U_j$ only, a subgraph of $\mathbb F$. So the bound of Lemma~\ref{cap:product} holds for $w(J)/\nu_*$. In particular $w(J)\le\nu_*$.

\emph{(b) The tails of the losses (\cite[Lemma~3.14]{LowTemp}).} There $H$ is a sum of positive semidefinite matrices with entries $\ge0$ and with supports in the cubes $Q_{r/4}(y_j)$, and one needs a bound of $\int e^{sH:(G_F-G_{F-\mathcal C})}dW_F^X$. As there, Jensen's inequality for the conditional law given $\mathcal C$ bounds the integrand by $\E_{F-\mathcal C}[f(S+T)]$ with $f=\prod_je^{s\Psi_j}\ge0$, where $\Psi_j$ is a function of $S+T$ on $Q_{r/4}(y_j)$. By \eqref{several:upper} and \eqref{several:upper2} the integral is at most $\nu_*\E[f(S+T)]$ for two samples of the spins of $F$. Given the spins outside of the cubes $Q^j$ the factors of $f$ are independent, and by \cite[Theorem~2.5(iv)]{Ordered} the law of the spins in $Q_{r/4}(y_j)$, given any spins outside of $Q^j$, has a density of at most $C$ with respect to the one for $\mathbb F$. So $\E[f(S+T)]$ is at most $C^{k}$ times the product over $j$ of the means of $e^{s\Psi_j}$ for two samples of $\mathbb F$. The function $\Psi_j$ is centred with the kernel $G_F$, and by Lemma~\ref{several:isolate}(ii) $0\le G_F-G_{\mathbb F}\le G_F-G_{F^j}\le CA_r$ on its support. So the centring with $G_{\mathbb F}$ costs at most a constant for each test, that is, a factor $e^{Cn_0}$ in total. The means with this centring are estimated there. By \eqref{several:loss} the bound for $G_F-G_{F-\mathcal C}$ gives the one for the losses. So the lemma holds for $W^X_F/\nu_*$. The diagonal tests that are used for the potentials do not change, since $G(z,z)$ is one or zero.

\emph{(c) The reverse exposure (\cite[Lemma~3.15]{LowTemp}).} Flagged components of two currents without sources are erased, and $w(J)$ is the weight of a pair of currents on the rest $J$ with the sources $X$ and $\varnothing$ and with the visits. Gluing gives all pairs on $F$ with these sources and visits for which no component of a point of $X$ is flagged. The argument does not use how many sources there are.

\emph{(d) The conditional losses and the volumes (\cite[Lemmas~3.16 and 3.18]{LowTemp}).} Let $Z$ be the weight of the visits with the clocks, and $n_0=kK$ the number of the bands. One assumes $Z\ge e^{-D_0n_0}\nu_*$ in place of $Z\ge e^{-D_0n_0}$. Then the law of $\mathcal C$ under the tilted law has a density of at most $e^{D_0n_0}$ with respect to $W^X_F/\nu_*$, and (b) applies. The density $w(J)/Z$ of the tilted law with respect to the law of the clocks and of the currents without sources is at most $e^{D_0n_0}$ too, since $w(J)\le\nu_*$. The additional losses in \cite[Lemma~3.16]{LowTemp} are bounded by Lemma~\ref{several:isolate}(i) for two marks in a band, and by \eqref{several:loss}. In \cite[Lemma~3.18]{LowTemp} the event $w(J)<e^{-(D_0+1)n_0}\nu_*$ has the tilted probability $\le e^{-n_0}$, and by (a) the contradiction is the same one. The bound for the clocks, \cite[Lemma~3.17]{LowTemp}, is for currents without sources. It rests on the estimate \cite[(A.5)]{Ordered} of $\int e^{-|\mathcal C\cap E|/U_h}dW^{ab}_J$ for two tests on the two sides of a band $E=E_v(y_j)$. By Lemma~\ref{several:isolate}(i) and (ii) this integral is at most the one for the subgraph $J^j$ of $\mathbb F$ plus $CA_r$, and $A_r\le C\kappa_1^{p_-}A_v$. So by \eqref{several:kappa} the estimate for $\mathbb F$ gives the one that is needed, with the constant $C_M$.

\emph{(e) The potentials (\cite[Lemma~3.19]{LowTemp})} use (b) for the diagonal tests, and bounds for the kernel. The kernel is $G_{\mathbb F}$ here, for the test, for the equilibrium potential and for the capacity.

\emph{(f) The single current (\cite[Lemma~3.20]{LowTemp}).} Let $D$ be given and add a second current. The first one, outside of $D$, is a current without sources on $F-D$. A site $z\notin D$ is in $\mathcal C$ if and only if its component meets $D$, since every component of $\mathcal C$ contains a point of $X\subset D$. So the probability of $z\in\mathcal C$ is at most the one that the component of $z$ in two currents without sources on $F$ meets $D$, as there. By Lemma~\ref{several:isolate} this is at most $CA_{(K_1-6)v}$ for the part of $D$ outside of $Q_{K_1v}(y_j)$, and for $T=D\cap Q_{K_1v}(y_j)$ it is at most the probability on $\mathbb F$ plus $CA_r$. The sum of the last term over $z\in E_v(y_j)$ is at most $Cv^3A_r\le C\kappa_1^{p_-}U_v\le\frac1{64}aU_v$ by \eqref{several:kappa}. The estimates of \cite[Theorem~A.1(3)]{Ordered} for the equilibrium potential of $T$ are used for $\mathbb F$ only. Since $D\subset\mathcal C$, the visits remain.

So we get, for given $y_1,\dots,y_k$ and with the constants of Lemma~\ref{cap:single}, that the event that $D$ meets all $B(y_j)$ and all $q_j$ are deficient has a weight of at most $\frac43\nu_*e^{-BkK}$. The choice of the $y_j$ and of $B$, $\kappa_1$, $K$ is the one in the proof of Proposition~\ref{cap:main}.\qed

\subsubsection{One source in each of many boxes}
Let $p_+$ and $p_-$ be the laws of the spins on $D$ in the model on $F$, if the spins outside of $\mathbb F$ are all plus or all minus, and
\[
 \operatorname{Aff}(D)=\sum_s\big(p_+(s)\,p_-(s)\big)^{1/2}.
\]
This is the bound of \cite[(9.2)]{Huang} for the probability that $D$ is not connected to the ghost, as in the proof of Proposition~\ref{cap:gap}. For every function $\mathsf b\ge0$ with support in $D$ the Cauchy--Schwarz inequality and the symmetry give
\begin{equation}\label{several:aff}
 \operatorname{Aff}(D)\le\big\langle e^{-\sigma(\mathsf b)}\big\rangle^+_F,\qquad\sigma(\mathsf b)=\sum_z\mathsf b(z)\sigma_z .
\end{equation}

\begin{proposition}\label{several:boxes}
Let $0<\delta\le\frac12$ and $C_4\ge1$. There are $L_0,C,c>0$ with the following property. Let $\beta>\beta_c$ be close to $\beta_c$ with $m(\beta)\le\frac{11}{10}m(\beta-\delta t)$, let $r=\lfloor c_1N(\beta)\rfloor$ and $L\ge L_0$. Let the cubes $Q_{Lr}(z_i)$, $i\le n$, be disjoint, with
\begin{equation}\label{several:count}
 \#\{i:\ z_i\in Q_R(y)\}\le C_4\Big(\frac R{Lr}\Big)^{3/2}\qquad\text{for all }R\ge Lr\text{ and all sites }y .
\end{equation}
Let the points of $Y$ and the sites $z_i$, $n<i\le n'$, have distance at least $20r$ from these cubes, and let $z_i$, $F$, $b_i$, $Y$ and $X$ be as in Section~\ref{several:setting} otherwise, $n\ge1$. In particular $n+|Y|$ is even. If $\mathbb F$ is large enough, depending on all these data, then
\[
 \langle\sigma_X\rangle_F\ \E^X\big[\operatorname{Aff}(D)\big]\le2^{|Y|}\,C^{n'}\prod_{i=1}^n\big(\nu_i\,e^{-cL}\big).
\]
\end{proposition}
Here $t=\beta-\beta_c$, and $m(\beta)$ is the mean of a spin in the plus state with the coupling $\beta$. (In Section~\ref{sec:rare}, Section~\ref{sec:discussion}, Appendix~\ref{sec:two}, and Appendices~\ref{app:clusters}--\ref{app:boosts}, bare $m$ denotes either the mass gap or an integer count, such as a number of boxes.) In the application $Y$ is any part of a fixed finite set for which $n+|Y|$ is even.
\begin{proof}
Lengths of paths and contents are counted in cells, as in the proof of Lemma~\ref{cap:many}.

\emph{1. Paths.} Every component of the current contains an even number of sources. So the component of $b_i$ contains a source outside of $Q_{Lr}(z_i)$, and $D$ contains a path from $b_i$ to the boundary of this cube. The cells that it visits before it leaves $Q_{(L-20)r}(z_i)$ for the first time, together with all cells that meet $Q_r(z_i)$, contain a path $\gamma_i$ of neighboring cells from the cell of $z_i$ to a cell at distance at least $(L-22)r$ from $z_i$. (In $Q_r(z_i)$ the graph $F$ may have edges between distant sites. This cube meets a bounded number of cells only.) Let $\mathcal W_i$ be the set of the cells of $\gamma_i$ that are not deficient, and those at distance less than $5r$ from $Q_r(z_i)$. Let $\delta_0>0$ be a small absolute constant, and let $\mathcal B$ be the set of the indices $i$ for which the content of $\mathcal W_i$ is less than $\delta_0L$.

\emph{2. Boxes with a small content.} Let $i\in\mathcal B$. As in step 1 of the proof of Lemma~\ref{cap:many} there is a path $\gamma'_i$ of $\ell_i\ge L-25$ different cells, and among them there are at least $c_3\ell_i$ visited and deficient cells with mutual distances of at least $20r$ and with distances of at least $4r$ from $Q_r(z_i)$. Cells that belong to different boxes have a distance of at least $20r$, and all of them have a distance of at least $4r$ from $Y$ and from the other changed cubes. For given $\ell_i$ there are at most $54^{\ell_i}$ choices of $\gamma'_i$ and of the set of cells. All these cells lie in the cubes $Q_{Lr}(z_i)$, $i\le n$. Let $\Lambda_0$ be the union of the cubes $Q_{(L+20)r}(z_i)$, $i\le n$. It does not depend on $\mathbb F$, and $\mathbb F$ is large, so it is admissible at all centres in $\Lambda_0$. We use Proposition~\ref{several:main} with $P=7/c_3$ for all these cells of all boxes in $\mathcal B$ together. This fixes the constant $c_2=c$ in the definition of a deficient cell. For every set $\mathcal B_0$ of indices
\begin{equation}\label{several:small}
 \langle\sigma_X\rangle_F\Pr{}^X(\mathcal B=\mathcal B_0)\le\nu_*\prod_{i\in\mathcal B_0}\ \sum_{\ell\ge L-25}54^\ell e^{-7\ell}\le\nu_*\,(Ce^{-L})^{|\mathcal B_0|}.
\end{equation}
For $\mathcal B_0=\varnothing$ this is $\langle\sigma_X\rangle_F\le\nu_*$, which holds by Lemma~\ref{several:visits}.

\emph{3. Boxes with a large content.} Let $i\notin\mathcal B$. As in step 2 of the proof of Lemma~\ref{cap:many} there is a set $\mathcal V_i\subset\mathcal W_i$ of at least $\delta_0L$ cells such that every dyadic cube with a side of $\ell'\ge1$ cells contains at most $\ell'$ cells of $\mathcal V_i$. We take away the cells at distance less than $5r$ from $Q_r(z_i)$. Their number is bounded, so at least $\frac12\delta_0L$ cells remain if $L\ge L_0$. For each of them, with the centre $z$, let $T_z$ be the part of $D$ in the concentric cube of side $7r$. There is a probability $\pi_z$ on $T_z$ with $G_{\mathbb F}(\pi_z,\pi_z)\le A_r/c_2$. The sets $T_z$ are outside of the cubes $Q_{2r}(z_i)$, $i\le n'$. Let $\mathcal V$ be the union of the sets $\mathcal V_i$, $i\notin\mathcal B$. It satisfies \eqref{tilt:count} with $a=\frac32$ and a constant $C_4'$ that depends on $C_4$ only. Indeed let $r\le R\le Lr$. Then $Q_R(y)$ meets at most $CC_4$ of the boxes, and in each of them it is covered by $8$ dyadic cubes with sides of at most $CR/r$ cells. So it contains at most $CC_4R/r$ centres. For $R\ge Lr$ it meets at most $CC_4(R/(Lr))^{3/2}$ boxes, and each contains at most $CL$ centres. The product is at most $CC_4(R/r)^{3/2}L^{-1/2}$.

\emph{4. The affinity.} Put $\mathsf b=u_0A_r^{-1/2}\sum_{z\in\mathcal V}\pi_z$ with the number $u_0$ of Theorem~\ref{tilt:many}. As in the proof of Proposition~\ref{cap:gap} we choose $\pi_z$ as a function of the set $T_z$, once and for all as the minimizer on $T_z$ for the kernel $G$ of the lattice. Then only finitely many functions $\mathsf b$ occur, and for large $\mathbb F$ we have $G(\pi_z,\pi_z)\le2A_r/c_2$ and $\langle e^{-\sigma(\mathsf b)}\rangle^+_{\mathbb F}\le2\langle e^{-\sigma(\mathsf b)}\rangle^+$. By Theorem~\ref{tilt:many}
\[
 \big\langle e^{-\sigma(\mathsf b)}\big\rangle^+_{\mathbb F}\le2e^{-c|\mathcal V|}\le2e^{-c'L(n-|\mathcal B|)} .
\]
It remains to compare $F$ and $\mathbb F$. The law on $F$ has the density $\prod_ig_i$, up to a constant, with respect to the one on $\mathbb F$, where $g_i\ge0$ is a function of the spins in $Q_r(z_i)$ (for infinite couplings, the indicator that certain spins are equal). Given the spins outside of the cubes $Q_{2r}(z_i)$, $i\le n'$, the functions $g_i$ are independent, and by \cite[Theorem~2.5(iv)]{Ordered} the conditional mean of $g_i$ changes at most by a factor $e^{C_0}$ if the spins outside are changed. So for all functions $\varphi\ge0$ of the spins outside of these cubes
\begin{equation}\label{several:density}
 \langle\varphi\rangle^+_F\le e^{C_0n'}\langle\varphi\rangle^+_{\mathbb F}.
\end{equation}
With \eqref{several:aff} this gives $\operatorname{Aff}(D)\le2e^{C_0n'}e^{-c'L(n-|\mathcal B|)}$.

\emph{5. The sum.} By \eqref{several:small} and step 4
\[
 \langle\sigma_X\rangle_F\,\E^X[\operatorname{Aff}(D)]\le2\nu_*e^{C_0n'}\sum_{\mathcal B_0}(Ce^{-L})^{|\mathcal B_0|}e^{-c'L(n-|\mathcal B_0|)}=2\nu_*e^{C_0n'}\big(Ce^{-L}+e^{-c'L}\big)^n .
\]
This is the claim.
\end{proof}

\begin{remark}\label{several:nu}
Suppose that the only change in $Q_r(z_i)$ is that sites in a cube $Q_s(z)\subset Q_{r/2}(z_i)$, $s\ge1$, are joined to one vertex, and that $b_i$ is this vertex. Then $\nu_i\le C(A_r/A_s)^{1/2}$. Indeed the mean of $\sigma_{b_i}$ does not decrease if also the spins next to the boundary of $Q_r(z)\subset Q_{2r}(z_i)$ are held at $+1$. If $C_0s\le r$ with the constant $C_0$ of \cite[Theorem~2.5(iii)]{Ordered}, the bound is that theorem. If $C_0s>r$, then $A_r/A_s\ge c$, and $\nu_i\le1$. So a small patch feels the boundary values at distance $r$ only weakly, as a single site does.
\end{remark}

\subsection{Two copies of the plus state and the wrong phase}\label{sec:two}
Without a field a boundary of minus spins favors the wrong phase inside of a box. This is rare in the plus state, but it is not rare \emph{given} the spins outside. So the bound in \cite[Proposition~VIII.3.1(iii)]{PartEight}, which holds for all values of the distant spins, is false here, and with it the argument in \cite[Section~VIII.3]{PartEight} fails. (Parts (i) and (ii) of that proposition remain true, and we use them.) We show in this section that a state of bounded energy does not see the wrong phase in many boxes at once. The idea is to compare the plus state with an independent copy of itself. For two equal copies the random currents give a bound by Theorem~\ref{tilt:many}, and the spectral theorem brings us back to one copy.

\subsubsection{Setting}\label{two:setting}
Lengths are in units of $R=R(\beta)$ lattice steps, $\beta>\beta_c$ is close to $\beta_c$, and $\Pp$, $\E$ belong to the plus state without a field. Constants do not depend on $\beta$. Let $\pi$ be the law of the infinite row at time $0$. By Corollary~\ref{pure:gap}, and by the symmetry of the plus state under the rotations of the lattice, in each of the three directions of the lattice, for functions $F$ and $G$ of the spins on the two sides of a slab of width $w$
\begin{equation}\label{two:slab}
 |\E[FG]-\E[F]\,\E[G]|\le e^{-\nu_0w}\|F\|_2\|G\|_2 .
\end{equation}

\emph{Patches.} Since $R\le CN(\beta)$, there is a small number $\rho_0\le\frac12$ such that $2\rho_0R\le c_1N(\beta)$, with the constant $c_1$ of Section~\ref{several:setting}, and such that the conditions on the distances in \cite[Theorem~2.5(iv)]{Ordered} are satisfied for sets in $Q_{\rho_0}(x)$ and sites at distance at least one from $x$. (In Section~\ref{sec:tilt} a patch was a site with a probability on a cube. From now on it is a set of sites.) A \emph{patch} $b$ is a nonempty set of sites in a cube $Q_\rho(x)$ with $\frac1R\le\rho\le\rho_0$. A single site is allowed. Let
\[
 \kappa_b=\one\{\sigma\text{ is constant on }b\}\big/\Pp(\sigma\text{ is constant on }b),\qquad m_b=\E[\kappa_b\sigma_b],
\]
where $\sigma_b$ is the value of the spins on $b$, if they are constant. The law with the density $\kappa_b$ with respect to $\Pp$ is the plus state on the graph in which the sites of $b$ are identified to one vertex, and $m_b$ is the mean of the spin of this vertex. Let $\eta$ be any assignment on the sites at distance at least one from $x$. Then
\begin{equation}\label{two:patch}
 \frac1C\le\E[\kappa_b\mid\eta]\le C,\qquad\big|\E[\kappa_b\sigma_b\mid\eta]\big|\le C\rho^{p/2},\qquad\frac{|\E[\kappa_b\sigma_b\mid\eta]|}{\E[\kappa_b\mid\eta]}\le C\rho^{p/2} ,
\end{equation}
with $1<p<\frac32$ as in \cite[Proposition~VIII.3.1]{PartEight}. Indeed, by \cite[Theorem~2.5(iv)]{Ordered} the logarithms of the cross ratios of $b$ and these sites are at most $C(A_R/A_{\rho R})^{1/2}$, and this is at most $C'\rho^{p/2}$ by \cite[(VIII.2.1)]{PartEight}. The first bound follows, since cross ratios bound the densities. For the other two let $\eta$ be given. By the symmetry $\Pp(b\pm\mid-\eta)=\Pp(b\mp\mid\eta)$, so the square of $\Pp(b+\mid\eta)/\Pp(b-\mid\eta)$ is the cross ratio that belongs to $b\pm$ and $\pm\eta$. The same bounds hold with a constant $c>0$ in place of the distance one, if $\rho\le\frac c2$, and then $C$ depends on $c$. For a finite set $\mathsf K$ of patches in cubes $Q_{\rho_i}(x_i)$ with mutual distances of the $x_i$ of at least $4$ let $\Pp^{\mathsf K}$ be the law with the density $\prod\kappa_{b}/\E\prod\kappa_b$. By \eqref{two:patch}, used for one patch after the other, the normalization lies between $C^{-|\mathsf K|}$ and $C^{|\mathsf K|}$, and for functions $F\ge0$ of the spins outside of the cubes $Q_1(x_i)$
\begin{equation}\label{two:density}
 C^{-|\mathsf K|}\,\E[F]\le\E^{\mathsf K}[F]\le C^{|\mathsf K|}\,\E[F] .
\end{equation}

\subsubsection{Two equal copies}
\begin{lemma}\label{two:identity}
Let $H$ be a finite graph with couplings $\ge0$ and with a ghost $g$, and let $\sigma,\tau$ be two independent samples of the spins with $\sigma_g=\tau_g=1$. Let $V$ and $Y$ be disjoint finite sets of vertices other than $g$. Then
\[
 0\le\E\Big[\prod_{y\in Y}\sigma_y\prod_{v\in V}(\sigma_v-\tau_v)\Big]\le\frac{2^{|V|}}{Z_H^2}\sum_{\partial\mathsf n_1=V\cup Y,\ \partial\mathsf n_2=\varnothing}w(\mathsf n_1)\,w(\mathsf n_2)\,\one_{\mathcal M},
\]
where $\mathcal M$ is the event that no $v\in V$ is connected to $g$ by $\mathsf n_1+\mathsf n_2$.
\end{lemma}
Here and below $w(\mathsf n)=\prod_eK_e^{\mathsf n_e}/\mathsf n_e!$ for a current $\mathsf n$ on a graph $H$ with the couplings $K_e$, and $Z_H=\sum_{\partial\mathsf n=\varnothing}w(\mathsf n)$, as in \cite[Section~2.1.2]{Huang}. So $\E\prod_{x\in X}\sigma_x=Z_H^{-1}\sum_{\partial\mathsf n=X}w(\mathsf n)$. Sets of sources are understood up to $g$: $g$ is one more source if the set is odd.
\begin{proof}
Multiply out. The term in which $\tau$ is taken at the points of $B\subset V$ is $(-1)^{|B|}Z_H^{-2}$ times the sum over $\partial\mathsf n_1=Y\cup(V\setminus B)$, $\partial\mathsf n_2=B$. By the switching rule, that is, the argument after (2.3) in \cite[Section~2.1.2]{Huang}, this is the sum over $\partial\mathsf n_1=Y\cup V$, $\partial\mathsf n_2=\varnothing$ with the condition that each component of $\mathsf n_1+\mathsf n_2$ that does not contain $g$ contains an even number of points of $B$. So for given $\mathsf n_1,\mathsf n_2$ we need the sum of $(-1)^{|B|}$ over these sets $B$. If some $v\in V$ is in the component of $g$, the sum is zero, since we may add $v$ to $B$ or take it away. Otherwise all these $B$ have an even number of elements, and there are at most $2^{|V|}$ of them.
\end{proof}

\begin{lemma}\label{two:miss}
Let $J$ be a set of vertices of $H$ that does not contain $g$, and let $Y$ be a finite set of vertices outside of $J\cup\{g\}$. Let $p_+$ and $p_-$ be the laws of the spins on $J$ for $\sigma_g=1$ and $\sigma_g=-1$, and $\operatorname{Aff}_H(J)=\sum_s(p_+(s)p_-(s))^{1/2}$. Then
\[
 \sum_{\substack{\partial\mathsf n_1=Y\text{ on }H\setminus J\\\partial\mathsf n_2=\varnothing\text{ on }H}}w(\mathsf n_1)w(\mathsf n_2)\,\one\{J\not\leftrightarrow g\}\le9^{|Y|}\,Z_{H\setminus J}\,Z_H\,\operatorname{Aff}_H(J) .
\]
Here $J\not\leftrightarrow g$ means that $J$ is not connected to $g$ by $\mathsf n_1+\mathsf n_2$.
\end{lemma}
\begin{proof}
For $Y=\varnothing$ this is contained in the proof of \cite[Lemma~14.1]{Huang}. We recall it. Let $\mathcal C$ be the component of $g$ in $\mathsf n_1+\mathsf n_2$, and $D$ the set of the other vertices, so $J\subset D$. For given $\mathcal C$ the sum over the currents on $D$ is $Z_{D\setminus J}Z_D$, where the graph $D$ has no ghost. With the weight $\Phi(\mathcal C)$ of the currents on $\mathcal C$ the Cauchy--Schwarz inequality gives
\[
 \sum_{\mathcal C}\Phi(\mathcal C)\,Z_{D\setminus J}Z_D\le\Big(\sum_{\mathcal C}\Phi(\mathcal C)Z_{D\setminus J}^2\Big)^{1/2}\Big(\sum_{\mathcal C}\Phi(\mathcal C)Z_D^2\Big)^{1/2}.
\]
The first factor is at most $Z_{H\setminus J}$. The second one is at most $Z_H\operatorname{Aff}_H(J)$ by \cite[(9.2)]{Huang}.

Now let $Y$ be arbitrary. Consider the configurations with $Y\cap\mathcal C=S$. For given $\mathcal C$ the first current on $D$ has the sources $Y\setminus S$, so the sum over the currents on $D$ is at most $Z_{D\setminus J}Z_D$. The remaining weight $\Phi_S(\mathcal C)$ is the one of the currents on $\mathcal C$ that connect all of $\mathcal C$, with the sources $S$ in $\mathsf n_1$, up to $g$, and none in $\mathsf n_2$. Let $H^S$ be the graph $H$ with one new edge of coupling one between each $y\in S$ and $g$, in addition to the edges that are there. Give $\mathsf n_1$ the value one and $\mathsf n_2$ the value zero on the new edges. This is an injective map of the currents on $\mathcal C$. It does not change the weight, $\mathsf n_1$ has no sources any more, and $\mathcal C$ is still connected. So $\Phi_S(\mathcal C)$ is at most the weight $\Phi^S(\mathcal C)$ that belongs to $\mathcal C$ in the first part of the proof for the graph $H^S$. The graph on $D$ is the same for $H$ and $H^S$, because $S\subset\mathcal C$. Hence the first part for $H^S$ shows that the sum over the configurations in question is at most
\[
 \sum_{\mathcal C}\Phi^S(\mathcal C)\,Z_{D\setminus J}Z_D\le Z_{H^S\setminus J}\,Z_{H^S}\operatorname{Aff}_{H^S}(J).
\]
The new edges multiply the weight of each assignment of the spins by at most $e^{|S|}$. So $Z_{H^S\setminus J}\le e^{|S|}Z_{H\setminus J}$, and also $Z_{H^S}\,p^S_\pm(s)\le e^{|S|}Z_H\,p_\pm(s)$ for the laws $p^S_\pm$ that belong to $H^S$, and therefore $Z_{H^S}\operatorname{Aff}_{H^S}(J)\le e^{|S|}Z_H\operatorname{Aff}_H(J)$. The sum of $e^{2|S|}$ over $S\subset Y$ is $(1+e^2)^{|Y|}\le9^{|Y|}$.
\end{proof}

\begin{proposition}\label{two:array}
There are $l_0,C,c>0$ with the following property. Let $l\ge l_0$. Let $\mathsf K$ be a finite set of patches $b_i\subset Q_{\rho_i}(x_i)$ with mutual distances of the $x_i$ of at least $l$ and
\begin{equation}\label{two:count}
 \#\{i:\ x_i\in Q_\varrho(y)\}\le C_5\,(1+\varrho/l)^{3/2}\qquad\text{for all }\varrho\text{ and }y .
\end{equation}
Let $V\subset\mathsf K$, and let $Y$ be a finite set of sites with distance at least $l$ from all $x_i$. Then for two independent samples $\sigma,\tau$ of $\Pp^{\mathsf K}$
\[
 0\le\E^{\mathsf K}\Big[\prod_{y\in Y}\sigma_y\prod_{i\in V}(\sigma_{b_i}-\tau_{b_i})\Big]\le C^{|\mathsf K|+|Y|}\prod_{i\in V}\big(\rho_i^{p/2}e^{-cl}\big).
\]
Here $l_0,C,c$ may depend on $C_5$, but not on $\mathsf K$, $V$ and $Y$. In particular the places of the points of $Y$ do not matter.
\end{proposition}
\begin{proof}
For $V=\varnothing$ there is nothing to show. It is enough to consider a large cube of the lattice with plus spins outside, that is, a graph $H$ with a ghost, in which the patches in $\mathsf K$ are identified to vertices. Let $F$ be the graph $H$ without the ghost. We expose $\mathsf n_1$ in Lemma~\ref{two:identity}. Let $J$ be the union of the components of $\mathsf n_1$ that meet $V$. On the event in the lemma $g\notin J$. Let $Y'=Y\cap J$. For given $J$ and $Y'$ the rest of $\mathsf n_1$ is a current on $H\setminus J$ with the sources $Y\setminus Y'$, and Lemma~\ref{two:miss} applies. Moreover $Z_{H\setminus J}/Z_H\le Z_{F\setminus J}/Z_F$, since $Z_H/Z_{H\setminus J}$ increases with the couplings to the ghost. Indeed, after the sum over the spins on $J$ it is the mean on $H\setminus J$ of a polynomial in the spins, whose coefficients are $\ge0$ and increase with the couplings, so this is Griffiths' inequality. So the mean in question is at most
\begin{equation}\label{two:reduced}
 2^{|V|}9^{|Y|}\sum_{Y'\subset Y}\langle\sigma_{V\cup Y'}\rangle_F\ \E_F^{V\cup Y'}\Big[\one\{Y'\subset J\}\,\operatorname{Aff}_H(J)\Big],
\end{equation}
where $\E_F^{V\cup Y'}$ is the law of a single current on $F$ with these sources, and $J$ is the union of the components that meet $V$. The graph $F$ has no ghost, so only the sets $Y'$ occur for which $|V|+|Y'|$ is even. If $Y'\subset J$, then $J$ is the union $\mathsf D$ of the components of all sources. So \eqref{two:reduced} does not become smaller if we replace $\operatorname{Aff}_H(J)$ by $\operatorname{Aff}_H(\mathsf D)$ and leave out the indicator.

Now we use Proposition~\ref{several:boxes} for the graph $F$, the sources $V\cup Y'$ and the cubes $Q_{l/3}(x_i)$, $i\in V$. These cubes are disjoint, they contain no point of $Y'$, and by \eqref{two:count} they satisfy \eqref{several:count}. The unit of length there is $r=\lfloor c_1N(\beta)\rfloor$ lattice steps, which is comparable with $R$. So $L=lR/(3r)$ is large if $l$ is large, and by the choice of $\rho_0$ all patches lie in the cubes $Q_r(x_i)$, in which the graph may be changed. The patches in $\mathsf K\setminus V$ are changes of the graph in cubes without a source. All $\beta$ close to $\beta_c$ are allowed by Corollary~\ref{pure:good-all}. The numbers $\nu_i$ there are means of the spin of $b_i$ with plus spins at distance $2r$, and $\nu_i\le C\rho_i^{p/2}$ by \eqref{two:patch}. So each term of the sum in \eqref{two:reduced} is at most $2^{|Y|}C^{|\mathsf K|}\prod_{i\in V}(C\rho_i^{p/2}e^{-cl})$. There are at most $2^{|Y|}$ terms.
\end{proof}

\subsubsection{The norm bound}
Let $T>0$ be a multiple of $\frac1R$, and let $\mathsf F$ be a bounded function of the spins at times strictly between $-T$ and $T$. We define an operator $[\mathsf F]_T$ on $L^2(\pi)$ by
\[
 \langle\varphi,[\mathsf F]_T\,\varphi'\rangle=\E\big[\overline{\varphi(\sigma_{(-T)})}\ \mathsf F\ \varphi'(\sigma_{(T)})\big],
\]
where $\sigma_{(t)}$ is the row at time $t$. For $\mathsf F=1$ it is $e^{-2TH}$, where $H=H_R$ is the generator of the Markov chain of the rows (Corollary~\ref{pure:gap}), and $\|[\mathsf F]_T\|\le\|\mathsf F\|_\infty$. If $|\E[\mathsf F\mid\sigma_{(-T)},\sigma_{(T)}]|\le M$, then $\|[\mathsf F]_T\|\le M$.

\begin{theorem}\label{two:norm}
There are $l_1,C,c>0$ with the following property. Let $m\ge1$, $l\ge l_1$ and $T\ge2l$. Let $b_s\subset Q_{\rho_s}(x_s)$, $s=1,\dots,m$, be patches. Suppose that the points $x_s$ have times in $[-T+l,T-l]$, and that their projections to the plane of the space coordinates have mutual distances of at least $lm^2$. Then for every $A\subset\{1,\dots,m\}$
\[
 \Big\|\Big[\prod_{s=1}^m\kappa_{b_s}\prod_{s\in A}(\sigma_{b_s}-m_{b_s})\Big]_T\Big\|\le C^m\prod_{s\in A}\big(\rho_s^{p/2}e^{-cl}\big).
\]
\end{theorem}
The constants do not depend on $m$. If the state $\varphi$ has energies at most $y$, then $\varphi=e^{-TH}\varphi_T$ with $\|\varphi_T\|\le e^{yT}\|\varphi\|$. So for $T$ of the order $l$ the gain $e^{-clm}$ is larger than the loss $e^{2yT}$, if $m$ is a large multiple of $y$.
\begin{proof}
We write $\kappa_s,m_s$ for $\kappa_{b_s},m_{b_s}$. For $A=\varnothing$ the claim follows from \eqref{two:patch}, since the cubes $Q_1(x_s)$ are disjoint. In the same way, for all $A$,
\begin{equation}\label{two:trivial}
 \Big\|\Big[\prod_{s=1}^m\kappa_s\prod_{s\in A}(\sigma_{b_s}-m_s)\Big]_T\Big\|\le C^m\prod_{s\in A}\rho_s^{p/2} .
\end{equation}

\emph{1. Two copies.} Let $\sigma,\tau$ be two independent samples of the plus state, and $\mathcal L=L^2(\pi)\otimes L^2(\pi)$. Let $\mathsf O$ be the operator on $\mathcal L$ that belongs in the same way to the function
\[
 \widehat{\mathsf F}(\sigma,\tau)=\prod_{s=1}^m\kappa_s(\sigma)\kappa_s(\tau)\prod_{s\in A}(\sigma_{b_s}-\tau_{b_s}) .
\]
The operator $\mathsf O^*$ belongs to the patches that are reflected in the plane of the time zero. Let $\psi$ be a linear combination of finitely many products of spins of the row, and $\Psi=\psi\otimes1$, that is, the function $\psi(\sigma)$. By the Markov property, for each integer $q\ge1$,
\[
 \big\langle\Psi,(\mathsf O\mathsf O^*)^q\,\Psi\big\rangle=\E\Big[\overline{\psi(\sigma_{(0)})}\ \prod_{j=1}^{2q}\widehat{\mathsf F}_j\ \psi(\sigma_{(4qT)})\Big],
\]
where $\widehat{\mathsf F}_j$ belongs to the patches moved by $(2j-1)T$ in time, and reflected before for even $j$. Let $\mathsf K$ be the set of these $2qm$ patches. The centres of two patches in different rows $j$ have a distance of at least $2l$, and those in the same row at least $lm^2$. We check \eqref{two:count}. A cube $Q_\varrho(y)$ meets at most $C(1+\varrho/l)$ rows. In each row it contains at most $m$ of the points, and at most $C(1+\varrho/(lm^2))^2$. For $\varrho\le lm^2$ the second number is bounded. For $\varrho=\lambda lm^2$ with $\lambda\ge1$ we have $m\le m\lambda^{1/2}=(\varrho/l)^{1/2}$. So \eqref{two:count} holds with an absolute constant $C_5$. The spins in $\psi$ are at the times $0$ and $4qT$, at distance at least $l$ from all these centres. So Proposition~\ref{two:array} applies to each term, and the factors $\kappa$ cost at most $C^{|\mathsf K|}$. We get
\[
 0\le\big\langle\Psi,(\mathsf O\mathsf O^*)^q\,\Psi\big\rangle\le C_\psi\,\mathsf Q^{2q},\qquad\mathsf Q=C^m\prod_{s\in A}\big(\rho_s^{p/2}e^{-cl}\big),
\]
where $C_\psi$ does not depend on $q$. Indeed the number of the points in $Y$ is bounded, and their places do not matter in Proposition~\ref{two:array}.

\emph{2. The spectral theorem.} Let $\mu$ be the spectral measure of the bounded self-adjoint operator $\mathsf O\mathsf O^*\ge0$ in the vector $\Psi$. Then $\int\lambda^q\,d\mu(\lambda)\le C_\psi\mathsf Q^{2q}$ for all $q$. So $\mu$ has its support in $[0,\mathsf Q^2]$, and
\[
 \|\mathsf O^*(\psi\otimes1)\|^2=\int\lambda\,d\mu(\lambda)\le\mathsf Q^2\,\|\psi\|^2 .
\]
The constant $C_\psi$ has disappeared. The functions $\psi$ are dense in $L^2(\pi)$, and $\mathsf O^*$ is bounded. So this holds for all $\psi\in L^2(\pi)$. Therefore $|\langle\varphi\otimes1,\mathsf O(\varphi'\otimes1)\rangle|\le\mathsf Q\,\|\varphi\|\,\|\varphi'\|$ for all $\varphi,\varphi'\in L^2(\pi)$. In this scalar product we may take the mean over $\tau$. So we have shown
\begin{equation}\label{two:mean}
 \|[\overline{\mathsf F}]_T\|\le\mathsf Q,\qquad\overline{\mathsf F}(\sigma)=\prod_{s=1}^m\kappa_s(\sigma)\ \E_\tau\Big[\prod_{s=1}^m\kappa_s(\tau)\prod_{s\in A}(\sigma_{b_s}-\tau_{b_s})\Big].
\end{equation}

\emph{3. One copy.} We write $\sigma_{b_s}-\tau_{b_s}=(\sigma_{b_s}-m_s)-(\tau_{b_s}-m_s)$ and multiply out:
\[
 \overline{\mathsf F}=\sum_{B\subset A}(-1)^{|B|}\,\mathsf y_B\,\mathsf F_{A\setminus B},\qquad\mathsf y_B=\E\Big[\prod_{s=1}^m\kappa_s\prod_{s\in B}(\sigma_{b_s}-m_s)\Big],\qquad\mathsf F_{A}=\prod_{s=1}^m\kappa_s\prod_{s\in A}(\sigma_{b_s}-m_s).
\]
We claim that
\begin{equation}\label{two:factor}
 |\mathsf y_\varnothing-1|\le C^me^{-clm},\qquad|\mathsf y_B|\le C^me^{-clm}\prod_{s\in B}\rho_s^{p/2}\quad(B\ne\varnothing),\qquad\text{if }m\ge2,
\end{equation}
and for $m=1$ these numbers are zero. Let $g_s$ be $\kappa_s$ for $s\notin B$ and $\kappa_s(\sigma_{b_s}-m_s)$ for $s\in B$. Then $\E[g_s]=1$ in the first and $\E[g_s]=0$ in the second case, by the definition of $m_s$. So for $m=1$ there is nothing to show. Given the spins outside of the cubes $Q_1(x_s)$ the functions $g_s$ are independent. So we may replace each $g_s$ by its conditional mean, which is bounded by $C$ or by $C\rho_s^{p/2}$ and depends only on spins next to $Q_1(x_s)$. Let $m\ge2$. Among the projections of the points $x_s$ to the plane of the space coordinates two have a distance of at least $lm^2$. So in one of the two directions the coordinates of the $m$ points extend over a length of at least $lm^2$, and two consecutive ones have a gap of at least $lm$. By \eqref{two:slab} for a slab of width $lm-4$ in this gap the mean of the product of all $g_s$ is the product of the two means that belong to the two sides, up to $e^{-\nu_0(lm-4)}$ times the product of the bounds. A part of the points with $k\ge2$ elements has a gap of at least $lm^2/k\ge lm$ too. After at most $m-1$ steps only the means of the single $g_s$ are left. This proves \eqref{two:factor}.

By \eqref{two:mean}, \eqref{two:trivial} and \eqref{two:factor}
\[
 \|[\mathsf F_A]_T\|\le\|[\overline{\mathsf F}]_T\|+\sum_{B\subset A}|\mathsf y_B-\one\{B=\varnothing\}|\,\|[\mathsf F_{A\setminus B}]_T\|\le\mathsf Q+2^mC^{2m}e^{-clm}\prod_{s\in A}\rho_s^{p/2}.
\]
Since $e^{-clm}\le\prod_{s\in A}e^{-cl}$, this is the claim, with other constants.
\end{proof}

\subsubsection{Boundary values in many boxes}
Let $l\ge l_1$. We consider boxes $Q_{l/2}(x_s)$, $s=1,\dots,m$, for which the projections of the $x_s$ to the plane of the space coordinates have mutual distances of at least $2lm^2$. Let $\zeta_s$ be the spins on $\partial Q_{l/2}(x_s)$. For a patch $b$ in a cube $Q_\rho(x)$ with $|x-x_s|\le\frac l8$ let
\[
 \bar m_b(\zeta_s)=\E[\kappa_b\sigma_b\mid\zeta_s]\big/\E[\kappa_b\mid\zeta_s]
\]
be the mean of the spin of the vertex $b$ in the box with the boundary values $\zeta_s$, and $\bar m_b(+)$ the one for plus spins. By stochastic monotonicity in the boundary values $\bar m_b(\zeta_s)\le\bar m_b(+)$, and by \eqref{two:patch} the difference is at most $C\rho^{p/2}$.
\begin{lemma}\label{two:plus}
$0\le\bar m_b(+)-m_b\le C\rho^{p/2}e^{-cl}$.
\end{lemma}
\begin{proof}
The first inequality holds since plus boundary values raise the mean. For the second one we go through step 2 of the proof of Theorem~\ref{pure:limit}. Let $\Sigma$ be the set of the sites whose distance from $x_s$ is between $\frac l4$ and $\frac{3l}8$, and consider the plus state in which $b$ is one vertex, with an additional field $1/S$ on $\Sigma$. By the inequality of Griffiths, Hurst and Sherman \cite{GHS} the field raises the mean of $\sigma_b$ by at most
\[
 S^{-1}\sum_{y\in\Sigma}\big(\E[\kappa_b\sigma_b\sigma_y]-m_b\,\E[\kappa_b\sigma_y]\big)=S^{-1}\sum_{y\in\Sigma}\E\big[\kappa_b(\sigma_b-m_b)\,\sigma_y\big].
\]
The mean of $\kappa_b(\sigma_b-m_b)$ is zero. We replace this function and $\sigma_y$ by their conditional means given the spins at distance at least one from $x$ and from $y$, which are at most $C\rho^{p/2}$ and $CA_R^{1/2}$ in absolute value. In one of the three directions there is a slab of width at least $\frac l8-3$ between the two cubes. So by \eqref{two:slab} each term is at most $C\rho^{p/2}A_R^{1/2}e^{-cl}$. As $\Sigma$ has at most $CR^3l^3$ sites and $S\ge cR^3A_R^{1/2}$, the sum is at most $C\rho^{p/2}e^{-c'l}$. If in addition the spins on $\partial Q_{l/2}(x_s)$ are plus, then the law of the spins on a surface in the middle of $\Sigma$ changes by at most $Cl^2e^{-cl}$ in total variation. Indeed this holds for any two assignments of the spins outside of $\Sigma$, on both sides, by Proposition~\ref{ring3:weak} and Lemma~VIII.3.2(iv), since the field is present in the whole shell. Given the spins on this surface, the mean of the spin of the vertex $b$ is at most $C\rho^{p/2}$ in absolute value, by the third bound in \eqref{two:patch}. So it changes by at most $C\rho^{p/2}l^2e^{-cl}$. The field raises the mean also for plus spins on $\partial Q_{l/2}(x_s)$. This proves the lemma.
\end{proof}

In each box we take finitely many patches $b_{s,j}\subset Q_{\rho_{s,j}}(x_{s,j})$ with $|x_{s,j}-x_s|\le\frac l8$, and weights $w_{s,j}\ge0$. Put
\[
 \delta_s=\sum_jw_{s,j}\big(\bar m_{b_{s,j}}(+)-\bar m_{b_{s,j}}(\zeta_s)\big)\ge0,\qquad\omega_s=\sum_jw_{s,j}\,\rho_{s,j}^{p/2} .
\]
So $\delta_s\le C\omega_s$. If the patches are those near a pinned row, as in \cite[Section~VIII.3]{PartEight}, then $w_{s,j}=\rho_{s,j}^{p/2}$, there are at most $C/\rho$ patches of the size $\rho$, and $\omega_s\le C$ since $p>1$. (Patches of a size between $\rho_0$ and $\frac12$ are divided into a bounded number of smaller ones.)
\begin{corollary}\label{two:use}
Let $T\ge2l$, and let the times of the $x_s$ lie in $[-T+\frac{9l}8,T-\frac{9l}8]$. Then for all $\varphi,\varphi'\in L^2(\pi)$
\[
 \E\Big[|\varphi(\sigma_{(-T)})|\ \prod_{s=1}^m\delta_s\ |\varphi'(\sigma_{(T)})|\Big]\le\|\varphi\|\,\|\varphi'\|\prod_{s=1}^m\big(C\omega_se^{-cl}\big).
\]
\end{corollary}
\begin{proof}
Both sides are multilinear in the weights. So it is enough to consider one patch $b_s\subset Q_{\rho_s}(x'_s)$ with the weight one in each box. The boxes are disjoint and do not meet the rows at the times $\pm T$. Given all spins outside of their interiors, the spins in different boxes are independent, and
\[
 \E[\kappa_{b_s}(\bar m_{b_s}(+)-\sigma_{b_s})\mid\zeta_s]=\E[\kappa_{b_s}\mid\zeta_s]\,\big(\bar m_{b_s}(+)-\bar m_{b_s}(\zeta_s)\big)\ge\tfrac1C\,\delta_s .
\]
So the left side is at most
\[
 C^m\,\E\Big[|\varphi(\sigma_{(-T)})|\prod_{s=1}^m\kappa_{b_s}\big(\bar m_{b_s}(+)-\sigma_{b_s}\big)\,|\varphi'(\sigma_{(T)})|\Big].
\]
Write $\bar m_{b_s}(+)-\sigma_{b_s}=(\bar m_{b_s}(+)-m_{b_s})-(\sigma_{b_s}-m_{b_s})$ and multiply out. Use Lemma~\ref{two:plus} for the first numbers, and Theorem~\ref{two:norm} for each set $A$ of the other ones. The projections of the points $x'_s$ have mutual distances of at least $lm^2$. There are $2^m$ terms.
\end{proof}

\begin{corollary}[Boxes at any heights]\label{two:heights}
Let $T\ge4l$, and let the times of the $x_s$ be arbitrary. Let $\delta_{s,j}$ belong to the box $s$ after a translation by $2Tj$ in time. Then
\[
 \limsup_{k\to\infty}\Big(\E\prod_{j=1}^k\prod_{s=1}^m\delta_{s,j}\Big)^{1/k}\le\prod_{s=1}^m\big(C\omega_s\,e^{-cl}\big).
\]
\end{corollary}
\begin{proof}
Write the time of $x_s$ as $t_s+2Ta_s$ with $t_s\in[-\frac T2,\frac{3T}2)$ and an integer $a_s$. So the boxes in the column $s$ have the times $t_s+2Ti$ with $a_s<i\le a_s+k$. The integers $i$ that occur in all columns form an interval of $k-a$ elements, where $a$ does not depend on $k$. We bound the factors that belong to other $i$ by $C\omega_s$. Their number does not depend on $k$. So for the upper limit we may assume that all $a_s$ are zero, that is, that the times of the $x_s$ are in $[-\frac T2,\frac{3T}2)$. Let $A_1$ be the set of the $s$ for which the time is in $[-\frac T2,\frac T2)$, and $A_2$ the set of the other ones. Since $\delta_{s,j}^2\le C\omega_s\delta_{s,j}$, the Cauchy--Schwarz inequality gives
\[
 \E\prod_{j,s}\delta_{s,j}\le\Big(\prod_{s}C\omega_s\Big)^{k/2}\Big(\E\prod_{j}\prod_{s\in A_1}\delta_{s,j}\Big)^{1/2}\Big(\E\prod_j\prod_{s\in A_2}\delta_{s,j}\Big)^{1/2}.
\]
In the first mean the boxes lie in the slabs between the times $(2j\pm1)T$, and in the second one in those between $2jT$ and $(2j+2)T$. So by Corollary~\ref{two:use} and the Markov property the two means are at most $\prod_{s\in A_i}(C\omega_se^{-cl})^k$. This proves the claim, with half of the rate.
\end{proof}

\subsection{Proof of Theorem~\ref{rare:main} and several copies}\label{app:rare-proof}
We work in the setting of Appendix~\ref{two:setting}, with lengths in units of $R=R(\beta)$ lattice steps.

\subsubsection{The influence of the outside on one tile}
We cut the space into cubes of side one, the \emph{tiles}. A tile lies in a cube $Q_1(x)$, where $x$ is its centre. Let $x$ be the centre of a tile, $l\ge20$, $Q=Q_l(x)$, and let $N'$ be a set of pinned sites in the interior of $Q$ that lies in at most six planes, each of them orthogonal to one of the coordinate axes, and at most two for each axis. We choose the first one of the numbers $\varrho=2,\frac52,\dots,5$ for which these planes have distance at least $\frac15$ from the faces of the cube $Q_\varrho(x)$ that are parallel to them. There is one, since each plane excludes at most one of the seven numbers. Let $\mathsf T=\partial Q_\varrho(x)$. So the planes meet this surface only in faces that are orthogonal to them. As in step~1 of the proof of \cite[Lemma~VIII.3.4]{PartEight} the sites in $\mathsf T\setminus N'$ are covered by sets $b_1,b_2,\dots$ in cubes of radii $\rho_j\le\rho_0$, such that $b_j$ has distance at least $\frac{\rho_j}2$ from $N'$ and from $\partial Q$, and for each $i$ there are at most $C2^i$ sets with $2^{-i-1}<\rho_j\le2^{-i}$. Indeed the sites of $\mathsf T$ at a distance between $\rho$ and $2\rho$ from the planes lie in a bounded number of strips of width $\rho$, and the sites in the planes and next to them, at most $CR$ in number, are taken one by one. (Larger sets are divided into a bounded number of smaller ones.) With the notation of Section~\ref{two:setting} let
\[
 \bar m_j(n,\zeta)=\frac{\E[\kappa_{b_j}\sigma_{b_j}\mid n,\zeta]}{\E[\kappa_{b_j}\mid n,\zeta]}
\]
for assignments $n$ on $N'$ and $\zeta$ on $\partial Q$. This is the mean of the spin of $b_j$, if $b_j$ is one vertex. It increases with $n$ and $\zeta$. We write $+$ for the assignment $\zeta=+$ on $\partial Q$, and we leave out $n$ if there are no pins. By \cite[Proposition~VIII.3.1(i)]{PartEight}, whose proof needs no field, and since $|m_{b_j}|\le\frac12$ by \eqref{two:patch}, if $\rho_0$ is small,
\begin{equation}\label{rare:const}
 e^{-C_0}\le\frac{\Pp(b_j\pm\mid n,\zeta)}{\Pp(b_j\pm)}\le e^{C_0},\qquad e^{-C_0}\le\E[\kappa_{b_j}\mid n,\zeta]\le e^{C_0},\qquad|\bar m_j(n,\zeta)|\le1-c .
\end{equation}
We put with a constant $C_6$
\begin{gather*}
 \phi_x(n,\zeta)=C_6\sum_j\rho_j^{p/2}\big(\bar m_j(n,+)-\bar m_j(n,\zeta)\big)\ge0,\qquad\psi_x=\min\big(1,\phi_x^{1/2}\big),\\
 \delta_x(\zeta)=\sum_j\rho_j^{p/2}\big(\bar m_j(+)-\bar m_j(\zeta)\big)\ge0 .
\end{gather*}
All of these are bounded and \emph{decreasing} functions of $\zeta$. There are no pins in $\delta_x$. Both $\phi_x$ and $\delta_x$ depend on the set $N'$ through the cover.

\begin{lemma}\label{rare:shell}
If $C_6$ is large, then for all $n$ and $\zeta$ the two laws of the spins on $\mathsf T$, given $n,\zeta$ and given $n$ and $+$ on $\partial Q$, have a distance of at most $\psi_x(n,\zeta)$ in total variation.
\end{lemma}
\begin{proof}
We use \cite[Lemma~VIII.3.2]{PartEight} for $V=\partial Q$ and $\eta=\zeta$. The increments of the martingale $M_j=\mathbf E[v\mid\sigma_{b_1},\dots,\sigma_{b_j}]$ are at most $\operatorname{osc}_j\le C\rho_j^{p/2}$, by \cite[Proposition~VIII.3.1(ii)]{PartEight}. So the square of the distance is at most $\sum_j\mathbf E[(M_j-M_{j-1})^2]\le C\sum_j\rho_j^{p/2}\,\mathbf E[\operatorname{osc}_j]$. By the pin inequality \cite[(VIII.3.2)]{PartEight} $\mathbf E[\operatorname{osc}_j]\le\mathbf E[v\mid b_j+]-\mathbf E[v\mid b_j-]$. Since $\tanh$ has the Lipschitz constant one, this is at most half of the logarithm of
\[
 \frac{\Pp(b_j+\mid n,+)\,\Pp(b_j-\mid n,\zeta)}{\Pp(b_j-\mid n,+)\,\Pp(b_j+\mid n,\zeta)},
\]
that is, $\operatorname{artanh}\bar m_j(n,+)-\operatorname{artanh}\bar m_j(n,\zeta)$. By \eqref{rare:const} this is at most $C(\bar m_j(n,+)-\bar m_j(n,\zeta))$.
\end{proof}

\begin{lemma}[The mean over the pins]\label{rare:mean}
Let $x_1,\dots,x_m$ be centres of tiles for which the boxes $Q_{l+1}(x_i)$ are disjoint, and let $N'_i$ be sets of pins in the boxes $Q_l(x_i)$ as above. Then, given all spins outside of the union of the boxes $Q_l(x_i)$,
\[
 \E\Big[\prod_{i=1}^m\phi_{x_i}\big(\sigma_{N'_i},\sigma_{\partial Q_l(x_i)}\big)\ \Big|\ \text{the spins outside}\Big]\le\prod_{i=1}^mC\,\delta_{x_i}\big(\sigma_{\partial Q_l(x_i)}\big).
\]
\end{lemma}
\begin{proof}
No site of one box $Q_l(x_i)$ has a neighbor in another one. So, given the spins outside, the spins in different boxes are independent, and we may assume $m=1$. Consider one term of $\phi_x$. By \eqref{rare:const} the law of $\sigma_{N'}$ given $\zeta$ has a density of at most $e^{2C_0}$ with respect to the law with the weight $\kappa_{b_j}$ given $\zeta$. The function $\bar m_j(n,+)-\bar m_j(n,\zeta)$ is $\ge0$. So we may take its mean for the law with this weight, in which $b_j$ is one vertex. There the mean of $\bar m_j(\sigma_{N'},\zeta)$ is $\bar m_j(\zeta)$. The function $\bar m_j(\,\cdot\,,+)$ is increasing, so its mean given $\zeta$ is at most the one given $+$ on $\partial Q$, and this is $\bar m_j(+)$.
\end{proof}

\subsubsection{The wrong phase in several boxes}
\begin{lemma}\label{rare:wrong}
There are $C,c>0$ and $l_2$ such that the following holds for $l\ge l_2$, $m\ge1$ and $T\ge8l$. Let $x_1,\dots,x_m$ be centres of tiles with times $\ge0$, such that their projections to the plane of the space coordinates have mutual distances of at least $4lm^2$. Then for all $v\in L^2(\pi)$
\[
 \E\Big[\prod_{i=1}^m\delta_{x_i}\big(\sigma_{\partial Q_l(x_i)}\big)\ |(e^{-TH}v)(\sigma_{(-T)})|^2\Big]\le(Ce^{-cl})^m\,\|v\|^2 .
\]
\end{lemma}
\begin{proof}
Let $g$ be the product of the $\delta_{x_i}$. It is a bounded decreasing function $\ge0$ of the spins. Let $\mathsf p(\sigma_{(-T)})=\E[g\mid\sigma_{(-T)}]$, a function of a row. The left side is $\|\mathsf p^{1/2}e^{-TH}v\|^2\le\|\mathsf O\|\,\|v\|^2$ with $\mathsf O=e^{-TH}\,\mathsf p\,e^{-TH}$. Let $\psi$ be a bounded function of the row. By the Markov property
\[
 \langle\psi,\mathsf O^k\psi\rangle\le\|\psi\|_\infty^2\ \E\Big[\prod_{j=1}^k\mathsf p\big(\sigma_{(2jT)}\big)\Big].
\]
Here $\mathsf p(\sigma_{(2jT)})=\E[g_j\mid\sigma_{(2jT)}]$, where $g_j$ is the translate of $g$ by $(2j+1)T$ in time. If $g',G\ge0$ are decreasing functions of the spins, and $X$ is a set of sites, then by association given $\sigma_X$
\begin{equation}\label{rare:nested}
 \E\big[\E[g'\mid\sigma_X]\,G\big]=\E\big[\E[g'\mid\sigma_X]\,\E[G\mid\sigma_X]\big]\le\E\big[\E[g'G\mid\sigma_X]\big]=\E[g'G] .
\end{equation}
Conditional means of decreasing functions are decreasing again. So we may use this for one row after the other, and the mean above is at most $\E\prod_jg_j$. By Corollary~\ref{two:heights}, with $2l$ in place of $l$, the upper limit of the $k$th root of $\E\prod_{j\le k}g_j$ is at most $(Ce^{-cl})^m$, since $\sum_j\rho_j^{p}\le C\sum_i2^i2^{-ip}\le C$. So the spectral measure of $\mathsf O$ in the vector $\psi$ has its support in $[0,(Ce^{-cl})^m]$. The bounded functions are dense.
\end{proof}

\subsubsection{Proof of Theorem~\ref{rare:main}}
Let $\mathsf w=e^{-TH}v$. If $F$ is a function of the spins in a slab, let $N$ be the set of the sites of the slab that have a neighbor outside of it. Given $\sigma_N$, the other spins in the slab and the spins outside of it are independent. So we may replace $F$ by $\E[F\mid\sigma_N]$. This changes neither $\E[F]$ nor the left side of \eqref{rare:bound}. The set $N$ lies in six planes, and in the other case of the theorem let $N$ be the set of the given sites in the two rows. Let $x_1,\dots,x_K$ be the centres of the tiles that meet $N$, in any order. There are $K\le Cr^2l$ of them, since the height is at most $l$. (The factor $l$ is harmless, because $l\ge C\log r$ with a large $C$, and $r\ge2$.) Let $n_k$ be the spins on the part of $N$ in the $k$th tile, and $\mathcal F_k$ the $\sigma$-field of $n_1,\dots,n_{k-1}$. Let
\[
 V=\bigcup_kQ_{2l}(x_k).
\]
The row at time $-T$ does not meet $V$. Let $\zeta$ stand for all spins outside of $V$, and let $\Pp_\zeta$ and $\Pp_+$ be the laws of the spins in $V$ given $\zeta$, and given plus spins on $\partial V$. For the box $Q_l(x_k)$ and the pins $N'_k$, that is, the sites of $n_1,\dots,n_{k-1}$ in the interior of this box, we write $\phi_k,\psi_k,\delta_k$. We regard them as functions of the spins, with $\zeta=\sigma_{\partial Q_l(x_k)}$. (Some of the sites of $\partial Q_l(x_k)$ may belong to $N$.) We shall use
\begin{equation}\label{rare:tile}
 \big\|\Pp_\zeta(n_k\in\cdot\mid\mathcal F_k)-\Pp_+(n_k\in\cdot\mid\mathcal F_k)\big\|\le2\,\E_\zeta[\psi_k\mid\mathcal F_k].
\end{equation}
Indeed, given $n_1,\dots,n_{k-1}$ and the spins on the surface $\mathsf T$ for the centre $x_k$, the law of $n_k$ is the same for $\Pp_\zeta$ and $\Pp_+$. So it is enough to bound the distance of the two laws of $\sigma_{\mathsf T}$. By the Markov property both of them are averages, over $\sigma_{\partial Q_l(x_k)}$, of the laws in Lemma~\ref{rare:shell} for the given pins in the box. We compare each of them with the law for plus spins on the whole of $\partial Q_l(x_k)$. So the distance is at most $\E_\zeta[\psi_k\mid\mathcal F_k]+\E_+[\psi_k\mid\mathcal F_k]$. Given $\mathcal F_k$ the function $\psi_k$ is decreasing, and $\Pp_+$ dominates $\Pp_\zeta$ stochastically. So the second term is at most the first one.

\emph{1. The law with plus spins around $N$ is dominated by the vacuum.} We claim that
\begin{equation}\label{rare:plus}
 \Pp_+(\sigma_N=n)\le2\,\Pp(\sigma_N=n)\qquad\text{for \emph{all} }n .
\end{equation}
By Bayes' rule the quotient of the two sides without the factor $2$ is $\Pp(\partial V+\mid n)/\Pp(\partial V+)$. This increases with $n$. So it is enough to consider $n=+$ on $N$, where it is the product over $k$ of
\[
 \mathsf q_k=\Pp_+(n_k=+\mid n_1=\dots=n_{k-1}=+)\big/\Pp(n_k=+\mid n_1=\dots=n_{k-1}=+).
\]
Let $\mathsf f(\xi)$ be the probability of $n_k=+$ given $n_1=\dots=n_{k-1}=+$ and $\sigma_{\mathsf T}=\xi$. By \cite[Proposition~VIII.3.1(i)]{PartEight} $\mathsf f$ is at most $e^{C_0}$ times the denominator. So $\mathsf q_k-1$ is at most $e^{C_0}$ times the distance of the laws of $\sigma_{\mathsf T}$ for the numerator and the denominator, and as above this is at most $2\,\E[\psi_k\mid n_1=\dots=n_{k-1}=+]$. Here $\E$ is the vacuum, which is dominated by $\Pp_+$. By Jensen's inequality it is enough to bound the mean of $\phi_k$. Let $N^k$ be the set of all sites of $n_1,\dots,n_{k-1}$, so $N'_k\subset N^k$. As in the proof of Lemma~\ref{rare:mean} we may put the weight $\kappa_{b_j}$ into the law, given $\sigma_{N^k}=+$. So the mean of $\phi_k$ is at most
\[
 C\sum_j\rho_j^{p/2}\Big(\bar m_j(N'_k+,\partial Q_l(x_k)+)-m_j(N^k+)\Big),
\]
where $m_j(N^k+)$ is the mean of the spin of $b_j$ in the plus state in which $b_j$ is one vertex, given plus spins on $N^k$. By Griffiths' inequality $m_j(N^k+)\ge m_j(N'_k+)$. Now both terms, for the pins $N_k'+$, are means in a ferromagnetic system with fields $\ge0$: the plus state is the limit of finite systems with plus spins at the boundary, and plus spins are the limit of large positive fields. By the inequality of Griffiths, Hurst and Sherman \cite{GHS} the derivative of a mean with respect to a field $\ge0$ on $\partial Q_l(x_k)$ decreases, if a field $\ge0$ is added on $N'_k$. So the difference of the two means \emph{decreases}, if the pins are added:
\[
 \bar m_j(N'_k+,\partial Q_l(x_k)+)-m_j(N'_k+)\le\bar m_j(+)-m_{b_j}\le C\rho_j^{p/2}e^{-cl} .
\]
The last bound is Lemma~\ref{two:plus}, with $2l$ in place of $l$. So $\mathsf q_k\le1+Ce^{-cl/2}$, and the product of the $K$ numbers $\mathsf q_k$ is at most $2$, if $l\ge C\log r$ with a large $C$.

\emph{2. The density along the tiles.} Fix $\zeta$, and let $\mathsf D(n)=\Pp_\zeta(\sigma_N=n)/\Pp_+(\sigma_N=n)=\prod_k\mathsf D_k$ with
\[
 \mathsf D_k=\frac{\Pp_\zeta(n_k\mid n_1,\dots,n_{k-1})}{\Pp_+(n_k\mid n_1,\dots,n_{k-1})} .
\]
By \cite[Proposition~VIII.3.1(i)]{PartEight} $\mathsf D_k\le e^{2C_0}$. So with \eqref{rare:tile}
\[
 \E_\zeta[\mathsf D_k\mid\mathcal F_k]\le1+\E_\zeta[(\mathsf D_k-1)_+\mid\mathcal F_k]\le1+e^{2C_0}\sum_{n_k}\big(\Pp_\zeta(n_k\mid\mathcal F_k)-\Pp_+(n_k\mid\mathcal F_k)\big)_+\le1+C_7\,\E_\zeta[\psi_k\mid\mathcal F_k] .
\]
So the products of $\mathsf D_k/(1+C_7\E_\zeta[\psi_k\mid\mathcal F_k])$ form a supermartingale under $\Pp_\zeta$ that begins with one, and by Markov's inequality
\begin{equation}\label{rare:super}
 \Pp_\zeta\Big(\log\mathsf D>lM+C_7\sum_{k=1}^K\E_\zeta[\psi_k\mid\mathcal F_k]\Big)\le e^{-lM} .
\end{equation}

\emph{3. The sum of the conditional influences.} The $\sigma$-fields $\mathcal F_k$ increase with $k$, and all conditional means in \eqref{rare:super} belong to the same law $\Pp_\zeta$. So we may use the dual form of Doob's inequality: for random variables $X_1,\dots,X_K\ge0$ and every $q\ge1$
\begin{equation}\label{rare:doob}
 \Big\|\sum_k\E_\zeta[X_k\mid\mathcal F_k]\Big\|_q\le q\,\Big\|\sum_kX_k\Big\|_q .
\end{equation}
(The $X_k$ need not be adapted. For the proof let $q>1$ and take the mean of the left sum times $Y\ge0$ with $\|Y\|_{q'}=1$. This is $\sum_k\E_\zeta[X_k\,\E_\zeta[Y\mid\mathcal F_k]]\le\E_\zeta[\sum_kX_k\,\max_k\E_\zeta[Y\mid\mathcal F_k]]$. By Doob's inequality the maximum has at most the norm $q'/(q'-1)=q$ in $L^{q'}$.)

Let $\theta=e^{-c_3l}$, where $c_3$ is a quarter of the constant $c$ in Lemma~\ref{rare:wrong}. We say that $k$ is \emph{weak}, if $\psi_k>\theta$. This is an event for the spins in $V$. Let $\mathsf Z$ be the largest number of weak $k$ for which the projections of the $x_k$ to the plane of the space coordinates have mutual distances of at least $4lM^2$. If $\mathsf Z<M$, then the projections of all weak centres have distance less than $4lM^2$ from fewer than $M$ of them. So their number is at most $\mathsf X=C\,l^2M^5$. (Of the tiles at the sides of a slab at most $C\,lM^2\cdot l$ have a projection at such a distance from a given point, since its height is at most $l$.) Therefore
\[
 \sum_k\E_\zeta[\psi_k\mid\mathcal F_k]\le K\theta+\mathsf Y+K\max_k\Pp_\zeta(\mathsf Z\ge M\mid\mathcal F_k),\qquad\mathsf Y=\sum_k\E_\zeta\big[\one\{\psi_k>\theta,\ \mathsf Z<M\}\mid\mathcal F_k\big].
\]
The first term is at most one for $l\ge C\log r$. By \eqref{rare:doob} the $q$th moment of $\mathsf Y$ is at most $(q\mathsf X)^q$. With $q=lM$ we get $\Pp_\zeta(\mathsf Y>e\,lM\,\mathsf X)\le e^{-lM}$. By Doob's maximal inequality the last term is larger than one with a probability of at most $K\,\Pp_\zeta(\mathsf Z\ge M)$. So with \eqref{rare:super} there is a number $\mathsf a\le C\,l^3M^6$ with
\begin{equation}\label{rare:density}
 \Pp_\zeta(\mathsf D>e^{\mathsf a})\le2e^{-lM}+K\,\Pp_\zeta(\mathsf Z\ge M).
\end{equation}

\emph{4. Weak tiles in many places.} If $\mathsf Z\ge M$, there is a set $\mathsf S$ of $M$ weak indices with these distances. For weak $k$ we have $1\le\theta^{-2}\phi_k$. The boxes $Q_{l+1}(x_k)$, $k\in\mathsf S$, are disjoint and do not meet the row at time $-T$. So by Lemmas~\ref{rare:mean} and~\ref{rare:wrong}
\[
 \E\big[\Pp_\zeta(\mathsf Z\ge M)\,|\mathsf w(\sigma_{(-T)})|^2\big]\le\sum_{\mathsf S}\theta^{-2M}\,\E\Big[\prod_{k\in\mathsf S}C\delta_k\ |\mathsf w(\sigma_{(-T)})|^2\Big]\le\big(K\,C\,e^{2c_3l}\,e^{-4c_3l}\big)^M\|v\|^2 ,
\]
and this is at most $e^{-c_3lM}\|v\|^2$ for $l\ge C\log r$.

\emph{5. The end.} Since $F$ is a function of $\sigma_N$ with $0\le F\le1$, we have by \eqref{rare:plus}
\[
 \E_\zeta[F]\le e^{\mathsf a}\,\E_+[F]+\Pp_\zeta(\mathsf D>e^{\mathsf a})\le2e^{\mathsf a}\,\E[F]+\Pp_\zeta(\mathsf D>e^{\mathsf a}) .
\]
The row at time $-T$ is a function of $\zeta$. So we may multiply by $|\mathsf w(\sigma_{(-T)})|^2$ and take the mean. By \eqref{rare:density}, step~4 and $\|\mathsf w\|\le\|v\|$ this gives \eqref{rare:bound}, since $K\le Cr^2l\le e^{c_3l/2}$.\qed

\subsubsection{Several copies}
For $k$ independent copies let $F$ be a function of the spins in $k$ slabs, one in each copy, and $v\in L^2(\pi)^{\otimes k}$. We show \eqref{rare:bound} with $H_1+\dots+H_k$ in place of $H$ for $l\ge C\log(kr)$, with constants that do not depend on $k$. Then (iv) follows in the same way as (i) to (iii). Let $N=N_1\cup\dots\cup N_k$, with one set in each copy. The tiles of all copies are put into one order, so $K\le Ckr^2l$, and $\Pp_\zeta$ and $\Pp_+$ are product laws. All bounds that concern one tile, in particular \eqref{rare:const} and \eqref{rare:tile}, do not change, and neither does step~2. There are three changes.

In step~1 the quotient of the two laws is again largest for $n=+$, and there it is the product of the $K$ numbers $\mathsf q_k\le1+Ce^{-cl/2}$ of all copies together. So it is at most $2$ and not only at most $2^k$.

In step~3 let $\mathsf Z_i$ be the number $\mathsf Z$ for the tiles in the $i$th copy, and $\mathsf Z=\mathsf Z_1+\dots+\mathsf Z_k$. The number of the weak tiles in the $i$th copy is at most $C\,l^2M^4\,\mathsf Z_i$, by the same argument. So for $\mathsf Z<M$ there are at most $\mathsf X=C\,l^2M^5$ weak tiles in all copies together, and \eqref{rare:density} follows with the same $\mathsf a$.

In step~4 there are now, for $\mathsf Z\ge M$, sets $\mathsf S_i$ of $m_i$ weak tiles in the $i$th copy whose projections have mutual distances of at least $4lM^2$, with $m_1+\dots+m_k=M$. There are at most $K^M$ choices of these sets. Let $\mathsf p_i$ be the conditional mean of the product of the $\delta_x$, $x\in\mathsf S_i$, given the row $\sigma^i_{(-T)}$. The copies are independent, so the mean in question is
\[
 \Big\langle v,\ \bigotimes_{i=1}^k\big(e^{-TH_i}\,\mathsf p_i\,e^{-TH_i}\big)\,v\Big\rangle\le\prod_{i=1}^k(Ce^{-cl})^{m_i}\,\|v\|^2=(Ce^{-cl})^M\|v\|^2 .
\]
Here we used that the norm of a tensor product is the product of the norms, and the bound of $\|\mathsf O\|$ in the proof of Lemma~\ref{rare:wrong} for the copies with $m_i\ge1$. For $m_i=0$ the factor has norm one. The rest of the proof does not change.

\section{Cluster locality, few balls, and finite readings}\label{app:clusters}
\noindent\emph{Conventions:} Lengths are in units of $R=R(\beta)$ lattice steps, times are multiples of $1/R$, $H=H_R$ is the row generator, and $p=p_-$ (see Table~\ref{tab:notation}).

\subsection{Clusters on the lattice row, without a field}\label{sec:clu0}
In this section we derive for the pure phase what \cite[Section~VIII.6]{PartEight} contains for the theories with a field. Two regions of the row at a large distance are almost independent, also if other spins are held fixed. The exceptions are rare in the vacuum, and by Section~\ref{sec:rare} a state of bounded energy does not see them. We never have to say which spins are typical.

We use the notation of Section~\ref{sec:rare} and Appendices~\ref{sec:two} and~\ref{app:rare-proof}. In particular times are multiples of $\frac1R$. Tiles, the sets $A^s$ and the operators $E_X$ are those of \cite[Section~VIII.6]{PartEight}. The sets $A^s$ consist of whole tiles. So the distances of such sets are only correct up to an additive constant. All distances are large, and we absorb this in the constants without further notice. In this section \emph{pins} are the spins on a set $X$ of sites. As in \cite[Section~VIII.3]{PartEight} we take pinned sites away from the sets whose spins are observed. If infinitely many spins are fixed, statements about conditional laws hold almost surely. It is enough to prove such statements for finite sets of pins, with constants that do not depend on their number. Indeed, let $K_1\subset K_2\subset\dots$ be cubes that exhaust the lattice, and let $F$ be a bounded function of the spins. By the martingale convergence theorem $\E[F\mid\sigma_{X\cap K_k}]$ converges to $\E[F\mid\sigma_X]$, almost surely and in the mean. We assume that for each box $Q$ that is used the part $X\cap Q$ lies in at most two rows. There is no condition on the other sites, and the set $X$ may be infinite. For a site $x$ let $Q=Q_l(x)$, and let $\phi_x$ and $\delta_x$ be the functions of Appendix~\ref{app:rare-proof} for the pins in the interior of $Q$. We put
\[
 \bar\phi_x(\sigma_X)=\E\big[\phi_x\mid\sigma_X\big]=C_6\sum_j\rho_j^{p/2}\Big(\bar m_j(n,+)-\E\big[\bar m_j(n,\zeta)\mid\sigma_X\big]\Big),\qquad n=\sigma_{X\cap Q}.
\]
So $\bar\phi_x$ measures how much the pins outside of $Q$ can be felt at $x$, compared with plus spins on $\partial Q$. It is a complicated function of all pins. We only need its mean values.

\subsubsection{Pins are averaged away}
\begin{lemma}\label{clu0:sm}
For each $n\ge1$ there is a constant $C_n$ with the following property. Let $x_1,\dots,x_n$ be sites for which the boxes $Q_{l+1}(x_i)$ are disjoint. Let $X_1\supset X_2\supset\dots\supset X_n$ be sets of pins, let $\mathcal X\subset X_n$ be a set of sites outside of all the boxes $Q_l(x_i)$, and let $h\ge0$ be a bounded decreasing function of the spins outside of the interiors of these boxes. Then
\[
 \E\Big[h\prod_{i=1}^n\bar\phi_{x_i}(\sigma_{X_i})\,\Big|\,\sigma_{\mathcal X}\Big]\le C_n\,\E\Big[h\prod_{i=1}^n\delta_{x_i}\,\Big|\,\sigma_{\mathcal X}\Big].
\]
Here $\delta_{x_i}$ is formed with the same patches as $\bar\phi_{x_i}$. If $X_1=\dots=X_n$, this holds with $C_n=C^n$.
\end{lemma}
The right side contains no pins except $\sigma_{\mathcal X}$, and $\prod\delta_{x_i}$ is a decreasing function. Products of this kind were estimated in Section~\ref{sec:two}.
\begin{proof}
\emph{Equal sets.} Let $X_i=X$ for all $i$. Given $\sigma_X$ the function $h$ and all $\phi_{x_i}$ are nonnegative and decreasing. So by association $\E[h\mid\sigma_X]\prod\bar\phi_{x_i}(\sigma_X)\le\E[h\prod\phi_{x_i}\mid\sigma_X]$. Take the mean given $\sigma_{\mathcal X}$, and use Lemma~\ref{rare:mean} for the mean of $\prod\phi_{x_i}$ given all spins outside of the interiors of the boxes.

\emph{Nested sets.} Constants $C$ depend on $n$ now. Both sides are linear in the weights of each box. So let there be one patch $b_i$ in each box, with weight one. The patch $b_i$ does not meet $X_i$, but it may meet $X_1,\dots,X_{i-1}$. Let $\E^{(k)}$ be the mean in the plus state in which each of the patches $b_1,\dots,b_k$ is one vertex, and let $s_i$ be the spin of the vertex $b_i$. By \eqref{rare:const} the conditional mean of $\kappa_{b_k}$, given the spins outside of the interior of the box and any pins in the box that do not meet $b_k$ and occur in the definition of $\bar\phi_{x_k}$, is between $1/C$ and $C$. So we may pass from $\E$ or $\E^{(k-1)}$ to $\E^{(k)}$, given such pins, at the cost of a factor $C$ (a product of at most $k$ such bounds), for nonnegative functions of the pins and of the spins outside of the boxes. For a set $X$ that does not meet $b_1,\dots,b_k$, with $\mathcal X\subset X\subset X_k$, let
\[
 q_k(X)=\E^{(k)}\Big[h\prod_{i\le k}\big(\bar m_i(\sigma_X,+)-s_i\big)\,\Big|\,\sigma_X\Big],
\]
where $\bar m_i(\sigma_X,+)$ is the mean of $s_i$ given the pins of $X$ in $Q_l(x_i)$ and plus spins on the boundary. Given $\sigma_X$ and all spins outside of the interiors of the boxes the $s_i$ are independent. So we may replace $s_i$ by $\bar m_i(\sigma_X,\zeta_i)\le\bar m_i(\sigma_X,+)$. In particular $q_k(X)\ge0$.

(a) $q_{k-1}(X)\,\bar\phi_{x_k}(\sigma_X)\le C\,q_k(X)$ for $X=X_k$. Indeed, after the passage to $\E^{(k)}$ both factors on the left are conditional means, given $\sigma_X$, of nonnegative decreasing functions of the spins outside of the interiors of the boxes. So this is association. For $k=1$ let $q_0(X)=\E[h\mid\sigma_X]$.

(b) Let $z\in X\setminus\mathcal X$ and $X'=X\setminus\{z\}$. Then $\E^{(k)}[q_k(X)\mid\sigma_{X'}]\le q_k(X')$. If $z$ is not in the interior of one of the first $k$ boxes, the numbers $\bar m_i(\sigma_X,+)$ do not depend on $\sigma_z$, and we have equality. Let $z$ be in the interior of the first box. Then only $\bar m_1$ depends on $\sigma_z$. Put $h_1=h\prod_{2\le i\le k}(\bar m_i(\sigma_X,+)-s_i)$ and $g(\sigma_z)=\E^{(k)}[h_1\mid\sigma_X]$. As above $g\ge0$, and $g$ is a decreasing function of $\sigma_z$, while $\bar m_1(\sigma_X,+)$ is an increasing one. Hence
\[
 \E^{(k)}\big[\bar m_1(\sigma_X,+)\,g(\sigma_z)\mid\sigma_{X'}\big]\le\E^{(k)}\big[\bar m_1(\sigma_X,+)\mid\sigma_{X'}\big]\;\E^{(k)}\big[g(\sigma_z)\mid\sigma_{X'}\big]\le\bar m_1(\sigma_{X'},+)\;\E^{(k)}\big[h_1\mid\sigma_{X'}\big].
\]
In the last step we used that plus spins on the boundary of the box raise the law of $\sigma_z$. The term $\E^{(k)}[s_1h_1\mid\sigma_X]$ has the mean $\E^{(k)}[s_1h_1\mid\sigma_{X'}]$. This is the claim.

Now begin with $X_1$. By (a) for $k=1$ and by (b), used for the finitely many pins of $X_1\setminus X_2$ in the boxes one after the other, and for the other ones together, the first factor and $h$ may be replaced by $Cq_1(X_2)$. All other factors are functions of $\sigma_{X_2}$. Before we use (b) for $\E^{(k)}$, we also pass to $\E^{(k)}$ in the mean given $\sigma_{\mathcal X}$, which costs a factor $C$. Then use (a) for $k=2$ and $X=X_2$, go down to $X_3$, and so on, at the end from $X_n$ to $\mathcal X$. We arrive at $Cq_n(\mathcal X)$. There are no pins in the boxes any more, so $\bar m_i(+)-s_i$ may be replaced by $\bar m_i(+)-\bar m_i(\zeta_i)$, and we go back from $\E^{(n)}$ to $\E$.
\end{proof}

\subsubsection{Mixing in total variation}\label{clu0:mixsec}
Let $U$ be a set of sites that is covered by $\mathsf p$ cubes $Q_1(u_1),\dots,Q_1(u_{\mathsf p})$, each of which meets $U$. We keep this cover in all definitions that follow. Let $l\ge l_3$ and $m\ge1$ be integers, $d\ge C_7lm^4$, with constants $l_3$, $C_8$ and $C_7\ge4C_8$ that are chosen in the proof. For $1\le i\le m^2$ let $S_i$ be the outer boundary of $\bigcup_jQ_{\varrho_i}(u_j)$ with $\varrho_i=\frac d4+C_8ilm^2\le\frac d2$, and let $Z_i\subset S_i$ be a set of at most $C\mathsf pd^2$ sites, such that the cubes $Q_1(z)$, $z\in Z_i$, cover $S_i$. Let $X$ be a set of pins and $N$ a part of $X$ that contains all pins at distance at most $d$ from $\{u_1,\dots,u_{\mathsf p}\}$. Let
\[
 \mathcal B(X)=\big\{\sigma_X:\text{ for every }i\le m^2\text{ there is }z\in Z_i\text{ with }\bar\phi_z(\sigma_X)>e^{-c_3l}\big\} .
\]
\begin{proposition}\label{clu0:mix}
There are $l_3,C_7,C_8,c_3,c>0$ such that for $\mathsf pd^2\le e^{cl}$ the following holds.
\begin{enumerate}
\item If $\sigma_X\notin\mathcal B(X)$ and $\sigma_N\notin\mathcal B(N)$, then the laws of $\sigma_U$ given $\sigma_X$ and given $\sigma_N$ have a distance of at most $e^{-cl}$ in total variation.
\item $\Pp(\mathcal B(X))\le e^{-clm}$ for every set $X$ of pins.
\item In the situation of (i) also $\big|\Pp(\sigma_U=\xi\mid\sigma_X)/\Pp(\sigma_U=\xi\mid\sigma_N)-1\big|\le e^{C_0\mathsf p-cl}$ for \emph{every} assignment $\xi$ on $U$ (without the pinned sites).
\end{enumerate}
\end{proposition}
\begin{proof}
(i) First let $X$ be finite. Let $V=X\setminus N$, and compare with the law given $\sigma_N$ and plus spins on $V$. Fix $i$, and let $z\in Z_i$. The sets $V$ and $Q_l(z)$ are disjoint. Given $\sigma_X$, the law of the spins on the surface $\mathsf T$ about $z$ is a mean of the laws in Lemma~\ref{rare:shell} over $\zeta$. So its distance from the law given the pins in $Q_l(z)$ and plus spins on $\partial Q_l(z)$ is at most $\E[\psi_z\mid\sigma_X]\le\bar\phi_z(\sigma_X)^{1/2}$. If we replace the spins on $V$ by plus, the law of $\zeta$ becomes higher, and since $\psi_z$ is decreasing we get the same bound. By \cite[Lemma~VIII.3.5]{PartEight}, whose proof uses only the distance in total variation on $\mathsf T$, the logarithm of the cross ratio of $S_i\cap Q_1(z)$ and $V$ for the two assignments $\sigma_V$ and $+$ on $V$ is at most $C\bar\phi_z(\sigma_X)^{1/2}$. We do not know this for other assignments on $V$. But in the proof of \cite[Lemma~VIII.3.2(iv)]{PartEight} the spins on which the two assignments agree are fixed, and the other spins on $V$ are equal to one spin $v$. So only the cross ratios for these two assignments occur. Hence the two laws of the spins on $S_i$ have a distance of at most $C\sum_{z\in Z_i}\bar\phi_z(\sigma_X)^{1/2}$. Given $\sigma_N$ and the spins on $S_i$, the spins on $U$ and on $V$ are independent. So the same bound holds for the laws of $\sigma_U$. It holds for each $i$. The law given $\sigma_N$ is the mean of the one given $\sigma_X$. The pins of $X$ and of $N$ in $Q_l(z)$ are the same, so $\E[\bar\phi_z(\sigma_X)\mid\sigma_N]=\bar\phi_z(\sigma_N)$, and by the Cauchy--Schwarz inequality the law given $\sigma_N$ has a distance of at most $C\sum_{z\in Z_i}\bar\phi_z(\sigma_N)^{1/2}$ from the one with plus spins on $V$, for every $i$. Here the best index may be another one. So
\begin{equation}\label{clu0:min}
 \big\|\Pp(\sigma_U\in\cdot\mid\sigma_X)-\Pp(\sigma_U\in\cdot\mid\sigma_N)\big\|\le C\min_i\sum_{z\in Z_i}\bar\phi_z(\sigma_X)^{1/2}+C\min_i\sum_{z\in Z_i}\bar\phi_z(\sigma_N)^{1/2} .
\end{equation}
Now let $X$ be infinite. We do not fix plus spins at infinitely many sites. Instead we use \eqref{clu0:min} for $X\cap K_k$ and $N\cap K_k$, where the cubes $K_k$ increase to the whole lattice and contain all boxes $Q_l(z)$ from the beginning. Then $\phi_z$ is the same bounded function for all $k$, and $\bar\phi_z(\sigma_{X\cap K_k})$ is its conditional mean. The set $U$ is finite. So for $k\to\infty$ all terms in \eqref{clu0:min} converge almost surely, and \eqref{clu0:min} holds for $X$ and $N$. If $\sigma_X\notin\mathcal B(X)$ and $\sigma_N\notin\mathcal B(N)$, its right side is at most $C\mathsf pd^2e^{-c_3l/2}$.

(ii) If $\mathcal B(X)$ occurs, there are $z_i\in Z_i$, $i\le m^2$, with $\bar\phi_{z_i}(\sigma_X)>e^{-c_3l}$. There are at most $(C\mathsf pd^2)^{m^2}$ choices, but we need fewer. Let $i<i'$. The site $z_i$ has the distance $\varrho_i$ from one of the points $u_j$, up to one lattice step, and $z_{i'}$ has at least the distance $\varrho_{i'}$ from it. So $|z_i-z_{i'}|\ge C_8lm^2-1$ in the maximum norm. We divide the plane of the coordinates one and two into squares of side $\frac12C_8lm^2$. If the $z_i$ occupy at least $m$ of the columns over these squares, choose one $z_i$ in each of at least $m/9$ occupied columns that do not touch each other, and call the third axis the direction of the time. Otherwise one column contains at least $m$ of the $z_i$. Their third coordinates have mutual distances of at least $C_8lm^2-1$, and we call the first axis the direction of the time. In both cases we have found a set $\mathsf S$ of $m'=\lceil m/9\rceil$ indices for which the projections of the $z_i$ to the plane orthogonal to the time have mutual distances of at least $\frac12C_8lm^2-1$. There are at most $m^{2m'}(C\mathsf pd^2)^{m'}$ choices of $\mathsf S$ and of the $z_i$, $i\in\mathsf S$. For each of them Markov's inequality, Lemma~\ref{clu0:sm} for $X_1=\dots=X_{m'}=X$ and $\mathcal X=\varnothing$, and Corollary~\ref{two:use} for constant functions $\varphi,\varphi'$ and a large number $T$ show that the probability is at most $(e^{c_3l}\,C\,e^{-c'l})^{m'}$. If $c_3$ and $c$ are small, the sum is at most $e^{-c''lm}$. We used that $m^2\le d\le e^{cl}$, that $l_3$ is large, and that $C_8$ is so large that the distances above are at least $4lm'^2$, as Corollary~\ref{two:use} with $2l$ in place of $l$ requires.

(iii) Let $X$ be finite. In (i) the law given $\sigma_X$ and the law given $\sigma_N$ are both compared with the law given $\sigma_N$ and plus spins on $V$, each of them on a surface $S_i$ of its own. These surfaces have distance at least one from the cubes $Q_1(u_j)$. So by \cite[Proposition~VIII.3.1(i)]{PartEight}, for one cube after the other, $\Pp(\sigma_U=\xi\mid\sigma_N,\sigma_{S_i})\le e^{C_0\mathsf p}\,\Pp(\sigma_U=\xi\mid\sigma_N)$. We integrate this function of $\sigma_{S_i}$ with respect to the two laws of $\sigma_{S_i}$ that are compared. So $\Pp(\sigma_U=\xi\mid\sigma_X)$ and $\Pp(\sigma_U=\xi\mid\sigma_N)$ both differ from the probability of $\sigma_U=\xi$, given $\sigma_N$ and plus spins on $V$. The sum of the two differences is at most $e^{C_0\mathsf p}\,\Pp(\sigma_U=\xi\mid\sigma_N)$ times the right side of \eqref{clu0:min}. This bound for $|\Pp(\sigma_U=\xi\mid\sigma_X)-\Pp(\sigma_U=\xi\mid\sigma_N)|$ holds for infinite $X$ too, by the same limit, and $\Pp(\sigma_U=\xi\mid\sigma_N)>0$.
\end{proof}

The event $\mathcal B(X)$ depends on all pins, also on very distant ones. The next lemma shows that this is not important.
\begin{lemma}\label{clu0:layers}
In the situation of Proposition~\ref{clu0:mix}, with $\mathsf pd^2\le e^{cl}$, let $U$ lie in a cube of radius $r\ge2$, and let the whole set $X$ lie in at most two rows. There are events $\mathcal B_\nu$, $\nu\ge0$, with $\mathcal B(X)\subset\bigcup_\nu\mathcal B_\nu$ up to a set of probability zero, such that $\mathcal B_\nu$ depends on the pins of $X$ in a cube of radius $2^{\nu+1}(r+d)$ only, $\Pp(\mathcal B_0)\le e^{-clm}$, and $\Pp(\mathcal B_\nu)\le e^{-c2^\nu d}$ for $\nu\ge1$.
\end{lemma}
\begin{proof}
Let $\mathsf Q_\nu$ be the cube of radius $2^\nu(r+d)$ with the centre of the cube that contains $U$. The centres $u_j$ have distance at most $r+1$ from this point. So for $\nu\ge1$ and all $z\in\bigcup_iZ_i$ the box $Q_l(z)$ has distance at least $c\,2^\nu(r+d)$ from the boundary of $\mathsf Q_\nu$. For $z\in\bigcup_iZ_i$ let $\Lambda_{\nu,z}$ be the mean of $\phi_z$, given the pins of $X$ in $\mathsf Q_{\nu}$ and plus spins on the boundary of this cube, $\nu\ge1$. Since $\phi_z$ is decreasing, $\Lambda_{\nu,z}$ increases with $\nu$, and $\Lambda_{\nu,z}\le\bar\phi_z(\sigma_X)$. We claim that
\[
 0\le\E[\Lambda_{\nu+1,z}-\Lambda_{\nu,z}]\le\E[\bar\phi_z(\sigma_X)-\Lambda_{\nu,z}]\le C\,e^{-c2^\nu d}.
\]
Let $\lambda$ be the law of $\zeta=\sigma_{\partial Q_l(z)}$ given $\sigma_X$, and $\lambda_+$ its law given the pins in $\mathsf Q_\nu$ and plus spins on the boundary of $\mathsf Q_\nu$. Let $h_j(n,\zeta)=\bar m_j(n,+)-\bar m_j(n,\zeta)\in[0,2]$. The difference in question is the mean of $C_6\sum_j\rho_j^{p/2}\int h_j\,d(\lambda-\lambda_+)$. The mean of the distance of $\lambda$ and $\lambda_+$ in total variation is at most $Ce^{-c2^\nu d}$. Indeed $\lambda$ is a mean, over the spins $\omega$ on the boundary of $\mathsf Q_\nu$, of the laws of $\zeta$ given the pins in $\mathsf Q_\nu$ and $\omega$. The distance of such a law from $\lambda_+$ is estimated as in the proof of Proposition~\ref{clu0:mix}(i), with the finite set $V=\partial\mathsf Q_\nu$, with one surface about $Q_l(z)$, boxes of a size of the order $2^\nu d$, and Lemma~\ref{clu0:sm} for $n=1$. The larger boxes meet at most two rows of pins, too. Since $h_j$ decreases with $\zeta$, the mean of $\int h_j\,d\lambda_+$ is at most the one of $\int h_j\,d\lambda$, and this is at most $C\rho_j^{p/2}$ by Lemma~\ref{rare:mean}. Let $\epsilon>0$ be small. By H\"older's inequality for the measure $|\lambda-\lambda_+|$, and since $h_j\le2$,
\[
 \Big|\int h_j\,d(\lambda-\lambda_+)\Big|\le C\,\|\lambda-\lambda_+\|^{\epsilon}\Big(\int h_j\,d\lambda+\int h_j\,d\lambda_+\Big)^{1-\epsilon}.
\]
So its mean is at most $Ce^{-c\epsilon2^\nu d}\rho_j^{(1-\epsilon)p/2}$, if $l$ is large. The sum of $\rho_j^{p/2+(1-\epsilon)p/2}$ over the patches converges, since $p>1$ and there are at most $C2^i$ patches with $2^{-i-1}<\rho_j\le2^{-i}$. This proves the claim. So $\bar\phi_z(\sigma_X)-\lim_\nu\Lambda_{\nu,z}$ is nonnegative and has the mean zero, and $\bar\phi_z(\sigma_X)=\Lambda_{1,z}+\sum_{\nu\ge1}(\Lambda_{\nu+1,z}-\Lambda_{\nu,z})$ almost surely. Let $\mathcal B_0$ be defined like $\mathcal B(X)$ with $\Lambda_{1,z}>\frac12e^{-c_3l}$ in place of the condition there. The proof of Proposition~\ref{clu0:mix}(ii) also works with the threshold $\frac12e^{-c_3l}$, and $\Lambda_{1,z}\le\bar\phi_z(\sigma_X)$. So the same bound holds for $\mathcal B_0$. Let $\mathcal B_\nu$, $\nu\ge1$, be the event that $\Lambda_{\nu+1,z}-\Lambda_{\nu,z}>2^{-\nu-1}e^{-c_3l}$ for some $z$, and use Markov's inequality.
\end{proof}

\subsubsection{States, and smoothed vectors}
We fix $l=m$ and $d=\lceil C_7l^5\rceil$. So $\Pp(\mathcal B(X))\le e^{-cd^{2/5}}$, and outside of the exceptional events the distance in Proposition~\ref{clu0:mix}(i) is at most $e^{-cd^{1/5}}$. Let
\[
 \alpha=\tfrac2{45}.
\]
The condition of Corollary~\ref{rare:states} for $s=c\,d^{2/5}$ is $\log r\le c\,d^\alpha$, with another $c$, and the corollary gives $e^{-cd^{2\alpha}}$ for states and $e^{-c\,t\,d^\alpha}$ for vectors $e^{-tH}u$, $t\le1$. We do not try to find the best powers.

\begin{lemma}[Mixing in the vacuum]\label{clu0:vacuum}
There are $C,c>0$ with the following properties for $d\ge C$, $r\ge2$, $\theta\ge1$ and $\log(r\theta)\le c\,d^\alpha$.
\begin{enumerate}
\item Let $U$ be a set of sites in a cube of radius $r+\theta$, and let $X$ and $N$ be as in Proposition~\ref{clu0:mix}. The mean over $\sigma_X$ of the distance in total variation of the laws of $\sigma_U$ given $\sigma_X$ and given $\sigma_N$ is at most $Ce^{-cd^{1/5}}$.
\item Let $A_1,\dots,A_n$ be unions of tiles in a ball of radius $r$ in the row at time $0$ with mutual distances of at least $3d$, and let $G_i$ be the set of all sites over $A_i$ at times in $(0,\theta]$, or in $[0,\theta]$ if $X=\varnothing$. Let $X$ be a set in the row at time $0$ that contains $\bigcup_iA_i^d$. The mean over $\sigma_X$ of the distance in total variation of the law of $\sigma_{G_1\cup\dots\cup G_n}$ given $\sigma_X$ from the product of the laws of the $\sigma_{G_i}$ given $\sigma_{A_i^d}$ is at most $Cn\,e^{-cd^{1/5}}$. The same holds for $X=\varnothing$, with the laws of the $\sigma_{G_i}$ in the product.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Use Proposition~\ref{clu0:mix}(i) outside of $\mathcal B(X)\cup\mathcal B(N)$, and (ii) there for these events. (ii) Add the sets $G_i$ one after the other. For the $i$th one use (i) for $U=G_i$ and the pins on $X\cup G_1\cup\dots\cup G_{i-1}$ and on $A_i^d$. The boxes in the proof of Proposition~\ref{clu0:mix} have distance at most $d$ from $G_i$. So they do not meet the other sets $G_j$, and the pins in these boxes lie in one row.
\end{proof}

A \emph{state} is a vector $f\in L^2(\pi)$ with energies at most $y$, where $y>0$ is fixed. We say that $w$ \emph{is made from} $E_Bf$, if it arises from the function $(E_Bf)(\sigma_B)$ by finitely many steps, each of which is a conditional expectation $\E[\,\cdot\mid\sigma_X]$, with any set $X$ of sites of the lattice, or a multiplication by a function of the spins with absolute value at most one.
\begin{lemma}\label{clu0:clean}
There is $c>0$ such that the following holds for $r\ge2$, $s\ge(C\log r)^9$ and $s\ge s_0(y)$. Let $f$ be a state, and let $B$ be a set in the row in a ball of radius $r$. Let $0\le F\le1$ be \emph{any} function of the spins of the lattice with $\E[F]\le e^{-s}$. If $w$ is made from $E_Bf$, then
\[
 \E\big[F\,|w|^2\big]\le e^{-cs^{2/9}}\|f\|^2 .
\]
The same bound holds for $\E\big[F\,\E[|E_Bf|^2\mid\sigma_X]\big]$, for all sets $X$. All this holds for $k$ independent copies too, if $s\ge(C\log(kr))^9$, with constants that do not depend on $k$.
\end{lemma}
\begin{proof}
If $w=\phi w'$ with $|\phi|\le1$, then $\E[F|w|^2]\le\E[F|w'|^2]$, and if $w=\E[w'\mid\sigma_X]$, then $\E[F|w|^2]\le\E\big[\E[F\mid\sigma_X]\,|w'|^2\big]$. So we may go back to $E_Bf$, and $F$ is replaced by a function $F'$ with $0\le F'\le1$ and the same mean. Now $E_Bf$ is a function of $\sigma_B$. So with $F''=\E[F'\mid\sigma_B]$
\[
 \E[F'\,|E_Bf|^2]=\E[F''\,|E_Bf|^2]\le\E\big[F''\,E_B|f|^2\big]=\E[F''\,|f|^2] .
\]
The function $F''$ depends on the spins in $B$ only, and $\E[F'']=\E[F]$. So Corollary~\ref{rare:states}(ii) gives the claim. For copies use part (iv) of the corollary.
\end{proof}
The function $F$ may depend on infinitely many spins at any place. It is only important that $E_Bf$ is a function of the spins in a ball.

We shall compare means of unbounded functions. For two laws $\mu,\mu'$ and a function $g$
\begin{equation}\label{clu0:squares}
 \Big|\int g\,d\mu-\int g\,d\mu'\Big|^2\le2\,\|\mu-\mu'\|\Big(\int|g|^2d\mu+\int|g|^2d\mu'\Big),
\end{equation}
by the Cauchy--Schwarz inequality for the measure $|\mu-\mu'|$. Here $\|\mu-\mu'\|$ is the distance in total variation.

\subsubsection{Locality}
\begin{proposition}\label{clu0:local}
There are $c>0$ and $d_0(y)$ such that the following holds for $d\ge d_0(y)$ and $\log r\le c\,d^\alpha$. Let $f$ be a state, and let $A$ be a union of tiles in a ball of radius $r\ge2$.
\begin{enumerate}
\item $\|(1-E_{A^d})e^{-tH}E_Af\|\le e^{-cd^{2\alpha}}\|f\|$ for all $t\ge0$.
\item Let $B$ be another union of tiles in this ball, let $g$ be a function on $A$ that is made from $E_Bf$, and let $X$ be a set in the row. Then $\|(E_X-E_{X\cap A^d})g\|\le e^{-cd^{2\alpha}}\|f\|$.
\item Let $F\in\mathcal G_a[a_1,a_2]$ be one of the cutoff functions of Section~II.2, $a\ge1$. Then
\[
 \|(1-E_{A^d})F(H)E_Af\|\le Ca^3\exp\big(-c\,(d^{2\alpha}/a)^{1/2}\big)\|f\| ,
\]
where $C$ and $c$ depend on $a_1,a_2$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Let $g=E_Af$. For $t=0$ there is nothing to show. Let $t>0$, let $U$ be the set $A$ in the row at time $t$, $X$ the whole row at time $0$, and $N$ the part $A^d$ of it. The function $(1-E_{A^d})e^{-tH}g$ is the difference of the means of $g(\sigma_U)$ given $\sigma_X$ and given $\sigma_N$. Let $F$ be the indicator of $\mathcal B(X)\cup\mathcal B(N)$, with $\mathsf p\le Cr^2$. By Proposition~\ref{clu0:mix} and \eqref{clu0:squares} the square of its norm is at most
\[
 2\,\E\Big[\big(e^{-cd^{1/5}}+F\big)\Big(\E\big[|g(\sigma_U)|^2\mid\sigma_X\big]+\E\big[|g(\sigma_U)|^2\mid\sigma_N\big]\Big)\Big].
\]
We have $\E[F]\le2e^{-cd^{2/5}}$. So the claim follows from Lemma~\ref{clu0:clean} for $B=A$ in the row at time $t$.

(ii) Here $U=A\setminus X$, the pins are $\sigma_X$ and $\sigma_{X\cap A^d}$, and $g$ is a function of $\sigma_U$ and of $\sigma_{X\cap A}$, which are pins in both cases. The proof is the same, with Lemma~\ref{clu0:clean} for $w=g$, since $\E[F\,\E[|g|^2\mid\sigma_X]]=\E[\E[F\mid\sigma_X]\,|g|^2]$.

(iii) Take the polynomial $\sum_kc_ke^{-kH}$ of Lemma~II.2.3 with $l=1$ there and with a degree of the order $N$. Its distance from $F(H)$ is at most $Ca^3e^{-c\sqrt{N/a}}$, and $\sum|c_k|\le aC^N$. Use (i) for each power of $e^{-H}$, and let $N$ be a small multiple of $d^{2\alpha}$.
\end{proof}

For vectors that are not states we need a positive time. Let $G$ be a union of tiles in a ball of radius $r\ge2$, and let $\mathsf A$ be a square integrable function of the spins over $G$ at times in $[t,\theta]$, where $\theta\ge1$. For example $\mathsf A=g(\sigma_{(t)})$ with a function $g$ on $G$. Put $\mathsf A^0=\E[\mathsf A\mid\sigma_{(0)}]$. For $\mathsf A=g(\sigma_{(t)})$ this is $e^{-tH}g$.
\begin{proposition}\label{clu0:smooth}
There are $C,c>0$ such that for $d\ge C$, $\log(r\theta)\le c\,d^\alpha$ and $0<t\le1$
\[
 \|(1-E_{G^d})\mathsf A^0\|\le C\,e^{-c\,t\,d^\alpha}\,\big(\E|\mathsf A|^2\big)^{1/2}.
\]
\end{proposition}
\begin{proof}
Let $X$ be the row at time $0$ and $N$ its part $G^d$. The set over $G$ is covered by $C r^2\theta$ cubes. Outside of $\mathcal B(X)\cup\mathcal B(N)$ the difference of the two conditional means of $\mathsf A$ is estimated by Proposition~\ref{clu0:mix} and \eqref{clu0:squares}. This part has a norm of at most $Ce^{-cd^{1/5}}(\E|\mathsf A|^2)^{1/2}$. Let $F$ be the indicator of $\mathcal B(X)\cup\mathcal B(N)$. The rest is at most
\[
 \E\big[F\,|\mathsf A^0-E_N\mathsf A^0|^2\big]\le2\,\E\big[F\,|\mathsf A^0|^2\big]+2\,\E\big[E_N[F]\,|\mathsf A^0|^2\big].
\]
If we shift the functional by $-t$ in time, it is still a function of spins at times $\ge0$. So $\mathsf A^0=e^{-tH}u$ with $\|u\|^2\le\E|\mathsf A|^2$. Now $E_N[F]$ is a function on a ball with a mean of at most $2e^{-cd^{2/5}}$, and $F$ is at most the sum of the indicators of $\mathcal B(N)$ and of the events $\mathcal B_\nu$ in Lemma~\ref{clu0:layers}, whose probabilities are at most $\exp(-c2^\nu d^{2/5})$. By Corollary~\ref{rare:states}(i), for $s=c2^\nu d^{2/5}$, the rest is at most $C\sum_\nu\exp(-c\,2^{\nu/9}\,t\,d^\alpha)\|u\|^2$. For $td^\alpha\ge1$ this is at most $C\,e^{-c'td^\alpha}\|u\|^2$, and for $td^\alpha\le1$ the claim is trivial.
\end{proof}
\begin{corollary}\label{clu0:ql}
Let $A$ be a union of tiles in a ball of radius $r\ge2$, $d\ge C$ and $\log r\le c\,d^\alpha$. Then $\|(1-E_{A^d})e^{-tH}E_A\|\le Ce^{-c\,d^\alpha}$ for all $t\ge1$, and $\|(1-E_{A^d})F(H)E_A\|\le Ca^3\exp(-c\,(d^\alpha/a)^{1/2})$ for the functions $F\in\mathcal G_a[a_1,a_2]$, $a\ge1$. In particular this holds for $e^{-i\tau H}F(H)$ with $|\tau|\le1$.
\end{corollary}
\begin{proof}
For $t\ge1$ the vector $e^{-tH}g$ is $e^{-H}u$ with $\|u\|\le\|g\|$, and the proof of Proposition~\ref{clu0:smooth} applies with the bound for the time one. The second claim follows from the first one as in the proof of Proposition~\ref{clu0:local}(iii). The functions $e^{-i\tau E}F(E)$ are in a class $\mathcal G_{Ca}[a_1,a_2]$.
\end{proof}

\subsubsection{Products and independent dynamics}\label{clu0:prod}
Let $A_1,\dots,A_n$ be unions of tiles in a ball of radius $r\ge2$ with mutual distances of at least $D$, and $A=\bigcup A_i$. Let $\mathsf P_A$ be the law of $\sigma_A$ in the vacuum, $\mathsf Q_A$ the product of the laws of the $\sigma_{A_i}$, and $\rho_A=d\mathsf P_A/d\mathsf Q_A$. With a field $\rho_A$ is close to one everywhere. Here this is false: a part of the wrong phase may cover $A_1$ and $A_2$. We put
\[
 \mathcal G_A=\big\{|\rho_A-1|\le e^{-c_4D}\big\},\qquad\mathcal J_Ax=\one_{\mathcal G_A}x,\qquad\iota_Ag=\one_{\mathcal G_A}g .
\]
Here $x\in L^2(\mathsf Q_A)$ is a function on $A$ in the space $L^2(\pi)^{\otimes n}$ of $n$ independent copies, and $\mathcal J_Ax$ is the same function, cut off, as an element of $L^2(\pi)$. In the same way $\iota_A$ maps functions on $A$ in $L^2(\pi)$ to $L^2(\pi)^{\otimes n}$. If $e^{-c_4D}\le\frac12$, the norms of both maps are at most $1+e^{-c_4D}$. We always assume this, and $D_0(y)$ below is large enough for it. For the neighborhoods $A_i^{D/3}$ we use these definitions with $\frac D3$ in place of $D$. (Their mutual distances may be a little smaller than $\frac D3$, since they consist of tiles. The constant $c_4$ is small enough for this.) Let $\widehat H=H_1+\dots+H_n$. A state of the copies is a vector $x\in L^2(\pi)^{\otimes n}$ with energies at most $y$ for $\widehat H$.
\begin{proposition}\label{clu0:products}
There are $C,c_4,c>0$ and $D_0(y)$, which do not depend on $n$, such that for $D\ge D_0(y)$ and $\log(nr)\le c\,D^\alpha$ the following holds with $\epsilon=Cn^Ce^{-cD^{2\alpha}}$.
\begin{enumerate}
\item $\mathsf P_A(\mathcal G_A^c)+\mathsf Q_A(\mathcal G_A^c)\le Cn\,r^Ce^{-c_4D}$. Let $f$ be a state of the system or of the copies, and let $w$ be a function on $A$ that is made from $E_Af$, or from $\bigotimes E_{A_i}f$. Then $\|(1-\one_{\mathcal G_A})w\|\le\epsilon\|f\|$. So on such vectors $\mathcal J_A$ and $\iota_A$ are inverse to each other and isometric up to errors of this size.
\item Let $A^+=\bigcup A_i^{D/3}$ and $E^+=\bigotimes_iE_{A_i^{D/3}}$. For all $t\ge0$, for states $f$ of the system and states $x$ of the copies, with $g=E_Af$ and $x_A=\bigotimes E_{A_i}x$,
\[
 \big\|e^{-tH}g-\mathcal J_{A^+}E^+e^{-t\widehat H}\iota_Ag\big\|\le\epsilon\|f\|,\qquad\big\|e^{-t\widehat H}x_A-\iota_{A^+}E_{A^+}e^{-tH}\mathcal J_Ax_A\big\|\le\epsilon\|x\| .
\]
\item For the cutoff functions $F$ of Proposition~\ref{clu0:local}(iii) the bounds in (ii) hold for $F(H)$ and $F(\widehat H)$ in place of $e^{-tH}$ and $e^{-t\widehat H}$ with the right side $Cn^Ca^3\exp(-c\,(D^{2\alpha}/a)^{1/2})$ times $\|f\|$ or $\|x\|$.
\item Let $\epsilon_t=Cn^Ce^{-c\min(t,1)D^\alpha}$ for $t>0$. Then $\|e^{-tH}\one_{\mathcal G_A^c}\|+\|e^{-t\widehat H}\one_{\mathcal G_A^c}\|\le\epsilon_t$, and for \emph{all} functions $g$ on $A$, regarded as elements of $L^2(\pi)$ or of $L^2(\pi)^{\otimes n}$,
\[
 \big\|e^{-tH}\mathcal J_Ag-\mathcal J_{A^+}E^+e^{-t\widehat H}g\big\|\le\epsilon_t\Big(\int|g|^2d\mathsf Q_A\Big)^{1/2}.
\]
For cutoff functions $F\in\mathcal G_a[a_1,a_2]$ this bound holds for $F(H)$ and $F(\widehat H)$ with the right side $Cn^Ca^3\exp(-c\,(D^\alpha/a)^{1/2})$ times the same norm of $g$. All this remains true, if $\mathcal J_Ag$ on the left side is replaced by $\one_{\mathcal G_{A^+}}g$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) We add the sets $A_i$ one after the other. The mean, over $\sigma_{A_1\cup\dots\cup A_{i-1}}$, of the distance in total variation of the law of $\sigma_{A_i}$ given these spins from the law without this condition is estimated as in the proof of Proposition~\ref{clu0:mix}(i), with one surface at the distance $\frac D4$ from $A_i$ and boxes of size $l=cD$. It is at most $C\sum_z\E[\bar\phi_z]^{1/2}\le Cr^CD^2e^{-cD}$, by Lemma~\ref{clu0:sm} for $n=1$ and Lemma~\ref{two:plus}. So the distance of $\mathsf P_A$ and $\mathsf Q_A$ is at most $Cn\,r^Ce^{-c'D}$, and this is half of $\int|\rho_A-1|\,d\mathsf Q_A$. Use Markov's inequality for $\mathsf Q_A$, and then $\mathsf P_A(\mathcal G_A^c)\le\mathsf Q_A(\mathcal G_A^c)+\int|\rho_A-1|\,d\mathsf Q_A$. The bound for $w$ is Lemma~\ref{clu0:clean} for the indicator $F$ of $\mathcal G_A^c$, in the system or in the copies, with $s=cD$.

(ii) We show the first claim. Let $\mathsf K$ be the kernel of $E^+e^{-t\widehat H}$: given $\sigma_{A^+}$ at time $0$, the spins on the sets $A_i$ at time $t$ are independent, each with its law given the spins on $A_i^{D/3}$. So for $\xi=\sigma_{A^+}$ the second vector is $\one_{\mathcal G_{A^+}}(\xi)\int\one_{\mathcal G_A}g\,d\mathsf K(\cdot\mid\xi)$. By Lemma~\ref{clu0:clean} we may insert $\one_{\mathcal G_{A^+}}$ in front of $e^{-tH}g$ and $\one_{\mathcal G_A}$ in front of $g$ there. Let $g_1=\one_{\mathcal G_A}g$. It remains to compare the means of $g_1$ for the law given the whole row at time $0$ and for $\mathsf K$. By Proposition~\ref{clu0:mix}, used for $A_i$ in the row at time $t$ and for the pins in the row at time $0$, together with the spins on the sets $A_j$, $j<i$, in the row at time $t$, the two laws of $\sigma_{A_i}$ have a distance of at most $e^{-cD^{1/5}}$, outside of an event for these pins whose probability is at most $e^{-cD^{2/5}}$. Let $\Theta(\sigma_{(0)})$ be the minimum of one and of $ne^{-cD^{1/5}}$ plus the sum of the conditional probabilities of these $n$ events, given $\sigma_{(0)}$. We exchange the laws of the $\sigma_{A_i}$ one after the other. So the distance of the two laws of $\sigma_A$ is at most $\Theta$. By \eqref{clu0:squares} the square of the norm of the difference is at most
\[
 4\,\E\Big[\Theta\;\E\big[|g_1(\sigma_{(t)})|^2\mid\sigma_{(0)}\big]\Big]+4\,\E\Big[\Theta\,\one_{\mathcal G_{A^+}}\int|g_1|^2d\mathsf K(\cdot\mid\sigma_{A^+})\Big].
\]
The first term is estimated by Lemma~\ref{clu0:clean}. In the second one replace $\Theta$ by $\Theta_1=\E[\Theta\mid\sigma_{A^+}]$, and the law of $\sigma_{A^+}$ by $2\mathsf Q_{A^+}$, which is allowed on $\mathcal G_{A^+}$. Under $\mathsf Q_{A^+}$ and the reversible kernels $\mathsf K$ the spins on $A$ at time $t$ have the law $\mathsf Q_A$. So with a function $\Theta_2$ on $A$, the conditional mean of $\Theta_1$ for the product law, this term is at most $8\int\Theta_2|g_1|^2d\mathsf Q_A\le16\,\E[\one_{\mathcal G_A}\Theta_2|g|^2]$, since $d\mathsf Q_A\le2\,d\mathsf P_A$ on $\mathcal G_A$. We have
\[
 \E[\one_{\mathcal G_A}\Theta_2]\le2\int\Theta_2\,d\mathsf Q_A=2\int\Theta_1\,d\mathsf Q_{A^+}\le4\,\E[\Theta]+2\,\mathsf Q_{A^+}(\mathcal G_{A^+}^c)\le Cne^{-cD^{1/5}} .
\]
So Lemma~\ref{clu0:clean} for the function $\one_{\mathcal G_A}\Theta_2$ on $A$ gives the claim. In this lemma $s=cD^{1/5}$ is not enough for the rate $D^{2\alpha}$. Therefore treat the constant part $ne^{-cD^{1/5}}$ of $\Theta$ alone, where the lemma is not needed, and use the lemma for the conditional probability, with $s=cD^{2/5}$. The factors $n$ and $r^C$ are absorbed, since $\log(nr)\le c\,D^\alpha$. For the second claim we first replace $e^{-t\widehat H}x_A$ by $E^+e^{-t\widehat H}x_A$, a function on $A^+$. This costs $n\,e^{-cD^{2\alpha}}\|x\|$, by the proof of Proposition~\ref{clu0:local}(i) in one copy after the other, with Lemma~\ref{clu0:clean} for copies. Then we compare the means of $\one_{\mathcal G_A}x_A$ for $\mathsf K$ and for the law in one system given the spins on $A^+$. This is done as above, with the roles of $\mathsf P$ and $\mathsf Q$ exchanged, with the pins on $A^+$ in place of the whole row, and with Lemma~\ref{clu0:clean} for copies.

(iii) follows from (ii) as in the proof of Proposition~\ref{clu0:local}(iii).

(iv) The first bound is the one for the adjoint operators $\one_{\mathcal G_A^c}e^{-tH}$ and $\one_{\mathcal G_A^c}e^{-t\widehat H}$, and this is Corollary~\ref{rare:states}(i) and~(iv) with $s=cD$. So we may assume in the second one that $g=\one_{\mathcal G_A}g$. Then $\int|g|^2d\mathsf P_A\le2\|g\|^2$, where $\|g\|^2=\int|g|^2d\mathsf Q_A$. By Proposition~\ref{clu0:smooth} and Corollary~\ref{clu0:ql} we may replace $e^{-tH}g$ by $E_{A^+}e^{-tH}g$. This is the mean of $g(\sigma_A)$, for $A$ in the row at time $t$, given the spins on $A^+$ at time $0$ \emph{only}. The second vector is $\one_{\mathcal G_{A^+}}$ times the mean of $g$ for the kernel $\mathsf K$ of the proof of (ii), and it depends on the same spins. We compare the two laws as in (ii), now for the pins on $A^+$ and on the sets $A_j$, $j<i$. Their distance is at most $ne^{-cD^{1/5}}+\Theta'(\sigma_{A^+})$, where $\Theta'$ is the sum of the conditional probabilities, given $\sigma_{A^+}$, of $n$ events with probabilities of at most $e^{-cD^{2/5}}$. Let $\mathcal B'$ be the event that $\Theta'>e^{-cD^{1/5}}$. It is an event for the spins on $A^+$, and $\Pp(\mathcal B')\le e^{-c'D^{2/5}}$ by Markov's inequality. We consider three parts of the space.

Outside of $\mathcal B'$ and on $\mathcal G_{A^+}$ the laws have a distance of at most $2ne^{-cD^{1/5}}$. The mean of the second moment of $g$ is $\int|g|^2d\mathsf P_A$ for the first law, and at most $2\int|g|^2d\mathsf Q_A$ for $\mathsf K$ on $\mathcal G_{A^+}$, as in (ii). So \eqref{clu0:squares} gives the claim for this part. On $\mathcal G_{A^+}^c$ the second vector is zero, and the norm of the first one is at most $\|\one_{\mathcal G_{A^+}^c}e^{-tH}g\|$, which we have estimated. On $\mathcal B'\cap\mathcal G_{A^+}$ we estimate the two vectors one by one. The norm of the first one is at most $\|\one_{\mathcal B'}e^{-tH}g\|$, since $\mathcal B'$ is an event for $\sigma_{A^+}$. The norm of the second one is at most $\sqrt2$ times the norm of $\one_{\mathcal B'\cap\mathcal G_{A^+}}e^{-t\widehat H}g$ in the space of the copies, for the same reason, and $\mathsf Q_{A^+}(\mathcal B'\cap\mathcal G_{A^+})\le2\,\Pp(\mathcal B')$. So Corollary~\ref{rare:states}(i) and~(iv), with $s=c\,D^{2/5}$, bound both of them by $\epsilon_t\|g\|$.

For cutoffs use the times $t=1,2,\dots$ as in Corollary~\ref{clu0:ql}. The polynomials of Lemma~II.2.3 have no constant term. For the last claim write
\[
 \one_{\mathcal G_{A^+}}g-\one_{\mathcal G_A}g=\one_{\mathcal G_A^c}\one_{\mathcal G_{A^+}}g-\one_{\mathcal G_{A^+}^c}\one_{\mathcal G_A}g .
\]
In $L^2(\pi)$ the norms of $\one_{\mathcal G_{A^+}}g$ and of $\one_{\mathcal G_A}g$ are at most $\sqrt2\,\|g\|$. So by the first bound in (iv), for $A$ and for $A^+$, the operator $e^{-tH}$ maps the difference to a vector of norm at most $\epsilon_t\|g\|$, and for cutoffs we use $F(H)=\big(F(H)e^H\big)e^{-H}$.
\end{proof}

In Proposition~\ref{clu0:products} the function $g$ lives on the sets $A_i$, and the product map reads the spins on the sets $A_i^{D/3}$. Later we need one and the same product map for different inputs. The sets that it reads need not be the sets $A_i^{D/3}$.
\begin{corollary}[Other sets for the product map]\label{clu0:enlarge}
Let $0<c_0\le\frac14$. Let $A_i$ and $\hat A_i$, $1\le i\le n$, be unions of tiles in a ball of radius $r\ge2$ with $A_i^{c_0D}\subset\hat A_i$, and let the sets $\hat A_i$ have mutual distances of at least $c_0D$. Some of the sets $A_i$ and $\hat A_i$ may be empty. Empty sets do not count for the smallest distance, and it is $\infty$ if fewer than two sets $\hat A_i$ are not empty. (Then $\rho_{\hat A}=1$.) Let $A=\bigcup A_i$, $\hat A=\bigcup\hat A_i$ and $\hat E=\bigotimes_iE_{\hat A_i}$. Let $\mathcal G_{\hat A}=\{|\rho_{\hat A}-1|\le e^{-c_4D'}\}$, where $D'$ is \emph{any} number between $c_0D$ and the smallest distance of the sets $\hat A_i$, and define $\mathcal G_A$ in the same way and the maps as above. (So one and the same map $\mathcal J_{\hat A}$ can be used for different values of $D$.) Then Proposition~\ref{clu0:products}(i) holds for $\hat A$, where the bound for the two probabilities is $Cn\,r^Ce^{-c_4D'}$, so at most $Cn\,r^Ce^{-c_4c_0D}$, and (ii), (iii) and (iv) hold with $\hat A$ and $\hat E$ in place of $A^+$ and $E^+$. The constants depend on $c_0$. Let $\|g\|$ be the norm of $L^2(\mathsf Q_A)$. In particular, for all functions $g$ on $A$ and $t>0$,
\[
 \big\|e^{-tH}\mathcal J_{\hat A}g-\mathcal J_{\hat A}\hat Ee^{-t\widehat H}g\big\|\le\epsilon_t\|g\| .
\]
If $\hat A_1',\dots,\hat A_n'$ is another such family for the same sets $A_i$, then
\[
 \big\|e^{-tH}\big(\one_{\mathcal G_{\hat A}}-\one_{\mathcal G_{\hat A'}}\big)g\big\|+\big\|e^{-t\widehat H}\big(\one_{\mathcal G_{\hat A}}-\one_{\mathcal G_{\hat A'}}\big)g\big\|+\big\|\big(\mathcal J_{\hat A}\hat E-\mathcal J_{\hat A'}\hat E'\big)e^{-t\widehat H}g\big\|\le\epsilon_t\|g\| .
\]
For cutoff functions the same bounds hold in the form of \textup{(iv)}.
\end{corollary}
\begin{proof}
The proofs of (ii), (iii) and (iv) use the following properties of the sets $A_i^{D/3}$. First, $e^{-tH}g$ is near $A^{c_0D}\subset\hat A$, by Propositions~\ref{clu0:local} and~\ref{clu0:smooth} and Corollary~\ref{clu0:ql}, and the same holds in the copies. Second, Proposition~\ref{clu0:mix} is used for $U=A_i$ in the row at time $t$, for the pins on $\hat A$, or on the whole row, at time $0$ and on the sets $A_j$, $j<i$, at time $t$, and now with a distance $d$ that is a small multiple of $c_0D$. The pins at distance at most $d$ from $U$ lie in $\hat A_i$, since $A_i^{c_0D}\subset\hat A_i$ and since $A_j\subset\hat A_j$ for $j\ne i$. Third, $\mathcal G_{\hat A}^c$ is rare in both laws. Indeed let $D''\ge D'$ be the smallest distance of the sets $\hat A_i$. By the proof of (i) $\int|\rho_{\hat A}-1|\,d\mathsf Q_{\hat A}\le Cn\,r^Ce^{-2c_4D''}$, if $c_4$ is small. So by Markov's inequality both probabilities are at most $Cn\,r^Ce^{-c_4D'}\le Cn\,r^Ce^{-c_4c_0D}$. The value of the threshold does not enter otherwise, except that it is at most $e^{-c_4c_0D}\le\frac12$. So $d\mathsf P_{\hat A}\le2\,d\mathsf Q_{\hat A}$ and $d\mathsf Q_{\hat A}\le2\,d\mathsf P_{\hat A}$ on $\mathcal G_{\hat A}$. If the spins on $\hat A$ have the law $\mathsf Q_{\hat A}$ at time $0$, then under the kernel of $\hat Ee^{-t\widehat H}$ the spins on $A$ have the law $\mathsf Q_A$ at time $t$. So the proofs do not change.

This gives the bounds with $\mathcal J_Ag=\one_{\mathcal G_A}g$ on the left side. The function $g$ is also a function on $\hat A$. So $\one_{\mathcal G_{\hat A}}g=\mathcal J_{\hat A}g$ has a norm of at most $\sqrt2\,\|g\|$ in $L^2(\pi)$, and the same holds for $\hat A'$. Hence for each two of the events $\mathcal G=\mathcal G_A,\mathcal G_{\hat A},\mathcal G_{\hat A'}$ we may write the difference of the functions $\one_{\mathcal G}g$ as at the end of the proof of (iv), and $e^{-tH}$ maps it to a vector of norm at most $\epsilon_t\|g\|$. In the copies the argument is the same. This gives the first display and the first two terms of the second one. The third term follows from the first display for $\hat A$ and for $\hat A'$.
\end{proof}

\begin{remark}\label{clu0:copies}
All results of this section hold for $k$ independent copies of the system in place of one, with $H_1+\dots+H_k$ in place of $H$. Indeed the copies are one ferromagnetic Ising model on $k$ disjoint lattices, the patches and the boxes lie in one of them, and association holds for the product law. From Lemma~\ref{clu0:vacuum} on the constants do \emph{not} depend on $k$, if the conditions contain $\log(kr\theta)$, $\log(kr)$ and $\log(nkr)$ in place of $\log(r\theta)$, $\log r$ and $\log(nr)$, and if the errors get a factor $Ck^C$. For this compare the laws in one copy after the other. Then the distances in total variation and the probabilities of the exceptional events are added over the copies, and \eqref{clu0:squares} is used once, for the laws of all copies together. The constants in Corollary~\ref{rare:states}(iv) do not depend on $k$, and the energy bound $y$ is the one for the sum of the energies. In Proposition~\ref{clu0:products} there are $n$ regions in each of the $k$ copies, and the maps $\mathcal J_A$ and $\iota_A$ are the products of the maps for the single copies. The density of each copy is close to one on its event. So the norms are at most $(1+e^{-c_4D})^k\le2$, and on the intersection of the events the product of the $k$ densities is at most $2$.
\end{remark}

\subsection{Few balls, and an empty collar}\label{sec:balls0}
Every excitation costs energy. So a state with energies at most $y$ should be a sum of functions that depend on the spins in a bounded number of small regions only. We prove this in Theorem~\ref{balls:main}, and deduce from it that among many thin sets in the plane one does not matter: the state is a sum of functions each of which does not depend on the spins in one of these sets (Corollary~\ref{balls:collars}). With a field we proved only this consequence, in \cite[Proposition~VIII.6.5]{PartEight}, by a computation with the joint law of two rows. It used that typical pins are good. Here we expand the state itself in the pins, one tile after the other, and use Lemma~\ref{clu0:sm} for the terms with many distant tiles.

Let $y>0$ be fixed, and let $f$ be a state, that is, a vector with energies at most $y$. For disjoint finite sets $Z,I$ of tiles in the row let
\begin{equation}\label{balls:D}
 D^Z_I=\sum_{J\subset I}(-1)^{|I\setminus J|}\,E_{Z\cup J}f .
\end{equation}
This is a function of the spins on $Z\cup I$ with $\|D_I^Z\|\le2^{|I|}\|f\|$. It measures how the tiles in $I$ act \emph{together} on the conditional mean of $f$, if the spins on $Z$ are given.

\subsubsection{Distant tiles do not act together}
\begin{proposition}\label{balls:mixed}
There is $c_5>0$, which does not depend on $y$, and for each $n\ge1$ there is $T_0(n,y)$ with the following property. Let $T\ge T_0(n,y)$, $d_1=\lceil T^{23}\rceil$ and $\log r\le T$. Let $I=\{i_1,\dots,i_n\}$ be a set of tiles in a ball of radius $r$ in the row with mutual distances of at least $d_1$, and let $Z$ be any set of other tiles in this ball. Then
\[
 \|D_I^Z\|\le e^{-(c_5n-5y)T}\,\|f\| .
\]
\end{proposition}
\begin{proof}
We may increase $T$ by less than one lattice step, so that it is a time of the lattice. Constants $C_n$ may depend on $n$ and change from line to line. Let $f_T=e^{TH}f$. This is a state too, and $\|f_T\|\le e^{yT}\|f\|$. For every set $Y$ in the row at time $0$ we have $E_Yf=\E[f_T(\sigma_{(T)})\mid\sigma_Y]$. So
\[
 D_I^Z=\int f_T(\sigma_{(T)})\ \sum_{J\subset I}(-1)^{|I\setminus J|}\,\mu_J(d\sigma_{(T)}),\qquad\mu_J=\Pp\big(\sigma_{(T)}\in\cdot\mid\sigma_{Z\cup J}\big).
\]
Let $\mu=\mu_I$. We shall bound signed measures by multiples of $\mu$. The following remark is used all the time. Let $Y$ be a set of pins, $J'$ a set of at most $n$ other tiles in the row at time $0$, and $V$ a set in the row at time $T$. By Bayes' formula
\begin{equation}\label{balls:bayes}
 \frac{\Pp(\sigma_V\in d\omega\mid\sigma_Y,\sigma_{J'})}{\Pp(\sigma_V\in d\omega\mid\sigma_Y)}=\frac{\Pp(\sigma_{J'}\mid\sigma_Y,\sigma_V=\omega)}{\Pp(\sigma_{J'}\mid\sigma_Y)}\in[e^{-C_0n},e^{C_0n}],
\end{equation}
for all values of the pins and for finite or infinite $V$ (almost surely, if infinitely many spins are fixed), since each tile has distance at least one from the row at time $T$ (\cite[Proposition~VIII.3.1(i)]{PartEight}, one tile after the other).

\emph{1. Each part of the late row sees one tile.} For $1\le j\le n$ let $G_j$ be the set of the tiles in the row at time $T$ whose projections to the row at time $0$ have a distance of at most $\frac{d_1}3$ from $i_j$. These sets are disjoint. Let $G_0$ be the rest of the row at time $T$, and let $Y_j$ consist of $Z$ and of $G_0\cup\dots\cup G_{j-1}$. Put
\[
 \mu^*_J=\Pp(\sigma_{G_0}\in\cdot\mid\sigma_Z)\prod_{j=1}^n\Pp\big(\sigma_{G_j}\in\cdot\mid\sigma_{Y_j},\sigma_{J\cap\{i_j\}}\big).
\]
So in the $j$th factor the tiles of $J$ that are far from $G_j$ have been left out. For $\mu_J$ the factors are the same with $\sigma_J$ in place of $\sigma_\varnothing$ and of $\sigma_{J\cap\{i_j\}}$. We use \eqref{balls:bayes} for the quotient of the two $j$th factors, with $Y=Y_j\cup(J\cap\{i_j\})$ and $J'=J\setminus\{i_j\}$. The distance of $J'$ from $G_j$ is at least $\frac{d_1}2$. So by Proposition~\ref{clu0:mix}(iii), for $U=J'$, $d=\lfloor\frac{d_1}4\rfloor$, and the pins on $Y\cup G_j$ and on $Y$, the right side of \eqref{balls:bayes} is $1+O(C_ne^{-cd_1^{1/5}})$, unless the pins lie in one of the events $\mathcal B(\,\cdot\,)$ there. The same holds for $G_0$. Let $\mathcal B$ be the union of these events, for all $j$ and $J$. It is an event for the pins on $Z\cup I$ in the first row and on parts of the row at time $T$. Since the quotients are always bounded, and since $\mu_J\le C_n\mu$ by \eqref{balls:bayes},
\[
 |\mu_J-\mu_J^*|\le C_n\big(e^{-cd_1^{1/5}}+\one_{\mathcal B}\big)\,\mu .
\]
The contribution of this error to $\|D_I^Z\|$ is at most $C_n(e^{-cd_1^{1/5}}\|f_T\|+\E[\one_{\mathcal B}|f_T(\sigma_{(T)})|^2]^{1/2})$. By Lemma~\ref{clu0:layers} $\mathcal B$ is contained in a union of events $\mathcal B_\nu$, $\nu\ge0$, each of which depends on the pins in a cube of radius $2^{\nu+1}(r+d_1)$, with $\Pp(\mathcal B_\nu)\le C_n\exp(-c2^\nu d_1^{2/5})$. By Corollary~\ref{rare:states}(ii), for the slab between the two rows and with the direction of the time reversed, $\E[\one_{\mathcal B_\nu}|f_T(\sigma_{(T)})|^2]\le\exp(-c(2^\nu d_1^{2/5})^{2/9})\|f_T\|^2$. The slab has a height of the order $T$, so the condition there is $2^\nu d_1^{2/5}\ge C(T+\nu+\log(r+d_1))^9$. It holds for large $T$, since $\log r\le T$ and $d_1^{2/5}\ge T^{9.2}$. As $d_1^{4/45}\ge T^2$, the sum over $\nu$ is at most $e^{-cT^2}\|f\|$, and this is small compared with the claim.

\emph{2. The main term.} The $j$th factor of $\mu_J^*$ depends on $J$ only through the question whether $i_j\in J$. So the alternating sum factorizes:
\[
 \sum_{J\subset I}(-1)^{|I\setminus J|}\mu^*_J=\Pp(\sigma_{G_0}\in\cdot\mid\sigma_Z)\prod_{j=1}^n\Big(\Pp\big(\sigma_{G_j}\in\cdot\mid\sigma_{Y_j},\sigma_{i_j}\big)-\Pp\big(\sigma_{G_j}\in\cdot\mid\sigma_{Y_j}\big)\Big).
\]
We number the tiles of $G_j$ and write the $j$th difference as a telescoping sum over $k\in G_j$. In the term $k$ the tiles of $G_j$ before $k$ have their law with the pin $\sigma_{i_j}$, the tiles after $k$ have it without this pin, and in the $k$th place stands
\[
 \Delta_k=\Pp\big(\sigma_k\in\cdot\mid\sigma_{Y_{j,k}},\sigma_{i_j}\big)-\Pp\big(\sigma_k\in\cdot\mid\sigma_{Y_{j,k}}\big),\qquad Y_{j,k}=Y_j\cup\{k'\in G_j:\ k'\text{ before }k\}.
\]
Let $l$ be the integer part of $T/16$. The box $Q=Q_l(x_k)$ about the centre of $k$ contains no site of the row at time $0$. We use Lemma~\ref{rare:shell} for the pins of $Y_{j,k}$ in $Q$, and the argument in the proof of \cite[Lemma~VIII.3.5]{PartEight}: the law of $\sigma_k$, given the spins on the surface $\mathsf T$ about $x_k$ and the pins, has a density of at most $e^{C_0}$ with respect to the law of $\sigma_k$ given the pins only. So
\[
 |\Delta_k|\le C\,t_k\,\Pp\big(\sigma_k\in\cdot\mid\sigma_{Y_{j,k}},\sigma_{i_j}\big),\qquad t_k^2=\min\big(1,\bar\phi_{x_k}(\sigma_{Y_{j,k}},\sigma_{i_j})+\bar\phi_{x_k}(\sigma_{Y_{j,k}})\big),
\]
because both laws of $\sigma_{\mathsf T}$ are compared with the one for plus spins on $\partial Q$. By \eqref{balls:bayes} the law of all tiles of $G_j$ after $k$ without the pin $\sigma_{i_j}$ is at most $e^{C_0}$ times the one with this pin. (This is one factor for all these tiles together.) In the same way we may add the other pins of $I$ in all $n+1$ factors. So the signed measure that belongs to $k_1\in G_1,\dots,k_n\in G_n$ is at most $C_n\,t_{k_1}\cdots t_{k_n}\,\mu$ in absolute value. In $t_k$ we may add the other pins of $I$ too. Indeed $\bar\phi_{x_k}$ is the conditional mean of a nonnegative function of the spins on $\partial Q$ and of the pins in $Q$, and by \eqref{balls:bayes}, for spins on $\partial Q$ in place of the late row, additional pins on $I$ change it by a factor between $e^{-C_0n}$ and $e^{C_0n}$. Hence
\[
 t_{k_j}^2\le C_n\,\bar\phi_{x_{k_j}}(\sigma_{X_j}),\qquad X_j=Z\cup I\cup\{\text{the tiles of the row at time }T\text{ before }k_j\},
\]
if we order these tiles as $G_0,G_1,\dots,G_n$. The sets $X_1\subset X_2\subset\dots\subset X_n$ increase, so we shall use Lemma~\ref{clu0:sm} with the opposite numbering.

\emph{3. The pins are averaged away.} The main term is a sum over $k_1,\dots,k_n$. We bound the norm of each term, and add the norms in step 4. By the Cauchy--Schwarz inequality the square of the norm of the term with $k_1,\dots,k_n$ is at most
\[
 C_n\,\E\Big[\E\Big[\prod_j\bar\phi_{x_{k_j}}(\sigma_{X_j})\,\Big|\,\sigma_{Z\cup I}\Big]\ \E\big[|f_T(\sigma_{(T)})|^2\mid\sigma_{Z\cup I}\big]\Big].
\]
The boxes $Q_l(x_{k_j})$ are far from each other, and they do not meet $\mathcal X=Z\cup I$. So by Lemma~\ref{clu0:sm} for $h=1$ this is at most
\[
 C_n\,\E\Big[\mathsf p(\sigma_{Z\cup I})\,|f_T(\sigma_{(T)})|^2\Big],\qquad\mathsf p(\sigma_{Z\cup I})=\E\Big[\prod_j\delta_{x_{k_j}}\,\Big|\,\sigma_{Z\cup I}\Big].
\]
Let $T'=2T$, so $f_T=e^{-T'H}f_{T+T'}$, and by the Markov property and Jensen's inequality we may replace $|f_T(\sigma_{(T)})|^2$ by $|f_{T+T'}(\sigma_{(T+T')})|^2$. We estimate the mean that arises as in the proof of Lemma~\ref{rare:wrong}. Let $g=\prod_j\delta_{x_{k_j}}$ and $\mathsf p'(\sigma_{(T+T')})=\E[\mathsf p(\sigma_{Z\cup I})\mid\sigma_{(T+T')}]$. The mean is $\langle v,\mathsf O\,v\rangle$ with $v=e^{T'H}f_{T+T'}=f_{5T}$ and $\mathsf O=e^{-T'H}\,\mathsf p'\,e^{-T'H}$. For a bounded function $\psi$ of the row the Markov property gives
\[
 \langle\psi,\mathsf O^k\psi\rangle\le\|\psi\|_\infty^2\ \E\Big[\prod_{i=1}^k\mathsf p'\big(\sigma_{(2iT')}\big)\Big],\qquad\mathsf p'\big(\sigma_{(2iT')}\big)=\E\big[\,\E[g_i\mid\sigma_{Y_i}]\,\big|\,\sigma_{(2iT')}\big] ,
\]
where $g_i$ and $Y_i$ arise from $g$ and $Z\cup I$ by a translation in time. All these functions are nonnegative and decreasing. So by \eqref{rare:nested}, used for the $k$ rows and then for the $k$ sets $Y_i$, the mean on the right is at most $\E\prod_ig_i$. The projections of the $x_{k_j}$ have mutual distances of at least $\frac{d_1}4\ge4ln^2$, and $T'\ge8l$. So Corollary~\ref{two:heights}, with $2l$ and $T'$ in place of $l$ and $T$, gives $\|\mathsf O\|\le(Ce^{-cl})^n$ as in that proof. Hence the mean is at most $(Ce^{-cl})^n\|f_{5T}\|^2\le(Ce^{-cT/16})^ne^{10yT}\|f\|^2$.

\emph{4. End.} There are at most $(Cd_1^2)^n$ choices of the $k_j$, and $d_1$ is a power of $T$. So for large $T$ the main term is at most $e^{-2c_5nT}e^{5yT}\|f\|$ with $c_5=\frac c{80}$, say, and the errors of step 1 are smaller.
\end{proof}

\subsubsection{The expansion}
\begin{theorem}[Few balls]\label{balls:main}
Let $y>0$ and $N_1\ge1$. There are an integer $n$ and $c,T_0>0$ with the following property. Let $T\ge T_0$, let $B$ be a union of tiles in a ball of radius $r\ge2$ in the row, which may be empty, $\log r\le cT$, and let $f$ be a state. Then
\[
 E_Bf=\sum_Sf_S+f',\qquad\|f'\|\le e^{-N_1T}\|f\| .
\]
The sum has at most $(Cr^2)^n$ terms, and the same set $S$ may occur in several of them. Each $S\subset B$ is a union of at most $n$ sets of tiles of diameter at most $T^{24}$, and $f_S$ is a function of $\sigma_S$ that is a sum of at most $2^n$ functions $\pm E_{S'}f$ with $S'\subset S$. So $\|f_S\|\le2^n\|f\|$. Each single function $E_{S'}f=E_{S'}E_Bf$ is made from $E_Bf$. (We do not claim this for their sum $f_S$.)
\end{theorem}
\begin{proof}
Let $1,\dots,K$ be the tiles of $B$, $K\le Cr^2$, and let $\mathbb B(i)$ be the set of the tiles at distance at most $d_1$ from the tile $i$. For a sequence $i_1>i_2>\dots$ define $S_0=\varnothing$ and
\[
 Y_j=S_{j-1}\cup\{1,\dots,i_j\},\qquad S_j=S_{j-1}\cup\big(\{1,\dots,i_j\}\cap\mathbb B(i_j)\big),\qquad j\ge1 .
\]
The sequence is \emph{admissible} if $i_{j+1}\notin S_j$ for all $j\ge1$. In this case the tiles $i_1,\dots,i_n$ have mutual distances greater than $d_1$. Indeed, if $i_{j+1}$ were in $\mathbb B(i_{j'})$ for some $j'\le j$, then $i_{j+1}<i_{j'}$ and $i_{j+1}\in S_{j'}\subset S_j$. We write $D_{i_1\dots i_j}^Z$ for \eqref{balls:D} with $I=\{i_1,\dots,i_j\}$, and $D^Z=E_Zf$ for $j=0$. By definition
\[
 D_I^{Z\cup\{i\}}-D_I^Z=D_{I\cup\{i\}}^Z\qquad(i\notin Z\cup I).
\]
Let $i_1,\dots,i_j$ be admissible, and add the tiles of $Y_j\setminus S_j=\{1,\dots,i_j\}\setminus S_j$ to $S_j\setminus I$ one after the other, in the order of their numbers. When $i=i_{j+1}$ is added, the set is $(S_j\setminus I)\cup(\{1,\dots,i-1\}\setminus S_j)$, and this is $Y_{j+1}$ without $i_1,\dots,i_{j+1}$. So
\[
 D_{i_1\dots i_j}^{Y_j\setminus I}=D_{i_1\dots i_j}^{S_j\setminus I}+\sum_{i_{j+1}}D_{i_1\dots i_{j+1}}^{Y_{j+1}\setminus I'},\qquad I'=I\cup\{i_{j+1}\},
\]
where the sum is over all $i_{j+1}<i_j$ for which the longer sequence is admissible. For $j=0$ this holds with $Y_0=B$. We begin with $E_Bf=D^{Y_0}$ and use this $n$ times:
\[
 E_Bf=\sum_{j=0}^{n-1}\ \sum_{i_1,\dots,i_j}D_{i_1\dots i_j}^{S_j\setminus I}+\sum_{i_1,\dots,i_n}D_{i_1\dots i_n}^{Y_n\setminus I}.
\]
This is an identity. The terms of the first sum are the $f_S$ with $S=S_j$, a union of $j$ sets in balls of radius $d_1+1$. The second sum is $f'$. By Proposition~\ref{balls:mixed} it is at most $(Cr^2)^ne^{-(c_5n-5y)T}\|f\|$. If $\log r\le\frac{c_5}8T$, this is at most $C^ne^{-(\frac34c_5n-5y)T}\|f\|$, and we choose $n$ such that $\frac12c_5n\ge5y+N_1$.
\end{proof}

\subsubsection{An empty collar}
\begin{corollary}\label{balls:collars}
Let $y>0$ and $N_1\ge1$, and let $n$ be as in Theorem~\ref{balls:main} for $N_1+1$. Let $q>2n$. There are $c,T_0>0$, depending on $q$ too, with the following property. Let $T\ge T_0$ and $\log r\le cT$. Let $B$ be a union of tiles in a ball of radius $r\ge2$ in the row, and let $\mathcal C_1,\dots,\mathcal C_q$ be sets of tiles such that every ball of radius $T^{25}$ meets at most two of them. Let $B_*$ be a finite or infinite union of tiles that contains $B^{T^{25}}$, and let $Q_j=E_{B_*\setminus\mathcal C_j}$. Then for all states $f$
\[
 \|(1-Q_q)\cdots(1-Q_1)f\|\le\|(1-E_B)f\|+e^{-N_1T}\|f\| .
\]
\end{corollary}
So $f=\sum_jg_j$, up to such an error, with $g_j=Q_j(1-Q_{j-1})\cdots(1-Q_1)f$. The function $g_j$ does not depend on the spins in the collar $\mathcal C_j$, and $\|g_j\|\le\|f\|$.
\begin{proof}
Since $\|1-Q_j\|\le1$, we may replace $f$ by $E_Bf$, and then by a term $f_S$ of Theorem~\ref{balls:main}. There are at most $(Cr^2)^n$ of them. The set $S$ lies in at most $n$ balls of radius $T^{24}$. Each of the balls of radius $T^{25}$ about the same centres meets at most two of the sets $\mathcal C_j$. So there is an index $j$ for which the set $S^{(q+1)d_1}$ does not meet $\mathcal C_j$. Let $w_0=f_S$ and $w_i=(1-Q_i)w_{i-1}$. We claim that for $i<j$ the vector $w_i$ is a function $w_i'$ on $S^{i(d_1+2)}$ that is a sum of at most $2^{n+i}$ functions made from $E_Bf$, up to an error of at most $C_q\,e^{-cd_1^{2\alpha}}\|f\|$. Indeed Proposition~\ref{clu0:local}(ii) for $X=B_*\setminus\mathcal C_{i+1}$, $A=S^{i(d_1+2)}$ and a ball of radius $r+2qd_1$ shows that $Q_{i+1}w_i'$ is a function on $S^{(i+1)(d_1+2)}$ up to such an error, and $\|1-Q_{i+1}\|\le1$. The set $S^{(j-1)(d_1+2)}$ lies in $B_*$ and does not meet $\mathcal C_j$. So $(1-Q_j)w_{j-1}'=0$. Hence $\|w_q\|\le\|w_j\|\le C_q\,e^{-cd_1^{2\alpha}}\|f\|$, and $d_1^{2\alpha}\ge T^2$. The sum over $S$ is at most $(Cr^2)^nC_qe^{-cT^2}\|f\|$, which is small.
\end{proof}

All statements of this section hold for $k$ independent copies of the system, with $H_1+\dots+H_k$ in place of $H$ and with the conditional expectations given the spins of all copies on a set. The constants depend on $k$ (Remark~\ref{clu0:copies}).

\subsection{Finite readings in the pure phase}\label{sec:readings0}
Lemma~II.2.4 of \cite{PartTwo} says that a bounded part of the lattice acts on distant spins only through finitely many smeared field variables, up to a small error. In \cite[Section~VIII.5]{PartEight} it is proved below the critical temperature with a field. We need it for the plus state without a field. The proof becomes shorter. It needs estimates in regions of bounded size only, and these are uniform in the fields and in the fixed spins outside. So it does not matter that there are two phases. (The compactness that comes from these finitely many readings is needed, together with the propagation estimates, to show that the slow vectors are sums of eigenvectors of $M$. A mass gap and a unique vacuum are not enough for this. Take a generalized free field whose masses have a continuous distribution on an interval $[a,b]$ with $a>0$. It has a unique vacuum and a gap, but its vectors with one particle are not sums of eigenvectors of $M$. For such a field no finite number of readings is enough.)

Lengths are in units of $R=R(\beta)$ lattice steps, $\beta>\beta_c$ is close to $\beta_c$, $\Pp$ is the plus state without a field, and $\Pp_0$ is the free state with the same coupling, that is, the limit of the laws in cubes with a free boundary.

\begin{lemma}\label{read0:density}
\cite[Lemma~VIII.5.1]{PartEight} holds for $\Pp$ and for $\Pp_0$: if $U$ is contained in $q$ cubes of radius $r\in[\frac1R,1]$ about sites, and $V$ has distance at least $\frac r2$ from $U$, then for all pins the density of the law of the spins on $U$ given the spins on $V$, with respect to their law without this condition, lies between $e^{-qC_0}$ and $e^{qC_0}$.
\end{lemma}
\begin{proof}
It is proved there for the Ising model on finite sets with any fields and pins. For a state on the whole lattice one conditions on the spins outside of a large cube, and the bound does not depend on their law.
\end{proof}

\begin{lemma}\label{read0:readings}
Lemma~II.2.4 of \cite{PartTwo} holds for the plus states $\Pp$ without a field, for $\beta\downarrow\beta_c$, and for finite families of systems of independent copies as there. The same is true for the minus states.
\end{lemma}
\begin{proof}
The appendix of \cite{PartTwo} derives the lemma from three facts (a), (b), (c). Besides them this derivation uses that the spins in a region depend on the other ones through its boundary only. It uses neither the uniqueness of the state nor the absence of a second phase. We show the three facts for $\Pp$, in the notation of \cite{PartTwo} and of \cite[Section~VIII.5]{PartEight}. For the minus states reverse all spins. A site whose cell lies in the collar $\mathcal C'$ is observed with the precision $\tau$ of the order $\mathsf t\,(R^3A_R)^{-1}$, see \cite[(VIII.5.5)]{PartEight}.

\emph{(a)} This is Lemma~\ref{read0:density}, as in \cite{PartEight}. For several copies the densities are multiplied.

\emph{(b) for one patch.} Let $Q_\ell\subset Q_D$ be cubes with the same centre and the radii $\frac1R\le\ell\le D\le c_1$, multiples of $\frac1R$. Let all sites of $Q_D\setminus Q_\ell$ be observed with a precision of at least $(\ell R)^{-3}A_{\ell R}^{-1}$. There may be further data and pins at finitely many sites outside of $Q_D$. Let $f$ be a bounded increasing function of finitely many spins outside of $Q_D$. We claim that for a small constant $c_1$
\begin{equation}\label{read0:patch}
 \E\,D_Y(f,Q_\ell)\le C\Big(\frac\ell D\Big)^8\|f\|_\infty ,
\end{equation}
where $D_Y(f,Q_\ell)$ is the difference of the conditional means of $f$ for all plus and for all minus on $Q_\ell$, given the data and the pins. For the free state $\Pp_0$, with finitely many further pins outside of $Q_D$, this is \cite[Lemma~2.4]{Therm} with the exponent $8$. It holds for couplings $\beta>\beta_c$ by \cite[Proposition~2.7]{Ordered}, and its condition on the pair function is satisfied for small $c_1$, by the first step of the proof of \cite[(VIII.5.6)]{PartEight}. Let $\Lambda$ be a large cube that contains $Q_D$, all sites with data or pins, and the sites on which $f$ depends. Pin the spins at the sites outside of $\Lambda$ that have a neighbor in $\Lambda$ to the value $+1$. Under $\Pp_0$ with these pins the spins in $\Lambda$ have the law of the model in $\Lambda$ with plus spins outside. So \eqref{read0:patch} holds for this law, with a constant that does not depend on $\Lambda$. For $\Lambda\uparrow\Z^3$ these laws converge to $\Pp$ on every finite set. For given pins and data each of the two conditional means of $f$ in $D_Y(f,Q_\ell)$ is a quotient of two finite sums of probabilities of finitely many spins, multiplied by the Gaussian densities of the data. The denominators have positive limits. So $D_y(f,Q_\ell)$ converges for every value $y$ of the data. Write the data as a function of finitely many spins and of a noise with a fixed law, and use $0\le D_y(f,Q_\ell)\le2\|f\|_\infty$ and dominated convergence. So \eqref{read0:patch} follows for $\Pp$, with the same constant.

\emph{(b) for bounded increasing functions, and for integrable functions.} This part of the proof in \cite{PartEight} uses the bound for one patch, Lemma~\ref{read0:density}, and inequalities for ferromagnetic models with arbitrary fields and pins. With $\ell=C\mathsf t^{-1/(3-p)}$, rounded up to a multiple of $\frac1R$, there are at most $C\ell^{-2}$ patches, and
\[
 \E|\Cov(f,g\mid Y)|\le C\ell^{-2}\Big(\frac\ell D\Big)^8\|f\|_\infty\|g\|_\infty\le C'\mathsf t^{-6/(3-p)}\|f\|_\infty\|g\|_\infty
\]
for bounded increasing $f$ and $g$, where $C'$ depends on the geometry only, for $\mathsf t\ge\mathsf t_0$ and $R\ge R(\mathsf t)$. The step to integrable functions and to independent copies does not change.

\emph{(c)} Let $Q$ be a cube that contains all sites whose cells meet the collar, and $Q'$ the cube with the same centre whose radius is larger by two. Given the spins on $\partial Q'$, the spins in $Q'$ have the same law under $\Pp$ and under $\Pp_0$. So by Lemma~\ref{read0:density} the density $\varrho$ of the law of $\sigma_Q$ under $\Pp$, with respect to the one under $\Pp_0$, lies between $e^{-C}$ and $e^C$. The data $Y$ depend on $\sigma_Q$ and on the noise only. So the density of $Y$ under $\Pp$ weighted by a function $f$ with $|f|\le C_1$ is the density of $Y$ under $\Pp_0$ weighted by $\E[f\mid\sigma_Q]\,\varrho$, and the absolute value of this function is at most $C_1e^C$. For $\Pp_0$ and all functions with a given bound these densities lie in a compact set of $L^2(\gamma_{\mathsf t})$. This is item~(iv) in the appendix of \cite{PartTwo}, and its conditions are \cite[Lemma~VIII.5.2(i) and (ii)]{PartEight}. The same holds for independent copies.
\end{proof}
As in \cite{PartTwo} the threshold for $\mathsf t$ depends on the geometries, on the numbers of copies and on the error $\epsilon$ in the lemma, and the reading and $R_0$ depend on these and on $\mathsf t$. They do not depend on $\beta$.

\section{Cluster boosts, asymptotic velocities, and slow states}\label{app:boosts}
\noindent\emph{Conventions:} Lengths are in units of $R=R(\beta)$ lattice steps, $H=H_R$ (or the limit Hamiltonian), and in Appendix~\ref{sec:uses0} the bare symbol $m>0$ denotes the mass gap of the limit theory (see Table~\ref{tab:notation}).

\subsection{The boosts of a cluster: what changes}\label{sec:boosts0}
Section~II.4 of \cite{PartTwo} puts the lattice rows and the limit theory in one space, and shows that energy, momentum and the generators of the boosts are sums over distant clusters. In the pure phase three things change. Distant regions are close to independent in total variation only, and not for all values of the spins. A vector $e^{-sH}f$ is local up to an error that depends on $s$. And a function of the spins in two distant regions belongs to a function on two copies of the system only if one leaves out a rare event. We show that nothing else changes. By Section~\ref{sec:rare} the rare events do no harm after an application of $e^{-sH}$.

\subsubsection{What we use}\label{bst:inputs}
Balls and regions lie in the plane, and a region is a union of tiles. For a region $G$ and $\theta\ge1$ let $G_\theta$ be the set of the sites over $G$ with times in $(0,\theta]$. Let $P$ be the law of the plus state, and $Q$ the law of two independent copies of it. If $G,G'$ are disjoint regions, then a pair of assignments on $G_\theta$ and on $G'_\theta$ is a configuration for $P$, and also one for $Q$, with $G_\theta$ in the first copy and $G'_\theta$ in the second one. The distance of two laws is the one in total variation. Fix $\delta_0\in(0,\frac1{45})$. By Section~\ref{sec:clu0} there is $C$ with the following properties. Let $\varrho\ge2$, and let $d\ge(C\log\varrho)^{1/\delta_0}$. Let all regions lie in a ball of radius $C_8\varrho$, $\theta\le3$, and
\[
 \tau=\tau(d)=\exp\big(-d^{\,9\delta_0}\big).
\]
The constants may depend on $C_8$, and on a number $c_0\in(0,\frac14]$ that is fixed in this section.
\begin{enumerate}[label=\textup{(M\arabic*)}]
\item If $G$ and $G'$ have distance at least $c_0d$, then the laws of the spins on $G_\theta\cup G'_\theta$ and on the row at time $0$ over $G\cup G'$ under $P$ and under $Q$ have a distance of at most $\tau$.
\item Let $G$ and $G'$ be as in (M1), let $G_+\supset G^{c_0d/2}$ and $G'_+\supset G'^{c_0d/2}$ be disjoint regions, and let $N\supset G_+\cup G'_+$ be a region. For an assignment $X$ on $N$ at time $0$ let $P^X$ be the law of the spins on $G_\theta\cup G'_\theta$ given $X$, and $Q^X$ the product of the law on $G_\theta$ given $X$ on $G_+$ and of the law on $G'_\theta$ given $X$ on $G'_+$. Then $\E\|P^X-Q^X\|\le\tau$, where $X$ has its law under $P$.
\item Let $0<s\le1$, and let $\mathsf A$ be a square integrable function of the spins on $G_\theta$ at times larger than $s$. Then $\|(1-E_{G^{c_0d/2}})\mathsf A^0\|\le Ce^{-cs\,d^{\delta_0}}(\E|\mathsf A|^2)^{1/2}$ with $\mathsf A^0=\E[\mathsf A\mid\sigma_{(0)}]$.
\end{enumerate}
Indeed (M1) and (M2) are Lemma~\ref{clu0:vacuum}(ii) with $\frac{c_0d}3$ in place of $d$, for the pinned sets $\varnothing$ and $N$. For (M2) we use this lemma also for the single region $G$ and the pinned set $G_+$, and for $G'$ and $G'_+$, to pass from the row on $G^{c_0d/3}$ to the row on $G_+$. The bounds there are $Ce^{-cd^{1/5}}$. For large $d$ this is smaller than $\tau$, since $9\delta_0<\frac15$. The third property is Proposition~\ref{clu0:smooth}, whose exponent $\frac2{45}$ is larger than $\delta_0$.

We write $\eta_s=Ce^{-cs\,d^{\delta_0}}$, where $C$ and $c$ may change from line to line. By Corollary~\ref{rare:states}(i) and (iv), if $F$ is a function of the spins in a slab of radius $C_8\varrho$ and height $3$, for one system or for two copies, with $0\le F\le1$ and a mean of at most $C\tau^{1/2}$ in the vacuum, then
\begin{equation}\label{bst:rare}
 \|F\|_{[s]}\le\eta_s\qquad(0<s\le1).
\end{equation}
Indeed $\E[F]\le e^{-s'}$ with $s'=c\,d^{\,9\delta_0}$, and this number is at least $C(3+\log\varrho)^9$. We use this in three forms.
On the lattice $e^{-sH}$ stands for $e^{-s'H}$, where $s'\ge s$ is the first multiple of $\frac1R$. In the scaling limit this makes no difference.
\begin{lemma}\label{bst:forms}
Let $F$ be as above, and $0<s\le1$.
\begin{enumerate}
\item If $f$ is a function of the row at time $0$ in the ball, with $|f|\le F|f|$ and $F$ an indicator, then $\|e^{-sH}f\|\le\eta_s\|f\|$.
\item Let $\mathsf A$ be a square integrable function of the spins in the slab at times larger than $s$. Then $\E[F_0|\mathsf A^0|^2]\le\eta_s^2\,\E|\mathsf A|^2$, if $F_0$ is a function of the row at time $0$ with the properties of $F$.
\item Let $F$, $\mathsf V\ge0$ and $\mathsf U$ be functions of the spins in the slab at times larger than $s$ only, with $|\mathsf U|^2\le F\,\mathsf V$ and $\E\mathsf V<\infty$. Then $\|\mathsf U^0\|\le\eta_s\,(\E\mathsf V)^{1/2}$.
\end{enumerate}
The same holds for two copies. There $\mathsf A^0$ is the conditional mean given the two rows at time $0$.
\end{lemma}
\begin{proof}
(i) $\langle\psi,e^{-sH}f\rangle=\langle Fe^{-sH}\psi,f\rangle$, and $\|Fe^{-sH}\psi\|\le\|F\|_{[s]}\|\psi\|$. (ii) All spins in $\mathsf A$ have times at least $s'$, the first multiple of $\frac1R$ that is not smaller than $s$. The function $\mathsf A$ translated by $-s'$ in time is a function $\mathsf A^{\leftarrow}$ of the spins at times $\ge0$, and $\mathsf A^0=e^{-s'H}(\mathsf A^\leftarrow)^0$. So the claim is \eqref{bst:rare} for the vector $(\mathsf A^{\leftarrow})^0$, whose norm is at most $(\E|\mathsf A|^2)^{1/2}$. (iii) With the same translation of all three functions
\[
 |\langle\psi,\mathsf U^0\rangle|=\big|\E\big[\overline{(e^{-s'H}\psi)(\sigma_{(0)})}\,\mathsf U^\leftarrow\big]\big|\le\E\big[F^\leftarrow|(e^{-s'H}\psi)(\sigma_{(0)})|^2\big]^{1/2}\,\E[\mathsf V]^{1/2}
\]
by the Cauchy--Schwarz inequality, and $F^\leftarrow$ has the properties of $F$.
\end{proof}

\subsubsection{The space for both, and the localization of rotated vectors}
We go through the places in \cite[Section~II.4]{PartTwo} where the model enters.
\begin{enumerate}[label=(\alph*)]
\item \emph{The space for both, Lemma~II.4.1.} The spaces are those of \cite[Section~II.4]{PartTwo}. So $\mathcal K$ is the ultraproduct of the spaces $L^2$ of the lattice rows, $\mathcal K^{(k)}$ is the one of the spaces of $k$ independent rows, and the space $\cH$ of the limit theory is a subspace of $\mathcal K$. We have $\cH^{\otimes k}\subset\mathcal K^{\otimes k}\subset\mathcal K^{(k)}$, and $\mathcal K^{(k)}$ is larger than $\mathcal K^{\otimes k}$ in general. The lattice operators act on $\mathcal K$ and on $\mathcal K^{(k)}$, and the Poincar\'e group acts on $\cH$ and on $\cH^{\otimes k}$ only. The number $R$ runs through the values of $R(\beta)$, with one $\beta$ for each of them, and the ultrafilter contains this set. One needs the limit of the lattice fields and its symmetries, that is, Theorem~\ref{pure:limit}, and the readings, that is, Lemma~\ref{read0:readings}, which takes the place of Lemma~II.2.4 in the proof. It holds for all bounded functions of the row, and all bounds for the error in the proof use the second moment of the function only. The mean of the field is not zero. For tests $f$ with support in a fixed bounded set the second moment of $X_R(f)$ is at most a constant times $R^{-3}\sum_{i\in\Z^3}|f(i/R)|^2$. For the field that is constant on the cells of side $\frac1R$, and in the limit, the second moment is at most a constant times the square of the norm of $f$ in $L^2$, by Theorem~\ref{pure:limit}(i) and \eqref{pure:lattice}, as in \cite[Section~VIII.7(a)]{PartEight}. So $e^{-sH}E_B$ is a Hilbert--Schmidt operator with values in $\cH$ for every bounded region $B$ and $s>0$. This holds for all vectors, also for those that belong to the wrong phase in $B$.
\item \emph{Proposition~II.4.2, the bound} $\|e^{\alpha(K_u-z_uH)}e^{-sH}E_B\|\le1$ for $|\alpha|\le cs/r$. Here $B$ is a ball of radius $r\ge1$ about $z$, $0<s\le r$, $u$ is a vector of Euclidean length one in the plane, $K_u$ is the generator of the boosts in the direction $u$ with $i[H,K_u]=P_u$, and $z_u=z\cdot u$. It uses the rotations of the limit theory, the reconstruction theorem and (a), and no mixing. The growth of the moments that is needed for the reconstruction theorem is \cite[(VIII.4.6)]{PartEight}. For the plus state it was shown in step 5 of the proof of Theorem~\ref{pure:limit}.
\item \emph{Proposition~II.4.2, the localization \textup{(II.4.1)}.} It takes the form
\begin{equation}\label{bst:rotlocal}
 \big\|(1-E_{A^{\varsigma}})\,e^{\alpha(K_u-z_uH)}\,e^{-sH}E_A\big\|\le Ce^{-cs\,\varsigma^{\delta_0}}\qquad\text{for }\varsigma\ge(C\log\varrho)^{1/\delta_0},
\end{equation}
where $A$ lies in the ball of radius $\varrho\ge2$ about $z$, $0<s\le1$ and $|\alpha|\le cs/\varrho$. Indeed the rotated functionals $R_\alpha\mathsf A_k$ in the proof there live over $A^1$ at times in $(\frac s4,2s)$, and $\E|R_\alpha\mathsf A_k|^2=\E|\mathsf A_k|^2$. So this is (M3) with $\frac s4$ in place of $s$. The bound passes to weak limits.
\end{enumerate}

We also need a general remark.
\begin{lemma}\label{bst:convex}
Let $K$ be self-adjoint, $a>0$, let $w$ be in the domains of $e^{aK}$ and $e^{-aK}$, with $\|e^{\pm aK}w\|\le1$ and $\|w\|\le\eta\le1$. Then $\|e^{\alpha K}w\|\le\eta^{1/2}$ for $|\alpha|\le\frac a2$.
\end{lemma}
\begin{proof}
$\|e^{\alpha K}w\|^2$ is the integral of $e^{2\alpha\lambda}$ for the spectral measure of $K$ in $w$. So its logarithm is a convex function of $\alpha$, by H\"older's inequality.
\end{proof}
So for vectors of this kind closeness in norm implies closeness after a rotation by half of the angle.

\subsubsection{Two clusters}
\begin{enumerate}[label=(\alph*),resume]
\item \emph{The map $\mathcal J$.} Let $B$ and $B'$ be regions in the ball of radius $\varrho\ge2$ about $z$ with a distance of at least $d$, where $(C\log\varrho)^{1/\delta_0}\le d\le2\varrho$. Let $B_+\supset B^{c_0d}$ and $B'_+\supset B'^{c_0d}$ be regions in the ball of radius $2\varrho$ about $z$ with a distance of at least $c_0d$ from each other. The vectors below depend on the spins on $B$ and $B'$, and the map $\mathcal J$ reads the spins on $B_+$ and $B'_+$. These may be the $\frac d3$-neighborhoods of $B$ and $B'$, but in the application to grids they are other sets. Let $\mathsf q$ be the density of the law of the row at time $0$ on $B_+\cup B'_+$ under $P$ with respect to its law under $Q$. Let $\mathsf G$ be the event of Section~\ref{clu0:prod} for the sets $B_+$ and $B'_+$, with $c_0d$ in place of $D$, that is,
\[
 \mathsf G=\big\{|\mathsf q-1|\le e^{-c_4c_0d}\big\}.
\]
For large $d$ we have $\frac12\le\mathsf q\le2$ on $\mathsf G$, and $P(\mathsf G^{\rm c})+Q(\mathsf G^{\rm c})\le C\varrho^Ce^{-c_4c_0d}\le\tau$ by Proposition~\ref{clu0:products}(i). Only these bounds are used below. So the threshold may also be $e^{-c_4D'}$ with any number $D'$ between $c_0d$ and the distance of $B_+$ and $B'_+$, and the same map $\mathcal J$ can be used for different $d$. The map $\mathcal J$ is now
\[
 \mathcal J:\mathcal K^{(2)}\to\mathcal K,\qquad\mathcal Jg=\one_{\mathsf G}\,(E_{B_+}\otimes E_{B'_+})g ,
\]
read as a function of the row on $B_+\cup B'_+$. So $\|\mathcal Jg\|^2\le2\|g\|^2$. The map $\mathcal J'$ in the other direction, $\mathcal J'f=\one_{\mathsf G}E_{B_+\cup B'_+}f$, read as a function on two copies, satisfies $\|\mathcal J'f\|^2\le2\|f\|^2$. The products $\mathcal J'\mathcal J$ and $\mathcal J\mathcal J'$ are the multiplications by $\one_{\mathsf G}$, after the projections. Let $u$ be a vector for two copies with energies at most $y$, $d\ge d_0(y)$, and let $g$ be its projection to the functions of the spins on $B_+$ and $B'_+$. By Corollary~\ref{rare:states}(iv) $\E_Q[\one_{\mathsf G^{\rm c}}|g|^2]\le\eta^2\|u\|^2$ with a small $\eta$. So $\big|\|\mathcal Jg\|^2-\|g\|^2\big|\le(\eta^2+e^{-c_4c_0d})\|u\|^2$. The error is small relative to $u$, and not always relative to $g$. For general vectors $\mathcal J$ is bounded, but not almost isometric. Proposition~\ref{bst:additive} uses the bound only.
\end{enumerate}
\begin{proposition}[Boosts act on clusters separately]\label{bst:additive}
There are $C,c>0$, which depend on $c_0$, with the following property. Let $0<s\le1$ and let $B,B',B_+,B'_+,\varrho,d,z$ be as in \textup{(d)}. Put $K=K_u-z_uH$ and $a=cs/\varrho$, and let $K_\otimes$ be the closure of $K\otimes1+1\otimes K$ on $\cH\otimes\cH$. For complex $\zeta$ with $|\operatorname{Re}\zeta|\le a$, $|\operatorname{Im}\zeta|\le a$ and \emph{all} $g=(E_B\otimes E_{B'})g\in\mathcal K^{(2)}$
\[
 \big\|e^{\zeta K}e^{-sH}\mathcal Jg-\mathcal J\,e^{\zeta K_\otimes}\big(e^{-sH}\otimes e^{-sH}\big)g\big\|\le C\,e^{-cs\,d^{\delta_0}}\,\|g\| .
\]
\end{proposition}
\begin{proof}
Let $\|g\|=1$. All regions below lie in the ball of radius $4\varrho$ about $z$. So by (b) all vectors $e^{\alpha K}e^{-s'H}f$, $e^{\alpha K_\otimes}(e^{-s'H}\otimes e^{-s'H})f$ with $s'\ge\frac s4$ and functions $f$ in this ball have at most the norm of $f$ for $|\alpha|\le a_1=c_1s/\varrho$. We show the claim for real $\zeta=\alpha$ with $|\alpha|\le\frac{a_1}2$ first. A vector of this kind that is at most $\eta_s$ for $\alpha=0$ is at most $\eta_s^{1/2}$ for these $\alpha$, by Lemma~\ref{bst:convex}, and $\eta_s^{1/2}$ is again of the form $\eta_s$.

\emph{1. We cut $g$.} Let $\mathsf G_0$ be the event $\mathsf G$ for $B$ and $B'$ in place of $B_+$ and $B'_+$, and $g_1=\one_{\mathsf G_0}g$. Since $B\subset B_+$ and $B'\subset B'_+$, we have $\mathcal Jg=\one_{\mathsf G}g$. The vector $g_1$ is a function on $B\cup B'$, and as a function of the row of one system it has at most the norm $\sqrt2$. For two copies $\|(e^{-sH}\otimes e^{-sH})(g-g_1)\|\le\eta_s$ by Lemma~\ref{bst:forms}(i). For one system
\[
 \mathcal Jg-g_1=\one_{\mathsf G}\one_{\mathsf G_0^{\rm c}}\,g-\one_{\mathsf G^{\rm c}}\one_{\mathsf G_0}\,g .
\]
The two functions on the right have norms of at most $\sqrt2$, since the density of the law of the row on $B_+\cup B'_+$ is at most $2$ on $\mathsf G$, and the one on $B\cup B'$ is at most $2$ on $\mathsf G_0$. They vanish outside of rare events. So $\|e^{-sH}(\mathcal Jg-g_1)\|\le\eta_s$, and the same holds after the rotation. So it is enough to compare
\[
 e^{\alpha K}e^{-sH}g_1\qquad\text{and}\qquad\mathcal J\,e^{\alpha K_\otimes}(e^{-sH}\otimes e^{-sH})g_1 .
\]

\emph{2. Common readings.} As in \cite{PartTwo} we use one geometry with a part near $B$ and a part near $B'$, at times in $(\frac s2,\frac{3s}2)$, for one system and for two copies, and a reading $W$ for a given tolerance. It is a function of the field in the two parts and of independent noise. Let $P(x)$ and $Q(x)$ be the probabilities of the value $x$ of $W$, and $P_x$ and $Q_x$ the conditional laws of the spins on $B\cup B'$ at the time $s$ given $W=x$. By (M1) for the neighborhoods of width one of $B$ and $B'$ the joint laws of these spins and of $W$ under $P$ and $Q$ have a distance of at most $\tau$. Let $\mathcal X$ be the set of all $x$ with
\[
 \tfrac12\le\frac{P(x)}{Q(x)}\le2,\qquad\|P_x-Q_x\|\le\tau^{1/2} .
\]
Then $W\notin\mathcal X$ has a probability of at most $C\tau^{1/2}$ under $P$ and under $Q$. Let $c_x=\E_Q[g_1(\sigma_{(s)})\mid W=x]$ and $c'_x=\E_P[g_1(\sigma_{(s)})\mid W=x]$. For two laws $\mu,\mu'$ and a square integrable function $f$
\begin{equation}\label{bst:trick}
 \Big|\int f\,d(\mu-\mu')\Big|^2\le4\,\|\mu-\mu'\|\Big(\int|f|^2d\mu+\int|f|^2d\mu'\Big),
\end{equation}
by the Cauchy--Schwarz inequality for the measure $|\mu-\mu'|\le\mu+\mu'$, whose total mass is $2\|\mu-\mu'\|$. So
\[
 \sum_{x\in\mathcal X}P(x)\,|c_x-c'_x|^2\le4\tau^{1/2}\sum_{x\in\mathcal X}P(x)\big(\E_P[|g_1|^2\mid x]+\E_Q[|g_1|^2\mid x]\big)\le C\tau^{1/2} .
\]
We define functionals, for one field and for two independent fields:
\[
 \mathsf A_1=\sum_xc'_x\,\Pp(W=x\mid\cdot\,),\qquad\mathsf A=\sum_xc_x\,\Pp(W=x\mid\cdot\,),\qquad\mathsf B=\sum_{x\in\mathcal X}c_x\,\Pp(W=x\mid\cdot\,).
\]
The function $\mathsf B$ is used for two independent fields, and for one field, where we write $\mathsf B^{\rm d}$. So $\E_Q|\mathsf B|^2\le1$ and $\E_P|\mathsf B^{\rm d}|^2\le2$. If the tolerance tends to zero, then $\mathsf A_1\Omega\to e^{-sH}g_1$ and $\mathsf A(\Omega\otimes\Omega)\to(e^{-sH}\otimes e^{-sH})g_1$, as in Lemma~II.4.1. For every tolerance
\[
 \mathsf A_1-\mathsf B^{\rm d}=\sum_{x\in\mathcal X}(c'_x-c_x)\,\Pp(W=x\mid\cdot\,)+\sum_{x\notin\mathcal X}c'_x\,\Pp(W=x\mid\cdot\,).
\]
The second moment of the first sum is at most $C\tau^{1/2}$, and by (II.4.2) this bounds the square of the norm of its vector after every rotation by $|\alpha|\le a_1$. Let $\mathsf U$ be the second sum, $\mathsf F=\Pp(W\notin\mathcal X\mid\cdot\,)$ and $\mathsf V=\sum_x|c'_x|^2\,\Pp(W=x\mid\cdot\,)$. These are functions of the spins at times larger than $\frac s2$, since the noise is averaged. We have $|\mathsf U|^2\le\mathsf F\,\mathsf V$ by the Cauchy--Schwarz inequality for the sum, $\E\mathsf V\le2$, and the mean of $\mathsf F$ is at most $C\tau^{1/2}$. So by Lemma~\ref{bst:forms}(iii) the vector of $\mathsf U$ is at most $\eta_{s/2}$, and after a rotation by $|\alpha|\le\frac{a_1}2$ it is again of this form. The same holds for $\mathsf A-\mathsf B$ and two copies. All bounds are uniform in the tolerance. So it is enough to show
\begin{equation}\label{bst:diag}
 \big\|(R_\alpha\mathsf B)^{\rm d}\Omega-\mathcal J\,(R_\alpha\mathsf B)(\Omega\otimes\Omega)\big\|\le\eta_s .
\end{equation}

\emph{3. The rotated functional.} The functional $R_\alpha\mathsf B$ is a function of the fields over the neighborhoods $G,G'$ of width one of $B$ and $B'$, at times in $(\frac s4,2s)$, and its second moments are at most $1$ for $Q$ and $2$ for $P$, in the limit theory. So for almost all $R$ they are at most $2$ and $3$ on the lattice. Let $N$ be the ball of radius $4\varrho$ about $z$ in the row at time $0$. By (M3) $\|(1-E_N)(R_\alpha\mathsf B)^{\rm d}\Omega\|\le\eta_s$, since the distance from $G\cup G'$ to the complement of $N$ is at least $\varrho\ge\frac d2$. Let $X$ be the row on $N$. With the laws in (M2), for $G_+=B_+$ and $G'_+=B'_+$, which contain the $\frac{c_0d}2$-neighborhoods of $G$ and $G'$ for large $d$, we have
\[
 E_N(R_\alpha\mathsf B)^{\rm d}\Omega=\int R_\alpha\mathsf B\,dP^X,\qquad\mathcal J(R_\alpha\mathsf B)(\Omega\otimes\Omega)=\one_{\mathsf G}\int R_\alpha\mathsf B\,dQ^X .
\]
Let $\mathsf S=\{\|P^X-Q^X\|\le\tau^{1/2}\}$. By (M2) $P(\mathsf S^{\rm c})\le\tau^{1/2}$.

On $\mathsf S\cap\mathsf G$ the square of the difference is at most $4\tau^{1/2}(\int|R_\alpha\mathsf B|^2dP^X+\int|R_\alpha\mathsf B|^2dQ^X)$ by \eqref{bst:trick}. The mean of the first integral is $\E_P|(R_\alpha\mathsf B)^{\rm d}|^2\le3$. The second integral depends on the row on $B_+\cup B'_+$ only, and on $\mathsf G$ we may pass to the law for two copies with the factor $2$. So its mean over $\mathsf G$ is at most $2\,\E_Q|R_\alpha\mathsf B|^2\le4$.

On $\mathsf S^{\rm c}\cup\mathsf G^{\rm c}$, a rare event for the row on $N$, the first vector is at most $\eta_{s/4}$ by Lemma~\ref{bst:forms}(ii). Here we used $|E_N\psi|^2\le E_N|\psi|^2$ and that the event depends on $\sigma_N$ only. The second vector vanishes outside of $\mathsf G$. On $\mathsf G\cap\mathsf S^{\rm c}$ the mean of its square is at most
\[
 2\,\E_Q\Big[\mathsf F_1\,\big|(R_\alpha\mathsf B)(\Omega\otimes\Omega)\big|^2\Big],\qquad\mathsf F_1=\one_{\mathsf G}\,P\big(\mathsf S^{\rm c}\mid\text{the row on }B_+\cup B'_+\big),
\]
and $\E_Q[\mathsf F_1]\le2P(\mathsf S^{\rm c})\le2\tau^{1/2}$. So Lemma~\ref{bst:forms}(ii) for two copies bounds it by $\eta_{s/4}^2$. This proves \eqref{bst:diag}. The claim for real $\alpha$ follows as in \cite{PartTwo}, since the graphs of $e^{\alpha K}$ and $e^{\alpha K_\otimes}$ are weakly closed and $\mathcal J$ is bounded.

\emph{4. The strip.} The difference is analytic for $|\operatorname{Re}\zeta|<\frac{a_1}2$, bounded by $C$ there, and at most $\eta_s$ on the real segment. The two constants theorem gives the claim for $|\operatorname{Re}\zeta|\le\frac{a_1}4$, $|\operatorname{Im}\zeta|\le\frac{a_1}4$.
\end{proof}
Cauchy's formula bounds the derivatives as before: $\|(K^ke^{-sH}\mathcal J-\mathcal JK_\otimes^k(e^{-sH}\otimes e^{-sH}))g\|\le C_k(\varrho/s)^k\,\eta_s\,\|g\|$.
\begin{enumerate}[label=(\alph*),resume]
\item \emph{Several regions.} For $n$ regions with mutual distances of at least $d$ and $d\ge(C\log(n\varrho))^{1/\delta_0}$ the proof is the same, and the right side becomes $Cn^C\,e^{-cs\,d^{\delta_0}}\|g\|$, with constants that do not depend on $n$. Indeed by Lemma~\ref{clu0:vacuum}(ii) the distances in (M1) and (M2) are at most $n\tau$. The bound $\|\mathcal J\|\le\sqrt2$ and \eqref{bst:trick} compare two laws, whatever $n$ is. The bound in (b) holds for products, since a tensor product of contractions is a contraction, and Lemma~\ref{bst:convex} contains no constants. By Corollary~\ref{rare:states}(iv) the bound \eqref{bst:rare} holds for $n$ copies with constants that do not depend on $n$.
\item \emph{Translations and rotations of the plane.} Translations in space by at most $\frac{c_0d}4$, and rotations of the plane about a point of the ball by angles of at most $c\,c_0d/\varrho$, act on functionals geometrically. They move each point of the ball by at most $\frac{c_0d}4$. So the regions stay at a distance of at least $\frac{c_0d}2$ from the complements of $B_+$ and $B'_+$, and (M2) applies to them. The second moments and the times of the functionals do not change, and these maps are unitary. So steps 1 to 3 hold for them. As in \cite{PartTwo} only real angles are needed for the rotations of the plane. For the momentum we use the Euclidean length. By the spectral condition the Euclidean length of $P$ is at most $H$. So $\|e^{b\cdot P}e^{-sH}\|\le1$ for all real $b$ of Euclidean length at most $s$. Step 4, for one coordinate after the other, gives the bound for $e^{i\zeta\cdot P}$, if both coordinates of $\operatorname{Re}\zeta$ are at most $\frac{c_0d}8$ in absolute value and $\operatorname{Im}\zeta$ has a Euclidean length of at most $\frac s2$. Indeed the imaginary parts that occur have a length of less than $s$. Without any motion, that is, for $\zeta=0$, the proposition says that $e^{-sH}$ acts on clusters separately.
\item \emph{Localization at all times, Proposition~II.4.4.} Its proof does not work here, because it needs a rate in \textup{(M3)} that is linear in the distance. In Section~\ref{sec:uses0} we use steps of unit length in time instead, for states of bounded energy.
\end{enumerate}
In this sense, for a fixed smoothing time and in the ranges of the scales that we use, $H$, $P$ and $K$ are sums over the clusters, up to errors that are smaller than every inverse power of the distance.

\subsection{Velocities and slow states}\label{sec:uses0}
Sections~5 and~6 of \cite{PartTwo} construct the asymptotic velocities and show that slow states are particles. They use the model through the results of Sections~3 and~4 there, and at a few places directly. In the pure phase two things are different. First, the errors are of the form $\exp(-d^{\,\mathsf a})$ with a small exponent $\mathsf a$ in place of $e^{-cd}$ and $e^{-c\sqrt d}$. Second, some bounds hold only for vectors of bounded energy, or after an application of $e^{-\tau H}$ with $\tau\ge\frac14$, because an arbitrary function of the spins may be supported by configurations in the wrong phase. We first collect what we use. Then we treat long times, where a new argument is needed. After that we go through the two sections.

We use the spaces and the conventions of \cite{PartTwo}. So $\mathcal K^{(k)}$ is formed from the spaces $L^2(\pi_R^{\otimes k})$ on the lattice, as in Section~II.4. It contains $\cH^{\otimes k}$ and is larger than $\mathcal K^{\otimes k}$, and the operators of the Poincar\'e group act on $\cH^{\otimes k}$. The generator of the boosts in the direction of a Euclidean unit vector $u$ is $K_u$, with $i[H,K_u]=P_u$. We fix an energy bound $y\ge m$ and put $n_0=\lfloor6y/m\rfloor$. From Section~\ref{use:five} on all vectors are orthogonal to the vacuum, unless we say otherwise.

\subsubsection{What we use}\label{use:facts}
There is a number $0<\mathsf a\le\frac1{60}$ such that (A) to (H) hold for $r\ge2$ and all $d$ with $d^{\,\mathsf a}\ge C\log r$. All regions are unions of tiles in a ball of radius $r$ in the row, and $C$ may depend on the energy bound $8y$. We write $\varepsilon(d)=C\exp(-d^{\,\mathsf a})$. The bounds in the sections that we quote have larger exponents than $\mathsf a$. So constants and factors like $r^C$ are absorbed here. A vector $v$ is \emph{near} a region $A$, with the error $\eta$, if $\|(1-E_A)v\|\le\eta$. The norms of all vectors in the list are at most one. As in Section~\ref{sec:clu0} a vector is \emph{made from} $u$, if it arises from $u$ by finitely many steps, each of which is a conditional expectation $E_X$ or a multiplication by a function of the spins with absolute value at most one.
\begin{enumerate}[label=(\Alph*)]
\item \emph{Locality, for all vectors.} $\|(1-E_{A^d})e^{-\tau H}E_A\|\le\varepsilon(d)$ for $\tau\ge\frac14$. For $F\in\mathcal G_B[a_1,b_1]$ with $b_1\le8y$ and $1\le B\le d^{1/100}$ one has $\|(1-E_{A^d})F(H)E_A\|\le\varepsilon(d)$, where $C$ depends on $a_1$ too. The same holds for $e^{-i\tau H}F(H)$, $|\tau|\le1$. (Proposition~\ref{clu0:smooth} and Corollary~\ref{clu0:ql}. There the exponents are $\frac2{45}$ for $e^{-\tau H}$, and $\frac1{45}$ for $F(H)$ with a factor $B^{-1/2}$. For $B\le d^{1/100}$ this leaves the exponent $\frac1{45}-\frac1{200}=\frac{31}{1800}>\frac1{60}$.)
\item \emph{Conditional expectations, for vectors of bounded energy.} Let $v$ have energies at most $8y$ and be near $A$ with the error $\eta$. Let $w$ arise from $v$ by $q$ conditional expectations $E_X$, where the sets $X$ in the row are arbitrary. Then $w$ is near $A^{qd}$ with the error $q\,\varepsilon(d)+\eta$. (Proposition~\ref{clu0:local}(ii), used $q$ times for $E_Av$, which is made from the projection of $v$ to $A^{qd}$. For $q\ge1/\varepsilon(d)$ there is nothing to show, and for smaller $q$ the radius of $A^{qd}$ is allowed.)
\item \emph{Mixing in the vacuum.} Let $X,U,U'$ be disjoint sets in the row, where $U$ lies in the ball and $U'$ has distance at least $d$ from $U$. The distance in total variation between the law of $(\sigma_U,\sigma_{U'})$ given $\sigma_X$ and the product of its two marginals, given $\sigma_X$, has a mean of at most $\exp(-d^{1/6})$. The same holds for more than two sets in the ball with mutual distances of at least $d$. (Lemma~\ref{clu0:vacuum}(i) for the pins on $X\cup U'$ and on $X$.)
\item \emph{Rare events.} Let $v$ have energies at most $8y$ and be near the ball with the error $\eta$, and let $w$ be made from $v$. If $0\le F\le1$ is any function of the spins with $\E[F]\le\exp(-\frac13d^{1/6})$, then $\E[F|w|^2]^{1/2}\le\varepsilon(d)+\eta$. We say that $w$ does not \emph{see} the event, if $F$ is the indicator of an event. (Lemma~\ref{clu0:clean}.) There is a second form for \emph{all} vectors. If $F$ is a function of the spins in the ball with this bound for $\E[F]$, then $\|F^{1/2}e^{-\tau H}\|\le\varepsilon(d)$ for $\tau\ge\frac14$, and so $\|\varphi(H)F^{1/2}\|\le\varepsilon(d)$ for all functions $\varphi$ with $|\varphi|\le1$ and support in $[0,8y]$. (Corollary~\ref{rare:states}(i).)
\item \emph{Product maps.} Let $A_1,\dots,A_n$ and $C_1,\dots,C_n$ be regions with $A_i^{c_0d}\subset C_i$, and let the sets $C_i$ have mutual distances of at least $c_0d$. Here $c_0\in(0,\frac14]$ is fixed, and the constants depend on it. Let $A$ be the union of the $A_i$. We use the maps of Section~\ref{clu0:prod}. The raw product map $\mathcal J^0$ reads a function of the spins on the sets $C_i$ in $n$ independent copies as a function in one system, and multiplies it by the indicator of an event $\mathcal G$. This is the event that the density $\varrho$ of the law of these spins, with respect to the product of the $n$ laws, differs from one by at most $e^{-c\hat d}$, where $\hat d$ is any number between $c_0d$ and the smallest distance of the sets $C_i$, and $c$ is small. So one and the same map can be used for different $d$. (Sets $C_i$ that are empty are left out here. If fewer than two sets remain, then $\varrho=1$.) The complement of $\mathcal G$ has a probability of at most $e^{-c'd}$, in one system and in the copies. (For a general vector the projection to the spins on the sets $C_i$ comes first.) If nothing else is said, then $C_i=A_i^{D/3}$ for regions with mutual distances of at least $D$. So $\|\mathcal J^0\|\le1+e^{-cd}\le2$ for all vectors, and for $k$ independent rows the norm is at most $(1+e^{-cd})^k\le2$. Vectors of bounded energy near the ball, and vectors made from them, do not see the complement of $\mathcal G$, neither in one system nor in the copies, by (D). So $\mathcal J^0$ preserves scalar products of such vectors near $A_1\times\dots\times A_n$, up to $\varepsilon(d)+C\eta$. Every $v$ of bounded energy near $A$ is $\mathcal J^0v_\otimes$ up to such an error, where $v_\otimes$ is $E_Av$, read in the copies and multiplied by the indicator of the event $\mathcal G$ for the sets $A_i$, $\|v_\otimes\|\le2$. Moreover $e^{-\tau H}\mathcal J^0f=\mathcal J^0e^{-\tau(H_1+\dots+H_n)}f$ up to $\varepsilon(d)$ for $\tau\ge\frac14$ and \emph{all} $f$ on $A_1\times\dots\times A_n$, and the same holds for $F(H)$ and $F(H_1+\dots+H_n)$ with $F$ as in (A). So $f$ lives on the sets $A_i$, and the same map $\mathcal J^0$, which reads the sets $C_i$, stands on both sides. (Proposition~\ref{clu0:products} and Corollary~\ref{clu0:enlarge}.)
\item \emph{Functionals at positive times.} Let $\mathsf A$ be a square integrable function of the field over $G$ at times in $[\frac14,\theta]$, $1\le\theta\le r$. Then $\|(1-E_{G^d})\mathsf A\Omega\|\le\varepsilon(d)(\E|\mathsf A|^2)^{1/2}$. For times in $[s,\theta]$ with a fixed $s>0$ this holds with a constant $C$ that depends on $s$. (Proposition~\ref{clu0:smooth}.)
\item \emph{An empty collar.} There is a number $n_1$ that depends on $y$ only, with the following property. Let $q>2n_1$, $\varrho\ge C_q$, and let $B$ be a ball of radius $r\ge\varrho$ with $\log r\le c_q\,\varrho^{1/50}$. Let $\mathcal C_1,\dots,\mathcal C_q$ be sets of tiles such that every ball of radius $\varrho^{1/2}$ meets at most two of them, and let $Q_i$ be the conditional expectation given the spins in $2B\setminus\mathcal C_i$. Then $\|(1-Q_q)\cdots(1-Q_1)f\|\le\|(1-E_B)f\|+\exp(-\varrho^{1/50})$ for all $f$ with energies at most $6y$. (Corollary~\ref{balls:collars} for $T=\varrho^{1/50}$ and $N_1=1$.)
\item \emph{Boosts.} Lemma~II.4.1 and the first bound in Proposition~II.4.2 hold without change. The bound \textup{(II.4.1)} holds with $\varepsilon(\varsigma)$ on the right side, and Proposition~II.4.3 with $\varepsilon(d)$, for \emph{all} $g$ on $B\times B'$. Here too the product map may read any sets as in (E). The same is true for translations and rotations of the plane that move each point of the ball by at most $\frac{c_0}4d$. (Section~\ref{sec:boosts0} with $\delta_0\in(\frac1{60},\frac1{45})$. There the product map is the one in (E). The number $s$ is fixed, except in the first bound of Proposition~II.4.2, which holds for $0<s\le r$.)
\end{enumerate}
For $n$ regions, or for vectors in $k$ independent copies, the energy bound is the one for the sum of the energies. Then (A) to (F) and (H) hold for $d^{\,\mathsf a}\ge C\log(nkr)$, where $C$ does not depend on $n$ and $k$. (See Remark~\ref{clu0:copies}.) In (G) the constants may depend on $k$. We use it for $k\le n_0$ only, and $n_1$ stands for the largest of the numbers for these $k$. All bounds for norms also hold in one factor of a product, with the other factors as spectators. The compactness in Lemma~II.4.1 is claimed only if every factor is localized, as in \cite{PartTwo}.

\subsubsection{Long times}
Proposition~II.4.4 compares the evolution at a long real time with $e^{-xH}$ for large $x$, and needs errors that are much smaller than $e^{-x}$. They are not available here. We go in steps of length one instead. The point is that the errors of the steps are added and not multiplied.

\begin{lemma}\label{use:propagation}
Let $v\in\cH\ominus\C\Omega$ have energies at most $E\le7y$, $\|v\|\le1$, and be near $A$ with the error $\eta$, where $A$ is a region in the ball of radius $r$. Let $t\ge0$, let $j\ge\max(t,1)$ be an integer, and $d\ge4$ with $d^{\,\mathsf a}\ge C\log(r+jd)$.
\begin{enumerate}
\item $\|(1-E_{A^{jd}})\,e^{-itH}v\|\le\eta+j\,\varepsilon(d)$.
\item Let $E<E'\le8y$, and let $\varphi_1$ be a fixed Gevrey cutoff with values in $[0,1]$ that is one on $[m,E]$ and has its support in $(0,E')$. The vector $v'=\varphi_1(H)E_{A^{jd}}e^{-itH}v$ is in $\cH\ominus\C\Omega$, it has energies at most $E'$ and a norm of at most one, and $\|v'-e^{-itH}v\|\le\eta+j\,\varepsilon(d)$. It is near $A^{jd+d'}$ with the error $\varepsilon(d')$ for every $d'\ge d$.
\end{enumerate}
Here $C$ in $\varepsilon(d)$ and $\varepsilon(d')$ depends on $\varphi_1$ too. The same holds for $k$ independent copies with $H_1+\dots+H_k$ and products of regions, if $d^{\,\mathsf a}\ge C\log(kr+kjd)$.
\end{lemma}
\begin{proof}
Let $\tau=t/j\le1$ and $\mathsf T=e^{-i\tau H}\varphi_1(H)$, with $\varphi_1$ as in (ii). Put $g_0=E_Av$ and $g_{q+1}=E_{A^{(q+1)d}}\mathsf Tg_q$. Then $\|g_q\|\le1$. The vectors $v_q=e^{-iq\tau H}v$ satisfy $v_{q+1}=\mathsf Tv_q$, so
\[
 v_{q+1}-g_{q+1}=\mathsf T\,(v_q-g_q)+(1-E_{A^{(q+1)d}})\,\mathsf Tg_q .
\]
The operator $\mathsf T$ has norm at most one. By (A) the last term is at most $\varepsilon(d)$, since $g_q$ is a function of the spins on $A^{qd}$. (Neighborhoods are rounded to tiles, so we use (A) with the distance $d-2$. This changes $\varepsilon(d)$ by a bounded factor only.) So $\|v_j-g_j\|\le\|v_0-g_0\|+j\varepsilon(d)$. As $g_j$ is a function of the spins on $A^{jd}$, this proves (i). In (ii) we have $\varphi_1(H)e^{-itH}v=e^{-itH}v$, which gives the first bound, and the second one is (A). By Lemma~II.4.1 $v'$ is in $\cH$.
\end{proof}
Here we need (A) for all vectors, since the $g_q$ do not have bounded energy. If $\|v\|\le q$, then the bounds are $\eta+jq\,\varepsilon(d)$ and $q\,\varepsilon(d')$. In (ii) the two distances have different purposes. The error depends on $d$, which will be a small power of the time. The tails of $v'$ depend on $d'$, which will be a fixed fraction of the radius of the last ball. So $e^{-itH}v$ is close to a vector with much smaller tails, that is, to a state in the sense of \cite{PartTwo}. The bound $E'$ is chosen a little above $E$.

\subsubsection{The asymptotic velocities, after \cite[Section~II.5]{PartTwo}}\label{use:five}
\emph{The exponents.} Let $\mathsf b=\mathsf a/10$. In Section~II.5 a number was called exponentially small if it is at most $Ce^{-ct^{1/20}}$. Here it is so if it is at most $Ce^{-ct^{\mathsf b}}$. In the rest of this section a \emph{state} on a region is a state in the sense of Section~II.5.1, with this new meaning. We take $\delta$ so small that $20\delta\le\mathsf b$. All regions have a radius of at most $t^C$, so for $d\ge t^{c'}$ with a fixed $c'>0$ the condition $d^{\,\mathsf a}\ge C\log r$ holds. The distances that occur are at least $ct^{1/5}$, and $\varepsilon(ct^{1/5-\mathsf b})$ is exponentially small, also with a power of $t$ as a factor, because $\mathsf a(\frac15-\mathsf b)>\mathsf b$. In \eqref{use:smooth} below the integer $s$ is at most $t^{\mathsf b/2}$ in place of $t^{1/60}$:
\begin{equation}\label{use:smooth}
 v=e^{-sH}w,\qquad w=\varphi(H)e^{sH}v,\qquad\|w\|\le e^{Cs},\qquad1\le s\le t^{\mathsf b/2}.
\end{equation}
By (A), used $s$ times for a fixed function and the distance $d/s$, $w$ is near $A^d$ with an exponentially small error for every $d\ge t^{1/5}$, if $v$ is a state on $A$. Moreover $w$ has energies at most $8y$. So $w$ is $e^{Cs}$ times a vector to which (B) and (D) apply. A \emph{controlled} vector may differ from a state by $C_0e^{-t^{\delta_1}}$, $\delta_1=\frac14\mathsf a\delta$, in place of $C_0e^{-t^{\delta/5}}$. This is smaller than any power of $1/t$, and nothing else is used.

\emph{Conventions of Section~II.5.1.} The raw product map is the one in (E). In \cite{PartTwo} it is a bijection on functions, and here it is so only up to rare events. The statements there about states remain true: product maps are almost isometric on states, they commute with cutoffs in the energy up to exponentially small errors, and they are associative on states. It also does not matter which sets $C_i$ a map reads. Indeed let $x$ be a state on the product of the regions $A_i$, and consider two maps that read the sets $C_i$ and $C_i'$, with the events $\mathcal G$ and $\mathcal G'$. Up to an exponentially small error $x$ is a function on $A$. Then the images are $\one_{\mathcal G}x$ and $\one_{\mathcal G'}x$, and their difference consists of $\one_{\mathcal G}\one_{\mathcal G'^{\rm c}}x$ and of a term with $\mathcal G$ and $\mathcal G'$ exchanged. Let $F$ be $\one_{\mathcal G}$ times the conditional probability of $\mathcal G'^{\rm c}$ in one system, given the spins on the sets $C_i$. On $\mathcal G$ the density of the law of these spins with respect to the copies is between $\frac12$ and $2$. So the square of the norm of the first term is at most $2\,\E_\otimes[F|x|^2]$, and $\E_\otimes[F]\le2\,\Pp(\mathcal G'^{\rm c})$. By (D) in the copies this is exponentially small. Here we used only that $A_i\subset C_i$ and $A_i\subset C_i'$. So $C_i=A_i$ is allowed in this comparison. The number of the regions is at most $t^C$, and this is allowed in (A) to (F) and (H). (In Section~\ref{use:six} it is at most $e^{CL^\kappa}$, and this is allowed by the choice of $\kappa$ there.)

\emph{Associativity.} Let $x$ be a state on the product of regions $A_{ij}$, and $U_i=\bigcup_jA_{ij}$. As in \cite{PartTwo} we regroup each part of $x$ by itself and leave out the factors that are in the vacuum. A group all of whose factors are in the vacuum does not occur. In the first step we read $x$ for every $i$ as a function in one system, with a map that reads sets $C_{ij}\supset A_{ij}$. In the second step we read the result as a function in one system, with a map that reads sets $D_i$ with $U_i^{c_0d}\subset D_i$ as in (E). The event of the first step may depend on spins outside of the sets $D_i$, and the second step begins with the projection to the spins on the $D_i$. So we change the first step before. Up to an exponentially small error $x$ is a function of the spins on the $A_{ij}$. By the comparison above, used for one group after the other with the other groups as spectators, the first step may read the sets $A_{ij}$ themselves. Then its result is $\one_{\mathcal G_1}x$, where the event $\mathcal G_1$ is the intersection of the events of the groups and depends on the spins on the sets $U_i\subset D_i$ only. The projection in the second step acts as one on this function, and the second step gives $\one_{\mathcal G_2}\one_{\mathcal G_1}x$ with its event $\mathcal G_2$. We compare this with $\one_{\mathcal S}x$, where $\mathcal S$ is the event of the map that reads the sets $A_{ij}$ in one step. Let $\Pp$ be the law in one system, $\mathsf Q_1$ the one with independent groups, and $\mathsf Q_2$ the one with independent factors. On $\mathcal G_2$ the density of $\Pp$ with respect to $\mathsf Q_1$, for the spins on the sets $D_i$, is at most $2$. On $\mathcal G_1$ the density of $\mathsf Q_1$ with respect to $\mathsf Q_2$, for the spins on the sets $U_i$, is the product of the densities of the groups. Each of them is at most $1+e^{-cd}$, and $e^{cd}$ is much larger than the number of the groups. So the product is at most $2$. On $\mathcal S$ the density of $\Pp$ with respect to $\mathsf Q_2$, for the same spins, is between $\frac12$ and $2$. Hence
\begin{equation}\label{use:assoc}
\begin{aligned}
 \int\one_{\mathcal G_1\cap\mathcal G_2}\one_{\mathcal S^{\rm c}}\,|x|^2\,d\Pp&\le2\int\one_{\mathcal G_1}\one_{\mathcal S^{\rm c}}\,|x|^2\,d\mathsf Q_1\le4\int\one_{\mathcal S^{\rm c}}\,|x|^2\,d\mathsf Q_2,\\
 \int\one_{\mathcal S}\one_{\mathcal G_1^{\rm c}\cup\mathcal G_2^{\rm c}}\,|x|^2\,d\Pp&\le2\int F\,|x|^2\,d\mathsf Q_2,\qquad F=\one_{\mathcal S}\,\Pp\big(\mathcal G_1^{\rm c}\cup\mathcal G_2^{\rm c}\mid\text{the spins on the sets }U_i\big).
\end{aligned}
\end{equation}
The mean of $F$ for $\mathsf Q_2$ is at most $2\,\Pp(\mathcal G_1^{\rm c}\cup\mathcal G_2^{\rm c})$. By (E) this and $\mathsf Q_2(\mathcal S^{\rm c})$ are as small as (D) requires. The function $x$ is made from a state. So by (D) in the copies both lines of \eqref{use:assoc} are exponentially small, and $\one_{\mathcal G_2}\one_{\mathcal G_1}x-\one_{\mathcal S}x$ is too. By the comparison above the map in one step may read any other sets. At last consider the cutoffs in the energy. The function $\one_{\mathcal G_1}x$ lives on the sets $U_i$. If the first step ends with a cutoff in the sum of the energies of the groups, we exchange it with the second raw map, by (E), which holds for all vectors. If it ends with one cutoff for each group, we remove these cutoffs before the comparison above. For this we use (E) for the first maps, with the larger sets that they read at first, and the fact that the cutoffs do not change $x$. Then all cutoffs that are left stand on the left side of the raw map in one step. By (E) they can be exchanged with this map, and they do not change $x$. So our product maps are associative on states, up to exponentially small errors. The vacuum of a factor is the constant function. If one leaves it out, the density for fewer regions occurs in place of the one for all regions. This is again a change on an event that states do not see. If a vector $x$ is orthogonal to the vacuum in one factor, then the mean of $\mathcal J^0x$ in the vacuum is exponentially small relative to $\|x\|$, for \emph{every} $x$: it is the mean of $(\varrho\one_{\mathcal G}-1)x$ in the independent copies, and by (E) the function in brackets is at most $e^{-cd}+\one_{\mathcal G^{\rm c}}$ in absolute value, so its second moment is exponentially small. The maps $\mathcal J=\varphi_E(H)\mathcal J^0$ remove this mean, as in \cite{PartTwo}.

\begin{enumerate}[label=(\alph*)]
\item \emph{Lemma~II.5.1, translations in space and rotations.} Write $v=e^{-H}w$ with \eqref{use:smooth} for $s=1$. By Lemma~II.4.1 $e^{-H}E_{A^d}w$ is the limit of vectors of functionals over $A^{d+1}$ at times in $(\frac12,\frac32)$ with second moments of at most $\|w\|^2$. The moved functionals live at the same times. So (F) replaces Lemma~II.2.1. For (ii) use (H) for the projection of $\varphi(H_\otimes)e^{H_\otimes}x$ to the spins on the sets $A_i^d$, as for the boosts in (c).
\item \emph{Lemma~II.5.1, translations in time.} Let $d=\frac18t^{1/4}$ and $x'=\varphi(H_\otimes)e^{H_\otimes}x$. The vectors $w$ and $x'$ are near $A^d$ and $A_1^d\times\dots\times A_k^d$ with exponentially small errors. These errors must not enter the two functions of $\zeta$ in the proof, because there a bound is raised to a small power. So we use these functions for the projections $w_1=E_{A^d}w$ and $x_1'=(E_{A_1^d}\otimes\dots\otimes E_{A_k^d})x'$, as in \cite{PartTwo}. These vectors do not have bounded energy, but (A) and (E) hold for all vectors. The map $\mathcal J^0$ is still the one for the regions $A_i$. It reads neighborhoods of a width of at least $\frac13t^{1/3}$ of these regions, and $x_1'$ lives on the sets $A_i^d$. So this is a case of (E). So for real $\zeta\in[\frac14,d]$ the functions are at most $t^C\varepsilon(cd)$. Seen from $1+i\tau$, $|\tau|\le t^{4\delta}$, the segment $[\frac14,d]$ has harmonic measure at least $c/(1+|\tau|)$. So the functions are at most $t^C\varepsilon(cd)^{ct^{-4\delta}}$ there, and this is exponentially small, since $\frac{\mathsf a}4-4\delta>\mathsf b$. Now we go back to $v$ and $x$. For (i) note $\|e^{-(1+i\tau)H}(w-w_1)\|\le\|w-w_1\|$. For (ii) we have, up to exponentially small errors, $v=\mathcal J^0x=\mathcal J^0e^{-H_\otimes}x_1'=e^{-H}\mathcal J^0x_1'$, by (E). Apply the unitary operator $e^{-i\tau H}$, use the bound at $1+i\tau$, and replace $x_1'$ by $x'$ in $\mathcal J^0e^{-(1+i\tau)H_\otimes}x_1'$.
\item \emph{Lemma~II.5.1, boosts.} The functional of $e^{\zeta K_u}e^{-H}w'$, $w'=E_{A_j^d}w_j$, with real $\zeta$ lives at times of at least $\frac14$. So (F) gives the bound on the real segment, for all vectors $w'$. The recursion becomes $\eta_{j+1}\le C\eta_j+t^C\varepsilon(cd)^c$ with $d=t^{1/4-4\delta}$, and after $Ct^{3\delta}$ steps the error is exponentially small, since $3\delta<\mathsf b$. For (ii) use (H) with $g=Ex_j'$, where $E$ is the projection to the spins near the regions. In (H) the function $g$ need not have bounded energy. We need the result at $\zeta=0$ and at $\zeta=ia$ only. By Lemma~II.4.1 the vectors $e^{-H}\mathcal J^0g$ and $e^{-H_\otimes}g$ are in $\cH$ and in $\cH^{\otimes k}$, where the operators $e^{iaK}$ are defined and unitary. So the difference of $x_j=e^{-H_\otimes}x_j'$ and $e^{-H_\otimes}g$, which is exponentially small, stays so.
\item \emph{Lemma~II.5.1, the vector $x$.} Here $w_\otimes$ is the vector that belongs to $w$ in (E). Then $x=\varphi_E(H_\otimes)e^{-H_\otimes}w_\otimes$, and $\mathcal J^0x=v$ up to an exponentially small error by (E). It remains to see that $x$ is near $A_1\times\dots\times A_k$ itself. We know that it is near $A_1^{2d}\times\dots\times A_k^{2d}$. Let $\bar E=E_{A_1}\otimes\dots\otimes E_{A_k}$. Let $\varrho$ and $\mathcal G$ be the density and the event in the definition of $\mathcal J^0$, and let $\varrho_A$ and $\mathcal G_A$ belong in the same way to the sets $A_i$ themselves. We may assume that $x$ is a function of the spins that $\mathcal J^0$ reads. This changes $x$ by an exponentially small vector, and $\bar Ex$ not at all. Given the spins on $A=\bigcup A_i$, the law of the other spins in one system has the density $\varrho/\varrho_A$ with respect to the law in the copies. So
\[
 E_A\mathcal J^0x=\varrho_A^{-1}\,\bar E[\varrho\,\one_{\mathcal G}\,x],\qquad\big|E_A\mathcal J^0x-\bar Ex\big|\le C\,\bar E\big[(e^{-cd}+\one_{\mathcal G^{\rm c}})|x|\big]\quad\text{on }\mathcal G_A .
\]
The right side is a function on $A$, and on $\mathcal G_A$ its norm in one system is at most $\sqrt2$ times the one in the copies. So by (D) for $x$ in the copies $E_A\mathcal J^0x-\mathcal J^0\bar Ex$ is exponentially small on $\mathcal G\cap\mathcal G_A$. On the complement of $\mathcal G\cap\mathcal G_A$ we estimate the two vectors one by one. The vector $E_A\mathcal J^0x$ is $E_Av$ up to an exponentially small error, and by (D) in the one system $E_Av$ does not see this event. The vector $\mathcal J^0\bar Ex$ is zero outside of $\mathcal G$. On $\mathcal G\setminus\mathcal G_A$ its norm is at most $\sqrt2$ times the norm of $\one_{\mathcal G_A^{\rm c}}\bar Ex$ in the copies, and $\bar Ex$, which is made from $x$, does not see $\mathcal G_A^{\rm c}$ there. Hence $E_A\mathcal J^0x-\mathcal J^0\bar Ex$ is exponentially small. The vector $x-\bar Ex$ does not see rare events either. So $\mathcal J^0$ is almost isometric on it, and the rest is as in \cite{PartTwo}.
\item \emph{Lemma~II.5.2, and Lemmas~II.5.5 to~II.5.8.} In the first proof take $s$ equal to the integer part of $t^{\mathsf b/2}$. The bound $2e^{-s}$ is negligible. The other proofs use the preceding results only.
\item \emph{Grids, Lemmas~II.5.3 and~II.5.4, Proposition~II.5.9.} The projection $Q_G$ is now the conditional expectation given the spins in $10B_t$ outside of the collar. By (G) with $\varrho=t^{1/2}$ Lemma~II.5.3 holds with $\mathsf m>2n_1+2$ grids. The number $n_1$ is larger than in \cite{PartTwo}, but it is a constant. In its last claim conditional expectations are applied to a state, one after the other, and (B) gives the localization. Then $\varphi_E(H)$ follows, and (A) applies to every vector.

For Lemma~II.5.4 let $v_1$ and $v_2$ be the two functions there, which are equal to the state $v$ up to exponentially small errors. Given $W$ they depend on the spins in two sets $U$ and $U'$ at a distance of at least $t^{1/4}$. Let $\varrho_W$ be the density of the law of $(\sigma_U,\sigma_{U'})$ given $W$ with respect to the product $\mu'_W$ of its marginals. By (C) the event $\mathcal B=\{|\varrho_W-1|>e^{-t^{\mathsf b}}\}$ is rare, both in the vacuum and for the law $\mu'_W$, averaged over $W$. (If $\varrho$ is the density of a law with respect to another one at the distance $\epsilon$ in total variation, then $|\varrho-1|>\epsilon^{1/2}$ has a probability of at most $2\epsilon^{1/2}$ for the second law and $4\epsilon^{1/2}$ for the first one.) Hence
\[
 |\E\Cov(\bar v_1,v_2\mid W)|\le e^{-t^{\mathsf b}}+\E\big[\one_{\mathcal B}|v_1|^2\big]^{1/2}\E\big[\one_{\mathcal B}|v_2|^2\big]^{1/2}+\E\big[F_1|v_1|^2\big]^{1/2}\E\big[F_2|v_2|^2\big]^{1/2},
\]
where $F_1$ is the probability of $\mathcal B$ if $\sigma_{U'}$ is chosen from its law given $W$ and independently of $\sigma_U$, and $F_2$ is defined in the same way. These are functions of the spins in the row with values in $[0,1]$, and by (C) their means are at most $\exp(-ct^{1/24})$. So by (D) for $v$, and since $v_1-v$ and $v_2-v$ are exponentially small, the right side is exponentially small. The rest of the proof does not change.

The map $\mathcal J_G$ reads the cores of the tiles. (Here the tiles are those of the grid $G$ in \cite{PartTwo}, and not the ones of side one.) An inner state lives on the sets $T^\circ$, and the neighborhoods of $T^\circ$ of the width $\frac18t^{7/20}$ lie in the cores. So this is a case of (E) too, with a distance of the order $t^{7/20}$. For \emph{every} vector $x$ the vector $\mathcal J_Gx$ is $\varphi_E(H)$ applied to a function of norm at most $2\|x\|$ of the spins in the cores. So by (A) it is good for $G$, in the sense of \cite{PartTwo}, with a smaller collar. In the second claim of Proposition~II.5.9(iv) the vector $x$ is in the vacuum in all tiles outside of a set $S$ of tiles, and one needs a function of the spins in the cores of $S$ alone. The indicator in $\mathcal J^0$ depends on the cores of all tiles. So we need one more step. Let $g$ be the function of the spins in the cores of $S$ with $\mathcal J^0x=\one_{\mathcal G}g$, and let $\mathcal G_S$ be the event in (E) for these cores only. Then
\begin{equation}\label{use:cuts}
 \one_{\mathcal G}g-\one_{\mathcal G_S}g=\one_{\mathcal G_S^{\rm c}}\big(\one_{\mathcal G}g\big)-\one_{\mathcal G^{\rm c}}\big(\one_{\mathcal G_S}g\big).
\end{equation}
The vacuum factors of $x$ are constants. So the norm of $g$ for the product law of the cores of $S$ alone is the same as the one for all cores, and it is at most $\|x\|$. The functions $\one_{\mathcal G}g$ and $\one_{\mathcal G_S}g$ have norms of at most $2\|x\|$ in the one system. So by the second form of (D)
\begin{equation}\label{use:localmap}
 \big\|\mathcal J_Gx-\varphi_E(H)\,\one_{\mathcal G_S}g\big\|\le\varepsilon(t^{1/4})\,\|x\|
\end{equation}
for \emph{every} such $x$, whether it is a state or not. Now (A) gives the claim. For the inverse map let $v$ be a state on $tD$ that is good for $G$, let $A$ be the set on which it lives as a good state, and let $w_0=\varphi(H)e^Hv$ and $d=\frac18t^{1/4}$. By (d) $\iota_Gv=\varphi_E(H_\otimes)e^{-H_\otimes}w_\otimes$, where $w_\otimes$ is the function $E_{A^d}w_0$, read in the copies and multiplied by the indicator of the event for all tiles. First we use that $w_0$ has bounded energy. By (A) it is near $(tD)^d$. So by Proposition~\ref{clu0:local}(ii) $E_{A^d}w_0$ is a function $g$ of the spins in the tiles near $tD$ only, up to an exponentially small error. Let $S$ be the set of these tiles. Only now we read $g$ in the copies. There $\one_{\mathcal G}g$ and $\one_{\mathcal G_S}g$ have norms of at most $2\|g\|$, where $\mathcal G$ and $\mathcal G_S$ belong to the sets $A^d\cap T$. By \eqref{use:cuts} and the second form of (D) in the copies $e^{-H_\otimes}$ maps their difference to an exponentially small vector. The function $\one_{\mathcal G_S}g$ is constant in the factors of all other tiles, and $\varphi_E(H_\otimes)e^{-H_\otimes}$ does not change this. So $\iota_Gv$ is in the vacuum in the tiles far from $tD$, up to an exponentially small error. The rest of the proof of Proposition~II.5.9 does not change.
\item \emph{Seeds, and tails of boosted vectors: Lemmas~II.5.10 and~II.5.11.} Let $v$ be a seed at $t_1$ and $t\ge t_1$. By (A) $e^{-it_1H}v$ is near $\frac{21}{10}B_{t_1}$ with an error that is exponentially small in $t_1$. We need more, an error that is small in terms of $t$. The vector $\varphi_1(H)e^{-H}E_{2B_{t_1}}g$ is near the ball with the radius $2t_1^{1+\delta}+\frac14t^{1+\delta}$ with the error $C\varepsilon(\frac14t^{1+\delta})$, also by (A). Now use Lemma~\ref{use:propagation} for the time $t-t_1$ with $j=\lceil\max(t-t_1,1)\rceil$ and $d=\frac14t^\delta$: the vector $e^{-itH}v$ is near $\frac52B_t$ with the error $C\,t\,\varepsilon(\frac14t^\delta)\le e^{-2t^{\delta_1}}$ for large $t$. By part (ii) of the lemma, with $E=4y$, $E'=\frac92y$ and $d'=\frac14t^{1+\delta}$, it differs by such an error from a state on $3B_t$. This is uniform in $t_1\le t$. For $u\in\mathcal D$ argue in the same way from the time $0$, with $E=2y$ and $E'=3y$: by (A) $u$ is near the ball with the radius $\frac14t^{1+\delta}$ with the error $C_u\,\varepsilon(ct^{1+\delta})$. This is (i) of Lemma~II.5.10. In (ii) use (A), and in (iii) use (F) for times in $[s,\theta]$, where $s>0$ depends on the local functional.

In Lemma~II.5.11 let first $\zeta$ be real, $|\zeta|<a$, and $k+1\le c_2s$. By Lemma~II.4.1 $e^{-(k+1)H}w$ is the limit of vectors of functionals with second moments of at most $\|w\|^2$. After the rotation these functionals live at times between $\frac14$ and $C(1+s)$, if $c_1$ is small, and over points at a distance of at most $1+\frac s4$ from $B$. So by (F) the parts of their vectors outside of $B^s$ are at most $C\varepsilon(\frac s2)\|w\|$. The bound passes to the weak limit, so $\|h_k(\zeta)\|\le C\varepsilon(\frac s2)\|w\|$ for real $\zeta$, uniformly in $k+1\le c_2s$. The function $h_k$ is analytic and bounded in the strip, as in \cite{PartTwo}. The harmonic measure of the base of the half strip gives $\|h_k(ib')\|\le C\exp(-c\,s^{\mathsf a})\|w\|$. With $N=c_3s^{\mathsf a}$ in the polynomial for $\varphi_0$ the first claim holds with $C\exp(-s^{\mathsf a/3})$ in place of $Ce^{-c\sqrt s}$. For the second claim apply it with $s=t^\delta$, and then Lemma~\ref{use:propagation} with $d=\frac14t^\delta$, $E=\frac72y$, $E'=4y$ and $d'=\frac14t^{1+\delta}$.
\item \emph{Large velocities: Lemma~II.5.16.} The first claim and the statement that the limits
\[
 \lim_{t\to\infty}a_\ell(t),\qquad a_\ell(t)=\langle1-\chi_\ell\rangle_t,
\]
exist and agree for all fixed $\ell\ge\ell_1$ are proved as before. In \cite{PartTwo} the common limit $a_\infty$ was shown to vanish with the help of a bound for the speed that is uniform in time. Here we argue as follows. Let $0<\delta'\le\delta$ be small. We claim that there are $C$ and $t_0$ such that
\begin{equation}\label{use:uniform}
 a_\ell(t)\le a_\ell(t_1)+Ct_1^{-\delta/2}\qquad\text{for all }t\ge t_1\ge t_0\text{ and }\ell_1\le\ell\le t_1^{\delta'} ,
\end{equation}
if $v\in\mathcal D$ is controlled from $t_0$ on. We have to look at the dependence on $\ell$ in the calculus. Where $\chi_\ell$ is not constant, $R_\sigma\le2\ell$, so $|k_c|\le C\ell^{1/2}$ for all points. There the first derivatives of the functions $u_a$ in $k$ and in $E$ are at most $C\ell^{1/2}$ and $C\ell$, their higher derivatives are at most $C\ell$, and the $\mathsf w_a$ are smooth functions of the $u_a$. So all derivatives of $\chi_\ell$ of order $j$ are at most $C_j\ell^{\,j}\le C_jt^{\delta'j}$. For $\delta'\le\delta$ these are the bounds of a symbol. The function $\chi_\ell$ is zero for $|k|\ge C\ell^{1/2}$ and not only for $|k|\ge C'$. This does not matter: the functions $F_S$ contain the cutoffs $\chi_T$, which restrict $k_T$ to $|k_T|\le Ct^\delta$ in any case, and all bounds up to Proposition~II.5.9 depend on the bounds for the derivatives only. (Lemma~II.5.7 is stated for functions with support in a ball of radius $Ct^{C\delta}$.) The function $\mathsf D\chi_\ell=\chi'(R_\sigma/\ell)\,\mathsf DR_\sigma/\ell$ is bounded uniformly in $\ell$, since $|\mathsf DR_\sigma|\le C(1+R_\sigma)$, and it is not negative for $\ell\ge\ell_1$. Its derivatives of order $j$ are at most $C_j\ell^{\,j}$ too. Indeed $\mathsf DR_\sigma=\sum_a\mathsf w_a\mathsf Du_a$. Where $R_\sigma\le2\ell$, all derivatives of $\mathsf Du_a$ are at most $C_j\ell$, and by the chain rule those of $\mathsf w_a$ of order $j$ are at most $C_j\ell^{\,j}$. So the derivatives of $\mathsf DR_\sigma$ of order $j$ are at most $C_j\ell^{\,j+1}$, and $\mathsf D\chi_\ell$ contains the factor $\frac1\ell$. In \textup{(II.5.4)} the remainder of second order of the substitution $k\mapsto k+\frac{p-k}{t+1}$ contains second derivatives of $\chi_\ell$ and two factors $|p-k|\le C\ell^{1/2}$. So it is $O(t^{-2}\ell^3)$, with derivatives of order $j$ that are larger by at most $C_j\ell^{\,j}$. So \textup{(II.5.4)}, with an error $O(t^{-3/2})$ that is uniform in $\ell\le t_1^{\delta'}$ if $\delta'$ is small, and the positivity in Proposition~II.5.9(iii) give $a_\ell(t+1)\le a_\ell(t)+C(t^{-1-\delta/2}+t^{-3/2})$. (In such inequalities we take real parts. By Proposition~II.5.9(iii) the imaginary parts are negligible.) Sum over $t$. This proves \eqref{use:uniform}.

Now let $\ell=t_1^{\delta'}$. By (A) the vector $v\in\mathcal D$ is near the ball with the radius $\frac14t_1^{1+\delta'/5}$, with an error of at most $C_v\,\varepsilon(ct_1)$. By Lemma~\ref{use:propagation}(ii) with $d=t_1^{\delta'/6}$, $E=2y$, $E'=3y$ and $d'=\frac14t_1^{1+\delta'/5}$ the vector $v_{t_1}$ is a state on the ball with the radius $t_1^{1+\delta'/5}$, up to an error that is smaller than any power of $1/t_1$. On configurations with $|\mathsf x_c|\le2t_1^{\delta'/5}$ for all $c$ we have $R_\sigma\le Ct_1^{2\delta'/5}<\ell$, and so $1-\chi_\ell=0$. By Proposition~II.5.9(iv) $a_\ell(t_1)$ is negligible. Let $t\to\infty$ in \eqref{use:uniform}. Since the limits agree for all $\ell$, we get $a_\infty\le2Ct_1^{-\delta/2}$ for all large $t_1$. So $a_\infty=0$. The claim for the norm follows with Proposition~II.5.9(iii), because $(1-\chi_\ell)^2\le1-\chi_\ell$.
\item \emph{Lemmas~II.5.12 to~II.5.15, Proposition~II.5.17, Theorem~II.5.18, Lemmas~II.5.19 and~II.5.20.} These use the calculus and controlled vectors only. In Lemma~II.5.19 a vector in $\mathcal D$ is localized in a ball of radius $t^{1/2}$ by (A).
\item \emph{Proposition~II.5.21.} Let a square $Z$ occur for $x$ and not for $x'$. (If only $x'$ has such a square, exchange the two vectors.) The different squares of the two collections together have positive distances. The product maps for $b_t$ and for $b_t'$ read neighborhoods of the sets $tZ_i$, and we choose the width of all of them to be the same small multiple of $t$, small in comparison with these distances. By the comparison of two maps in the conventions above this is allowed. The state $b_t$ is orthogonal to the vacuum in the factor of $Z$. The vector $\mathcal J_{D'}b_t'$ is, up to a small error, a function $g'$ of the spins in a set $W$ that has a distance of at least $ct$ from the neighborhood $U$ of $tZ$, and $g'$ is made from this vector. Let $V$ be the union of the other sets of spins that the product map for $b_t$ reads. It has a distance of at least $ct$ from $U$ too. We may assume that $b_t$ is a function of the spins on $U$ and $V$. Let $\mathcal G$ be the event in (E) for $U$ and the parts of $V$, and $\mathcal G'$ the one for the parts of $V$ alone. We compare two laws of the spins on $U\cup V\cup W$: their law $\mu_1$ in one system, and the product $\mu_2$ of its marginals on $U$ and on $V\cup W$. (The spins between these sets do not occur. Neighboring spins are never almost independent.) The scalar product is the mean of $\bar g'\one_{\mathcal G}b_t$ for $\mu_1$, up to a small error. The mean of $\bar g'\one_{\mathcal G'}b_t$ for $\mu_2$ is zero, since $b_t$ has mean zero in the factor of $Z$, and the other two functions do not depend on the spins in $U$. By (C) for $U$ and $V\cup W$, and by (E), there is an event $\mathcal B$ that is rare for $\mu_1$ and for $\mu_2$, such that outside of $\mathcal B$ the density of $\mu_1$ with respect to $\mu_2$ is close to one and both $\mathcal G$ and $\mathcal G'$ occur. So the difference of the two means outside of $\mathcal B$ is small. On $\mathcal B$ we use the Cauchy--Schwarz inequality for each of the two means. For $\mu_1$ the function $g'$ does not see $\mathcal B$ by (D). For $\mu_2$ integrate over the spins in $U$ first. Then $\one_{\mathcal B}$ becomes a function $0\le F_1\le1$ of the spins in $V\cup W$ with a small mean in one system, and (D) applies again. For $b_t$ we go to the copies. On $\mathcal G$ the law $\mu_1$ of the spins on $U\cup V$ has a density between $\frac12$ and $2$ with respect to the law in the copies, and on $\mathcal G'$ the same is true for $\mu_2$. So
\[
 \E_{\mu_1}\big[\one_{\mathcal B}\one_{\mathcal G}|b_t|^2\big]+\E_{\mu_2}\big[\one_{\mathcal B}\one_{\mathcal G'}|b_t|^2\big]\le2\,\E_\otimes\big[F_2|b_t|^2\big],
\]
where $F_2=\one_{\mathcal G}\,\mu_1(\mathcal B\mid\sigma_{U\cup V})+\one_{\mathcal G'}\,\mu_2(\mathcal B\mid\sigma_{U\cup V})$ and $\E_\otimes[F_2]\le2\mu_1(\mathcal B)+2\mu_2(\mathcal B)$. So (D) in the copies, for $\frac12F_2$, shows that this is small. Hence the scalar product tends to zero.

\emph{Rotations of the plane.} We do not use rotated grids. On one particle $\Omega_+$ is the identity, so let $k\ge2$, and let $x$ be adapted to $D$. The regions $tD_i$ lie in a ball of radius $Ct$ and have mutual distances of at least $ct$. In the proof of Lemma~II.5.20 there are states $b_t^0$ of the size $C\|x\|$ with $b_t^0-x_t\to0$ on the product of regions $tD_i'^{\,C\epsilon_1}$, where the closure of $D_i'$ is contained in $D_i$ and $\epsilon_1$ is small. So there is $c_1>0$ such that these regions have a Euclidean distance of at least $4c_1t$ from the complements of the $tD_i$. Let $U(\vartheta)$ be the rotation by the angle $\vartheta$, and $D^\vartheta$ the rotated sets. There is $c'>0$ such that for $|\vartheta|\le c'$ the rotation moves each point of the ball by at most $c_1t$, and by as little as (H) requires for the distances of the regions $tD_i$. By (H), used as in (c), $U(\vartheta)\mathcal J_Db_t^0$ and $\mathcal J_DU(\vartheta)^{\otimes k}b_t^0$ differ by an exponentially small vector. Here the map is the same on both sides. Now let $A_i$ be the set of the points of $tD_i\cap tD_i^\vartheta$ whose distances from the complements of $tD_i$ and of $tD_i^\vartheta$ are at least $c_1t$. By (F), applied in each factor to the rotated functionals as in (a), $U(\vartheta)^{\otimes k}b_t^0$ is a state of the size $C\|x\|$ on $A_1\times\dots\times A_k$. Both $\mathcal J_D$ and $\mathcal J_{D^\vartheta}$ read sets that contain the $A_i$. So by the comparison of two maps in the conventions above $\mathcal J_DU(\vartheta)^{\otimes k}b_t^0$ and $\mathcal J_{D^\vartheta}U(\vartheta)^{\otimes k}b_t^0$ differ by an exponentially small vector. The rotations commute with $H$. So part (ii) of Lemma~II.5.20, for $x$ and $D$ and for $U(\vartheta)^{\otimes k}x$ and $D^\vartheta$, gives $U(\vartheta)\Omega_+x=\Omega_+U(\vartheta)^{\otimes k}x$. The rotated sets $D_i^\vartheta$ and $D_i'^{\,\vartheta}$ have the same Euclidean radii and distances. So $c'$ is the same in each step, and a finite number of steps gives all rotations. For the boosts use the second part of (g).
\item \emph{Lemma~II.5.22, the time reflection, Theorem~II.5.23, Corollary~II.5.24.} No change. The complex conjugation $\Theta$ commutes with the new product maps, since the densities are real.
\end{enumerate}

\subsubsection{Slow states, after \cite[Section~II.6]{PartTwo}}\label{use:six}
\emph{Fibers.} In Section~II.6.1 replace the tails $q\,e^{-c_0\sqrt s}$ in the definition of $\mathfrak L_A(q,c_0)$ by $q\exp(-c_0s^{\mathsf a})$. Lemma~II.6.1 remains true. Indeed for $w\in E_{B'}\mathcal K$, $B'$ in a ball of radius $\varrho'$, (H) and the two constants theorem give $\|(1-E_{B'^s})K_ue^{-H}w\|\le C\varrho'^C\exp(-cs^{\mathsf a})\|w\|$ for all $s\ge0$. (For $s^{\mathsf a}<C\log\varrho'$ this is the bound without the projection, if the powers of $\varrho'$ are large enough.) The sums over $k$ and $j$ in the proof converge, since $\|w_{kj}\|\le C(1+k)^C\exp(-cj^{\mathsf a})\|v_k\|$ by (A), and their tails have the form claimed, because $(k+j+s)^{\mathsf a}\le k^{\mathsf a}+j^{\mathsf a}+s^{\mathsf a}$. In the proof of Lemma~II.6.2 the image of the unit ball under $\varphi_*(H)E_{B(0,\rho)}$ is contained in such a set by (A), which holds for all vectors.

\emph{Exponents.} In Section~II.6.2 replace $\kappa=\frac1{100}$ by $\kappa=\frac{\mathsf b}{10}$ and the exponent $\frac1{20}$ by $\mathsf b$. So a cell has a radius of at most $e^{2L^\kappa}$, a number is exponentially small if it is at most $Ce^{-cL^{\mathsf b}}$, and scales $L\le L'\le\exp(L^{\mathsf b})$ are compared. The condition $d^{\,\mathsf a}\ge C\log r$ holds for $r=e^{CL^\kappa}$ and $d\ge L^{1/5}$, because $\frac{\mathsf a}5>\kappa$. The numbers $e^{CL^\kappa}$ of sets of tiles are harmless, as $\kappa<\mathsf b$. We list the places where the exponents enter.
\begin{enumerate}[label=(\roman*)]
\item \emph{Collars} are used with $\varrho=L^{1/2}$ and balls of radius at most $e^{CL^\kappa}$, also for $k\le n_0$ independent rows. This is allowed in (G), since $\frac1{100}>\kappa$, and the error is exponentially small, since $\frac1{100}>\mathsf b$. If the radius of the ball is less than $\varrho$, take a larger ball in (G). The cutoffs $\varphi_E$ at the scale $L$ have Gevrey constants of at most $C\log L$, and this is allowed in (A).
\item \emph{Proposition~II.6.4(ii).} The cutoffs of the second decomposition have Gevrey constants of at most $CL^{\mathsf b}$. This is allowed in (A) for $d=cL^{1/4}$, because $\mathsf b\le\frac1{600}<\frac1{400}$. So they move supports by less than $L^{1/4}$, up to $e^{CL^\kappa}\varepsilon(cL^{1/4})$, and $\frac{\mathsf a}4>\mathsf b>\kappa$. By (f) above Lemma~II.5.4 holds for grids of different sides, in cells. In part (v) of the proposition the last claim uses that a product map reads a vector that is occupied near $D_z$ only as a function of the spins near $D_z$. This is \eqref{use:localmap}, for each component of the family as a whole, where $S$ is the set of all tiles that are allowed near $D_z$. The errors are relative to the norms of the components, so their squares are summed. The later statements on the localization of $S_L$, $S_L^+$ and of the maps in Lemma~II.6.12 follow from this one.
\item \emph{The first step of every map} is $\Pi\varphi_{E_1}(H)E_{B_z}$, applied to an arbitrary family. By (A) the result is a state on slightly larger cells. This is one of the places where a bound for all vectors is needed.
\item \emph{Lemma~II.6.6(ii).} There are at most $Ce^{CL_1^\kappa}$ cores in $k$ rows. This number is allowed, because (E) needs only $d^{\,\mathsf a}\ge C\log(nkr)$. The raw map is the tensor product of the raw maps of the $k$ rows, and in each row the density is the one for all cores together. By (E) the norm of this map is at most $(1+e^{-cd})^k\le2$, and on inner states scalar products are preserved up to an exponentially small error. The vacuum factors are treated as in Section~\ref{use:five}. If a vector has to be orthogonal to the vacuum in each row, apply the projection onto these vectors. It changes $\mathcal J_kx$ by an exponentially small part only, if $x$ is occupied in at least one tile of each row, by the bound for the mean of $\mathcal J^0x$ there.
\item \emph{The tower.} A vector $u_t$, $u\in\mathcal D$, $0\le t\le t_*+1$, is a state on the ball $B_*$ up to an error of at most $e^{-t_*^{\delta_1}}$, by Lemma~\ref{use:propagation}(ii) with $j=\lceil t_*+1\rceil$, $d=ct_*^{\delta}$, $E=2y$, $E'=3y$ and $d'=ct_*^{1+\delta}$. (In \cite{PartTwo} the error was $e^{-t_*^{\delta/6}}$.) The numbers $\rho_i$ satisfy $\rho_{i+1}\le(C\log\rho_i)^{3/\kappa}$, a decrease that is faster than any power, and this is all that is used.
\item \emph{Lemma~II.6.12.} The states $b_z^{(i)}=\varphi_*(H)E_{B(z,C'L_*)}g_z^{(i)}$ are localized by (A) for all $g_z^{(i)}$. The tails at the scale $\lambda=\sigma_i^{2/5}$ are at most $C\exp(-\sigma_i^{2\mathsf b/5})\|g_z^{(i)}\|$, and the number of the $z$ is at most $Ce^{2\sigma_i^\kappa}$ with $\kappa<\frac{2\mathsf b}5$. The $r_z'$ of one class are vectors of bounded energy, orthogonal to the vacuum, near balls at mutual distances of at least $\lambda$. By (C) and (D), for two balls at a time, their scalar products are at most $C\exp(-c\lambda^{\mathsf b})$ times the product of their sizes. The sum of these errors over all pairs contains the number of the $z$ as a factor only, and is small enough. The same argument holds for the vectors $r_z''$, with balls of radius $C\sigma_i$ at mutual distances of at least $\sigma_i$.
\item \emph{Proposition~II.6.13} uses Lemma~\ref{use:propagation} in place of Proposition~II.4.4, see (v). The slow vectors in the limit $L\to\infty$ are controlled as in Section~\ref{use:five}.
\end{enumerate}
All other steps of the section use the calculus at the scale $L$, the representation of the Poincar\'e group, and the geometry of the configurations. So Theorem~II.6.15 and Corollary~II.6.16 hold for the pure phase.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}